\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=158mm,textheight=243mm,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,microtype,needspace,array,tabularx,graphicx}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning,fit,decorations.pathreplacing}
\usepackage{xurl,etoolbox,float,fancyvrb}
\usepackage[bookmarksnumbered=true,pdfstartview=FitH,colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\usepackage{bookmark}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{maintheorem}{Theorem}

\theoremstyle{definition}

\theoremstyle{remark}

\microtypesetup{expansion=false}
\allowdisplaybreaks[2]

\theoremstyle{definition}
\newtheorem{research}{Question}
\AtBeginEnvironment{research}{\Needspace{5\baselineskip}}
\AtBeginEnvironment{theorem}{\Needspace{5\baselineskip}}
\AtBeginEnvironment{maintheorem}{\Needspace{6\baselineskip}}
\AtBeginEnvironment{lemma}{\Needspace{4\baselineskip}}
\AtBeginEnvironment{proposition}{\Needspace{4\baselineskip}}
\AtBeginEnvironment{corollary}{\Needspace{4\baselineskip}}
\AtBeginEnvironment{proof}{\Needspace{3\baselineskip}}
\definecolor{ink}{RGB}{26,69,101}
\definecolor{sea}{RGB}{29,99,93}
\definecolor{rust}{RGB}{145,61,38}
\definecolor{mist}{RGB}{225,240,240}
\newcommand{\dd}{\,d}

\newcommand{\RR}{\mathbb R}
\newcommand{\CC}{\mathbb C}

\newcommand{\pf}[1]{\hyperref[proof:#1]{p.\,\pageref*{proof:#1}}}
\newcommand{\markpf}[1]{\phantomsection\label{proof:#1}}

\newcommand{\sgn}{\operatorname{sgn}}

\tikzset{>=Latex,every node/.style={font=\small},ax/.style={->,ink!85,semithick},
  coord/.style={thin,ink!55},arcplot/.style={line width=1.25pt,line cap=round,line join=round,ink}}
\newcommand{\HH}{\mathbb H}
\newcommand{\Rea}{\operatorname{Re}}
\newcommand{\Ima}{\operatorname{Im}}
\newcommand{\asinh}{\operatorname{arsinh}}
\newcommand{\pv}{\operatorname{pv}}

\def\rowa{(8.37840,3.12847)(8.37747,3.12846)(8.37468,3.12843)(8.37002,3.12837)(8.36350,3.12830)(8.35512,3.12820)(8.34488,3.12808)(8.33278,3.12794)(8.31882,3.12777)(8.30300,3.12758)(8.28533,3.12737)(8.26580,3.12713)(8.24442,3.12686)(8.22119,3.12656)(8.19612,3.12623)(8.16920,3.12587)(8.14044,3.12547)(8.10984,3.12504)(8.07741,3.12457)(8.04314,3.12406)(8.00705,3.12351)(7.96913,3.12291)(7.92939,3.12226)(7.88784,3.12156)(7.84449,3.12080)(7.79932,3.11998)(7.75236,3.11910)(7.70361,3.11814)(7.65308,3.11711)(7.60076,3.11600)(7.54667,3.11479)(7.49082,3.11349)(7.43321,3.11209)(7.37386,3.11057)(7.31277,3.10893)(7.24994,3.10716)(7.18540,3.10524)(7.11914,3.10317)(7.05119,3.10092)(6.98154,3.09849)(6.91022,3.09586)(6.83723,3.09301)(6.76258,3.08992)(6.68629,3.08657)(6.60837,3.08293)(6.52884,3.07899)(6.44769,3.07471)(6.36495,3.07006)(6.28063,3.06501)(6.19474,3.05953)(6.10730,3.05357)(6.01831,3.04709)(5.92778,3.04005)(5.83573,3.03240)(5.74216,3.02408)(5.64709,3.01503)(5.55051,3.00518)(5.45243,2.99448)(5.35286,2.98283)(5.25179,2.97016)(5.14921,2.95639)(5.04512,2.94140)(4.93950,2.92510)(4.83234,2.90738)(4.72361,2.88810)(4.61328,2.86714)(4.50131,2.84434)(4.38765,2.81955)(4.27224,2.79260)(4.15501,2.76328)(4.03587,2.73140)(3.91472,2.69671)(3.79143,2.65896)(3.66587,2.61786)(3.53784,2.57309)(3.40714,2.52427)(3.27351,2.47100)(3.13665,2.41278)(2.99618,2.34904)(2.85162,2.27912)(2.70239,2.20218)(2.54775,2.11724)(2.38670,2.02303)(2.21793,1.91788)(2.03962,1.79959)(1.84908,1.66501)(1.64218,1.50940)(1.41186,1.32491)(1.14419,1.09648)(0.80288,0.78587)(0.00000,0.00000)}
\def\rowb{(8.37294,3.50645)(8.37200,3.50644)(8.36920,3.50639)(8.36452,3.50631)(8.35798,3.50619)(8.34956,3.50605)(8.33928,3.50586)(8.32713,3.50565)(8.31311,3.50540)(8.29723,3.50511)(8.27948,3.50478)(8.25988,3.50442)(8.23841,3.50401)(8.21508,3.50357)(8.18989,3.50308)(8.16285,3.50255)(8.13396,3.50196)(8.10322,3.50133)(8.07063,3.50065)(8.03620,3.49992)(7.99992,3.49912)(7.96181,3.49827)(7.92186,3.49735)(7.88009,3.49636)(7.83649,3.49530)(7.79106,3.49416)(7.74382,3.49294)(7.69477,3.49164)(7.64391,3.49024)(7.59125,3.48874)(7.53679,3.48713)(7.48054,3.48541)(7.42250,3.48356)(7.36269,3.48158)(7.30110,3.47947)(7.23775,3.47720)(7.17264,3.47476)(7.10578,3.47215)(7.03717,3.46935)(6.96683,3.46635)(6.89475,3.46312)(6.82096,3.45966)(6.74545,3.45594)(6.66824,3.45194)(6.58932,3.44764)(6.50872,3.44302)(6.42643,3.43805)(6.34247,3.43270)(6.25683,3.42694)(6.16953,3.42074)(6.08057,3.41405)(5.98996,3.40685)(5.89769,3.39909)(5.80378,3.39073)(5.70821,3.38171)(5.61099,3.37197)(5.51211,3.36148)(5.41157,3.35015)(5.30936,3.33793)(5.20546,3.32473)(5.09985,3.31050)(4.99252,3.29512)(4.88344,3.27853)(4.77256,3.26062)(4.65985,3.24128)(4.54526,3.22039)(4.42872,3.19785)(4.31017,3.17351)(4.18952,3.14722)(4.06666,3.11884)(3.94147,3.08820)(3.81382,3.05510)(3.68353,3.01935)(3.55041,2.98074)(3.41421,2.93901)(3.27464,2.89391)(3.13137,2.84515)(2.98397,2.79241)(2.83193,2.73533)(2.67460,2.67353)(2.51119,2.60657)(2.34067,2.53399)(2.16170,2.45530)(1.97250,2.36999)(1.77064,2.27766)(1.55274,2.17816)(1.31394,2.07203)(1.04723,1.96167)(0.74305,1.85408)(0.39218,1.76664)(0.00000,1.73057)}
\def\rowc{(8.36094,4.07643)(8.36000,4.07641)(8.35717,4.07634)(8.35247,4.07623)(8.34588,4.07607)(8.33741,4.07586)(8.32705,4.07560)(8.31482,4.07530)(8.30071,4.07494)(8.28471,4.07454)(8.26684,4.07409)(8.24709,4.07358)(8.22547,4.07302)(8.20197,4.07240)(8.17660,4.07173)(8.14935,4.07099)(8.12024,4.07020)(8.08926,4.06934)(8.05641,4.06841)(8.02169,4.06741)(7.98512,4.06634)(7.94668,4.06520)(7.90639,4.06397)(7.86424,4.06266)(7.82024,4.06125)(7.77439,4.05976)(7.72669,4.05817)(7.67715,4.05647)(7.62577,4.05466)(7.57256,4.05273)(7.51750,4.05069)(7.46062,4.04851)(7.40191,4.04619)(7.34138,4.04372)(7.27903,4.04109)(7.21486,4.03830)(7.14888,4.03533)(7.08109,4.03216)(7.01150,4.02880)(6.94010,4.02521)(6.86690,4.02140)(6.79191,4.01734)(6.71512,4.01301)(6.63655,4.00839)(6.55619,4.00348)(6.47403,3.99824)(6.39010,3.99265)(6.30438,3.98669)(6.21687,3.98033)(6.12757,3.97354)(6.03648,3.96630)(5.94360,3.95856)(5.84892,3.95030)(5.75243,3.94148)(5.65413,3.93205)(5.55399,3.92197)(5.45201,3.91121)(5.34817,3.89969)(5.24244,3.88739)(5.13480,3.87423)(5.02522,3.86017)(4.91367,3.84513)(4.80009,3.82905)(4.68444,3.81187)(4.56667,3.79349)(4.44670,3.77386)(4.32446,3.75287)(4.19986,3.73045)(4.07279,3.70650)(3.94313,3.68093)(3.81074,3.65364)(3.67546,3.62453)(3.53711,3.59349)(3.39545,3.56043)(3.25024,3.52524)(3.10118,3.48784)(2.94792,3.44813)(2.79006,3.40606)(2.62712,3.36159)(2.45855,3.31472)(2.28367,3.26553)(2.10172,3.21421)(1.91182,3.16107)(1.71293,3.10667)(1.50392,3.05187)(1.28364,2.99800)(1.05102,2.94696)(0.80541,2.90140)(0.54701,2.86466)(0.27742,2.84042)(0.00000,2.83185)}
\def\rowd{(8.33391,5.03531)(8.33296,5.03528)(8.33010,5.03519)(8.32533,5.03504)(8.31867,5.03483)(8.31009,5.03456)(8.29962,5.03423)(8.28723,5.03384)(8.27295,5.03339)(8.25676,5.03287)(8.23866,5.03228)(8.21867,5.03164)(8.19677,5.03092)(8.17297,5.03013)(8.14727,5.02928)(8.11967,5.02835)(8.09017,5.02734)(8.05877,5.02626)(8.02547,5.02510)(7.99028,5.02385)(7.95318,5.02252)(7.91420,5.02110)(7.87331,5.01959)(7.83054,5.01798)(7.78587,5.01627)(7.73930,5.01445)(7.69085,5.01252)(7.64050,5.01049)(7.58827,5.00833)(7.53414,5.00604)(7.47813,5.00363)(7.42023,5.00107)(7.36044,4.99837)(7.29876,4.99552)(7.23520,4.99251)(7.16975,4.98933)(7.10241,4.98597)(7.03318,4.98242)(6.96206,4.97868)(6.88906,4.97473)(6.81416,4.97056)(6.73737,4.96616)(6.65868,4.96151)(6.57810,4.95661)(6.49561,4.95143)(6.41121,4.94596)(6.32490,4.94019)(6.23668,4.93409)(6.14653,4.92766)(6.05444,4.92086)(5.96041,4.91369)(5.86442,4.90611)(5.76646,4.89810)(5.66652,4.88965)(5.56458,4.88073)(5.46061,4.87131)(5.35461,4.86136)(5.24653,4.85086)(5.13636,4.83978)(5.02405,4.82809)(4.90958,4.81575)(4.79291,4.80275)(4.67397,4.78904)(4.55274,4.77459)(4.42914,4.75939)(4.30311,4.74339)(4.17458,4.72656)(4.04346,4.70890)(3.90968,4.69036)(3.77312,4.67094)(3.63369,4.65061)(3.49124,4.62939)(3.34566,4.60726)(3.19678,4.58426)(3.04446,4.56041)(2.88851,4.53576)(2.72875,4.51039)(2.56496,4.48440)(2.39695,4.45794)(2.22449,4.43117)(2.04736,4.40434)(1.86536,4.37773)(1.67830,4.35169)(1.48602,4.32664)(1.28843,4.30307)(1.08554,4.28153)(0.87743,4.26262)(0.66434,4.24696)(0.44668,4.23518)(0.22500,4.22781)(0.00000,4.22528)}
\def\rowe{(8.28607,6.49407)(8.28510,6.49404)(8.28220,6.49394)(8.27736,6.49378)(8.27059,6.49356)(8.26188,6.49327)(8.25123,6.49291)(8.23865,6.49249)(8.22413,6.49200)(8.20768,6.49144)(8.18929,6.49082)(8.16897,6.49012)(8.14670,6.48936)(8.12251,6.48852)(8.09637,6.48761)(8.06830,6.48662)(8.03830,6.48556)(8.00635,6.48442)(7.97247,6.48320)(7.93665,6.48189)(7.89889,6.48051)(7.85920,6.47903)(7.81756,6.47747)(7.77399,6.47581)(7.72847,6.47406)(7.68102,6.47221)(7.63162,6.47026)(7.58028,6.46820)(7.52699,6.46604)(7.47176,6.46377)(7.41459,6.46137)(7.35546,6.45886)(7.29438,6.45623)(7.23136,6.45346)(7.16637,6.45056)(7.09943,6.44752)(7.03053,6.44434)(6.95967,6.44100)(6.88684,6.43751)(6.81205,6.43386)(6.73527,6.43004)(6.65652,6.42604)(6.57578,6.42186)(6.49306,6.41749)(6.40834,6.41292)(6.32161,6.40815)(6.23287,6.40317)(6.14212,6.39796)(6.04933,6.39253)(5.95451,6.38686)(5.85763,6.38095)(5.75870,6.37478)(5.65768,6.36835)(5.55458,6.36164)(5.44937,6.35466)(5.34204,6.34739)(5.23256,6.33983)(5.12092,6.33196)(5.00709,6.32378)(4.89106,6.31529)(4.77278,6.30648)(4.65224,6.29734)(4.52941,6.28788)(4.40425,6.27808)(4.27672,6.26797)(4.14680,6.25753)(4.01443,6.24677)(3.87958,6.23571)(3.74220,6.22435)(3.60226,6.21272)(3.45969,6.20083)(3.31444,6.18872)(3.16648,6.17642)(3.01574,6.16397)(2.86217,6.15142)(2.70572,6.13882)(2.54635,6.12625)(2.38401,6.11378)(2.21865,6.10148)(2.05025,6.08947)(1.87878,6.07784)(1.70422,6.06671)(1.52657,6.05620)(1.34584,6.04644)(1.16208,6.03757)(0.97532,6.02972)(0.78565,6.02304)(0.59315,6.01765)(0.39795,6.01368)(0.20018,6.01123)(0.00000,6.01039)}
\def\rowf{(8.23894,7.97281)(8.23796,7.97278)(8.23503,7.97269)(8.23013,7.97254)(8.22328,7.97234)(8.21447,7.97207)(8.20370,7.97175)(8.19098,7.97136)(8.17629,7.97092)(8.15965,7.97041)(8.14105,7.96984)(8.12049,7.96921)(8.09797,7.96851)(8.07348,7.96775)(8.04704,7.96693)(8.01864,7.96604)(7.98828,7.96509)(7.95595,7.96406)(7.92166,7.96297)(7.88541,7.96181)(7.84719,7.96057)(7.80701,7.95926)(7.76486,7.95788)(7.72074,7.95642)(7.67465,7.95488)(7.62660,7.95326)(7.57657,7.95156)(7.52457,7.94977)(7.47059,7.94790)(7.41464,7.94594)(7.35671,7.94389)(7.29680,7.94175)(7.23491,7.93951)(7.17103,7.93718)(7.10517,7.93474)(7.03731,7.93220)(6.96746,7.92956)(6.89561,7.92681)(6.82177,7.92394)(6.74592,7.92097)(6.66806,7.91787)(6.58818,7.91466)(6.50629,7.91132)(6.42238,7.90786)(6.33644,7.90427)(6.24846,7.90054)(6.15844,7.89668)(6.06638,7.89269)(5.97226,7.88855)(5.87608,7.88427)(5.77782,7.87985)(5.67749,7.87528)(5.57507,7.87056)(5.47054,7.86569)(5.36391,7.86067)(5.25516,7.85549)(5.14427,7.85016)(5.03123,7.84468)(4.91604,7.83905)(4.79867,7.83327)(4.67911,7.82734)(4.55735,7.82127)(4.43336,7.81505)(4.30714,7.80871)(4.17866,7.80224)(4.04791,7.79565)(3.91487,7.78896)(3.77952,7.78217)(3.64184,7.77530)(3.50181,7.76837)(3.35941,7.76140)(3.21463,7.75440)(3.06745,7.74740)(2.91784,7.74042)(2.76580,7.73350)(2.61131,7.72667)(2.45435,7.71995)(2.29492,7.71340)(2.13301,7.70704)(1.96862,7.70092)(1.80175,7.69508)(1.63239,7.68958)(1.46057,7.68446)(1.28629,7.67977)(1.10957,7.67555)(0.93044,7.67187)(0.74894,7.66876)(0.56510,7.66627)(0.37896,7.66444)(0.19057,7.66333)(0.00000,7.66295)}
\def\rowg{(8.19764,9.46512)(8.19665,9.46509)(8.19370,9.46502)(8.18877,9.46490)(8.18187,9.46472)(8.17299,9.46450)(8.16215,9.46422)(8.14933,9.46390)(8.13454,9.46352)(8.11778,9.46309)(8.09904,9.46262)(8.07833,9.46209)(8.05565,9.46150)(8.03099,9.46087)(8.00436,9.46018)(7.97575,9.45944)(7.94517,9.45864)(7.91261,9.45779)(7.87807,9.45688)(7.84155,9.45592)(7.80305,9.45490)(7.76258,9.45382)(7.72012,9.45268)(7.67568,9.45148)(7.62925,9.45022)(7.58084,9.44890)(7.53045,9.44752)(7.47807,9.44607)(7.42369,9.44456)(7.36733,9.44298)(7.30898,9.44134)(7.24863,9.43963)(7.18628,9.43785)(7.12194,9.43599)(7.05559,9.43407)(6.98725,9.43207)(6.91689,9.43000)(6.84453,9.42786)(6.77016,9.42564)(6.69377,9.42334)(6.61537,9.42096)(6.53494,9.41851)(6.45249,9.41597)(6.36801,9.41336)(6.28150,9.41066)(6.19295,9.40787)(6.10236,9.40501)(6.00973,9.40206)(5.91504,9.39903)(5.81830,9.39591)(5.71950,9.39271)(5.61863,9.38942)(5.51568,9.38605)(5.41066,9.38260)(5.30355,9.37907)(5.19434,9.37545)(5.08304,9.37176)(4.96963,9.36799)(4.85410,9.36415)(4.73645,9.36024)(4.61667,9.35626)(4.49475,9.35222)(4.37068,9.34812)(4.24446,9.34398)(4.11607,9.33978)(3.98551,9.33555)(3.85276,9.33129)(3.71783,9.32701)(3.58069,9.32272)(3.44135,9.31842)(3.29980,9.31414)(3.15602,9.30989)(3.01001,9.30567)(2.86177,9.30151)(2.71129,9.29742)(2.55856,9.29341)(2.40359,9.28951)(2.24637,9.28574)(2.08690,9.28211)(1.92517,9.27865)(1.76120,9.27537)(1.59499,9.27230)(1.42655,9.26946)(1.25587,9.26688)(1.08298,9.26457)(0.90789,9.26257)(0.73061,9.26088)(0.55116,9.25954)(0.36956,9.25856)(0.18583,9.25796)(0.00000,9.25775)}
\def\rowh{(8.16349,10.96567)(8.16250,10.96565)(8.15953,10.96559)(8.15458,10.96549)(8.14765,10.96535)(8.13874,10.96517)(8.12786,10.96495)(8.11499,10.96468)(8.10014,10.96438)(8.08330,10.96403)(8.06449,10.96365)(8.04370,10.96322)(8.02092,10.96275)(7.99617,10.96224)(7.96942,10.96168)(7.94070,10.96109)(7.90999,10.96045)(7.87730,10.95976)(7.84262,10.95904)(7.80596,10.95827)(7.76731,10.95745)(7.72667,10.95659)(7.68405,10.95569)(7.63943,10.95474)(7.59283,10.95374)(7.54423,10.95270)(7.49365,10.95161)(7.44106,10.95047)(7.38649,10.94929)(7.32991,10.94805)(7.27135,10.94677)(7.21078,10.94544)(7.14821,10.94406)(7.08364,10.94263)(7.01706,10.94115)(6.94848,10.93961)(6.87789,10.93803)(6.80529,10.93640)(6.73068,10.93471)(6.65406,10.93297)(6.57542,10.93118)(6.49476,10.92933)(6.41208,10.92744)(6.32738,10.92549)(6.24065,10.92348)(6.15189,10.92143)(6.06110,10.91932)(5.96827,10.91716)(5.87340,10.91495)(5.77649,10.91269)(5.67753,10.91038)(5.57653,10.90803)(5.47347,10.90562)(5.36835,10.90317)(5.26118,10.90067)(5.15194,10.89813)(5.04062,10.89555)(4.92724,10.89293)(4.81178,10.89027)(4.69423,10.88758)(4.57460,10.88486)(4.45287,10.88212)(4.32905,10.87935)(4.20313,10.87656)(4.07511,10.87376)(3.94497,10.87095)(3.81273,10.86814)(3.67836,10.86533)(3.54188,10.86254)(3.40326,10.85976)(3.26252,10.85700)(3.11965,10.85428)(2.97464,10.85159)(2.82750,10.84896)(2.67822,10.84638)(2.52680,10.84388)(2.37323,10.84145)(2.21753,10.83911)(2.05968,10.83688)(1.89970,10.83475)(1.73757,10.83275)(1.57332,10.83089)(1.40693,10.82917)(1.23842,10.82761)(1.06779,10.82623)(0.89505,10.82502)(0.72021,10.82402)(0.54327,10.82322)(0.36425,10.82263)(0.18315,10.82227)(0.00000,10.82215)}
\def\cola{(1.22393,1.16603)(1.22256,1.16761)(1.21847,1.17237)(1.21168,1.18035)(1.20225,1.19160)(1.19026,1.20619)(1.17580,1.22423)(1.15902,1.24580)(1.14006,1.27103)(1.11914,1.30001)(1.09646,1.33285)(1.07229,1.36963)(1.04691,1.41040)(1.02062,1.45519)(0.99372,1.50396)(0.96653,1.55666)(0.93933,1.61318)(0.91239,1.67337)(0.88594,1.73706)(0.86019,1.80405)(0.83529,1.87413)(0.81136,1.94709)(0.78848,2.02273)(0.76669,2.10083)(0.74602,2.18123)(0.72646,2.26376)(0.70800,2.34827)(0.69060,2.43463)(0.67423,2.52273)(0.65884,2.61248)(0.64438,2.70380)(0.63080,2.79663)(0.61805,2.89090)(0.60607,2.98658)(0.59483,3.08364)(0.58427,3.18204)(0.57435,3.28177)(0.56503,3.38282)(0.55627,3.48517)(0.54803,3.58881)(0.54028,3.69375)(0.53299,3.80000)(0.52612,3.90754)(0.51965,4.01639)(0.51356,4.12655)(0.50781,4.23804)(0.50239,4.35086)(0.49728,4.46503)(0.49245,4.58055)(0.48790,4.69744)(0.48359,4.81571)(0.47953,4.93538)(0.47568,5.05645)(0.47205,5.17894)(0.46861,5.30287)(0.46535,5.42825)(0.46227,5.55508)(0.45936,5.68340)(0.45659,5.81320)(0.45398,5.94451)(0.45150,6.07733)(0.44914,6.21168)(0.44691,6.34758)(0.44480,6.48502)(0.44279,6.62404)(0.44088,6.76463)(0.43907,6.90682)(0.43736,7.05060)(0.43572,7.19601)(0.43417,7.34303)(0.43270,7.49170)(0.43130,7.64201)(0.42996,7.79397)(0.42870,7.94760)(0.42749,8.10291)(0.42634,8.25991)(0.42525,8.41860)(0.42421,8.57899)(0.42322,8.74110)(0.42227,8.90493)(0.42137,9.07048)(0.42052,9.23778)(0.41970,9.40681)(0.41892,9.57761)(0.41818,9.75016)(0.41747,9.92447)(0.41679,10.10056)(0.41615,10.27843)(0.41553,10.45808)(0.41494,10.63953)(0.41438,10.82277)}
\def\colb{(2.00496,1.77574)(2.00420,1.77685)(2.00190,1.78017)(1.99809,1.78572)(1.99276,1.79351)(1.98594,1.80356)(1.97765,1.81590)(1.96791,1.83057)(1.95676,1.84760)(1.94423,1.86704)(1.93037,1.88893)(1.91524,1.91332)(1.89889,1.94026)(1.88140,1.96981)(1.86283,2.00201)(1.84328,2.03691)(1.82282,2.07455)(1.80157,2.11498)(1.77962,2.15823)(1.75708,2.20432)(1.73407,2.25327)(1.71070,2.30509)(1.68708,2.35976)(1.66334,2.41729)(1.63957,2.47765)(1.61589,2.54079)(1.59239,2.60668)(1.56918,2.67526)(1.54633,2.74649)(1.52391,2.82029)(1.50199,2.89659)(1.48063,2.97534)(1.45986,3.05645)(1.43974,3.13987)(1.42027,3.22551)(1.40148,3.31333)(1.38338,3.40324)(1.36598,3.49521)(1.34927,3.58916)(1.33325,3.68505)(1.31791,3.78284)(1.30323,3.88247)(1.28920,3.98393)(1.27581,4.08716)(1.26303,4.19215)(1.25084,4.29886)(1.23922,4.40728)(1.22815,4.51739)(1.21760,4.62916)(1.20756,4.74260)(1.19801,4.85768)(1.18892,4.97440)(1.18027,5.09275)(1.17203,5.21272)(1.16421,5.33432)(1.15676,5.45755)(1.14967,5.58239)(1.14294,5.70886)(1.13653,5.83696)(1.13043,5.96668)(1.12463,6.09804)(1.11912,6.23102)(1.11387,6.36565)(1.10888,6.50193)(1.10413,6.63985)(1.09961,6.77943)(1.09531,6.92067)(1.09121,7.06358)(1.08731,7.20817)(1.08360,7.35443)(1.08006,7.50239)(1.07670,7.65204)(1.07349,7.80339)(1.07044,7.95645)(1.06752,8.11122)(1.06475,8.26771)(1.06211,8.42594)(1.05958,8.58589)(1.05718,8.74759)(1.05489,8.91104)(1.05270,9.07624)(1.05061,9.24320)(1.04862,9.41192)(1.04672,9.58242)(1.04490,9.75470)(1.04317,9.92875)(1.04152,10.10460)(1.03993,10.28224)(1.03842,10.46169)(1.03698,10.64293)(1.03560,10.82599)}
\def\colc{(3.00439,2.35288)(3.00396,2.35379)(3.00269,2.35653)(3.00056,2.36110)(2.99759,2.36750)(2.99378,2.37575)(2.98913,2.38586)(2.98364,2.39784)(2.97734,2.41170)(2.97022,2.42747)(2.96230,2.44517)(2.95359,2.46481)(2.94411,2.48643)(2.93386,2.51005)(2.92288,2.53570)(2.91117,2.56340)(2.89877,2.59319)(2.88570,2.62509)(2.87198,2.65914)(2.85765,2.69537)(2.84274,2.73381)(2.82728,2.77448)(2.81131,2.81742)(2.79488,2.86266)(2.77801,2.91022)(2.76077,2.96012)(2.74319,3.01238)(2.72532,3.06703)(2.70720,3.12407)(2.68890,3.18353)(2.67045,3.24540)(2.65191,3.30970)(2.63333,3.37642)(2.61474,3.44556)(2.59621,3.51713)(2.57778,3.59110)(2.55948,3.66747)(2.54136,3.74622)(2.52346,3.82733)(2.50581,3.91079)(2.48844,3.99657)(2.47139,4.08465)(2.45467,4.17501)(2.43832,4.26762)(2.42234,4.36245)(2.40677,4.45947)(2.39160,4.55867)(2.37685,4.66001)(2.36253,4.76347)(2.34864,4.86903)(2.33519,4.97666)(2.32217,5.08633)(2.30959,5.19803)(2.29744,5.31173)(2.28571,5.42742)(2.27441,5.54508)(2.26352,5.66468)(2.25304,5.78622)(2.24296,5.90968)(2.23326,6.03505)(2.22394,6.16231)(2.21499,6.29146)(2.20640,6.42248)(2.19815,6.55537)(2.19024,6.69011)(2.18265,6.82671)(2.17537,6.96515)(2.16840,7.10544)(2.16171,7.24756)(2.15531,7.39151)(2.14917,7.53730)(2.14329,7.68491)(2.13766,7.83435)(2.13227,7.98562)(2.12711,8.13871)(2.12217,8.29363)(2.11743,8.45037)(2.11290,8.60893)(2.10856,8.76933)(2.10441,8.93154)(2.10043,9.09559)(2.09663,9.26147)(2.09298,9.42918)(2.08949,9.59872)(2.08614,9.77009)(2.08294,9.94330)(2.07988,10.11836)(2.07694,10.29525)(2.07413,10.47399)(2.07143,10.65457)(2.06885,10.83700)}
\def\cold{(4.33017,2.80636)(4.32997,2.80721)(4.32937,2.80978)(4.32837,2.81405)(4.32697,2.82005)(4.32518,2.82776)(4.32298,2.83720)(4.32039,2.84837)(4.31740,2.86128)(4.31401,2.87593)(4.31023,2.89235)(4.30606,2.91053)(4.30148,2.93050)(4.29652,2.95226)(4.29117,2.97583)(4.28544,3.00123)(4.27931,3.02846)(4.27281,3.05756)(4.26594,3.08852)(4.25869,3.12138)(4.25109,3.15615)(4.24312,3.19285)(4.23480,3.23150)(4.22614,3.27211)(4.21715,3.31472)(4.20783,3.35933)(4.19820,3.40597)(4.18827,3.45466)(4.17805,3.50542)(4.16756,3.55826)(4.15681,3.61321)(4.14582,3.67029)(4.13460,3.72950)(4.12318,3.79087)(4.11156,3.85441)(4.09977,3.92013)(4.08783,3.98805)(4.07576,4.05819)(4.06357,4.13054)(4.05130,4.20512)(4.03895,4.28194)(4.02656,4.36100)(4.01414,4.44231)(4.00171,4.52587)(3.98929,4.61168)(3.97691,4.69974)(3.96459,4.79005)(3.95233,4.88261)(3.94016,4.97741)(3.92811,5.07445)(3.91617,5.17373)(3.90438,5.27523)(3.89274,5.37894)(3.88127,5.48487)(3.86997,5.59299)(3.85887,5.70330)(3.84797,5.81580)(3.83727,5.93045)(3.82680,6.04727)(3.81655,6.16622)(3.80652,6.28731)(3.79673,6.41052)(3.78718,6.53584)(3.77787,6.66326)(3.76880,6.79276)(3.75997,6.92434)(3.75139,7.05798)(3.74305,7.19368)(3.73495,7.33142)(3.72708,7.47120)(3.71946,7.61300)(3.71207,7.75682)(3.70491,7.90265)(3.69798,8.05047)(3.69127,8.20029)(3.68478,8.35210)(3.67851,8.50588)(3.67244,8.66164)(3.66658,8.81937)(3.66092,8.97905)(3.65546,9.14070)(3.65018,9.30429)(3.64509,9.46984)(3.64018,9.63732)(3.63544,9.80675)(3.63087,9.97812)(3.62647,10.15142)(3.62222,10.32666)(3.61813,10.50382)(3.61418,10.68292)(3.61038,10.86393)}
\def\cole{(5.63620,3.01395)(5.63611,3.01482)(5.63585,3.01743)(5.63542,3.02179)(5.63481,3.02789)(5.63403,3.03574)(5.63308,3.04534)(5.63194,3.05669)(5.63063,3.06979)(5.62914,3.08466)(5.62746,3.10130)(5.62560,3.11971)(5.62356,3.13989)(5.62133,3.16187)(5.61891,3.18563)(5.61630,3.21120)(5.61350,3.23858)(5.61050,3.26777)(5.60730,3.29879)(5.60390,3.33166)(5.60031,3.36637)(5.59651,3.40294)(5.59251,3.44138)(5.58831,3.48170)(5.58390,3.52392)(5.57929,3.56804)(5.57448,3.61409)(5.56946,3.66206)(5.56425,3.71198)(5.55883,3.76386)(5.55322,3.81770)(5.54741,3.87353)(5.54141,3.93135)(5.53523,3.99119)(5.52886,4.05304)(5.52232,4.11693)(5.51560,4.18287)(5.50872,4.25086)(5.50168,4.32093)(5.49450,4.39307)(5.48717,4.46731)(5.47970,4.54365)(5.47211,4.62210)(5.46440,4.70267)(5.45659,4.78537)(5.44868,4.87021)(5.44069,4.95719)(5.43262,5.04631)(5.42449,5.13760)(5.41631,5.23104)(5.40808,5.32665)(5.39982,5.42442)(5.39155,5.52437)(5.38326,5.62648)(5.37498,5.73076)(5.36671,5.83722)(5.35847,5.94584)(5.35026,6.05664)(5.34210,6.16960)(5.33399,6.28472)(5.32594,6.40201)(5.31796,6.52146)(5.31007,6.64305)(5.30226,6.76680)(5.29454,6.89269)(5.28693,7.02071)(5.27943,7.15087)(5.27204,7.28316)(5.26477,7.41756)(5.25762,7.55408)(5.25060,7.69270)(5.24371,7.83343)(5.23695,7.97625)(5.23033,8.12115)(5.22385,8.26814)(5.21752,8.41720)(5.21132,8.56832)(5.20527,8.72151)(5.19936,8.87675)(5.19359,9.03404)(5.18797,9.19337)(5.18249,9.35474)(5.17715,9.51814)(5.17195,9.68356)(5.16690,9.85101)(5.16198,10.02047)(5.15720,10.19194)(5.15255,10.36542)(5.14804,10.54089)(5.14366,10.71837)(5.13940,10.89784)}
\def\colf{(6.98358,3.09857)(6.98354,3.09947)(6.98345,3.10218)(6.98328,3.10670)(6.98306,3.11303)(6.98276,3.12117)(6.98240,3.13112)(6.98196,3.14288)(6.98146,3.15645)(6.98089,3.17184)(6.98024,3.18905)(6.97951,3.20808)(6.97870,3.22894)(6.97781,3.25162)(6.97684,3.27613)(6.97578,3.30248)(6.97463,3.33066)(6.97339,3.36069)(6.97205,3.39256)(6.97062,3.42629)(6.96908,3.46187)(6.96744,3.49932)(6.96568,3.53863)(6.96382,3.57982)(6.96184,3.62289)(6.95975,3.66785)(6.95754,3.71470)(6.95520,3.76345)(6.95275,3.81411)(6.95016,3.86669)(6.94745,3.92119)(6.94461,3.97761)(6.94164,4.03598)(6.93854,4.09630)(6.93530,4.15856)(6.93193,4.22279)(6.92844,4.28900)(6.92480,4.35718)(6.92104,4.42734)(6.91715,4.49951)(6.91313,4.57368)(6.90898,4.64986)(6.90471,4.72805)(6.90032,4.80828)(6.89581,4.89054)(6.89119,4.97485)(6.88646,5.06120)(6.88162,5.14961)(6.87668,5.24009)(6.87164,5.33263)(6.86651,5.42725)(6.86130,5.52396)(6.85600,5.62274)(6.85064,5.72362)(6.84520,5.82660)(6.83970,5.93167)(6.83415,6.03885)(6.82856,6.14813)(6.82292,6.25952)(6.81725,6.37302)(6.81155,6.48864)(6.80583,6.60636)(6.80009,6.72621)(6.79435,6.84816)(6.78862,6.97224)(6.78288,7.09842)(6.77716,7.22672)(6.77146,7.35714)(6.76579,7.48966)(6.76014,7.62429)(6.75454,7.76103)(6.74897,7.89987)(6.74345,8.04082)(6.73799,8.18386)(6.73258,8.32900)(6.72723,8.47622)(6.72194,8.62554)(6.71673,8.77694)(6.71158,8.93043)(6.70651,9.08598)(6.70152,9.24362)(6.69661,9.40332)(6.69178,9.56508)(6.68704,9.72890)(6.68238,9.89478)(6.67781,10.06272)(6.67332,10.23270)(6.66893,10.40472)(6.66463,10.57879)(6.66042,10.75489)(6.65630,10.93302)}
\def\colg{(8.37840,3.12847)(8.37839,3.12940)(8.37836,3.13220)(8.37831,3.13685)(8.37823,3.14338)(8.37813,3.15176)(8.37801,3.16201)(8.37787,3.17413)(8.37770,3.18811)(8.37750,3.20395)(8.37727,3.22166)(8.37701,3.24125)(8.37672,3.26270)(8.37640,3.28602)(8.37604,3.31121)(8.37565,3.33828)(8.37521,3.36722)(8.37473,3.39804)(8.37421,3.43074)(8.37364,3.46532)(8.37302,3.50178)(8.37234,3.54013)(8.37161,3.58036)(8.37083,3.62249)(8.36998,3.66651)(8.36907,3.71243)(8.36809,3.76025)(8.36704,3.80997)(8.36592,3.86160)(8.36473,3.91514)(8.36346,3.97059)(8.36211,4.02796)(8.36068,4.08726)(8.35916,4.14848)(8.35756,4.21164)(8.35587,4.27674)(8.35410,4.34377)(8.35223,4.41275)(8.35027,4.48369)(8.34822,4.55658)(8.34607,4.63143)(8.34383,4.70825)(8.34149,4.78704)(8.33906,4.86781)(8.33653,4.95056)(8.33391,5.03531)(8.33119,5.12204)(8.32838,5.21078)(8.32548,5.30152)(8.32249,5.39427)(8.31941,5.48903)(8.31624,5.58582)(8.31299,5.68463)(8.30965,5.78547)(8.30624,5.88834)(8.30275,5.99325)(8.29919,6.10020)(8.29555,6.20921)(8.29185,6.32026)(8.28809,6.43336)(8.28427,6.54852)(8.28039,6.66575)(8.27646,6.78503)(8.27249,6.90638)(8.26847,7.02980)(8.26442,7.15529)(8.26033,7.28285)(8.25622,7.41249)(8.25208,7.54419)(8.24793,7.67798)(8.24376,7.81383)(8.23957,7.95177)(8.23539,8.09178)(8.23120,8.23386)(8.22701,8.37802)(8.22284,8.52425)(8.21867,8.67256)(8.21452,8.82294)(8.21039,8.97539)(8.20628,9.12991)(8.20219,9.28650)(8.19814,9.44516)(8.19412,9.60588)(8.19014,9.76866)(8.18620,9.93350)(8.18229,10.10040)(8.17844,10.26935)(8.17462,10.44036)(8.17086,10.61342)(8.16715,10.78852)(8.16349,10.96567)}
\def\approxcurve{(0.00000,1.00000)(0.05236,0.81773)(0.10472,0.64467)(0.15707,0.48079)(0.20942,0.32607)(0.26177,0.18048)(0.31411,0.04396)(0.36644,-0.08355)(0.41876,-0.20212)(0.47106,-0.31184)(0.52336,-0.41282)(0.57564,-0.50517)(0.62791,-0.58903)(0.68015,-0.66453)(0.73238,-0.73183)(0.78459,-0.79110)(0.83678,-0.84251)(0.88894,-0.88627)(0.94108,-0.92257)(0.99320,-0.95162)(1.04528,-0.97365)(1.09734,-0.98889)(1.14937,-0.99758)(1.19553,-1.00000)(1.20137,-0.99996)(1.25333,-0.99630)(1.30526,-0.98686)(1.35716,-0.97191)(1.40901,-0.95172)(1.46083,-0.92658)(1.51261,-0.89677)(1.56434,-0.86258)(1.61604,-0.82430)(1.66769,-0.78223)(1.71929,-0.73666)(1.77085,-0.68790)(1.82236,-0.63623)(1.87381,-0.58197)(1.92522,-0.52539)(1.97657,-0.46681)(2.02787,-0.40651)(2.07912,-0.34478)(2.13030,-0.28192)(2.18143,-0.21819)(2.23250,-0.15389)(2.28351,-0.08929)(2.33445,-0.02464)(2.38533,0.03979)(2.43615,0.10374)(2.48690,0.16697)(2.53758,0.22924)(2.58819,0.29032)(2.63873,0.35000)(2.68920,0.40805)(2.73959,0.46428)(2.78991,0.51850)(2.84015,0.57051)(2.89032,0.62017)(2.94040,0.66729)(2.99041,0.71174)(3.04033,0.75338)(3.09017,0.79208)(3.13992,0.82773)(3.18959,0.86023)(3.23917,0.88948)(3.28867,0.91541)(3.33807,0.93796)(3.38738,0.95707)(3.43660,0.97269)(3.48572,0.98481)(3.53475,0.99340)(3.58368,0.99846)(3.62938,1.00000)(3.63251,0.99999)(3.68125,0.99802)(3.72988,0.99256)(3.77841,0.98367)(3.82683,0.97139)(3.87516,0.95579)(3.92337,0.93693)(3.97148,0.91490)(4.01948,0.88979)(4.06737,0.86170)(4.11514,0.83074)(4.16281,0.79703)(4.21036,0.76069)(4.25779,0.72186)(4.30511,0.68067)(4.35231,0.63728)(4.39939,0.59184)(4.44635,0.54450)(4.49319,0.49542)(4.53990,0.44478)(4.58650,0.39275)(4.63296,0.33949)(4.67930,0.28519)(4.72551,0.23003)(4.77159,0.17419)(4.81754,0.11785)(4.86335,0.06119)(4.90904,0.00440)(4.95459,-0.05235)(5.00000,-0.10886)(5.04528,-0.16497)(5.09041,-0.22049)(5.13541,-0.27525)(5.18027,-0.32907)(5.22499,-0.38180)(5.26956,-0.43327)(5.31399,-0.48331)(5.35827,-0.53178)(5.40240,-0.57852)(5.44639,-0.62340)(5.49023,-0.66627)(5.53392,-0.70702)(5.57745,-0.74551)(5.62083,-0.78164)(5.66406,-0.81529)(5.70714,-0.84636)(5.75005,-0.87478)(5.79281,-0.90044)(5.83541,-0.92329)(5.87785,-0.94325)(5.92013,-0.96028)(5.96225,-0.97431)(6.00420,-0.98533)(6.04599,-0.99329)(6.08761,-0.99818)(6.12907,-0.99999)(6.13270,-1.00000)(6.17036,-0.99872)(6.21148,-0.99438)(6.25243,-0.98699)(6.29320,-0.97658)(6.33381,-0.96318)(6.37424,-0.94684)(6.41450,-0.92762)(6.45458,-0.90557)(6.49448,-0.88077)(6.53421,-0.85330)(6.57375,-0.82325)(6.61312,-0.79071)(6.65230,-0.75578)(6.69131,-0.71857)(6.73013,-0.67920)(6.76876,-0.63780)(6.80721,-0.59448)(6.84547,-0.54938)(6.88355,-0.50265)(6.92143,-0.45441)(6.95913,-0.40483)(6.99663,-0.35404)(7.03395,-0.30221)(7.07107,-0.24949)(7.10799,-0.19605)(7.14473,-0.14203)(7.18126,-0.08761)(7.21760,-0.03295)(7.25374,0.02180)(7.28969,0.07645)(7.32543,0.13086)(7.36097,0.18486)(7.39631,0.23829)(7.43145,0.29099)(7.46638,0.34280)(7.50111,0.39357)(7.53563,0.44315)(7.56995,0.49140)(7.60406,0.53817)(7.63796,0.58333)(7.67165,0.62673)(7.70513,0.66826)(7.73840,0.70779)(7.77146,0.74521)(7.80430,0.78041)(7.83693,0.81329)(7.86935,0.84375)(7.90155,0.87170)(7.93353,0.89706)(7.96530,0.91976)(7.99685,0.93973)(8.02817,0.95693)(8.05928,0.97129)(8.09017,0.98278)(8.12084,0.99136)(8.15128,0.99702)(8.18150,0.99974)(8.19418,1.00000)(8.21149,0.99951)(8.24126,0.99633)(8.27081,0.99023)(8.30012,0.98120)(8.32921,0.96930)(8.35807,0.95454)(8.38671,0.93698)(8.41511,0.91668)(8.44328,0.89368)(8.47122,0.86806)(8.49893,0.83990)(8.52640,0.80928)(8.55364,0.77630)(8.58065,0.74104)(8.60742,0.70362)(8.63396,0.66414)(8.66025,0.62273)(8.68632,0.57949)(8.71214,0.53457)(8.73772,0.48810)(8.76307,0.44020)(8.78817,0.39102)(8.81303,0.34071)(8.83766,0.28941)(8.86204,0.23727)(8.88617,0.18445)(8.91007,0.13110)(8.93371,0.07737)(8.95712,0.02342)(8.98028,-0.03059)(9.00319,-0.08450)(9.02585,-0.13815)(9.04827,-0.19140)(9.07044,-0.24408)(9.09236,-0.29605)(9.11403,-0.34714)(9.13545,-0.39722)(9.15663,-0.44614)(9.17755,-0.49375)(9.19821,-0.53992)(9.21863,-0.58451)(9.23880,-0.62740)(9.25871,-0.66846)(9.27836,-0.70758)(9.29776,-0.74463)(9.31691,-0.77951)(9.33580,-0.81213)(9.35444,-0.84238)(9.37282,-0.87019)(9.39094,-0.89546)(9.40881,-0.91814)(9.42641,-0.93814)(9.44376,-0.95543)(9.46085,-0.96994)(9.47768,-0.98163)(9.49425,-0.99048)(9.51057,-0.99645)(9.52661,-0.99954)(9.53556,-1.00000)(9.54240,-0.99973)(9.55793,-0.99702)(9.57319,-0.99142)(9.58820,-0.98295)(9.60294,-0.97163)(9.61741,-0.95750)(9.63163,-0.94060)(9.64557,-0.92097)(9.65926,-0.89868)(9.67268,-0.87379)(9.68583,-0.84638)(9.69872,-0.81651)(9.71134,-0.78429)(9.72370,-0.74979)(9.73579,-0.71313)(9.74761,-0.67441)(9.75917,-0.63375)(9.77046,-0.59125)(9.78148,-0.54704)(9.79223,-0.50126)(9.80271,-0.45402)(9.81293,-0.40548)(9.82287,-0.35577)(9.83255,-0.30503)(9.84196,-0.25341)(9.85109,-0.20107)(9.85996,-0.14814)(9.86856,-0.09479)(9.87688,-0.04117)(9.88494,0.01257)(9.89272,0.06628)(9.90024,0.11978)(9.90748,0.17294)(9.91445,0.22560)(9.92115,0.27761)(9.92757,0.32881)(9.93373,0.37907)(9.93961,0.42822)(9.94522,0.47614)(9.95056,0.52268)(9.95562,0.56772)(9.96041,0.61111)(9.96493,0.65274)(9.96917,0.69248)(9.97314,0.73023)(9.97684,0.76586)(9.98027,0.79929)(9.98342,0.83041)(9.98630,0.85913)(9.98890,0.88537)(9.99123,0.90906)(9.99328,0.93012)(9.99507,0.94850)(9.99657,0.96414)(9.99781,0.97700)(9.99877,0.98704)(9.99945,0.99423)(9.99986,0.99856)(10.00000,1.00000)}
\def\extrema{(0.00000,1.00000)(1.19553,-1.00000)(3.62938,1.00000)(6.13270,-1.00000)(8.19418,1.00000)(9.53556,-1.00000)(10.00000,1.00000)}
\def\infinitecurve{(0.00000,1.00000)(0.05236,0.81775)(0.10472,0.64477)(0.15707,0.48104)(0.20942,0.32653)(0.26177,0.18119)(0.31411,0.04496)(0.36644,-0.08222)(0.41876,-0.20046)(0.47106,-0.30985)(0.52336,-0.41051)(0.57564,-0.50258)(0.62791,-0.58618)(0.68015,-0.66148)(0.73238,-0.72865)(0.78459,-0.78786)(0.83678,-0.83930)(0.88894,-0.88318)(0.94108,-0.91970)(0.99320,-0.94909)(1.04528,-0.97157)(1.09734,-0.98738)(1.14937,-0.99678)(1.19553,-0.99993)(1.20137,-1.00000)(1.25333,-0.99731)(1.30526,-0.98897)(1.35716,-0.97526)(1.40901,-0.95645)(1.46083,-0.93283)(1.51261,-0.90466)(1.56434,-0.87224)(1.61604,-0.83585)(1.66769,-0.79579)(1.71929,-0.75233)(1.77085,-0.70578)(1.82236,-0.65641)(1.87381,-0.60451)(1.92522,-0.55037)(1.97657,-0.49426)(2.02787,-0.43647)(2.07912,-0.37727)(2.13030,-0.31693)(2.18143,-0.25571)(2.23250,-0.19387)(2.28351,-0.13167)(2.33445,-0.06934)(2.38533,-0.00714)(2.43615,0.05471)(2.48690,0.11599)(2.53758,0.17648)(2.58819,0.23597)(2.63873,0.29426)(2.68920,0.35117)(2.73959,0.40652)(2.78991,0.46013)(2.84015,0.51186)(2.89032,0.56154)(2.94040,0.60905)(2.99041,0.65425)(3.04033,0.69702)(3.09017,0.73726)(3.13992,0.77486)(3.18959,0.80976)(3.23917,0.84186)(3.28867,0.87110)(3.33807,0.89743)(3.38738,0.92080)(3.43660,0.94118)(3.48572,0.95854)(3.53475,0.97287)(3.58368,0.98416)(3.62938,0.99198)(3.63251,0.99242)(3.68125,0.99766)(3.72988,0.99990)(3.77841,0.99918)(3.82683,0.99552)(3.87516,0.98898)(3.92337,0.97962)(3.97148,0.96748)(4.01948,0.95264)(4.06737,0.93518)(4.11514,0.91517)(4.16281,0.89271)(4.21036,0.86788)(4.25779,0.84077)(4.30511,0.81150)(4.35231,0.78016)(4.39939,0.74686)(4.44635,0.71173)(4.49319,0.67486)(4.53990,0.63638)(4.58650,0.59641)(4.63296,0.55507)(4.67930,0.51248)(4.72551,0.46877)(4.77159,0.42406)(4.81754,0.37848)(4.86335,0.33214)(4.90904,0.28518)(4.95459,0.23772)(5.00000,0.18988)(5.04528,0.14177)(5.09041,0.09353)(5.13541,0.04526)(5.18027,-0.00292)(5.22499,-0.05089)(5.26956,-0.09855)(5.31399,-0.14578)(5.35827,-0.19250)(5.40240,-0.23859)(5.44639,-0.28396)(5.49023,-0.32851)(5.53392,-0.37216)(5.57745,-0.41482)(5.62083,-0.45641)(5.66406,-0.49686)(5.70714,-0.53608)(5.75005,-0.57402)(5.79281,-0.61060)(5.83541,-0.64578)(5.87785,-0.67948)(5.92013,-0.71167)(5.96225,-0.74229)(6.00420,-0.77131)(6.04599,-0.79869)(6.08761,-0.82439)(6.12907,-0.84838)(6.13270,-0.85041)(6.17036,-0.87065)(6.21148,-0.89117)(6.25243,-0.90993)(6.29320,-0.92692)(6.33381,-0.94212)(6.37424,-0.95554)(6.41450,-0.96717)(6.45458,-0.97702)(6.49448,-0.98510)(6.53421,-0.99142)(6.57375,-0.99599)(6.61312,-0.99884)(6.65230,-0.99997)(6.69131,-0.99943)(6.73013,-0.99722)(6.76876,-0.99339)(6.80721,-0.98796)(6.84547,-0.98097)(6.88355,-0.97246)(6.92143,-0.96246)(6.95913,-0.95101)(6.99663,-0.93817)(7.03395,-0.92396)(7.07107,-0.90843)(7.10799,-0.89164)(7.14473,-0.87363)(7.18126,-0.85445)(7.21760,-0.83415)(7.25374,-0.81277)(7.28969,-0.79038)(7.32543,-0.76702)(7.36097,-0.74275)(7.39631,-0.71761)(7.43145,-0.69166)(7.46638,-0.66495)(7.50111,-0.63754)(7.53563,-0.60947)(7.56995,-0.58080)(7.60406,-0.55158)(7.63796,-0.52186)(7.67165,-0.49169)(7.70513,-0.46112)(7.73840,-0.43020)(7.77146,-0.39898)(7.80430,-0.36750)(7.83693,-0.33581)(7.86935,-0.30396)(7.90155,-0.27199)(7.93353,-0.23994)(7.96530,-0.20785)(7.99685,-0.17577)(8.02817,-0.14374)(8.05928,-0.11178)(8.09017,-0.07995)(8.12084,-0.04827)(8.15128,-0.01678)(8.18150,0.01448)(8.19418,0.02761)(8.21149,0.04550)(8.24126,0.07623)(8.27081,0.10666)(8.30012,0.13674)(8.32921,0.16646)(8.35807,0.19579)(8.38671,0.22472)(8.41511,0.25321)(8.44328,0.28125)(8.47122,0.30881)(8.49893,0.33589)(8.52640,0.36247)(8.55364,0.38853)(8.58065,0.41406)(8.60742,0.43904)(8.63396,0.46347)(8.66025,0.48733)(8.68632,0.51062)(8.71214,0.53333)(8.73772,0.55545)(8.76307,0.57699)(8.78817,0.59792)(8.81303,0.61826)(8.83766,0.63800)(8.86204,0.65714)(8.88617,0.67567)(8.91007,0.69361)(8.93371,0.71094)(8.95712,0.72768)(8.98028,0.74383)(9.00319,0.75938)(9.02585,0.77435)(9.04827,0.78874)(9.07044,0.80256)(9.09236,0.81581)(9.11403,0.82850)(9.13545,0.84064)(9.15663,0.85223)(9.17755,0.86329)(9.19821,0.87382)(9.21863,0.88383)(9.23880,0.89334)(9.25871,0.90235)(9.27836,0.91087)(9.29776,0.91892)(9.31691,0.92651)(9.33580,0.93363)(9.35444,0.94032)(9.37282,0.94658)(9.39094,0.95242)(9.40881,0.95785)(9.42641,0.96289)(9.44376,0.96755)(9.46085,0.97183)(9.47768,0.97576)(9.49425,0.97934)(9.51057,0.98259)(9.52661,0.98552)(9.53556,0.98703)(9.54240,0.98814)(9.55793,0.99046)(9.57319,0.99250)(9.58820,0.99426)(9.60294,0.99576)(9.61741,0.99702)(9.63163,0.99804)(9.64557,0.99883)(9.65926,0.99941)(9.67268,0.99979)(9.68583,0.99998)(9.69872,0.99998)(9.71134,0.99982)(9.72370,0.99949)(9.73579,0.99902)(9.74761,0.99841)(9.75917,0.99768)(9.77046,0.99682)(9.78148,0.99586)(9.79223,0.99479)(9.80271,0.99364)(9.81293,0.99241)(9.82287,0.99110)(9.83255,0.98973)(9.84196,0.98831)(9.85109,0.98684)(9.85996,0.98532)(9.86856,0.98378)(9.87688,0.98222)(9.88494,0.98063)(9.89272,0.97904)(9.90024,0.97744)(9.90748,0.97585)(9.91445,0.97426)(9.92115,0.97269)(9.92757,0.97114)(9.93373,0.96962)(9.93961,0.96813)(9.94522,0.96667)(9.95056,0.96526)(9.95562,0.96389)(9.96041,0.96257)(9.96493,0.96130)(9.96917,0.96010)(9.97314,0.95895)(9.97684,0.95787)(9.98027,0.95686)(9.98342,0.95591)(9.98630,0.95504)(9.98890,0.95425)(9.99123,0.95353)(9.99328,0.95290)(9.99507,0.95234)(9.99657,0.95187)(9.99781,0.95148)(9.99877,0.95118)(9.99945,0.95096)(9.99986,0.95083)(10.00000,0.95079)}
\def\smallangles{(0.00000,0.22143)(0.12500,0.39040)(0.25000,0.48689)(0.37500,0.54748)(0.50000,0.59259)(0.62500,0.63186)(0.75000,0.67058)(0.87500,0.71245)(1.00000,0.76096)}
\def\largeangles{(0.00000,0.22318)(0.03125,0.39218)(0.06250,0.48546)(0.09375,0.53919)(0.12500,0.57344)(0.15625,0.59722)(0.18750,0.61488)(0.21875,0.62874)(0.25000,0.64011)(0.28125,0.64981)(0.31250,0.65835)(0.34375,0.66610)(0.37500,0.67329)(0.40625,0.68012)(0.43750,0.68672)(0.46875,0.69319)(0.50000,0.69963)(0.53125,0.70610)(0.56250,0.71266)(0.59375,0.71936)(0.62500,0.72625)(0.65625,0.73338)(0.68750,0.74078)(0.71875,0.74850)(0.75000,0.75657)(0.78125,0.76504)(0.81250,0.77394)(0.84375,0.78333)(0.87500,0.79325)(0.90625,0.80376)(0.93750,0.81490)(0.96875,0.82674)(1.00000,0.83936)}
\def\limitcurve{(0.00000,0.71245)(0.00625,0.71246)(0.01250,0.71247)(0.01875,0.71249)(0.02500,0.71253)(0.03125,0.71257)(0.03750,0.71262)(0.04375,0.71268)(0.05000,0.71275)(0.05625,0.71282)(0.06250,0.71291)(0.06875,0.71301)(0.07500,0.71311)(0.08125,0.71323)(0.08750,0.71335)(0.09375,0.71349)(0.10000,0.71363)(0.10625,0.71378)(0.11250,0.71394)(0.11875,0.71411)(0.12500,0.71429)(0.13125,0.71448)(0.13750,0.71468)(0.14375,0.71489)(0.15000,0.71510)(0.15625,0.71533)(0.16250,0.71557)(0.16875,0.71581)(0.17500,0.71607)(0.18125,0.71633)(0.18750,0.71661)(0.19375,0.71689)(0.20000,0.71719)(0.20625,0.71749)(0.21250,0.71780)(0.21875,0.71812)(0.22500,0.71846)(0.23125,0.71880)(0.23750,0.71915)(0.24375,0.71951)(0.25000,0.71989)(0.25625,0.72027)(0.26250,0.72066)(0.26875,0.72106)(0.27500,0.72148)(0.28125,0.72190)(0.28750,0.72233)(0.29375,0.72278)(0.30000,0.72323)(0.30625,0.72369)(0.31250,0.72417)(0.31875,0.72465)(0.32500,0.72515)(0.33125,0.72565)(0.33750,0.72617)(0.34375,0.72670)(0.35000,0.72724)(0.35625,0.72778)(0.36250,0.72834)(0.36875,0.72892)(0.37500,0.72950)(0.38125,0.73009)(0.38750,0.73070)(0.39375,0.73131)(0.40000,0.73194)(0.40625,0.73258)(0.41250,0.73323)(0.41875,0.73389)(0.42500,0.73456)(0.43125,0.73525)(0.43750,0.73594)(0.44375,0.73665)(0.45000,0.73737)(0.45625,0.73811)(0.46250,0.73885)(0.46875,0.73961)(0.47500,0.74038)(0.48125,0.74116)(0.48750,0.74196)(0.49375,0.74277)(0.50000,0.74359)(0.50625,0.74442)(0.51250,0.74527)(0.51875,0.74613)(0.52500,0.74700)(0.53125,0.74789)(0.53750,0.74879)(0.54375,0.74970)(0.55000,0.75063)(0.55625,0.75157)(0.56250,0.75252)(0.56875,0.75349)(0.57500,0.75448)(0.58125,0.75548)(0.58750,0.75649)(0.59375,0.75752)(0.60000,0.75856)(0.60625,0.75962)(0.61250,0.76069)(0.61875,0.76178)(0.62500,0.76288)(0.63125,0.76400)(0.63750,0.76514)(0.64375,0.76629)(0.65000,0.76746)(0.65625,0.76864)(0.66250,0.76984)(0.66875,0.77106)(0.67500,0.77229)(0.68125,0.77354)(0.68750,0.77481)(0.69375,0.77610)(0.70000,0.77740)(0.70625,0.77872)(0.71250,0.78006)(0.71875,0.78142)(0.72500,0.78280)(0.73125,0.78419)(0.73750,0.78561)(0.74375,0.78704)(0.75000,0.78849)(0.75625,0.78997)(0.76250,0.79146)(0.76875,0.79297)(0.77500,0.79451)(0.78125,0.79606)(0.78750,0.79764)(0.79375,0.79924)(0.80000,0.80086)(0.80625,0.80250)(0.81250,0.80416)(0.81875,0.80585)(0.82500,0.80756)(0.83125,0.80929)(0.83750,0.81104)(0.84375,0.81282)(0.85000,0.81463)(0.85625,0.81646)(0.86250,0.81831)(0.86875,0.82019)(0.87500,0.82209)(0.88125,0.82402)(0.88750,0.82598)(0.89375,0.82796)(0.90000,0.82997)(0.90625,0.83201)(0.91250,0.83408)(0.91875,0.83617)(0.92500,0.83830)(0.93125,0.84045)(0.93750,0.84264)(0.94375,0.84485)(0.95000,0.84710)(0.95625,0.84937)(0.96250,0.85168)(0.96875,0.85402)(0.97500,0.85640)(0.98125,0.85881)(0.98750,0.86125)(0.99375,0.86373)(1.00000,0.86624)}

\def\signedprofile{(0.000000,0.000000)(0.001953,0.059006)(0.005859,0.140222)(0.009765,0.180918)(0.013671,0.212550)(0.017578,0.238880)(0.021484,0.261457)(0.025390,0.281692)(0.029296,0.299698)(0.033203,0.315775)(0.037109,0.330576)(0.041015,0.344325)(0.044921,0.356551)(0.048828,0.368004)(0.052734,0.378706)(0.056640,0.388377)(0.060546,0.397512)(0.064453,0.405994)(0.068359,0.413831)(0.072265,0.421061)(0.076171,0.427710)(0.080078,0.433931)(0.083984,0.439727)(0.087890,0.445119)(0.091796,0.450112)(0.095703,0.454626)(0.099609,0.458873)(0.103515,0.462678)(0.107421,0.466234)(0.111328,0.469385)(0.115234,0.472304)(0.119140,0.474926)(0.123046,0.477258)(0.126953,0.479373)(0.158203,0.487994)(0.189453,0.484941)(0.220703,0.473240)(0.251953,0.454966)(0.283203,0.431718)(0.314453,0.404929)(0.345703,0.375666)(0.376953,0.344617)(0.408203,0.312480)(0.439453,0.280135)(0.470703,0.247900)(0.501953,0.216111)(0.533203,0.185007)(0.564453,0.155104)(0.595703,0.126499)(0.626953,0.099233)(0.658203,0.073646)(0.689453,0.049511)(0.720703,0.027088)(0.751953,0.006418)(0.783203,-0.012889)(0.814453,-0.030302)(0.845703,-0.045954)(0.876953,-0.060178)(0.908203,-0.073004)(0.939453,-0.084470)(0.970703,-0.094381)(1.001953,-0.103064)(1.033203,-0.110580)(1.064453,-0.116994)(1.095703,-0.122374)(1.126953,-0.126791)(1.158203,-0.130312)(1.189453,-0.133089)(1.220703,-0.135097)(1.251953,-0.136335)(1.283203,-0.137075)(1.314453,-0.137171)(1.345703,-0.136808)(1.376953,-0.136029)(1.408203,-0.134828)(1.439453,-0.133298)(1.470703,-0.131439)(1.501953,-0.129331)(1.533203,-0.126972)(1.564453,-0.124461)(1.595703,-0.121762)(1.626953,-0.118934)(1.658203,-0.116019)(1.689453,-0.112962)(1.720703,-0.109895)(1.751953,-0.106749)(1.783203,-0.103588)(1.814453,-0.100400)(1.845703,-0.097221)(1.876953,-0.094044)(1.908203,-0.090890)(1.939453,-0.087770)(1.970703,-0.084686)(2.001953,-0.081653)(2.033203,-0.078666)(2.064453,-0.075739)(2.095703,-0.072872)(2.126953,-0.070072)(2.158203,-0.067341)(2.189453,-0.064675)(2.220703,-0.062083)(2.251953,-0.059570)(2.283203,-0.057127)(2.314453,-0.054754)(2.345703,-0.052457)(2.376953,-0.050237)(2.408203,-0.048092)(2.439453,-0.046023)(2.470703,-0.044022)(2.501953,-0.042086)(2.533203,-0.040232)(2.564453,-0.038441)(2.595703,-0.036713)(2.626953,-0.035062)(2.658203,-0.033470)(2.689453,-0.031936)(2.720703,-0.030475)(2.751953,-0.029069)(2.783203,-0.027715)(2.814453,-0.026429)(2.845703,-0.025176)(2.876953,-0.023995)(2.908203,-0.022861)(2.939453,-0.021771)(2.970703,-0.020732)(3.001953,-0.019735)(3.033203,-0.018786)(3.064453,-0.017882)(3.095703,-0.017007)(3.126953,-0.016183)(3.158203,-0.015393)(3.189453,-0.014635)(3.220703,-0.013916)(3.251953,-0.013233)(3.283203,-0.012573)(3.314453,-0.011953)(3.345703,-0.011354)(3.376953,-0.010786)(3.408203,-0.010248)(3.439453,-0.009733)(3.470703,-0.009246)(3.501953,-0.008780)(3.533203,-0.008334)(3.564453,-0.007908)(3.595703,-0.007510)(3.626953,-0.007125)(3.658203,-0.006761)(3.689453,-0.006414)(3.720703,-0.006087)(3.751953,-0.005773)(3.783203,-0.005478)(3.814453,-0.005197)(3.845703,-0.004927)(3.876953,-0.004670)(3.908203,-0.004428)(3.939453,-0.004201)(3.970703,-0.003984)}
\def\signedlower{(0.000000,0.000000)(0.015625,0.001846)(0.031250,0.005875)(0.046875,0.010989)(0.062500,0.016856)(0.078125,0.023275)(0.093750,0.030103)(0.109375,0.037232)(0.125000,0.044575)(0.140625,0.052061)(0.156250,0.059631)(0.171875,0.067234)(0.187500,0.074824)(0.203125,0.082348)(0.218750,0.089773)(0.234375,0.097074)(0.250000,0.104224)(0.312500,0.130966)(0.375000,0.154138)(0.437500,0.173317)(0.500000,0.188417)(0.562500,0.199571)(0.625000,0.207061)(0.687500,0.211256)(0.750000,0.212568)(0.812500,0.211406)(0.875000,0.208164)(0.937500,0.203235)(1.000000,0.196975)(1.062500,0.189708)(1.125000,0.181712)(1.187500,0.173232)(1.250000,0.164470)(1.312500,0.155599)(1.375000,0.146756)(1.437500,0.138053)(1.500000,0.129577)(1.562500,0.121395)(1.625000,0.113555)(1.687500,0.106090)(1.750000,0.099021)(1.812500,0.092361)(1.875000,0.086112)(1.937500,0.080272)(2.000000,0.074831)(2.062500,0.069775)(2.125000,0.065081)(2.187500,0.060736)(2.250000,0.056721)(2.312500,0.053020)(2.375000,0.049614)(2.437500,0.046486)(2.500000,0.043618)(2.562500,0.040991)(2.625000,0.038588)(2.687500,0.036394)(2.750000,0.034392)(2.812500,0.032568)(2.875000,0.030907)(2.937500,0.029397)(3.000000,0.028024)(3.062500,0.026777)(3.125000,0.025646)(3.187500,0.024621)(3.250000,0.023692)(3.312500,0.022850)(3.375000,0.022089)(3.437500,0.021400)(3.500000,0.020778)(3.562500,0.020215)(3.625000,0.019707)(3.687500,0.019249)(3.750000,0.018835)(3.812500,0.018462)(3.875000,0.018126)(3.937500,0.017823)(4.000000,0.017550)(4.062500,0.017304)(4.125000,0.017082)(4.187500,0.016883)(4.250000,0.016704)(4.312500,0.016542)(4.375000,0.016397)(4.437500,0.016267)(4.500000,0.016150)(4.562500,0.016044)(4.625000,0.015950)(4.687500,0.015865)(4.750000,0.015788)(4.812500,0.015720)(4.875000,0.015658)(4.937500,0.015603)(5.000000,0.015553)(5.062500,0.015509)(5.125000,0.015469)(5.187500,0.015433)(5.250000,0.015401)(5.312500,0.015372)(5.375000,0.015347)(5.437500,0.015324)(5.500000,0.015303)(5.562500,0.015284)(5.625000,0.015268)(5.687500,0.015253)(5.750000,0.015239)(5.812500,0.015227)(5.875000,0.015217)(5.937500,0.015207)(6.000000,0.015199)(6.062500,0.015191)(6.125000,0.015184)(6.187500,0.015178)(6.250000,0.015172)(6.312500,0.015167)(6.375000,0.015163)(6.437500,0.015159)(6.500000,0.015155)(6.562500,0.015152)(6.625000,0.015149)(6.687500,0.015147)(6.750000,0.015145)(6.812500,0.015143)(6.875000,0.015141)(6.937500,0.015139)(7.000000,0.015138)(7.062500,0.015136)(7.125000,0.015135)(7.187500,0.015134)(7.250000,0.015133)(7.312500,0.015132)(7.375000,0.015132)(7.437500,0.015131)(7.500000,0.015130)(7.562500,0.015130)(7.625000,0.015129)(7.687500,0.015129)(7.750000,0.015129)(7.812500,0.015128)(7.875000,0.015128)(7.937500,0.015128)(8.000000,0.015127)}
\def\signedupper{(0.000000,0.000000)(0.015625,0.002783)(0.031250,0.007206)(0.046875,0.012616)(0.062500,0.018723)(0.078125,0.025340)(0.093750,0.032331)(0.109375,0.039596)(0.125000,0.047050)(0.140625,0.054624)(0.156250,0.062260)(0.171875,0.069909)(0.187500,0.077534)(0.203125,0.085111)(0.218750,0.092610)(0.234375,0.100003)(0.250000,0.107264)(0.312500,0.134606)(0.375000,0.158585)(0.437500,0.178713)(0.500000,0.194854)(0.562500,0.207086)(0.625000,0.215647)(0.687500,0.220874)(0.750000,0.223154)(0.812500,0.222898)(0.875000,0.220538)(0.937500,0.216463)(1.000000,0.211024)(1.062500,0.204542)(1.125000,0.197294)(1.187500,0.189520)(1.250000,0.181426)(1.312500,0.173181)(1.375000,0.164927)(1.437500,0.156774)(1.500000,0.148809)(1.562500,0.141102)(1.625000,0.133702)(1.687500,0.126646)(1.750000,0.119954)(1.812500,0.113642)(1.875000,0.107713)(1.937500,0.102167)(2.000000,0.096996)(2.062500,0.092195)(2.125000,0.087756)(2.187500,0.083662)(2.250000,0.079894)(2.312500,0.076434)(2.375000,0.073263)(2.437500,0.070362)(2.500000,0.067712)(2.562500,0.065294)(2.625000,0.063092)(2.687500,0.061089)(2.750000,0.059269)(2.812500,0.057617)(2.875000,0.056120)(2.937500,0.054763)(3.000000,0.053536)(3.062500,0.052426)(3.125000,0.051423)(3.187500,0.050518)(3.250000,0.049701)(3.312500,0.048965)(3.375000,0.048302)(3.437500,0.047705)(3.500000,0.047168)(3.562500,0.046685)(3.625000,0.046251)(3.687500,0.045861)(3.750000,0.045511)(3.812500,0.045197)(3.875000,0.044915)(3.937500,0.044662)(4.000000,0.044436)(4.062500,0.044233)(4.125000,0.044051)(4.187500,0.043889)(4.250000,0.043743)(4.312500,0.043613)(4.375000,0.043496)(4.437500,0.043392)(4.500000,0.043299)(4.562500,0.043216)(4.625000,0.043142)(4.687500,0.043076)(4.750000,0.043016)(4.812500,0.042964)(4.875000,0.042917)(4.937500,0.042875)(5.000000,0.042837)(5.062500,0.042804)(5.125000,0.042774)(5.187500,0.042748)(5.250000,0.042724)(5.312500,0.042703)(5.375000,0.042684)(5.437500,0.042668)(5.500000,0.042653)(5.562500,0.042640)(5.625000,0.042628)(5.687500,0.042617)(5.750000,0.042608)(5.812500,0.042600)(5.875000,0.042593)(5.937500,0.042586)(6.000000,0.042580)(6.062500,0.042575)(6.125000,0.042571)(6.187500,0.042567)(6.250000,0.042563)(6.312500,0.042560)(6.375000,0.042557)(6.437500,0.042554)(6.500000,0.042552)(6.562500,0.042550)(6.625000,0.042549)(6.687500,0.042547)(6.750000,0.042546)(6.812500,0.042544)(6.875000,0.042543)(6.937500,0.042542)(7.000000,0.042541)(7.062500,0.042541)(7.125000,0.042540)(7.187500,0.042539)(7.250000,0.042539)(7.312500,0.042539)(7.375000,0.042538)(7.437500,0.042538)(7.500000,0.042537)(7.562500,0.042537)(7.625000,0.042537)(7.687500,0.042537)(7.750000,0.042536)(7.812500,0.042536)(7.875000,0.042536)(7.937500,0.042536)(8.000000,0.042536)}
\def\signedback{(8.000000,0.042536)(7.937500,0.042536)(7.875000,0.042536)(7.812500,0.042536)(7.750000,0.042536)(7.687500,0.042537)(7.625000,0.042537)(7.562500,0.042537)(7.500000,0.042537)(7.437500,0.042538)(7.375000,0.042538)(7.312500,0.042539)(7.250000,0.042539)(7.187500,0.042539)(7.125000,0.042540)(7.062500,0.042541)(7.000000,0.042541)(6.937500,0.042542)(6.875000,0.042543)(6.812500,0.042544)(6.750000,0.042546)(6.687500,0.042547)(6.625000,0.042549)(6.562500,0.042550)(6.500000,0.042552)(6.437500,0.042554)(6.375000,0.042557)(6.312500,0.042560)(6.250000,0.042563)(6.187500,0.042567)(6.125000,0.042571)(6.062500,0.042575)(6.000000,0.042580)(5.937500,0.042586)(5.875000,0.042593)(5.812500,0.042600)(5.750000,0.042608)(5.687500,0.042617)(5.625000,0.042628)(5.562500,0.042640)(5.500000,0.042653)(5.437500,0.042668)(5.375000,0.042684)(5.312500,0.042703)(5.250000,0.042724)(5.187500,0.042748)(5.125000,0.042774)(5.062500,0.042804)(5.000000,0.042837)(4.937500,0.042875)(4.875000,0.042917)(4.812500,0.042964)(4.750000,0.043016)(4.687500,0.043076)(4.625000,0.043142)(4.562500,0.043216)(4.500000,0.043299)(4.437500,0.043392)(4.375000,0.043496)(4.312500,0.043613)(4.250000,0.043743)(4.187500,0.043889)(4.125000,0.044051)(4.062500,0.044233)(4.000000,0.044436)(3.937500,0.044662)(3.875000,0.044915)(3.812500,0.045197)(3.750000,0.045511)(3.687500,0.045861)(3.625000,0.046251)(3.562500,0.046685)(3.500000,0.047168)(3.437500,0.047705)(3.375000,0.048302)(3.312500,0.048965)(3.250000,0.049701)(3.187500,0.050518)(3.125000,0.051423)(3.062500,0.052426)(3.000000,0.053536)(2.937500,0.054763)(2.875000,0.056120)(2.812500,0.057617)(2.750000,0.059269)(2.687500,0.061089)(2.625000,0.063092)(2.562500,0.065294)(2.500000,0.067712)(2.437500,0.070362)(2.375000,0.073263)(2.312500,0.076434)(2.250000,0.079894)(2.187500,0.083662)(2.125000,0.087756)(2.062500,0.092195)(2.000000,0.096996)(1.937500,0.102167)(1.875000,0.107713)(1.812500,0.113642)(1.750000,0.119954)(1.687500,0.126646)(1.625000,0.133702)(1.562500,0.141102)(1.500000,0.148809)(1.437500,0.156774)(1.375000,0.164927)(1.312500,0.173181)(1.250000,0.181426)(1.187500,0.189520)(1.125000,0.197294)(1.062500,0.204542)(1.000000,0.211024)(0.937500,0.216463)(0.875000,0.220538)(0.812500,0.222898)(0.750000,0.223154)(0.687500,0.220874)(0.625000,0.215647)(0.562500,0.207086)(0.500000,0.194854)(0.437500,0.178713)(0.375000,0.158585)(0.312500,0.134606)(0.250000,0.107264)(0.234375,0.100003)(0.218750,0.092610)(0.203125,0.085111)(0.187500,0.077534)(0.171875,0.069909)(0.156250,0.062260)(0.140625,0.054624)(0.125000,0.047050)(0.109375,0.039596)(0.093750,0.032331)(0.078125,0.025340)(0.062500,0.018723)(0.046875,0.012616)(0.031250,0.007206)(0.015625,0.002783)(0.000000,0.000000)}

\def\edgecurve{(0.0000,0.000000)(0.0125,0.000000)(0.0250,0.000000)(0.0375,-0.000000)(0.0500,-0.000000)(0.0625,0.000000)(0.0750,0.000000)(0.0875,0.000000)(0.1000,-0.000000)(0.1125,-0.000000)(0.1250,0.000000)(0.1375,0.000000)(0.1500,0.000000)(0.1625,-0.000000)(0.1750,-0.000000)(0.1875,0.000000)(0.2000,0.000000)(0.2125,0.000000)(0.2250,-0.000000)(0.2375,-0.000000)(0.2500,0.000000)(0.2625,0.000000)(0.2750,0.000000)(0.2875,-0.000000)(0.3000,-0.000000)(0.3125,0.000000)(0.3250,0.000001)(0.3375,0.000000)(0.3500,-0.000000)(0.3625,-0.000001)(0.3750,0.000000)(0.3875,0.000001)(0.4000,0.000000)(0.4125,-0.000000)(0.4250,-0.000001)(0.4375,0.000000)(0.4500,0.000001)(0.4625,0.000000)(0.4750,-0.000001)(0.4875,-0.000001)(0.5000,0.000000)(0.5125,0.000001)(0.5250,0.000001)(0.5375,-0.000001)(0.5500,-0.000001)(0.5625,0.000000)(0.5750,0.000001)(0.5875,0.000001)(0.6000,-0.000001)(0.6125,-0.000001)(0.6250,0.000000)(0.6375,0.000001)(0.6500,0.000001)(0.6625,-0.000001)(0.6750,-0.000002)(0.6875,0.000000)(0.7000,0.000002)(0.7125,0.000001)(0.7250,-0.000001)(0.7375,-0.000002)(0.7500,0.000000)(0.7625,0.000002)(0.7750,0.000002)(0.7875,-0.000002)(0.8000,-0.000003)(0.8125,0.000000)(0.8250,0.000003)(0.8375,0.000002)(0.8500,-0.000002)(0.8625,-0.000004)(0.8750,0.000000)(0.8875,0.000005)(0.9000,0.000004)(0.9125,-0.000004)(0.9250,-0.000008)(0.9375,0.000000)(0.9500,0.000012)(0.9625,0.000009)(0.9750,-0.000014)(0.9875,-0.000046)(1.0000,0.000000)(1.0125,0.024534)(1.0250,0.048326)(1.0375,0.071320)(1.0500,0.093531)(1.0625,0.114994)(1.0750,0.135752)(1.0875,0.155839)(1.1000,0.175269)(1.1125,0.194057)(1.1250,0.212223)(1.1375,0.229797)(1.1500,0.246803)(1.1625,0.263258)(1.1750,0.279174)(1.1875,0.294569)(1.2000,0.309464)(1.2125,0.323879)(1.2250,0.337829)(1.2375,0.351324)(1.2500,0.364379)(1.2625,0.377011)(1.2750,0.389236)(1.2875,0.401066)(1.3000,0.412510)(1.3125,0.423580)(1.3250,0.434291)(1.3375,0.444656)(1.3500,0.454684)(1.3625,0.464383)(1.3750,0.473764)(1.3875,0.482838)(1.4000,0.491616)(1.4125,0.500107)(1.4250,0.508317)(1.4375,0.516254)(1.4500,0.523929)(1.4625,0.531349)(1.4750,0.538524)(1.4875,0.545457)(1.5000,0.552157)(1.5125,0.558630)(1.5250,0.564886)(1.5375,0.570930)(1.5500,0.576766)(1.5625,0.582402)(1.5750,0.587842)(1.5875,0.593095)(1.6000,0.598166)(1.6125,0.603057)(1.6250,0.607775)(1.6375,0.612325)(1.6500,0.616713)(1.6625,0.620942)(1.6750,0.625018)(1.6875,0.628943)(1.7000,0.632723)(1.7125,0.636362)(1.7250,0.639865)(1.7375,0.643234)(1.7500,0.646473)(1.7625,0.649587)(1.7750,0.652578)(1.7875,0.655451)(1.8000,0.658208)(1.8125,0.660853)(1.8250,0.663388)(1.8375,0.665817)(1.8500,0.668144)(1.8625,0.670370)(1.8750,0.672498)(1.8875,0.674532)(1.9000,0.676473)(1.9125,0.678325)(1.9250,0.680090)(1.9375,0.681770)(1.9500,0.683367)(1.9625,0.684885)(1.9750,0.686325)(1.9875,0.687689)(2.0000,0.688979)(2.0125,0.690198)(2.0250,0.691348)(2.0375,0.692430)(2.0500,0.693446)(2.0625,0.694398)(2.0750,0.695288)(2.0875,0.696118)(2.1000,0.696889)(2.1125,0.697603)(2.1250,0.698262)(2.1375,0.698867)(2.1500,0.699420)(2.1625,0.699922)(2.1750,0.700375)(2.1875,0.700780)(2.2000,0.701138)(2.2125,0.701452)(2.2250,0.701721)(2.2375,0.701948)(2.2500,0.702134)(2.2625,0.702280)(2.2750,0.702387)(2.2875,0.702456)(2.3000,0.702489)(2.3125,0.702487)(2.3250,0.702451)(2.3375,0.702382)(2.3500,0.702280)(2.3625,0.702147)(2.3750,0.701986)(2.3875,0.701795)(2.4000,0.701576)(2.4125,0.701330)(2.4250,0.701058)(2.4375,0.700762)(2.4500,0.700442)(2.4625,0.700098)(2.4750,0.699730)(2.4875,0.699343)(2.5000,0.698936)(2.5125,0.698509)(2.5250,0.698063)(2.5375,0.697598)(2.5500,0.697117)(2.5625,0.696621)(2.5750,0.696110)(2.5875,0.695583)(2.6000,0.695042)(2.6125,0.694489)(2.6250,0.693925)(2.6375,0.693351)(2.6500,0.692765)(2.6625,0.692168)(2.6750,0.691563)(2.6875,0.690954)(2.7000,0.690337)(2.7125,0.689712)(2.7250,0.689081)(2.7375,0.688447)(2.7500,0.687812)(2.7625,0.687175)(2.7750,0.686534)(2.7875,0.685890)(2.8000,0.685248)(2.8125,0.684612)(2.8250,0.683979)(2.8375,0.683345)(2.8500,0.682712)(2.8625,0.682087)(2.8750,0.681475)(2.8875,0.680873)(2.9000,0.680272)(2.9125,0.679676)(2.9250,0.679096)(2.9375,0.678541)(2.9500,0.678003)(2.9625,0.677468)(2.9750,0.676929)(2.9875,0.676402)(3.0000,0.675972)(3.0125,0.699223)(3.0250,0.720166)(3.0375,0.738856)(3.0500,0.755408)(3.0625,0.769953)(3.0750,0.782628)(3.0875,0.793549)(3.1000,0.802816)(3.1125,0.810517)(3.1250,0.816746)(3.1375,0.821602)(3.1500,0.825173)(3.1625,0.827537)(3.1750,0.828765)(3.1875,0.828928)(3.2000,0.828098)(3.2125,0.826346)(3.2250,0.823730)(3.2375,0.820304)(3.2500,0.816124)(3.2625,0.811245)(3.2750,0.805719)(3.2875,0.799592)(3.3000,0.792906)(3.3125,0.785701)(3.3250,0.778022)(3.3375,0.769908)(3.3500,0.761393)(3.3625,0.752510)(3.3750,0.743289)(3.3875,0.733763)(3.4000,0.723964)(3.4125,0.713916)(3.4250,0.703645)(3.4375,0.693173)(3.4500,0.682526)(3.4625,0.671726)(3.4750,0.660794)(3.4875,0.649747)(3.5000,0.638602)(3.5125,0.627380)(3.5250,0.616097)(3.5375,0.604767)(3.5500,0.593405)(3.5625,0.582022)(3.5750,0.570634)(3.5875,0.559252)(3.6000,0.547889)(3.6125,0.536552)(3.6250,0.525253)(3.6375,0.514000)(3.6500,0.502805)(3.6625,0.491673)(3.6750,0.480613)(3.6875,0.469630)(3.7000,0.458733)(3.7125,0.447928)(3.7250,0.437220)(3.7375,0.426615)(3.7500,0.416116)(3.7625,0.405729)(3.7750,0.395458)(3.7875,0.385308)(3.8000,0.375281)(3.8125,0.365380)(3.8250,0.355608)(3.8375,0.345970)(3.8500,0.336465)(3.8625,0.327098)(3.8750,0.317869)(3.8875,0.308780)(3.9000,0.299834)(3.9125,0.291031)(3.9250,0.282372)(3.9375,0.273858)(3.9500,0.265491)(3.9625,0.257270)(3.9750,0.249196)(3.9875,0.241270)(4.0000,0.233491)(4.0125,0.225861)(4.0250,0.218378)(4.0375,0.211042)(4.0500,0.203854)(4.0625,0.196813)(4.0750,0.189918)(4.0875,0.183169)(4.1000,0.176566)(4.1125,0.170107)(4.1250,0.163792)(4.1375,0.157621)(4.1500,0.151591)(4.1625,0.145703)(4.1750,0.139955)(4.1875,0.134346)(4.2000,0.128876)(4.2125,0.123542)(4.2250,0.118344)(4.2375,0.113281)(4.2500,0.108351)(4.2625,0.103554)(4.2750,0.098887)(4.2875,0.094349)(4.3000,0.089940)(4.3125,0.085658)(4.3250,0.081502)(4.3375,0.077469)(4.3500,0.073557)(4.3625,0.069768)(4.3750,0.066099)(4.3875,0.062548)(4.4000,0.059113)(4.4125,0.055793)(4.4250,0.052588)(4.4375,0.049496)(4.4500,0.046515)(4.4625,0.043642)(4.4750,0.040877)(4.4875,0.038219)(4.5000,0.035667)(4.5125,0.033220)(4.5250,0.030873)(4.5375,0.028626)(4.5500,0.026479)(4.5625,0.024432)(4.5750,0.022481)(4.5875,0.020624)(4.6000,0.018860)(4.6125,0.017189)(4.6250,0.015611)(4.6375,0.014123)(4.6500,0.012722)(4.6625,0.011406)(4.6750,0.010178)(4.6875,0.009036)(4.7000,0.007977)(4.7125,0.006999)(4.7250,0.006099)(4.7375,0.005281)(4.7500,0.004544)(4.7625,0.003885)(4.7750,0.003299)(4.7875,0.002786)(4.8000,0.002349)(4.8125,0.001989)(4.8250,0.001702)(4.8375,0.001481)(4.8500,0.001327)(4.8625,0.001245)(4.8750,0.001238)(4.8875,0.001299)(4.9000,0.001421)(4.9125,0.001602)(4.9250,0.001853)(4.9375,0.002180)(4.9500,0.002575)(4.9625,0.003020)(4.9750,0.003506)(4.9875,0.004048)(5.0000,0.004729)(5.0125,0.028317)(5.0250,0.048156)(5.0375,0.064502)(5.0500,0.077656)(5.0625,0.087924)(5.0750,0.095597)(5.0875,0.100938)(5.1000,0.104178)(5.1125,0.105526)(5.1250,0.105186)(5.1375,0.103357)(5.1500,0.100218)(5.1625,0.095930)(5.1750,0.090637)(5.1875,0.084478)(5.2000,0.077585)(5.2125,0.070080)(5.2250,0.062071)(5.2375,0.053655)(5.2500,0.044921)(5.2625,0.035958)(5.2750,0.026847)(5.2875,0.017656)(5.3000,0.008447)(5.3125,-0.000722)(5.3250,-0.009797)(5.3375,-0.018725)(5.3500,-0.027466)(5.3625,-0.035982)(5.3750,-0.044240)(5.3875,-0.052206)(5.4000,-0.059851)(5.4125,-0.067152)(5.4250,-0.074090)(5.4375,-0.080647)(5.4500,-0.086805)(5.4625,-0.092551)(5.4750,-0.097874)(5.4875,-0.102767)(5.5000,-0.107223)(5.5125,-0.111236)(5.5250,-0.114801)(5.5375,-0.117918)(5.5500,-0.120586)(5.5625,-0.122808)(5.5750,-0.124583)(5.5875,-0.125914)(5.6000,-0.126805)(5.6125,-0.127262)(5.6250,-0.127291)(5.6375,-0.126898)(5.6500,-0.126088)(5.6625,-0.124870)(5.6750,-0.123253)(5.6875,-0.121245)(5.7000,-0.118855)(5.7125,-0.116091)(5.7250,-0.112963)(5.7375,-0.109482)(5.7500,-0.105659)(5.7625,-0.101502)(5.7750,-0.097022)(5.7875,-0.092229)(5.8000,-0.087135)(5.8125,-0.081751)(5.8250,-0.076087)(5.8375,-0.070153)(5.8500,-0.063960)(5.8625,-0.057520)(5.8750,-0.050843)(5.8875,-0.043938)(5.9000,-0.036818)(5.9125,-0.029491)(5.9250,-0.021969)(5.9375,-0.014262)(5.9500,-0.006379)(5.9625,0.001669)(5.9750,0.009873)(5.9875,0.018223)(6.0000,0.026710)(6.0125,0.035324)(6.0250,0.044057)(6.0375,0.052900)(6.0500,0.061843)(6.0625,0.070878)(6.0750,0.079998)(6.0875,0.089194)(6.1000,0.098457)(6.1125,0.107781)(6.1250,0.117157)(6.1375,0.126579)(6.1500,0.136039)(6.1625,0.145530)(6.1750,0.155045)(6.1875,0.164579)(6.2000,0.174124)(6.2125,0.183674)(6.2250,0.193223)(6.2375,0.202765)(6.2500,0.212296)(6.2625,0.221810)(6.2750,0.231300)(6.2875,0.240762)(6.3000,0.250191)(6.3125,0.259584)(6.3250,0.268934)(6.3375,0.278237)(6.3500,0.287489)(6.3625,0.296687)(6.3750,0.305827)(6.3875,0.314905)(6.4000,0.323916)(6.4125,0.332857)(6.4250,0.341726)(6.4375,0.350520)(6.4500,0.359235)(6.4625,0.367868)(6.4750,0.376416)(6.4875,0.384877)(6.5000,0.393251)(6.5125,0.401533)(6.5250,0.409719)(6.5375,0.417809)(6.5500,0.425802)(6.5625,0.433697)(6.5750,0.441490)(6.5875,0.449179)(6.6000,0.456762)(6.6125,0.464241)(6.6250,0.471613)(6.6375,0.478878)(6.6500,0.486031)(6.6625,0.493072)(6.6750,0.500003)(6.6875,0.506824)(6.7000,0.513533)(6.7125,0.520125)(6.7250,0.526601)(6.7375,0.532964)(6.7500,0.539215)(6.7625,0.545351)(6.7750,0.551368)(6.7875,0.557267)(6.8000,0.563051)(6.8125,0.568724)(6.8250,0.574281)(6.8375,0.579719)(6.8500,0.585037)(6.8625,0.590242)(6.8750,0.595338)(6.8875,0.600321)(6.9000,0.605182)(6.9125,0.609923)(6.9250,0.614555)(6.9375,0.619086)(6.9500,0.623508)(6.9625,0.627806)(6.9750,0.631971)(6.9875,0.636019)(7.0000,0.640036)(7.0125,0.665996)(7.0250,0.686663)(7.0375,0.702588)(7.0500,0.714336)(7.0625,0.722443)(7.0750,0.727409)(7.0875,0.729677)(7.1000,0.729636)(7.1125,0.727634)(7.1250,0.723995)(7.1375,0.719019)(7.1500,0.712971)(7.1625,0.706086)(7.1750,0.698566)(7.1875,0.690598)(7.2000,0.682354)(7.2125,0.673982)(7.2250,0.665612)(7.2375,0.657350)(7.2500,0.649294)(7.2625,0.641533)(7.2750,0.634140)(7.2875,0.627174)(7.3000,0.620684)(7.3125,0.614708)(7.3250,0.609284)(7.3375,0.604437)(7.3500,0.600184)(7.3625,0.596535)(7.3750,0.593497)(7.3875,0.591071)(7.4000,0.589257)(7.4125,0.588047)(7.4250,0.587429)(7.4375,0.587388)(7.4500,0.587910)(7.4625,0.588979)(7.4750,0.590572)(7.4875,0.592667)(7.5000,0.595240)(7.5125,0.598267)(7.5250,0.601723)(7.5375,0.605583)(7.5500,0.609819)(7.5625,0.614402)(7.5750,0.619306)(7.5875,0.624506)(7.6000,0.629974)(7.6125,0.635680)(7.6250,0.641600)(7.6375,0.647706)(7.6500,0.653973)(7.6625,0.660377)(7.6750,0.666890)(7.6875,0.673489)(7.7000,0.680151)(7.7125,0.686853)(7.7250,0.693573)(7.7375,0.700289)(7.7500,0.706981)(7.7625,0.713629)(7.7750,0.720214)(7.7875,0.726719)(7.8000,0.733125)(7.8125,0.739416)(7.8250,0.745577)(7.8375,0.751594)(7.8500,0.757452)(7.8625,0.763138)(7.8750,0.768640)(7.8875,0.773945)(7.9000,0.779045)(7.9125,0.783928)(7.9250,0.788586)(7.9375,0.793010)(7.9500,0.797191)(7.9625,0.801124)(7.9750,0.804802)(7.9875,0.808219)(8.0000,0.811370)}

\def\powercurve{(22,0.00507332)(23,0.01335583)(24,0.02109817)(25,0.02835661)(26,0.03517955)(27,0.04160886)(28,0.04768099)(29,0.05342782)(30,0.05887740)(31,0.06405451)(32,0.06898111)(33,0.07367677)(34,0.07815899)(35,0.08244347)(36,0.08654433)(37,0.09047432)(38,0.09424499)(39,0.09786681)(40,0.10134934)(41,0.10470126)(42,0.10793056)(43,0.11104453)(44,0.11404986)(45,0.11695275)(46,0.11975887)(47,0.12247348)(48,0.12510146)(49,0.12764732)(50,0.13011524)(51,0.13250913)(52,0.13483260)(53,0.13708905)(54,0.13928164)(55,0.14141333)(56,0.14348688)(57,0.14550488)(58,0.14746978)(59,0.14938387)(60,0.15124929)(61,0.15306808)(62,0.15484214)(63,0.15657328)(64,0.15826320)(65,0.15991352)(66,0.16152575)(67,0.16310134)(68,0.16464165)(69,0.16614799)(70,0.16762158)(71,0.16906360)(72,0.17047515)(73,0.17185729)(74,0.17321103)(75,0.17453733)(76,0.17583711)(77,0.17711123)(78,0.17836053)(79,0.17958581)(80,0.18078782)(81,0.18196729)(82,0.18312492)(83,0.18426138)}
\def\powerpoints{24/0.02371951,28/0.04973754,32/0.07063152,36/0.08789641,40/0.10247679,44/0.11500429,48/0.12591991,56/0.14410820,64/0.15875120,72/0.17086877,80/0.18111217}

\def\crosspoint{2.406766,4.459473}

\newcommand{\result}[1]{\ref{#1} (\pf{#1})}
\newcommand{\La}{\mathcal L}
\newcommand{\calC}{\mathcal C}
\newcommand{\sinc}{\operatorname{sinc}}
\newcommand{\pospart}[1]{\big[#1\big]_{\ge0}}

\newcommand{\cB}{\mathcal B}

\newcommand{\av}[1]{\langle #1\rangle}
\newcommand{\cD}{\mathcal D}
\newcommand{\op}{O_*}

\newcommand{\bb}{\mathcal B}

\newcommand{\fall}[2]{(#1)_{\underline{#2}}}

\newcommand{\cat}{\operatorname{Cat}}
\newcommand{\cR}{\mathcal R}
\newcommand{\Op}{O_{\rm pol}}
\newcommand{\He}{\operatorname{He}}

\newcommand{\lap}[1]{\left\langle#1,e^{-nt}\right\rangle}

\makeatletter
\@addtoreset{maintheorem}{part}
\makeatother
\hypersetup{pdftitle={Bernstein approximation of powers, Borel singularities and algebraic independence of coefficient sequences},pdfauthor={Eren Ercan}}
\hypersetup{pdfauthor={Eren Ercan},pdftitle={Bernstein approximation of powers, Borel singularities and algebraic independence of coefficient sequences}}
\title[Bernstein approximation and Borel singularities]{Bernstein approximation of powers, Borel singularities\\ and algebraic independence of coefficient sequences}
\author{Eren Ercan}
\email{eren321@gmail.com}
\begin{document}
\begin{abstract}
We determine the Borel singularities of the expansion of $2nE_{2n}(|x|)$, where $E_m$ is the least uniform error in degree $m$ on $[-1,1]$. In the variable in which the first singularities are $\pm1$, the two principal continuations have precisely the nonzero integers as singularities. At the positive integer $r$ the leading exponent is $1-2r$ and its coefficient contains the Catalan number of index $r-1$.

The Varga--Carpenter coefficients at distinct indices $an+i$ are algebraically independent on every infinite subsequence. Coefficients of a relation may involve factorials, real exponentials and meromorphic germs in $1/n$. The assertion holds jointly for odd powers and distinct normalized polynomial multipliers. For a repeated maximum at fixed power we require $P_Q(1)$ to be a nonzero regular value of $P_Q(v)=v^pQ(v)^2/Q(0)^2$ for each multiplier sharing that maximum. In particular the Borel coefficient series on every arithmetic progression is non-D-finite. Analytic functions of the normalized coefficients have a first asymptotic term. High differences of shifts have Hermite profiles and arbitrarily many sign changes in a row.

For every positive power, with a logarithmic factor at even integers, we prove Borel summability and uniform expansions through the last extremum. For $|x|$ we prove the conformal mapping conjecture of Nazarov, Peherstorfer, Volberg and Yuditskii. When $p$ grows with $p^3/n^2\to\lambda<\infty$, the scaled error divided by its fixed-power limit tends to $e^{\lambda/24}$. We determine the exponentially small gap in the Hankel operator bound. All fixed powers have the same Gaussian transition in Richardson extrapolation.
\end{abstract}
\maketitle

\Needspace{10\baselineskip}
\part{Powers and logarithmic powers}
\section{The expansion at a corner}\label{p1:sec1}
Write $E_m(f)$ for the distance from $f$ to the polynomials of degree at most $m$ in the uniform norm on $[-1,1]$. Bernstein proved that $2nE_{2n}(|x|)\to\beta>0$. The expansion proposed by Varga and Carpenter \cite[(1.19)]{vc} has the form
\begin{equation}\label{p1:vc}
  2nE_{2n}(|x|)=\beta+\sum_{j=1}^{d}\frac{(-1)^jK_j}{n^{2j}}+O_d(n^{-2d-2}).
\end{equation}

The series diverges at every finite $n$. As $j\to\infty$,
\begin{equation}\label{p1:introorder}
              K_j\sim\frac{16}{\pi^2\beta}\frac{(2j)!}{(2\pi)^{2j}}.
\end{equation}
The ratio in \eqref{p1:introorder} eventually increases strictly to one. For sufficiently large $n,N$, the remainder divided by the first omitted term $(-1)^N K_N/n^{2N}$ lies in $(0,1)$ and tends to $1/2$ if $N\sim\pi n$.

Theorems~\ref{p4:sing} and~\ref{p6:principal} locate the singularities responsible for the late terms. The first determines \eqref{p1:introorder}. The singularity at $2$ determines a second exponentially small error after the contribution of the first cut is removed. Any nonzero polynomial over the field generated by factorials, $n^{cn}$ and analytic germs in $1/n$ and decaying exponentials, evaluated at coefficients with distinct indices $an+i$, vanishes at only finitely many $n$ (Theorem~\ref{p7:ind}). The normalized coefficients increase strictly through index $52$ (Theorem~\ref{p7:cert}).

\clearpage
\begingroup
\small
\makeatletter
\def\l@part{\@tocline{-1}{6pt}{0pt}{}{\bfseries}}
\makeatother
\setlength{\baselineskip}{10.6pt}
\tableofcontents
\endgroup
\clearpage
\subsection*{The normalization of the powers}
Approximate $-|x|$ on $[-2n,2n]$. The error alternates at $n+2$ points of $[0,2n]$, including the endpoints. In the limit write the error as $\beta\cos\theta(x)$, with $\theta(a_j)=j\pi$ at its extrema, $a_0=0$. In Figure~\ref{p1:fig:map} the map $\phi$ sends $ix$ to $i\theta(x)$. On the other edge the error at $-iy$ has imaginary part $y$ by evenness of the approximant.

To impose $\Ima H_p(iy)=-y^p$ for $y>0$, put $H_p(0)=0$ and, for $x>0$,
\begin{equation}\label{p1:normal}
 H_p(x)=
 \begin{cases}
   -x^p/\sin(\pi p/2),&p\notin2\mathbb N,\\
   (2/\pi)(-1)^{k+1}x^{2k}\log x,&p=2k,\quad k\ge1 .
 \end{cases}
\end{equation}
Extend evenly on the line and analytically into $\Rea z>0$. For $2n\ge p$ the best degree-$2n$ error on $[-2n,2n]$ is
\[
 B_n(p)=(2n)^p E_{2n}(H_p).
\]
Scaling a logarithm adds a polynomial. Write $P_n$ for the best polynomial and $R_n=H_p-P_n$.

\begin{maintheorem}\label{p1:expan}
For every $p>0$ there are real numbers $b_j=b_j(p)$, $b_0=B>0$, such that for every integer $d\ge0$,
\begin{equation}\label{p1:exp}
   B_n(p)=\sum_{j=0}^d b_j s_n^j+O_{p,d}(n^{-2d-2}),
             \qquad s_n=-\frac1{4n^2}.
\end{equation}
The coefficients are given recursively by \eqref{p1:recur}. In \eqref{p1:vc}, $K_j=b_j(1)/4^j$.
\end{maintheorem}

For example, the best degree-$n$ error for $t\log t$ on $[0,1]$ is $\pi B_n(2)/(4n^2)$ by $t=x^2$.

\begin{center}
\pdfbookmark[1]{Principal results}{frontresults}
\small
\renewcommand{\arraystretch}{1.18}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.27\linewidth} >{\raggedright\arraybackslash}X@{}}
\toprule
\textbf{Subject} & \textbf{Result and proof}\\
\midrule
Varga--Carpenter & Expansion, \result{p1:expan}. Signs by inequalities, \result{p1:signs}, \result{p1:third}. Large orders, \result{p1:factorial}.\\
Conformal map & The graph in \cite[Conjecture~7.1]{npvy} for $|x|$, \result{p1:map}. Uniqueness of the map and height, \result{p1:uniq}.\\
Large orders & Period, \result{p1:deform}. Jump, \result{p1:jumplemma}. Positivity below $1/2$, \result{p1:smallpos}. Borel sum, \result{p1:borel}.\\
Normalized coefficients & Strict increase through $52$, \result{p7:cert}, and eventually, \result{p1:increasing}. Integral estimates, \result{p1:firsteleven}, \result{p3:finite}, \result{p4:finite}.\\
Singularities & First cut, \result{p4:sing}. All nonzero integers, \result{p6:principal}. Second truncation, \result{p6:sharp}.\\
Shifts and recurrences & Independence on every infinite subsequence, \result{p7:ind}. Hermite profiles, \result{p7:profile}, \result{p7:analytic}.\\
High differences & Growing minors, \result{p2:signs}. Failure of complete monotonicity, \result{p5:main}. First negative order, \result{p7:first}.\\
Hankel determinants & Remainders, \result{p1:hankelpos}. Differences and signs after normalization, \result{p1:laguerre}.\\
Powers and logarithms & Last extremum, \result{p1:strong}. Extrapolation and positive minors, \result{p4:allpowers}.\\
Alternating measure & Jumps of every order and recovery of the phase, \result{p1:odd}.\\
Contact angles and errors & Eventual difference signs for $0<p\le2$, \result{p1:motion}, \result{p1:diff}.\\
Mixed powers & Expansion and the response to a second power, \result{p1:mix}.\\
Varying the exponent & Zero of $b_1$ and large-$p$ behaviour of each $b_j$, \result{p1:reversal}.\\
Growing powers & Uniform expansion on the scale $p^3/n^2$, \result{p1:joint}.\\
Hankel operators & Estimates, \result{p1:hankel}, \result{p1:hankelconst}. Spectra, \result{p1:halfline}.\\
Exponential corrections & The norm gap and the two terms of order $9^{-p}$, \result{p1:return}.\\
\bottomrule
\end{tabularx}
\end{center}

\begin{figure}[H]\centering
\begin{tikzpicture}[x=.595cm,y=.595cm,
 bar/.style={sea,line width=1.45pt},net/.style={ink!55,line width=.46pt},
 focus/.style={ink,line width=.95pt},dot/.style={circle,fill=sea,inner sep=2pt}]
\begin{scope}[shift={(0,1.2)}]
\fill[mist!58] (0,0) rectangle (8,8);
\foreach \t in {.4,1,2,3.5,5,6.5,8}{
\draw[net] (\t,0)--(\t,8); \draw[net](0,\t)--(8,\t);}
\draw[focus](2,0)--(2,8) (0,2)--(8,2);
\draw[ax](0,0)--(9.05,0)node[right]{$y$};
\draw[ax](0,0)--(0,9)node[above]{$ix$};
\draw[bar](0,0)--(0,8);
\draw[rust,very thick](0,0)--(8,0);
\foreach \h/\j in {1.20332/1,3.74220/2,6.65905/3}{
\node[dot]at(0,\h){};\node[left,sea]at(-.10,\h){$ia_{\j}$};}
\fill[rust](2,0)circle(2.2pt)node[below]{$2$};
\node[below left]at(0,0){$0$};
\end{scope}
\fill[ink](2,3.2)circle(2pt);
\draw[ink,->,thick](8.62,5.5)--(11.65,5.5)node[midway,above]{$\phi$};
\node[ink]at(4,.08){$\phi(ix)=i\theta(x)$};
\begin{scope}[shift={(13.35,0)}]
\fill[mist!58] (0,10.82215)--(8.16349,10.96567)--(8.37840,3.12847)
--plot coordinates{\rowa}--cycle;
\foreach \l in {\rowb,\rowc,\rowe,\rowf,\rowg,\rowh,\cola,\colb,\cold,\cole,\colf,\colg}
\draw[net]plot coordinates{\l};
\draw[focus]plot coordinates{\rowd};
\draw[focus]plot coordinates{\colc};
\fill[ink](\crosspoint)circle(2pt);
\draw[ax](0,0)--(9.1,0)node[right]{$u$};
\draw[ax](0,0)--(0,11.6) node[above]{$iv$};
\draw[ink!65,dashed](0,pi)--(9.18,pi);
\draw[bar](0,0)--(0,10.82);
\draw[rust,very thick]plot coordinates{\rowa};
\foreach \j/\lab in {1/{i\pi},2/{2i\pi},3/{3i\pi}}{
\node[dot]at(0,\j*pi){};\node[left,sea]at(-.1,\j*pi){$\lab$};}
\node[below left]at(0,0){$0$};
\fill[rust](3.00439,2.35288)circle(2.2pt);
\draw[rust,thin](3.00439,2.35288)--(4.3,1.67)node[right]{$\phi(2)$};
\node[rust]at(5.75,.8){$\beta\sinh u\sin v=y$};
\end{scope}
\end{tikzpicture}
\caption{The map for $|x|$ sends $ia_j$ to $ij\pi$. The image $u+iv$ of $y>0$ lies on the lower boundary, which approaches $v=\pi$. The marked intersection is $2+2i$ and its image. The grid uses a numerical degree-$512$ approximant.}
\label{p1:fig:map}
\end{figure}

\section{The extremal entire function}\label{p1:sec2}
Lubinsky \cite[Theorems~1.1--1.3]{lub} proved compact convergence, uniqueness and integral representations for ordinary powers. To construct the phase we need to locate the zeros of both extreme levels of the error, including possible complex zeros.

Write $\mathbb H=\{\Ima\zeta>0\}$ and use $z=-i\zeta$ for the right half-plane. Let $P$ be a compact limit of the $P_n$, and put $R=H_p-P$. We prove existence below. The uniform approximation in Section~\ref{p1:sec:uniform} will also give uniqueness of the limit.

\begin{maintheorem}\label{p1:map}
Let $p>0$. There is an analytic phase $\theta$ in the right half-plane, real and strictly increasing on the positive axis, such that
\[
 R(z)=B\cos\theta(z),\qquad \theta(0)=0,\qquad
 \theta(z)=z+\pi+O(1/z).
\]
The map $\phi(\zeta)=i\theta(-i\zeta)$ takes $\mathbb H$ conformally onto the region above the simple curve $\phi(\mathbb R)$. For $y>0$, writing $\phi(y)=u(y)+iv(y)$, we have
\begin{equation}\label{p1:boundary}
 u>0,\qquad 0<v<\pi,\qquad B\sinh u\,\sin v=y^p,\qquad
 \phi(-y)=-\overline{\phi(y)}.
\end{equation}
For $p=1$ both $u$ and $v$ are strictly increasing on $(0,\infty)$. In particular the boundary is a graph. The best entire approximant of exponential type one to $|x|$ is
\[
                 -P(z)=z+\beta\cosh\phi(iz),\qquad \Rea z>0 .
\]
\end{maintheorem}

This proves the conformal description in \cite[Conjecture~7.1]{npvy} for $|x|$. The rotation in the last formula distinguishes the real argument of the approximation problem from the boundary parameter in \cite[(7.6)]{npvy}. If $\rho(y)=\pi-v(y)$, the corresponding singular integral equation is
\begin{equation}\label{p1:hilb}
 B\sin\rho(y)\sinh\left(y+\frac{2y}{\pi}\pv\int_0^\infty
                 \frac{\rho(t)}{y^2-t^2}\dd t\right)=y^p.
\end{equation}

\subsection{Extrema and interpolation}
Write $h(t)=H_p(\sqrt t)$, $\alpha=p/2$. The two banks of the negative axis have imaginary parts $\mp v^\alpha$ at $-v$. For $k>\alpha$ the divided difference at $k+1$ nonnegative points is
\begin{equation}\label{p1:dd}
 h[t_0,\ldots,t_k]=\frac{(-1)^k}{\pi}
              \int_0^\infty \frac{v^\alpha\dd v}{\prod_{j=0}^k(v+t_j)} .
\end{equation}
Here zero occurs at most once. Integrate $h(w)/\prod(w-t_j)$ around the nodes and deform to the cut. The large circle contributes $O(r^{\alpha-k}\log r)$, and the small circle contributes $o(1)$. This proof permits repeated positive points.

First, $B_n$ stays bounded. Indeed the cosine coefficients of $H_p(2\sin(s/2))$ for $j>\alpha$ are
\[
           \frac2\pi\int_0^\infty (2\sinh(v/2))^p e^{-jv}\dd v
                   =O_p(j^{-p-1}).
\]
Shift the Fourier contour up from $[-\pi,\pi]$ around the slit $iv$, $v>0$, using $h(2-2\cos s)$ and $e^{ijs}$. Truncation at $n$ and multiplication by $n^p$ give the bound. For an integer $d_*>p+1$, the exponential sum $P_n(2n\sin(z/(2n)))$ has frequencies in $[-1,1]$ and modulus at most $C(1+|z|)^{d_*}$ on the real line. Multiply by $e^{iz}/(z+i)^{d_*}$ and use the maximum principle in the upper half-plane, then reflect. Local inversion gives subsequential limits $P$ with
\begin{equation}\label{p1:growth}
                |P(z)|\le C(1+|z|)^{d_*} e^{|\Ima z|}.
\end{equation}
Pass to a subsequence with $B_n\to B$. Then $B>0$, since $H_p$ has no even analytic extension through zero.

There are $n+2$ contacts on the interval $[0,2n]$. In the variable $t=x^2$ the approximant has degree $n$, and \eqref{p1:dd} allows at most $n$ interior stationary points by Rolle's theorem. Thus both endpoints occur, with orientation fixed by \eqref{p1:dd}. Write
\[
  x_j=2n\sin(s_j/2),\quad 0=s_0<\cdots<s_{n+1}=\pi,
     \qquad R_n(x_j)=(-1)^jB_n .
\]
For $1\le j\le n$ the angles satisfy
\begin{equation}\label{p1:bracket}
            (j-1)\pi/n\ \le\ s_j\ \le\ j\pi/(n+1).
\end{equation}
To see this, use $q=\cos s$, $N=n+1$, and list the contacts $q_i$ in increasing order. The normalized residual $g$ in this variable has positive divided differences in orders $N,N+1$. Its contact values are $(-1)^{N-i}$. If $q_i<-\cos(i\pi/N)$, use $q_0,\ldots,q_i$ followed by $-\cos(j\pi/N)$ for $i\le j\le N$. The alternating weak signs of $g-T_N$ end nonpositive, contradicting positivity in order $N+1$. Here $T_k(\cos s)=\cos(ks)$. If $q_i>-\cos(i\pi/n)$, use $-\cos(j\pi/n)$ for $0\le j\le i$, then $q_i,\ldots,q_n$, and apply the same argument to $g+T_n$ in order $N$.

Pass to a further subsequence with $x_j\to a_j\in[(j-1)\pi,j\pi]$ for $j\ge1$. Alternating signs separate consecutive limits. Put $a_0=0$ and
\[
 D(z)=\prod_{j\ge1}(1-z^2/a_j^2),\qquad
 F(z)=cD(z),\qquad
 \dd\lambda(y)=\frac{2y^{p-1}}{\pi B F(iy)}\dd y,\quad y>0 ,
\]
where $c>0$ makes $\lambda$ a probability. This is possible since
\begin{equation}\label{p1:D}
 \frac{\sinh y}{y}\le D(iy)\le
             (1+y^2/a_1^2)\frac{\sinh y}{y}.
\end{equation}
In integrals with $\dd\lambda(v)$ use the image measure under $v=y^2$. Put
\begin{equation}\label{p1:der}
 T(w)=\int_0^\infty \frac{w}{w-v}\dd\lambda(v),\qquad
              -zR'(z)=pB F(z)T(-z^2).
\end{equation}
To see this, interpolate $h'$ at $x_1^2,\ldots,x_n^2$. The cut of $h'$ has imaginary part $\alpha v^{\alpha-1}$ on its upper bank. With $D_n(z)=\prod_{j=1}^n(1-z^2/x_j^2)$, the remainder as in \eqref{p1:dd} gives
\[
 -z R_n'(z)=\frac{2p}{\pi}D_n(z)
     \int_0^\infty\frac{z^2}{z^2+y^2}\frac{y^{p-1}}{D_n(iy)}\dd y .
\]
The products converge locally since $x_j\ge2(j-1)$, and any fixed number of factors gives integrable domination once the number exceeds $p/2$. This proves \eqref{p1:der}. In particular the positive stationary points are precisely the $a_j$ and are simple.

\subsection{Lifting the cosine}
\begin{proof}[Proof of Theorem~\ref{p1:map}]\markpf{p1:map}
For each of the two levels $\pm B_n$, count a contact twice in the interior and once at an endpoint. Each list has $n+1$ entries. The polynomial $P_n(\sqrt t)\pm B_n$ interpolates $h$ at the corresponding list. Dividing the remainder by the nodal polynomial gives, up to a constant sign,
\[
 \frac1\pi\int_0^\infty
       \frac{v^\alpha\dd v}{(v+t)\prod_{\text{list}}(v+x_j^2)} .
\]
This is positive on the positive axis and has strictly signed imaginary part off the real axis. Hence $R_n\mp B_n$ has no nonreal zeros in the right half-plane. Hurwitz's theorem passes the exclusion to the limit. Every positive contact of $R$ is a double zero of the corresponding level by \eqref{p1:der}.

Consequently $1-(R/B)^2$ has an analytic square root there. Choose it positive on $(0,a_1)$ and integrate $-R'$ divided by $B$ times this root, starting at zero. This gives $\theta$, increasing through $\theta(a_j)=j\pi$, with $\cos\theta=R/B$. Near zero, writing $\delta=\min(1,p/2)$, we have
\begin{equation}\label{p1:near}
 |\theta(z)|\asymp|\sin\theta(z)|\asymp |z|^\delta
 \begin{cases}\sqrt{\log(1/|z|)},&p=2,\\1,&p\ne2.\end{cases}
\end{equation}
Indeed for $p\le2$ the first term of $B-R$ comes from $-H_p$. For $p>2$ the quadratic coefficient is positive by \eqref{p1:der}, since $\int v^{-1}\dd\lambda(v)<\infty$. These expansions fix the branch on the closed quadrant near zero.

Write $\theta(iy)=v(y)+iu(y)$. The imaginary part of $R(iy)$ is $-y^p$, so $\sin v\sinh u=y^p/B$. Near zero $u>0$ by the expansions, and $v$ is small. Continuity gives $0<v<\pi$ and $u>0$ on the whole ray. The boundary values are analytic locally away from zero, since the cosine has no critical value there.

In closed half-planes up to either bank,
\begin{equation}\label{p1:Texp}
 T(w)=1+\frac{t}{w}+\frac{r}{w^2}+O(|w|^{-3}),\qquad
          t=\int v\dd\lambda(v),\quad r=\int v^2\dd\lambda(v).
\end{equation}
The expansion continues to every order and may be differentiated. To justify such expansions, split the Cauchy integral at $|w|/2$. The lower part admits a geometric expansion with moment bounds. In the tail the density and each derivative are bounded by a polynomial times $e^{-\sqrt v}$, by \eqref{p1:D} and logarithmic differentiation of the product. Within one unit of a possible pole subtract the density at $\Rea w$ and integrate the constant explicitly on a symmetric interval. The difference quotient is bounded by the supremum of the derivative. For differentiated kernels integrate by parts on a smooth cutoff first. The same proof applies to densities in $y$ with decay $e^{-y}$.

At $z=iy$, \eqref{p1:der} and \eqref{p1:Texp} give
$y\frac{d}{dy}\Rea R(iy)\sim-pBF(iy)$. Integration over the last unit interval and \eqref{p1:D} give $-\Rea R(iy)\ge c_1 e^y/y^2$ for large $y$. Hence $v\to\pi$ and $\rho=\pi-v$ is bounded by a polynomial times $e^{-y}$. The same holds for each derivative, by differentiating the inverse cosine using \eqref{p1:growth} and the lower bound on $|R(iy)|$.

The boundary values of $\rho$ determine the phase by
\begin{equation}\label{p1:Lzero}
 L_0(z)=\frac{2z}{\pi}\int_0^\infty\frac{\rho(y)}{z^2+y^2}\dd y ,
            \qquad \theta(z)=z+\pi-L_0(z).
\end{equation}
Indeed the integral is the Schwarz integral of the even extension of $\rho$. It is bounded near zero by \eqref{p1:near} and the local H\"older continuity there, with $L_0(0)=\pi$. At infinity the preceding Cauchy integral estimate gives an expansion in odd inverse powers starting at $1/z$. Now $\theta-\pi+L_0$ has purely imaginary boundary values, so reflection gives an entire function. Its imaginary part grows at most linearly, since $|\sinh(\Ima\theta)|\le |R|/B$ and \eqref{p1:growth} holds. It is therefore affine. The value at zero and $\theta(a_j)=j\pi$, $a_j\sim j\pi$, give the second identity. Taking imaginary parts on $iy$ proves \eqref{p1:hilb}.

By \eqref{p1:boundary} each half of the boundary curve is injective, since its image determines $y^p$. Their real parts have opposite signs. The curve closes at infinity to a Jordan curve on the sphere, and $\phi(\zeta)=\zeta+i\pi+O(1/\zeta)$. The minimum principle gives $\Ima\phi>0$ in $\HH$. To see univalence, compose with a fractional linear map sending the upper half-plane to the disk. The resulting analytic function on a disk is continuous on its closure and maps the boundary homeomorphically onto a Jordan curve. The argument principle gives multiplicity one on the bounded side and zero on the other. In the original coordinates the image contains the positive imaginary axis.

\smallskip\noindent
\emph{The graph for $p=1$.}
In this case $B=\beta$ and $-P$ is the best entire approximant by \cite[Thm.~1.1]{lub}. We use the bounds $1/4<\beta<3/10$ \cite[(1.11)]{vc}. First $a_1\ge4\beta>1$. Indeed on $0<x<a_1$, keep just the first factor in each product of \eqref{p1:der}. This gives
\[
 -R'(x)\le(1-x^2/a_1^2)\frac2\pi\int_0^\infty
       \frac{x}{x^2+y^2}\frac{\dd y}{1+y^2/a_1^2}=1-x/a_1 .
\]
Integrate from one contact to the next.

Set $Q(y)=P(iy)+\beta$ and $D_+(y)=D(iy)$. Separating the integral of $x/(x^2+t^2)$ in \eqref{p1:der} and continuing the difference to $x=iy$ gives
\begin{equation}\label{p1:Q}
 \frac{Q'(y)}y=\frac2\pi\int_0^\infty
       \frac{D_+(y)-D_+(t)}{(y^2-t^2)D_+(t)}\dd t .
\end{equation}
All coefficients in the divided difference of the product are nonnegative. In particular $Q'/y$ increases and $yQ'\ge2Q$. The integrand at zero dominates $1/(a_1^2+t^2)$, so $Q'/y\ge1/a_1$.

For an upper bound telescope the product of $(a_j^2+y^2)/(a_j^2+t^2)$, taking the first factor last. The other factors have $\sum_{j\ge2}a_j^{-2}\le1/6$. Their divided difference after division by their product at $t$ is at most $e^{y^2/6}$ times its value at $y=0$, since each previous numerator grows by at most its factor $1+y^2/a_j^2$. That value is at most $\min(1/6,t^{-2})$. Thus
\[
    Q'(y)/y\le e^{y^2/6}\big(1/a_1+4/(\pi\sqrt6)\big).
\]
While $Q\le\beta$, $y^2\le 2\beta a_1\le 2\beta\pi$, hence $\beta Q'/y<1$.

Now $\beta\cosh(u+iv)=\beta-Q+iy$. Differentiation gives $u'$ the sign of $y-(\beta-Q)Q'\tanh^2 u$, which is positive by the last bound and $Q'>0$. Likewise $v'$ has the sign of $\beta-Q+yQ'\coth^2 u>0$. This proves the graph assertion.
\end{proof}

\section{Keeping the extrema at equal height}\label{p1:sec3}\label{p1:sec:uniform}
The cosine of $\theta(x)$ oscillates on a fixed scale, whereas the extrema of a polynomial crowd together near $2n$. Put $x=2n\sin(\tau/(2n))$. Then $\tau$ runs from $0$ to $n\pi$. The leading change of phase replaces $x$ by $\tau$ in the linear term of \eqref{p1:Lzero} and multiplies $L_0$ by $\cos(\tau/(2n))$. At the far endpoint this removes the entire correction. At the origin $L_0(0)=\pi$ cancels the extra half-period.

\begin{figure}[H]\centering
\begin{tikzpicture}[x=1.385cm,y=1.28cm]
\draw[coord](0,1)--(10,1) (0,-1)--(10,-1);
\draw[ax](-.06,0)--(10.52,0)node[right]{$x$};
\draw[rust,dashed,line width=1.1pt]plot coordinates{\infinitecurve};
\draw[arcplot]plot coordinates{\approxcurve};
\draw[sea,only marks,mark=*,mark size=2pt]plot coordinates{\extrema};
\foreach \x/\j/\h/\pos in {0/0/1/above,1.19553/1/-1/below,3.62938/2/1/above,6.1327/3/-1/below,8.19418/4/1/above,9.53556/5/-1/below,10/6/1/above}
{\node[sea,\pos] at(\x,\h){\ifnum\j=0 $0$\else\ifnum\j=1 $\pi$\else $\j\pi$\fi\fi};}
\node[ink,left]at(-.02,1){$1$};
\node[ink,left]at(-.02,-1){$-1$};
\node[rust]at(7.15,1.42){$\cos\theta$};
\draw[rust,->] (7.15,1.22)--(7.58,-.55);
\node[ink]at(4.53,-1.44){$\cos\Theta_{5,0}$};
\draw[ink,->](4.95,-1.27)--(5.56,-.80);
\end{tikzpicture}
\caption{The same limiting phase before and after the change of variable for $n=5$, $p=1$. The labels give the phase at each extremum of the solid curve. The endpoint $10$ lands on $6\pi$. The dashed curve has passed only $4\pi$ there. Both curves use the numerical limiting phase of Figure~\ref{p1:fig:map}.}
\label{p1:fig:phase}
\end{figure}

\begin{maintheorem}\label{p1:strong}
There are bounded real functions $L_k$ on $[0,\infty)$, analytic in the right half-plane, with $L_k(0)=0$ for $k\ge1$, such that, writing
\begin{equation}\label{p1:angle}
 \Theta_{n,d}(x)=2n\arcsin\frac{x}{2n}+\pi
       -\sqrt{1-\frac{x^2}{4n^2}}\sum_{k=0}^d s_n^k L_k(x),
\end{equation}
we have uniformly on $0\le x\le2n$
\begin{equation}\label{p1:approx}
 R_n(x)=\left(\sum_{k=0}^d b_k s_n^k\right)
                 \cos\Theta_{n,d}(x)+O_{p,d}(n^{-2d-2}).
\end{equation}
For all $0\le j\le n+1$, the contact $x_j$ satisfies
$\Theta_{n,d}(x_j)=j\pi+O_{p,d}(n^{-2d-2})$, uniformly in $j$.
\end{maintheorem}

\subsection{Correcting the imaginary part}
Changing the phase moves every contact while preserving the two extreme values. To obtain a polynomial after subtracting the residual, we must also preserve its imaginary part on the positive imaginary axis. A cosine preserves the two heights. The boundary condition determines the height at each order.

In formal series at $s=0$ write
\begin{equation}\label{p1:formal}
 \Theta_s(z)=\frac{\asinh(\sqrt{s}\,z)}{\sqrt{s}}+\pi
              -\sqrt{1+s z^2}\sum_{k\ge0}s^k L_k(z),\quad
 \mathcal R_s(z)=B(s)\cos\Theta_s(z),\; B(s)=\sum_{k\ge0}b_k s^k .
\end{equation}
At $s=0$ these are $\theta$ and $R$. We require each coefficient of positive order in $\mathcal R_s$ to extend to an even entire function. In the variable $z^2$ this says that the imaginary part vanishes on the cut. The zeros of $\sin\theta$ would obstruct division at every contact. The product $F$ removes precisely those zeros. Set
\begin{equation}\label{p1:A}
                  A(z)=\frac{\sin\theta(z)}{F(z)}
                      =\frac{pT(-z^2)}{z\theta'(z)} .
\end{equation}
The first quotient has removable singularities at every $a_j$ and no zeros in the closed right half-plane away from zero. By \eqref{p1:near} it has the size of $\theta$ near zero. At infinity it has an expansion in odd inverse powers, starting with $p/z$, by \eqref{p1:Texp} and \eqref{p1:Lzero}. On $iy$, $\Rea A=\sin v\cosh u/F(iy)$ decays exponentially up to a polynomial factor by \eqref{p1:boundary} and \eqref{p1:D}.

At step $k\ge1$ let $U_k$ be the coefficient of $s^k$ in \eqref{p1:formal} with $b_j,L_j$ set to zero for $j\ge k$. The coefficient with the missing terms restored is
\[
        U_k+b_k\cos\theta+B\sin\theta\, L_k .
\]
After division by $BF$, the last summand is $A L_k$. Prescribing its imaginary part is a scalar Cauchy integral problem. We also need the integral to vanish at zero. This one condition determines the change of height.
\begin{equation}\label{p1:recur}
\begin{aligned}
 b_k&=\frac2\pi\int_0^\infty\frac{\Ima U_k(iy)}{yF(iy)}\dd y ,
 & g_k(y)&=-\frac{\Ima(U_k(iy)+b_k\cos\theta(iy))}{BF(iy)},\\
 J_k(z)&=-\frac2\pi\int_0^\infty \frac{y g_k(y)}{y^2+z^2}\dd y ,
 & L_k(z)&=J_k(z)/A(z).
\end{aligned}
\end{equation}
Indeed $\Ima\cos\theta(iy)=-y^p/B$, so $\int g_k(y)\dd y/y=0$ by the normalization of $\lambda$. The upper bank in $z^2$ gives $\Ima J_k(iy)=g_k(y)$. By reflection the corrected coefficient is even and holomorphic off zero. Lemma~\ref{p1:bounds} gives removability there.

\begin{lemma}\label{p1:bounds}
Each $L_k$, $k\ge1$, is $O_\epsilon(|z|^{\delta-\epsilon})$ at zero for every $\epsilon>0$. At infinity it has an expansion in real odd inverse powers starting at $1/z$. Its real part on $iy$ is $O((1+y)^C e^{-y})$ at infinity. The estimates hold in the closed right half-plane and admit differentiation, losing one power at zero for each derivative.
\end{lemma}
\begin{proof}
Use induction. Near zero every positive-order phase coefficient already known, including the contributions from the elementary factors, is $O_\epsilon(|z|^{\delta-\epsilon})$. In the cosine, a term linear in the change of phase contains $\sin\theta$, while all remaining changes contain at least two factors. Thus $g_k=O_\epsilon(y^{2\delta-\epsilon})$ with the corresponding derivative estimates. By the zero moment,
\[
          J_k(z)=\frac{2z^2}{\pi}\int_0^\infty
                   \frac{g_k(y)}{y(y^2+z^2)}\dd y
                =O_\epsilon(|z|^{2\delta-\epsilon}).
\]
For the bound split at $|z|/2$ and $2|z|$. On the middle interval rescale to unit size and subtract at the possible pole as for \eqref{p1:Texp}, with a smooth cutoff for derivatives. The arbitrary loss absorbs the logarithm when $\delta=1$. Division by $A$ gives the assertion near zero.

At infinity on $iy$ the real part of $\Theta_s-\pi$ is coefficientwise exponentially small up to polynomial factors, while the imaginary part has polynomially bounded coefficients and constant term $u=y+O(1/y)$. In the imaginary part of the cosine, the first bound cancels the exponential growth of the hyperbolic sine. Thus $\Ima U_k(iy)$ and its derivatives grow at most polynomially. Division by $F(iy)$ gives exponential decay of $g_k$ with derivatives. Hence $J_k$ has an expansion in inverse even powers starting at $z^{-2}$ by the argument for \eqref{p1:Texp}. Since $\Ima J_k$ and $\Rea A$ are exponentially small on $iy$, so is $\Rea(J_k/A)$, with polynomial factors allowed. This proves the induction.
\end{proof}

\subsection{From the cut to a polynomial}
\begin{proof}[Proof of Theorem~\ref{p1:expan}]\markpf{p1:expan}
Truncate the two series $B(s)$ and $\sum s^kL_k$ at $d$, keeping the square root, inverse hyperbolic sine and cosine intact. Write $\mathcal R_{s,d}$ for this expression. At $s=s_n$ its phase on the interval is \eqref{p1:angle}. We claim that
\begin{equation}\label{p1:jump}
 \big|\Ima(\mathcal R_{s_n,d}-H_p)(iy)\big|
 \le C |s_n|^{d+1}
    \begin{cases}y^\delta,&0<y\le1,\\ (1+y)^C,&y\ge1.\end{cases}
\end{equation}
The first $d+1$ Taylor coefficients of this imaginary part vanish. For Taylor's remainder take $s_n\le s\le0$. At zero the cosine estimate of Lemma~\ref{p1:bounds} applies to the derivatives in $s$. At infinity the elementary part of the phase on $iy$ is purely imaginary apart from $\pi$, with imaginary part
\[
              \int_0^y (1-st^2)^{-1/2}\dd t\le y .
\]
Its $s$ derivatives have polynomial growth. The square root times the truncated sum is bounded there, with polynomially bounded $s$ derivatives, and its real part with these derivatives is exponentially small up to polynomial factors. As in Lemma~\ref{p1:bounds}, the product in the imaginary part of the cosine gives \eqref{p1:jump}.

Set $f(w)=(\mathcal R_{s_n,d}-H_p)(\sqrt w)$. The two branches at $w=4n^2$ give the same cosine. Indeed, near this point the phase is $(n+1)\pi$ plus $\sqrt{1-w/(4n^2)}$ times an analytic function. Across the rest of that ray the change of branch reflects the phase about $(n+1)\pi$. Hence the cosine is single-valued and $f$ is analytic off the negative axis. At infinity $f(w)=O_n(|w|^n)$, since the imaginary part of $2n\arcsin(\sqrt w/(2n))$ is at most $n\log |w|+O_n(1)$ in absolute value and the remaining correction is bounded.

Interpolate $f$ at the zeros of $C(w)=T_{n+1}(1-w/(2n^2))$ by a polynomial $q$ of degree at most $n$. The contour formula for the remainder, deformed to the cut, gives
\begin{equation}\label{p1:int}
 \|f-q\|_{[0,4n^2]}
 \le \frac2\pi\int_0^\infty
       \frac{|\Ima f(-y^2+i0)|}{y\cosh(2(n+1)\asinh(y/(2n)))}\dd y
       =O_{p,d}(n^{-2d-2}).
\end{equation}
Indeed $|C|\le1$ on the interval, $C(-y^2)$ gives the hyperbolic cosine and $w+y^2\ge y^2$. Take the limit to $w=0$ by continuity. For any fixed $N$ and $n\ge N$, the denominator's hyperbolic cosine dominates $\cosh(2N\asinh(y/(2N)))$, of growth $y^{2N}$. Take $2N$ larger than the exponent in \eqref{p1:jump}.

Thus $-q(x^2)$ has residual within $O_{p,d}(n^{-2d-2})$ of the prescribed cosine. The continuous phase runs from $0$ to $(n+1)\pi$. At successive first hits of $j\pi$ the cosine alternates, giving a matching lower bound by alternation in $x^2$. This proves \eqref{p1:exp}, including uniqueness of the coefficients.
\end{proof}

\subsection{Recovering the best polynomial}
The preceding interpolant has almost the best error. To estimate the best polynomial itself one must control the cost of passing from nearly equal extrema to equal ones. A fixed power of $n$ suffices, since we can first work to a higher order.

\begin{lemma}\label{p1:stab}
Let $0=\gamma_0<\cdots<\gamma_M=\pi$ have spacings at least $c/M$ and $|M\gamma_j-j\pi|\le C$. At the points $q_j=\cos\gamma_j$ the absolute barycentric weights, normalized to sum to one, are at least $M^{-C_1}$ up to a fixed factor. Polynomials of degree at most $M$ satisfy
$\|Q\|_{[-1,1]}\le C_2 M^{C_1}\max_j|Q(q_j)|$
for constants depending only on $c,C$.
\end{lemma}
\begin{proof}
Compare products of distances with those on the grid $\eta_j=j\pi/M$. In $\prod_{k\ne j}|q_j-q_k|$, split each factor into twice the two half-angle sines. On moving both angles linearly from the grid, the logarithms change in absolute value by at most
\[
 C_3\left(\frac1{|j-k|}+
       \frac1{\min(j+k,2M-j-k)}\right)
\]
by the spacing bound. Summation costs $O(\log M)$. On the grid the nodal polynomial is $W(q)=2^{1-M}(q^2-1)T'_M(q)/M$, with absolute derivatives at the nodes equal to $2^{1-M}M$ or twice that. This proves the weight assertion.

For a Lagrange numerator $\prod_{k\ne j}|\cos\gamma-q_k|$, also omit the nearest grid index $l$ to $\gamma$ if different from $j$. The omitted factor is at most two. The remaining factors are bounded above by the corresponding grid factors times a polynomial in $M$ in total. Indeed each sine increases by at most $C/(2M)$, and the original sines are bounded below by a constant times $|k-l|/M$ for $k\ne l$. The grid product with one or two factors omitted is bounded by $2^{1-M}$ times a polynomial, by $\|W\|\le2^{1-M}$ and Markov's inequality applied after each division by a linear factor at a zero. Dividing by the derivative and summing proves the result.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{p1:strong}]\markpf{p1:strong}
Take a truncation of order $D\ge d$ and $\gamma=\tau/n$, so $x=2n\sin(\gamma/2)$. In the $\tau$ variable the phase differs from $\tau+\pi$ by a bounded amount. On compact subintervals of $0<\tau<\infty$ its derivative tends to $\theta'>0$. For $\tau$ large the derivative is $1+O(\tau^{-2})$, by $x\ge2\tau/\pi$ and Lemma~\ref{p1:bounds}. On a fixed initial interval $[0,c_0]$ its absolute value stays below $\pi/2$ by uniform convergence. Hence the hits of $j\pi$, $j\ge1$, are unique, separated in $\tau$ by a positive constant, and satisfy the hypotheses of Lemma~\ref{p1:stab} with $M=n+1$. The constants may be chosen independently of fixed $D$ once $n$ is sufficiently large depending on $D$, since the positive-order corrections tend to zero in the weighted bounds just used.

Write $\epsilon=n^{-2D-2}$. At these hits and at zero, the signed deficits of the best residual from the truncated height are bounded below by $-O_D(\epsilon)$. Their weighted average is $O_D(\epsilon)$, since the signed barycentric weights annihilate degree $n$ in $\cos\gamma$ and \eqref{p1:int} holds. Thus every deficit is $O_D(n^{C_1}\epsilon)$. The second estimate in Lemma~\ref{p1:stab} applied to the difference of the two polynomials proves a uniform residual bound $O_D(n^{2C_1}\epsilon)$ relative to the order-$D$ cosine.

Choose $D$ large enough to make this $O(n^{-4d-4})$. At every true contact the phase is then within $O(n^{-2d-2})$ of an integer multiple of $\pi$ of the prescribed parity. The first contact is at zero and the last at $(n+1)\pi$ in phase. Monotonicity past $c_0$ and alternation force the intervening integers in order. Dropping terms above $d$ costs $O(n^{-2d-2})$ uniformly in both height and phase. This proves the theorem and, on compact intervals, uniqueness of $P$.
\end{proof}

\section{The first two signs}\label{p1:sec4}
The recursion integrates a different function at each step. For the first two corrections one can instead use moments of the original extrema. In the notation of \eqref{p1:Texp}, put
\[
 m=\frac2\pi\int_0^\infty\rho(y)\dd y,\qquad
 \ell=\frac6\pi\int_0^\infty y^2\rho(y)\dd y,\qquad
 d_0=r-t^2 .
\]
For $q>0$ let $C_q=t+q-1/\int(v+q)^{-1}\dd\lambda(v)$, and define
\begin{equation}\label{p1:fdef}
                     f=2\sum_{j\ge1}(d_0-a_j^2 C_{a_j^2}).
\end{equation}

\begin{theorem}\label{p1:signs}
For every $p>0$, the coefficients in \eqref{p1:exp} satisfy
\begin{align}
 \frac{6b_1}{pB}&=2m-t,\label{p1:b1}\\
 \frac{360 b_2}{pB}&=5f+8\ell+(68+20p)m^2-(32+20p)mt
                    -42r+(40+5p)t^2 .\label{p1:b2}
\end{align}
For $p=1$ both are strictly positive.
\end{theorem}

\subsection*{A derivative that removes the cut}
\begin{proof}[Proof of Theorem~\ref{p1:signs}]\markpf{p1:signs}
Use $w=y^2$, so $z=iy$, and write $\mathcal F(w)=F(iy)$. We work coefficientwise in $s$. A dot denotes an $s$ derivative at zero. Set
\[
 G_s(y)=\frac{\Theta_s(iy)-\pi}{i},\quad
 Z_s(y)=-\frac{\mathcal R_s(iy)}{B(s)}=\cosh G_s(y),\quad
 \gamma_s=\frac{B'(s)}{pB(s)} .
\]
We use the branch $y>0$ approached from below, and write $G,Z,\gamma$ for values at $s=0$. By construction $\Ima Z_s(y)=y^p/B(s)$ there. The same power law that fixes the jump also tells us how to differentiate it away. Put
\begin{equation}\label{p1:XY}
 X_s=\frac1p y\partial_y Z_s,\qquad
 Y_s=\frac1p(\partial_s+\gamma_s y\partial_y)Z_s .
\end{equation}
Each coefficient of $Y_s$ is entire in $w$. Indeed the cut cancels, and the estimates at zero give removability and $Y_s(0)=0$. At $s=0$, $X=\mathcal F T$ by \eqref{p1:der}.

The following two phase derivatives give the growth at infinity.
\[
 S_s=\sqrt{1-sw}\,\partial_y G_s,\qquad
 D_s=\frac{\sqrt{1-sw}}{y}\partial_sG_s .
\]
Use the expansions of $L_k$ in \eqref{p1:formal} to write, coefficientwise at infinity,
\[
 G_s\sim\frac{\arcsin(\sqrt{s}\,y)}{\sqrt{s}}
       +\sqrt{1-sw}\,y\sum_{j\ge0}\frac{h_j(s)}{w^{j+1}} .
\]
Here $h_0(0)=m$, $h_1(0)=\ell/3$ by \eqref{p1:Lzero}. Differentiation gives
\begin{align}
 S_s&\sim 1-\frac{m_s}{w}-\frac{\ell_s}{w^2}-\cdots,\qquad
 m_s=h_0(s)-2s h_1(s),\quad \ell_s=3h_1(s)-4s h_2(s),\label{p1:S}\\
 D_s&\sim\frac{w}{6}+s\frac{w^2}{15}+\cdots
     -s h'_0(s)-\frac{h_0(s)}2
     +\frac{h'_0(s)-s h'_1(s)-h_1(s)/2}{w}+\cdots .\label{p1:Dc}
\end{align}
The omitted positive powers in \eqref{p1:Dc} start at order $s^2$. The leading factor at $s=0$ is
\begin{equation}\label{p1:aexp}
 \mathcal A(w)=\frac{T(w)}{S(y)}=\frac{y\sinh G}{p\mathcal F(w)}
    \sim 1+\frac{a}{w}+\frac{b}{w^2}+\cdots,\quad
        a=t+m,\quad b=r+ma+\ell .
\end{equation}
In particular $Y/\mathcal F=\mathcal A(D+\gamma S)$ is entire. At $w=-a_j^2$ the common factor $\sinh G$ vanishes simply, cancelling the zero of $\mathcal F$. At infinity the quotient is $w/6+O(1)$, uniformly up to the cut by \eqref{p1:A}. It vanishes at zero, so
\begin{equation}\label{p1:Y}
 \frac{Y}{\mathcal F}=\frac w6,\qquad
 D=\frac{w}{6\mathcal A}-\gamma S .
\end{equation}
Comparing the constant and $1/w$ terms with \eqref{p1:Dc} gives
\begin{equation}\label{p1:g1}
 \gamma=\frac m2-\frac a6=\frac{2m-t}{6},\qquad
 \dot m=\frac{a^2-b}{6}+\gamma m-\frac{\ell}{2}.
\end{equation}
This proves \eqref{p1:b1}.

\subsection*{Separating the moving zeros from the cut}
The quotient in \eqref{p1:Y} stays regular at the moving zeros only if its denominator follows them. We recover its variation by separating the jump on the positive axis. Write
\[
 \mathcal D=\partial_s+2\gamma_s w\partial_w,\qquad
 \mathcal C[\eta](w)=\int_0^\infty\frac{\dd\eta(v)}{w-v}.
\]
We work coefficientwise in $s$. In a Laurent expansion at infinity $[\,\cdot\,]_{>0}$ keeps just the strictly positive powers of $w$.

\smallskip\noindent
\emph{Factorization.}
We use the factorization $X_s=\mathcal F_s T_s$ starting at $\mathcal F,T$, with $\mathcal F_s$ entire and $T_s$ analytic off $[0,\infty)$, normalized by $T_s\sim1+t_s/w+r_s/w^2+\cdots$. Put
\[
  \mathcal L_s=2w\partial_w\log\mathcal F_s,\qquad
  \mathcal A_s=T_s/S_s\sim1+a_s^*/w+b_s^*/w^2+c_s^*/w^3+\cdots .
\]
The values of $a_s^*,b_s^*,c_s^*$ at zero are denoted by $a,b,c_*$. Then
\begin{equation}\label{p1:flow}
 \begin{aligned}
 P_s^*&=\frac{Y_s}{\mathcal F_s}
 =\left[\mathcal A_s\,\frac{1-\sqrt{1-sw}\,\arcsin(\sqrt{sw})/\sqrt{sw}}{2s}\right]_{>0},\\
 H_s^*&=\mathcal L_s P_s^*+2w\partial_w P_s^*,\qquad
 \mathcal D\log X_s=H_s^*/T_s .
 \end{aligned}
\end{equation}

To construct the factors, take $V=\log(X_s/X)$, with constant coefficient zero. Off the positive cut its only possible poles are the $-a_j^2$, since $T$ has no zeros there. Let $V_+$ be the Cauchy integral of its jump on the cut, so $V_+$ has the same jump and vanishes at infinity. Set $T_s=T\exp V_+$ and $\mathcal F_s=X_s/T_s$. Across the positive axis,
$\mathcal F_s=\mathcal F\exp(V-V_+)$ is regular. At the negative zeros use the quotient $X_s/T_s$ instead.

By \eqref{p1:XY}, $B(s)X_s=-y\partial_y\mathcal R_s(iy)/p$. Its positive-order coefficients are entire and vanish at zero by \eqref{p1:recur}. Hence the jump of $V$ is that of $\log(B(s)X_s/(BX))$. For $p<2$ the jump of $V$ is $O(v^{1-p/2})$ near zero, by \eqref{p1:near}. For $p>2$ it is $O(v^{p/2-1})$, since $X$ has a nonzero linear term and jump of order $v^{p/2}$. At $p=2$ the leading term of $X$ is a nonzero multiple of $w\log(-w)$, giving jump $O(|\log v|^{-2})$ for $V$. Thus $V_+$ is bounded at zero. At infinity $X$ grows at least exponentially in $\sqrt v$ up to powers on the banks, whereas each ratio $[s^k]X_s/X$ grows at most polynomially by \eqref{p1:formal} and \eqref{p1:A}. The jumps of $X_s$ come only from $y^p/B(s)$, so those of $V$ decay exponentially in $\sqrt v$ up to powers. The estimates admit application of $v\partial_v$ by the same formulas. Subtraction at the pole as in \eqref{p1:Texp} proves the stated bounds on $V_+$ and its expansions at infinity. At zero use the split in Lemma~\ref{p1:bounds}, with $\int_0^{1/2}\dd v/(v\log^2 v)<\infty$ in the logarithmic case.

Now $Y_s/\mathcal F_s$ is entire. Near a negative zero use $T_sY_s/X_s$, since $Y_s$ and $X_s$ share the factor $\sinh G_s$ and $\partial_yG\ne0$ there. On $|w|=((j+1/2)\pi)^2$, $\cot\theta$ is uniformly bounded by \eqref{p1:Lzero}. Thus $X_s/X$ and $Y_s/X$ have polynomial bounds there coefficientwise by \eqref{p1:formal}, \eqref{p1:A} and Lemma~\ref{p1:bounds}. Cauchy's estimates give a polynomial at each order, with zero constant term. Its positive powers are those of $\mathcal A_s(D_s+\gamma_s S_s)$, giving the first identity in \eqref{p1:flow}. Commuting $\mathcal D$ with $y\partial_y$ gives the second.

\smallskip\noindent
\emph{The reciprocal.}
The reciprocal of $T$ determines a positive measure $\sigma$ on $[0,\infty)$ with
\begin{equation}\label{p1:recip}
 \frac1T=1-\mathcal C[\sigma],\qquad
 \int\dd\sigma=t,\quad\int v\dd\sigma=d_0,\quad
 C_q=\int\frac{v}{v+q}\dd\sigma,\quad f=\int v\mathcal L(v)\dd\sigma,
\end{equation}
where $\mathcal L=\mathcal L_s|_{s=0}=\sum_q2w/(w+q)$, $q=a_j^2$, $j\ge1$. To see the positivity directly, let $V$ multiply by $v$ on $L^2(\lambda)$ and put $\xi(v)=\sqrt v$. Cauchy--Schwarz gives $V-\xi\otimes\xi\ge0$. Solving the resolvent equation for the rank-one perturbation gives
\[
 \left\langle (w-V+\xi\otimes\xi)^{-1}\xi,\xi\right\rangle
 =\frac{T(w)-1}{1+(T(w)-1)}=1-1/T(w).
\]
Thus $\sigma$ is the spectral measure of $V-\xi\otimes\xi$ at $\xi$. On the positive axis its density is $\pi^{-1}\Ima(1/T)$ on the upper bank by Stieltjes inversion. At zero its mass is $1/\int v^{-1}\dd\lambda(v)$ by taking $w\uparrow0$ on the negative axis. Comparing coefficients at infinity and evaluating at $-q$ proves \eqref{p1:recip}.

\begin{figure}[H]\centering
\begin{tikzpicture}[x=1cm,y=1cm]
\begin{scope}[shift={(3.95,.15)}]
\draw[coord,->] (0,-.57)--(0,.87);
\draw[ink!80] (-3.75,0)--(-.04,0);\draw[ax] (2.97,0)--(3.34,0)node[right]{$w$};
\foreach \x/\j in {-3.08/3,-1.85/2,-.78/1}{
 \draw[ink,line width=.9pt] (\x-.068,-.068)--(\x+.068,.068) (\x+.068,-.068)--(\x-.068,.068);
 \node[below,ink]at(\x,-.08){$-a_\j^2$};}
\draw[rust,line width=1.05pt,->] (.05,.067)--(2.96,.067);
\draw[rust,line width=1.05pt,<-] (.05,-.067)--(2.96,-.067);
\node[ink] at (-1.9,.51){zeros of $\mathcal F$};
\node[rust] at (1.57,.51){jump of $T$};
\node at (-.24,1.24){$X(w)=\mathcal F(w)\,T(w)$};
\node[below right]at(.02,-.07){$0$};
\end{scope}
\begin{scope}[shift={(9,.15)}]
\draw[coord,->] (.72,1.35)--(5.92,1.35);
\draw[coord,->] (.72,.02)--(5.92,.02);
\node[sea,anchor=east]at(.54,1.35){$\lambda$};
\node[rust,anchor=east]at(.54,.02){$\sigma$};
\foreach \x/\t in {2.56/1,5.30/3}{
\fill[sea](\x,1.35)circle(2.25pt)node[above]{$\t$};
\node[below,sea]at(\x,1.27){$1/2$};}
\foreach \x/\t/\b in {1.19/0/3,3.93/2/1}{
\draw[rust,line width=1pt,fill=white](\x-.075,-.055)rectangle(\x+.075,.095);
\node[above]at(\x,.06){$\t$};
\node[below,rust]at(\x,-.04){$\b/2$};}
\end{scope}
\end{tikzpicture}
\caption{At left, the negative zeros and the positive cut of $X$ in \eqref{p1:der}, with schematic spacing. At right, a two-atom example of \eqref{p1:recip}, with locations above and masses below. Here $T=w(w-2)/((w-1)(w-3))$. The zeros of $T$ give the locations of the atoms of $\sigma$.}
\label{p1:fig:recip}
\end{figure}

For $p=1$ or $p>2$, deforming the Cauchy integral to the cut gives $1/T_s=1-\mathcal C[\sigma_s]$ coefficientwise, with signed measures at positive orders. At infinity the signed densities decay exponentially in $\sqrt v$ up to powers. At zero they are $O(v^{-1/2})$ for $p=1$. For $p>2$ the simple pole gives an atom. Subtracting the value of $V_+$ at zero leaves $O(|w|^\epsilon)$ for some $\epsilon>0$ by the same split, so the density is $O(v^{-1+\epsilon})$. Removing the positive cut from \eqref{p1:flow} gives
\begin{equation}\label{p1:splitflow}
                \mathcal D\log T_s=-\mathcal C[H_s^*\sigma_s].
\end{equation}
Indeed the jumps agree since $\mathcal D\log\mathcal F_s$ is regular there. Both sides are bounded at zero, vanish at infinity and are analytic off the cut. For all $p>0$ the same argument at $s=0$ works since $H=H_s^*|_{s=0}=w(\mathcal L+2)/6$ vanishes at zero. Comparing $1/w$ gives
\begin{equation}\label{p1:dt}
  \dot t=2\gamma t-M,\qquad M=\int H\dd\sigma=(2d_0+f)/6 .
\end{equation}

The elementary factor in \eqref{p1:flow} starts with $w/6+sw^2/15+4s^2w^3/105$. Comparing the constant terms in $D_s=P_s^*/\mathcal A_s-\gamma_s S_s$ gives
\begin{equation}\label{p1:height}
 \gamma_s=\tfrac12 h_0(s)+sh'_0(s)-a_s^*/6-s b_s^*/15-4s^2 c_s^*/105+O(s^3).
\end{equation}
Thus $\dot\gamma=\tfrac43\dot m-\tfrac16\dot t+\ell-b/15$. Substituting \eqref{p1:g1} and \eqref{p1:dt} into $2b_2=pB(\dot\gamma+p\gamma^2)$ proves \eqref{p1:b2}.

\subsection*{Bounding the moments}
Write $\eta_q=\int(v+q)^{-1}\dd\lambda(v)$. Expansion of the square gives
\begin{equation}\label{p1:squares}
 d_0-q C_q=\int\frac{v(v-t)^2}{v+q}\dd\lambda(v)+q C_q^2\eta_q .
\end{equation}
Hence
\begin{equation}\label{p1:fbound}
               f\ge\int(v-t)^2\mathcal L(v)\dd\lambda(v)
                   =(p+4)d_0 .
\end{equation}
The equality follows by integrating by parts in $y$ with density proportional to $y^{p-1}/F(iy)$.

For the other estimates take $p=1$. The real part of $A(iy)$ computed after \eqref{p1:A} gives, by the Schwarz integral and $A(z)\sim1/z$,
\[
 A(z)=\frac{2z}{\pi}\int_0^\infty
       \frac{\Rea A(iy)}{z^2+y^2}\dd y,\qquad
     \frac2\pi\Rea A(iy)\dd y=y\coth u(y)\dd\lambda(y).
\]
The formula follows by reflection as in \eqref{p1:Lzero}. Since $\mathcal A(w)=iyA(iy)$ in \eqref{p1:aexp}, matching coefficients gives
\begin{equation}\label{p1:mom}
 a\ge\int y^3\dd\lambda,\qquad
 b\ge\int y^5\dd\lambda\ge r^{3/2}/\sqrt t .
\end{equation}
The last inequality is log-convexity of moments.

Finally $\lambda$ has increasing density ratio to the measure with density $g(y)=y/((1+y^2)\sinh y)$. Indeed $a_1>1$ and $a_{j+1}\ge j\pi$, so each paired ratio of product factors is increasing. This comparison also holds after multiplying both densities by $y^2$. With $g_j=\int_0^\infty y^j g(y)\dd y$, positive covariance of increasing functions gives
\[
           t\ge g_2/g_0>6/5,\qquad
           a/t\ge g_3/g_2>2,\qquad m>t.
\]
Expanding $1/\sinh y$ in exponentials gives $g_2+g_0=\pi^2/4$ and $g_3+g_1=7\zeta(3)/2$. The bound $y/\sinh y\le(1+y^2/6)^{-1}$ gives $g_0\le\pi\sqrt6/(2+2\sqrt6)$ and $g_1\le(3/5)\log6$. On $[0,\sqrt6]$ the power series gives $y/\sinh y\ge1-y^2/6$. Hence $g_0\ge(7/6)\arctan\sqrt6-\sqrt6/6>0.94$. These estimates with $\zeta(3)>1.2$ imply the two inequalities.

Equation \eqref{p1:b1} now gives $b_1>0$. In \eqref{p1:b2} use \eqref{p1:fbound}, then $\ell=b-r-ma$ and \eqref{p1:mom}, to obtain
\begin{align*}
 \frac{360 b_2}{B}
 &\ge 80m^2-60mt+20t^2-25r+8r^{3/2}/\sqrt t\\
 &>40t^2-\frac{15625}{432}t>0 .
\end{align*}
The last line minimizes $8x^3-25x^2$ for $x=\sqrt{r/t}\ge0$. This proves the first two signs in \eqref{p1:vc}.
\end{proof}

\section{The third sign for the absolute value}\label{p1:sec5}\label{p1:sec:third}
The third coefficient involves the change in the measure $\sigma$ itself. We differentiate its Cauchy transform so that the derivative of the measure acts on a test function. For the increasing function $H$ in \eqref{p1:dt}, each pair of points then gives a nonnegative contribution.

\begin{maintheorem}\label{p1:third}
For $p=1$, $b_3>0$. In particular the correction of order $n^{-6}$ in \eqref{p1:vc} is strictly negative.
\end{maintheorem}
\begin{proof}\markpf{p1:third}
Write $\langle g\rangle=\int g(v)\dd\sigma(v)$ and let $\mathbb E$ denote integration against $\lambda$, with $v=y^2$. Put
\[
 Q=\mathbb E v^3,\quad W=\mathbb E v^4,\quad
 e=\langle v^2\rangle=Q-2rt+t^3,\qquad
 \langle v^3\rangle=W-2Qt-r^2+3rt^2-t^4 .
\]
Inverting $T$ gives the last two identities. Write
\[
 N=\langle vH\rangle,\qquad
 M_s=\int H_s^*\dd\sigma_s,\qquad M_0=M .
\]

\smallskip\noindent
\emph{Extracting the coefficient.}
From the first two powers of $1/w$ in \eqref{p1:splitflow},
\[
 \dot r=4\gamma r-N-tM,\qquad
 \ddot t=2\dot\gamma t+2\gamma\dot t-\dot M .
\]
The coefficients of $w^{-1},w^{-2}$ in $D_s=P_s^*/\mathcal A_s-\gamma_s S_s$ give
\begin{align*}
 h_0'&=h_1/2+s h_1'+((a_s^*)^2-b_s^*)/6
                 +s(a b-c_*)/15+\gamma_s m_s+O(s^2),\\
 h_1'(0)&=h_2(0)/2+(-a^3+2ab-c_*)/6+\gamma\ell .
\end{align*}
Use $a_s^*=t_s+m_s$, $b_s^*=r_s+m_s a_s^*+\ell_s$ and
$c_*=Q+mb+\ell a+5h_2(0)$. Substitution into \eqref{p1:height} yields
\begin{equation}\label{p1:thirdid}
\begin{aligned}
 \frac{45360b_3}{B}
  ={}&7560(\ddot\gamma+3\gamma\dot\gamma+\gamma^3)\\
  ={}&(2576m-280t)b+96c_*+(518m-567t)f+3948N+1260\dot M\\
     &+7840m^3-8680m^2t+9954mt^2-6195t^3\\
     &-5124Q+(-12124m+11494t)r .
\end{aligned}
\end{equation}

\smallskip\noindent
\emph{The change of measure.}
For a smooth $g$ let $g[w,v]=(g(w)-g(v))/(w-v)$, using the derivative on the diagonal. Subtracting \eqref{p1:splitflow} from \eqref{p1:flow} at $s=0$ gives
\[
 U(w)=\mathcal D\log\mathcal F_s|_{s=0}
 =H(w)-\int H[w,v]\dd\sigma(v)
 =\frac{(w-t)(\mathcal L+2)-\sum_q 2qC_q/(w+q)}6 .
\]
Thus $\mathcal D\mathcal L_s|_{s=0}=2wU'$. For the reciprocal, \eqref{p1:splitflow} gives $\mathcal D(1/T_s)=(1-\mathcal C[\sigma_s])\mathcal C[H_s^*\sigma_s]$. Equivalently,
\begin{equation}\label{p1:testflow}
 \begin{aligned}
 \int g\dd(\partial_s\sigma_s)
 &=\int\left(2\gamma_s(g+vg')-gH_s^*\right)\dd\sigma_s\\
 &\quad+\iint H_s^*(v)g[v,u]\dd\sigma_s(v)\dd\sigma_s(u).
 \end{aligned}
\end{equation}
Indeed for $g(v)=1/(w-v)$ use $g[v,u]=g(v)g(u)$ and $w\partial_w g=-g-vg'$. Taking imaginary parts on a horizontal line gives all translates of the Poisson kernel. Integrate against a smooth compactly supported test and let the height decrease to zero. Uniform convergence of the test and its first derivative justifies passage through the divided difference. Cutoffs then give \eqref{p1:testflow} for tests of polynomial growth with polynomially bounded derivative. The same proof gives \eqref{p1:testflow} for $p>2$.

Taking $g=H$ and adding $\langle\dot H^*\rangle$ gives
\begin{equation}\label{p1:variation}
 \dot M=2\gamma M+\langle (\mathcal D H_s^*)|_{s=0}-H^2\rangle
              +\iint H(v)H[v,u]\dd\sigma(v)\dd\sigma(u).
\end{equation}
In \eqref{p1:variation} use $H[v,u]\ge1/3$ and
\[
 (\mathcal D H_s^*)|_{s=0}
 =2\gamma H+\frac{v^2 U'}3+
          \frac{v^2(\mathcal L+4)+av(\mathcal L+2)}{15},\qquad
 6U'\ge\mathcal L+2+(v-t)\mathcal L' .
\]
The terms with $t$ simplify since $v\mathcal L'\le\mathcal L$ and $6M=2d_0+f$. Thus
\begin{align}
 3948N+1260\dot M\ \ge{}&
 \left\langle v^2\left(672\mathcal L+1652-35(\mathcal L^2-2v\mathcal L')\right)\right\rangle\notag\\
 &+(840\gamma+84a)(2d_0+f)+140t d_0 .\label{p1:combined}
\end{align}

\smallskip\noindent
\emph{Two comparisons for the product.}
Set $A_*=\max(3,m)$. We will use
\begin{equation}\label{p1:productbounds}
 y+1-A_*/y\le\mathcal L(y^2)\le y+1,\qquad
 \mathcal L^2-2v\mathcal L'\le v+\mathcal L+\tfrac14 .
\end{equation}
First $1<a_1<\sqrt2$. For the upper bound, if $a_1\ge A=\sqrt2$, replace $a_1$ by $A$ and $a_{j+1}$ by $j\pi$ in the product formula for $-R'$ on $(0,A)$, decreasing the integrand. Bound the product after the first factor below by $1-(x^2+y^2)/6$ using $\sum_{j\ge1}(j\pi)^{-2}=1/6$. Integration in $y$ as in Section~2 gives
\[
  2\beta\ge\int_0^A\left(1-\frac{x}A
      -\frac{x A}6(1-x^2/A^2)\right)\dd x
   =A/2-A^3/24>2(0.286),
\]
contrary to \cite[(1.11)]{vc}. Also $m<6$. Indeed $\rho$ decreases, so $u(y)\ge y$ by \eqref{p1:hilb}, subtracting $\rho(y)$ inside the principal value. For $y\ge1$, \eqref{p1:Q} gives $P(iy)+\beta\ge y^2/(2a_1)>\beta$, so $\rho\le\pi/2$. Splitting its integral at $1,4$ gives
\[
 m\le 2+3+\int_4^\infty\frac{y\dd y}{\beta\sinh y}<6 .
\]

The sequence $a_{j+1}$ lies between $j\pi$ and $(j+1)\pi$, $j\ge1$. Comparing with the logarithmic derivative of $\sinh y/y$ gives
\[
 y\coth y-1\le \mathcal L(v)\le y\coth y-1+2v/(v+1)\le y+1 .
\]
Also $a_{j+1}-j\pi=L_0(a_{j+1})\le m/a_{j+1}$, so $a_{j+1}^2\le(j\pi)^2+2A_*$. With $A=A_*$, comparison with the shifted product gives
\[
 \mathcal L(v)\ge \frac{2v}{v+2}+\frac v{\sqrt{v+2A}}-\frac v{v+2A}
                     \ge y+1-A/y .
\]
For the last step use $\sqrt{v+2A}\le y+A/y$ and
$y(4/(v+2)-2A/(v+2A))\le A^2/(v+A)$. The latter follows at $A=3$ from $12y\le9(v+2)$, and then by monotonicity.

For $v\le1$, $\mathcal L\le2v/(v+1)+v/3\le4/3$, so $\mathcal L^2-\mathcal L\le v$. For $v\ge1$, $|\mathcal L-1|\le y$. To bound $\mathcal L-2v\mathcal L'$ sum $k(q)=2v(v-q)/(v+q)^2$ over the zeros. This function decreases to $-1/4$ and then increases to zero. Moving $(j\pi)^2$ to $a_{j+1}^2$ on disjoint intervals therefore increases the sum by at most $1/4$. The first term is at most $k(1)$, so
\[
 \mathcal L-2v\mathcal L'\le y^2/\sinh^2 y-1+k(1)+1/4\le5/4
\]
by $y^2/\sinh^2 y\le6/(v+6)\le2-k(1)$. This proves \eqref{p1:productbounds}.

\smallskip\noindent
\emph{Combining the moments.}
A second use of \eqref{p1:squares} gives
\[
 \langle v^2\mathcal L\rangle
 =\mathbb E[v(v-t)^2\mathcal L]-2\sum_q q^2 C_q^2 \eta_q
 \ge 7e+2td_0 .
\]
Indeed the expectation equals $7e+4td_0$ by parts, $q C_q\le d_0$ by \eqref{p1:recip}, and $2\sum_q q C_q \eta_q=\mathbb E[(v-t)\mathcal L]=2t$. Inserting these bounds into \eqref{p1:combined} and \eqref{p1:thirdid}, the coefficient of $f$ is $882m-623t>0$. Use $f\ge5d_0$ to get
\begin{align*}
 \frac{45360 b_3}B\ge{}&
 (2576m-280t)b+96c_*-35W+(70t+3913/4)Q\\
 &+7840m^3-8680m^2t+4816mt^2+6881t^3/4+35t^4\\
 &+35r^2-(6986m+105t^2+5047t/2)r .
\end{align*}
By parts $\mathbb E[y^k\mathcal L]=(k+1)\mathbb E y^k$. Applying \eqref{p1:productbounds} gives
\[
 k\mathbb E y^k\le\mathbb E y^{k+1}\le k\mathbb E y^k+A_*\mathbb E y^{k-1}\qquad(k\ge1).
\]
Thus $b\ge\mathbb E y^5\ge4r$, $Q\le5b+A_*r$, $W\le7\mathbb E y^7+A_*Q$, and $\mathbb E y^7\le(6+A_*/5)Q$. Since $c_*\ge\mathbb E y^7$ by the Schwarz integral in \eqref{p1:mom}, the combined coefficient of $Q$ is bounded below by
$70t+337/4-324A_*/5$.
Let $d_*$ be the minimum of this number and zero. Using $Q\le5b+A_*r$ leaves a positive coefficient of $b$, as $m>t>6/5$ and $A_*\le6$. Using $b\ge4r$ now leaves the coefficient of $r$ at least
\[
 3318m-\tfrac{7287}2t-105t^2+(20+A_*)d_*\ \ge\ -960t .
\]
Indeed the expression increases in $m$ on $[t,6]$. At $m=t$ the quotient by $t$ is $-325.5-105t+23\min(0,70-110.15/t)$. Its minimum on $[6/5,6]$ occurs at an endpoint. The cubic part increases in $m\ge t$, hence
\[
           \frac{45360 b_3}B\ge 5696t^3+35r^2-960tr>0
\]
by completing the square and $t>6/5$.
\end{proof}

\section{Motion of all the extrema}\label{p1:sec6}\label{p1:sec:motion}
The same index $j$ can describe an extremum at a bounded distance from zero in one comparison and the last endpoint in another. For the degree-$2n$ contacts set
\[
       \tau_{j,n}=2n\arcsin(x_j/(2n)),\qquad 1\le j\le n+1 .
\]
In taking forward differences $\Delta$ in $n$, keep $j$ fixed. We write $U\asymp V$ for two positive quantities whose ratio stays between positive constants.

\begin{theorem}\label{p1:motion}
For $0<p\le2$, $b_1(p)>0$. For each fixed integer $k\ge0$, uniformly over all $1\le j\le n+1$ as $n\to\infty$,
\begin{equation}\label{p1:move}
       (-1)^k\Delta^k(a_j-\tau_{j,n})\asymp_{p,k} j n^{-k-2}.
\end{equation}
In particular all the scaled angles eventually increase strictly towards their limits. For $p>2$ the same estimates hold for $j\ge j_0(p,k)$.
\end{theorem}

\begin{figure}[H]\centering
\begin{tikzpicture}[x=11.55cm,y=4.6cm]
\foreach \h in {.2,.4,.6,.8}{
  \draw[coord,ink!23](0,\h)--(1,\h);
  \node[left,ink]at(-.005,\h){$\h$};}
\draw[ax](0,.14)--(0,.99);
\draw[ax](0,.15)--(1.08,.15);
\foreach \x/\k in {0/0,.25/{1/4},.5/{1/2},.75/{3/4},1/{1}}{
 \draw[ink](\x,.16)--(\x,.14)node[below]{$\k$};}
\node[ink,anchor=west]at(.01,.936){$n^2(a_j-\tau_{j,n})/j$};
\node[ink,anchor=east]at(1,.24){$(j-1)/n$};
\draw[ink,dashed,very thick] plot coordinates{\limitcurve};
\draw[rust,thick]plot coordinates{\smallangles};
\draw[rust,only marks,mark=*,mark size=2.05pt]plot coordinates{\smallangles};
\draw[white,only marks,mark=*,mark size=1.1pt]plot coordinates{\smallangles};
\draw[sea,thick,mark=*,mark size=1.18pt]plot coordinates{\largeangles};
\node[ink]at(.56,.89){$j\to\infty$};
\draw[ink,->](.59,.85)--(.63,.77);
\draw[rust,->](.50,.36)node[below]{$n=8$}--(.42,.555);
\draw[sea,->](.245,.43)node[below]{$n=32$}--(.177,.597);
\end{tikzpicture}
\caption{Contact motion for $|x|$. The first contact and an index $j\to\infty$ with $j=o(n)$ give different heights at the left edge. For growing $j$, \eqref{p1:cot} gives the dashed profile $m\pi(1-r\cot r)/(4r^2)$, with $r=(j-1)\pi/(2n)$. The filled dots and circles use numerical approximants.}
\label{p1:fig:angles}
\end{figure}
\begin{proof}\markpf{p1:motion}
\emph{The first sign up to the logarithmic case.}
Set $r_n(s)=R_n(2n\sin(s/2))$ and let $\nu_j$ be the barycentric weights at $x_j^2$, normalized to variation one with signs $(-1)^j$. They annihilate degree $n$ in $\cos s$. By \eqref{p1:dd} and partial fractions,
\[
 B_n=\frac{2\nu_0}{\pi}\int_0^\infty
     \frac{y^{p-1}\dd y}{\prod_{j=1}^{n+1}(1+y^2/x_j^2)}.
\]
Consequently $\nu_0$ has a positive limit by product convergence and domination as in \eqref{p1:der}. So does $|\nu_1|$, since $|\nu_1|/\nu_0=\prod_{j=2}^{n+1}(1-x_1^2/x_j^2)^{-1}$.

Average $r_{2n}$ at $s/2$ and $\pi+s/2$ with weights $\cos^2(s/4),\sin^2(s/4)$ respectively. This sends degree $2n$ to degree $n$. For frequencies $j>n$ the average uses the coefficients at $2j,2j-1,2j+1$ with multipliers $1,1/2,1/2$. In the Fourier integral of Section~2, changing $v$ to $v/2$ therefore multiplies the density for $r_n$ by
\[
       2^{p-1}(1+\cosh(v/2))
       \left(\frac{\sinh(v/4)}{\sinh(v/2)}\right)^p
                      =\cosh(v/4)^{2-p}\ge1 .
\]
Testing the average against $\nu$ gives at least $B_n$. Indeed for every $v>0$ the kernel $1+2\sum_{j\ge1}e^{-jv}\cos(js)=\sinh v/(\cosh v-\cos s)$ has positive test by the divided difference of a reciprocal. Low frequencies vanish and the high-frequency integrals converge absolutely.

The weighted deficit from $B_{2n}$ is nonnegative term by term. Retaining the second preimage at $s_1$ gives
\[
 B_{2n}-B_n\ \ge\
 |\nu_1|\sin^2(s_1/4)\big[B_{2n}+r_{2n}(\pi+s_1/2)\big].
\]
By \eqref{p1:approx} the last residual tends to $-B\cos a_1$, since its leading phase is $(2n+1)\pi-ns_1+o(1)$. Thus $n^2$ times the right side has positive limit. Equation \eqref{p1:exp} yields $b_1>0$, including $p=2$.

\smallskip\noindent
\emph{Fixed indices.}
For a fixed $j$, solve $\Theta_s(x)=j\pi$ formally near $x=a_j$. Its derivative in $x$ is positive there. The implicit function theorem and Theorem~\ref{p1:strong} justify every finite truncation. Equation \eqref{p1:Y} gives
\[
      \dot{\mathcal R}(z)=p\gamma R(z)-\gamma zR'(z)
                                     +pBz^2F(z)/6 .
\]
Differentiate the stationarity equation and use \eqref{p1:der} at $a_j$. The root has derivative $\gamma a_j+a_j^3/(6T(-a_j^2))$. The change to angular coordinates subtracts $a_j^3/6$, so
\begin{equation}\label{p1:fixed}
 a_j-\tau_{j,n}=\frac{a_j}{4n^2}
       \left[\gamma+\frac{a_j^2}{6}
            \left(\frac1{T(-a_j^2)}-1\right)\right]+O_j(n^{-4}).
\end{equation}
For $p\le2$ the bracket is positive, since $\gamma=b_1/(pB)>0$ and $0<T(-a_j^2)<1$. Differencing the expansion taken past order $k+2$ proves \eqref{p1:move} for each fixed $j$.

\smallskip\noindent
\emph{Growing indices.}
Put $q=(j-1)\pi$, $r_*=q/(2n)$, and take $D$ with $2D+2>k+2$. For $q$ large use $r\in[-\pi/2,\pi/2]$ as a continuous parameter. The truncated phase equation in the angle $T_*$ is
\[
 T_*=q+\cos(rT_*/q)
     \sum_{h=0}^{D}(-r^2/q^2)^h L_h\!\left(q\,\frac{\sin(rT_*/q)}r\right).
\]
Interpret the quotient at zero by continuity. On $|T_*-q|\le1$ the argument of $L_h$ is comparable with $q$ and the right side has derivative $O(q^{-2})$ in $T_*$. Contraction gives a unique solution $T_*(r)$ there. At $r=0$ this is $a_j$. At $r=r_*$ it equals $\tau_{j,n}+O(n^{-2D-2})$ by Theorem~\ref{p1:strong} and the bound on the derivative. Indeed \eqref{p1:bracket} gives $x_j\ge2(j-1)$, so the true angle lies in this neighborhood by \eqref{p1:angle}.

The expansion $L_0(x)=m/x+O(x^{-3})$ now gives
\begin{equation}\label{p1:cot}
      a_j-T_*(r)=\frac m q(1-r\cot r)
                         +\frac{r^2}{q^3}\,W_q(r),
                  \qquad \|W_q\|_{C^k}\le C_{p,k,D}.
\end{equation}
Indeed on putting $T_*=q+u/q$ the fixed point equation becomes $u=m r\cot r+O(q^{-2})$ with the same bound on all partial derivatives of the remainder through order $k+2$ on bounded $u$ sets. This follows from the differentiated expansions of the $L_h$. Implicit differentiation gives the estimate in $C^{k+2}$ for $u(r)$. Subtraction at zero and evenness give the factor $r^2$.

Substitute $r=q/(2N)$, $N\ge n$. The series
\[
       1-r\cot r=2\sum_{\ell\ge1}\zeta(2\ell)(r/\pi)^{2\ell}
\]
has positive coefficients and converges with all derivatives on this interval. After $k$ differentiations in $N$ and multiplication by $(-1)^k$, the first term of \eqref{p1:cot} is comparable with $qN^{-k-2}$, by keeping the first power for the lower bound and summing the series for the upper one. The remainder costs $O(q^{-1}N^{-k-2})$. Integrate over $N=n+t_1+\cdots+t_k$, $0\le t_i\le1$, to take the forward difference. The discrete error $O(n^{-2D-2})$ is smaller uniformly. This proves \eqref{p1:move} for all large $j$, for every $p>0$ since $m>0$.
\end{proof}

\section{Perturbations and moment matching}\label{p1:sec7}
The coefficient of a second power can be read directly from the measure at the first one. Write $e_n(g)$ for uniform distance on $[0,1]$ to polynomials of degree at most $n$, and put $h_p(t)=H_p(\sqrt t)$.

\begin{theorem}\label{p1:mix}
Let $0<p_1<\cdots<p_l$, $p=p_1$, and let $g,g_1,\ldots,g_l$ be real $C^\infty$ functions on $[0,1]$, with $g_1(0)=1$. Put
\[
       h=g+\sum_{j=1}^l g_j h_{p_j}.
\]
Then $(2n)^p e_n(h)$ has an expansion in powers of $(2n)^{-1}$ with exponents in the additive semigroup generated by $2$ and the $p_j-p$, $j>1$. The constant term is $B$. Keeping the exponents below $D$ leaves $O_D(n^{-D})$ for every $D>0$. Coefficients depend only on the derivatives at zero of the $g_j$.
In particular for $q>p$ and real $c$,
\begin{equation}\label{p1:response}
 \lim_{n\to\infty}(2n)^q\big(e_n(h_p+c h_q)-e_n(h_p)\big)
              =cB\int_0^\infty y^{q-p}\dd\lambda(y).
\end{equation}
\end{theorem}
\begin{proof}\markpf{p1:mix}
Taylor expand each $g_j$ at zero to an order high enough that the remainders times $h_{p_j}$ are $C^k$ with $k>p+D+1$. Their degree-$n$ errors are $O(n^{1-k})$ by Fourier truncation after the cosine substitution, as is that of $g$. The triangle inequality bounds the change in distance by this error. Since $t^a h_q(t)=(-1)^a h_{q+2a}(t)$ for integers $a\ge0$, it suffices to treat a finite linear combination of the $h_q$.

On scaling to $[0,2n]$ the target, modulo polynomials of degree at most $n$ in $x^2$, becomes
\[
             H_p(x)+\sum_{q>p} c_q(2n)^{p-q}H_q(x).
\]
Introduce a separate parameter $u_q$ for each added term. In \eqref{p1:formal} use series in $s$ and the $u_q$, of weights $2$ and $q-p$ respectively. At each positive multi-index compute $U$ from the terms of smaller weight. In \eqref{p1:recur} replace $U$ by $U$ minus the target coefficient at that index. The new coefficient then has the prescribed jump. The new data have polynomial growth at infinity and vanish at least as fast as $y^p$ in imaginary part at zero. Lemma~\ref{p1:bounds} applies without change.

There are only finitely many indices below $D$. For the truncated expression substitute $s=s_n$ and $u_q=c_q(2n)^{p-q}$. Ordinary multivariate Taylor expansion through total degree greater than $D$ divided by the smallest weight gives \eqref{p1:jump} with $O(n^{-D})$, since the same derivative estimates hold on the segment from zero to these parameters. The argument of \eqref{p1:int} and alternation prove the expansion. For a single $u_q$ the coefficient linear in that parameter at $s=0$ is
\[
      \frac2\pi\int_0^\infty \frac{y^{q-1}}{F(iy)}\dd y
                      =B\int y^{q-p}\dd\lambda(y).
\]
All pure $s$ terms cancel on subtraction, proving \eqref{p1:response}.
\end{proof}

\begin{corollary}\label{p1:diff}
Let $0<p\le2$ and put $d_n=B-B_n(p)$. For every fixed integer $k\ge0$,
\[
             (-1)^k\Delta^k d_n\sim (k+1)!\,\frac{b_1(p)}4 n^{-k-2}.
\]
In particular the scaled errors eventually increase strictly and are strictly concave. Among pairs of probability laws on $[-1,1]$ matching moments through degree $2n+1$, the largest absolute difference of their expectations of $|x|$ is
\[
          \frac{\beta}{n}-\frac{K_1}{n^3}+\frac{K_2}{n^5}-\frac{K_3}{n^7}+O(n^{-9}),
\]
with the expansion to every order given by \eqref{p1:vc}.
\end{corollary}
\begin{proof}\markpf{p1:diff}
Take the expansion beyond order $k+2$ before differencing. Integrating the $k$th derivative of $x^{-2}$ at $x=n+t_1+\cdots+t_k$ over $[0,1]^k$ gives the leading term. For the laws, subtract a best polynomial in both expectations to bound the gap by twice the error. Split the alternating weights at the $n+2$ contacts in $x^2$ into positive and negative parts, double each to mass one and symmetrize under $x\mapsto-x$ after rescaling. These laws attain the bound and match odd moments by symmetry.
\end{proof}

\section{Uniqueness in the boundary problem}\label{p1:sec8}
The jump determines both the height and the map. The normalization at infinity in the following statement is the one proved in Theorem~\ref{p1:map}.

\begin{theorem}\label{p1:uniq}
Within analytic functions continuous on the closed upper half-plane, with $\phi(0)=0$, symmetry $\phi(-\bar\zeta)=-\overline{\phi(\zeta)}$ and $\phi(\zeta)=\zeta+i\pi+O(1/\zeta)$ uniformly at infinity, \eqref{p1:boundary} determines a unique pair $(B,\phi)$ with $B>0$. Moreover $P$ is the unique entire approximant of exponential type at most one to $H_p$ on $\mathbb R$ with error at most $B$.
\end{theorem}
\begin{proof}\markpf{p1:uniq}
The last assertion follows from a sum of residues. Suppose $Q$ is another such approximant. Then $D_*=Q-P$ is bounded on the real line and of type at most one, so the classical Phragm\'en--Lindel\"of bound gives $|D_*(z)|\le\|D_*\|_{\mathbb R}e^{|\Ima z|}$. On $|z|=(j+1/2)\pi$, \eqref{p1:A} and \eqref{p1:Lzero} give $|F(z)|\gtrsim |z|e^{|\Ima z|}$ for large $j$ by evenness. Integrate
\[
                       \frac{D_*(z)}{zF(z)}
\]
on these circles. The integral tends to zero. At each of $\pm a_j$ the real part of the residue is nonnegative, since $a_jF'(a_j)$ has sign $(-1)^j$ and $|(-1)^jB-D_*(\pm a_j)|\le B$. The same holds at zero since $F(0)>0$. Hence every residue has zero real part. The disk inequality then gives $D_*=0$ at every contact. The quotient is entire and tends uniformly to zero along the circles, proving uniqueness.

Now let $(\widetilde B,\widetilde\phi)$ satisfy the boundary problem and put $\widetilde\theta(z)=-i\widetilde\phi(iz)$. Then $H_p-\widetilde B\cos\widetilde\theta$ extends to an even entire function of type at most one by reflection in $z^2$. Indeed the imaginary parts agree on the cut and both functions are bounded at zero. The real axis error is at most $\widetilde B$. To identify this height use the order-zero construction \eqref{p1:angle} with $\widetilde L_0=z+\pi-\widetilde\theta$. It is bounded at zero, equals $\pi$ there and is $O(1/z)$ at infinity. On $iy$ its real part is $O(y^p e^{-y})$ at infinity by \eqref{p1:boundary}. Thus \eqref{p1:jump} holds for $d=0$ with $y^2$ in the small-$y$ bound, since the $s$ derivative of the phase is $O(y^2)$ there. Equation \eqref{p1:int} and alternation give $B_n=\widetilde B+O(n^{-2})$. Hence $\widetilde B=B$. The uniqueness just proved identifies the cosines and the normalization at infinity identifies the phases.
\end{proof}

\section{An exponent with no quadratic correction}\label{p1:sec9}
For large powers the scaled errors approach the Bernstein limit from above. The normalization \eqref{p1:normal} lets us follow the coefficient continuously through the even integers.

\begin{theorem}\label{p1:reversal}
For $p\ge6$, $b_1(p)<0$. There is a $p_*\in(2,6)$ for which
\[
                   B_n(p_*)=B(p_*)+O(n^{-4}).
\]
As $p\to\infty$, the normalized coefficients satisfy
\[
     \frac{b_j(p)}{B(p)}=\frac{(-p^3/6)^j}{j!}\left(1+O_j(1/p)\right)\qquad(j\ge1\ \text{fixed}).
\]
\end{theorem}

\begin{proof}\markpf{p1:reversal}
Let $Y$ have law $\lambda$ in the $y$ variable. The Schwarz integral used in \eqref{p1:mom} works for every $p>0$. In fact
\[
 \frac{2}{\pi p}\Rea A(iy)\dd y=\frac{y\coth u(y)}p\dd\lambda(y).
\]
By the first three coefficients of $A$, this measure has mass one and second and fourth moments $a,b$ respectively. Also $F(0)\ge2$, since the barycentric identity in Theorem~\ref{p1:motion} gives $1/F(0)=\lim\nu_0\le1/2$ for every $p>0$. Define
\[
 \epsilon_j=\mathbb E[Y^j(\coth u(Y)-1)]
   \le\frac2\pi\int_0^\infty\frac{y^{j-1}}{F(iy)}\dd y
   \le\frac1\pi\int_0^\infty\frac{y^j}{\sinh y}\dd y
       \qquad (j=1,2,\ldots).
\]
Here $\coth u-1=e^{-u}/\sinh u$ and \eqref{p1:boundary} gives the first inequality. In particular $\epsilon_3\le\pi^3/8$.

Put $J(y)=\mathcal L(y^2)-y+1$. The product bounds in \eqref{p1:D}, applied term by term to logarithmic derivatives, give
\[
   y\coth y-1\le\mathcal L(y^2)\le y\coth y+1,\qquad 0\le J\le3.
\]
Integration by parts yields $\mathbb E[Y^j\mathcal L(Y^2)]=(p+j)\mathbb E Y^j$ for $j\ge0$. Substituting $\mathbb E Y=p-\epsilon_1$ and $\mathbb E Y^3=p(t+m)-\epsilon_3$ gives
\begin{equation}\label{p1:rev}
       \mathbb E J=1+\epsilon_1,\qquad
       pm=3t-\mathbb E[Y^2J(Y)]+\epsilon_3 .
\end{equation}
For $p\ge6$ the density of $Y$ has increasing ratio to $y^4/\sinh y$. Indeed $y^{p-6}$ and $y^2/(1+y^2/a_1^2)$ increase, and we pair $a_{j+1}\ge j\pi$ as before. Since $\int_0^\infty y^4/\sinh y\dd y\ge48$, we obtain
\[
 \mathbb E[Y^2J(Y)]\ge 6-3\mathbb E(6-Y^2)_+
 \ge6-\frac3{48}\int_0^{\sqrt6}(6-y^2)y^3\dd y
 =\frac{39}{8}>\epsilon_3 .
\]
Thus $2m<t$ for $p\ge6$ by \eqref{p1:rev}, proving the sign.

For each fixed integer $j$, integration by parts and $0\le J\le3$ imply $\mathbb E Y^j=p^j(1+O_j(1/p))$, using the recurrence backwards for $j<0$ and $p>|j|+2$.

\smallskip\noindent
\emph{Every fixed coefficient.}
The law of $v/p^2$ concentrates at one. The spectral measure of the rank-one perturbation in Figure~\ref{p1:fig:recip}, after rescaling, concentrates at zero. This is useful because $H_s^*(0)=0$, so that the leading mass makes no contribution to the change of the measure.

Put $u=p^3s$, $x=w/p^2$ and define
\[
 \Gamma=\gamma_s/p^2,\quad \Lambda=\mathcal L_s/p,\quad
 P_*=P_s^*/p^2,\quad J_*=H_s^*/p^3,\quad
 \Sigma(g)=p^{-2}\int g(v/p^2)\dd\sigma_s(v).
\]
All estimates in $u$ are coefficientwise. With $D=x\partial_x$ and $\partial_*=\partial_u+(2\Gamma/p)D$, equations \eqref{p1:flow}, \eqref{p1:splitflow} and \eqref{p1:testflow} give
\begin{align*}
 J_*&=\Lambda P_*+2DP_*/p,\qquad
 \partial_*\Lambda=\frac2p D\left(J_*(x)-\int J_*[x,z]\dd\Sigma(z)\right),\\
 \partial_u\Sigma(g)&=\tfrac{2\Gamma}p\Sigma(g+Dg)-\Sigma(gJ_*)
              +\iint J_*(x)g[x,z]\dd\Sigma(x)\dd\Sigma(z)
\end{align*}
for tests independent of $u$. Here $\Sigma$ also denotes the scaled measure.

We claim $\Sigma(g)=g(0)+O(1/p)$ for smooth tests with all derivatives of polynomial growth and $|D^k g|$ bounded by a polynomial uniformly in $p$ for each $k\ge0$. The tests may depend on $p$. We also claim
\[
 \Gamma=-1/6+O(1/p),\qquad
 \eta_j(u):=h_j(s)/p^{2j+2}=O_j(1/p),\qquad
 \Lambda=\Lambda|_{u=0}+O(1/p),
\]
with the last bound allowing polynomial growth and all fixed logarithmic derivatives. At $u=0$ the measure has mass $t/p^2=1+O(1/p)$ and atom $1/(p^2\mathbb E Y^{-2})=1+O(1/p)$ at zero. Its positive moments are $O(1/p)$, since $T(p^2 x)$ has Laurent series $x/(x-1)+O(1/p)$ and \eqref{p1:recip} inverts it. Positivity proves the test bound. The same Laurent estimate holds for $\mathcal A(p^2x)$ by the Schwarz integral above, since the $\epsilon_j$ are bounded for each fixed positive $j$. Thus $S=T/\mathcal A=1+O(1/p)$ in these coordinates, giving the initial $\eta_j$ bounds. Also $\Lambda|_{u=0}$ and its logarithmic derivatives are $O(1+\sqrt x)$ by the product sum.

Suppose the bounds on $\Sigma,\Lambda,\eta_j$ hold through a given order. Then $T_s(p^2x)=x/(x-1)+O(1/p)$ by inversion and $S_s=1+O(1/p)$ by \eqref{p1:S}. Since $sw=ux/p$, \eqref{p1:flow} gives $P_*=x/6+O(1/p)$. In
\[
            D_s/p^2=P_*/\mathcal A_s-\Gamma S_s
\]
the constant term on the left is $-\eta_0/2-u\partial_u\eta_0$ and that on the right is $-1/6-\Gamma+O(1/p)$. This proves the estimate for $\Gamma$. For $j\ge0$ the coefficient of $x^{-j-1}$ on the left is $p\partial_u\eta_j-u\partial_u\eta_{j+1}-\eta_{j+1}/2$. Its boundedness gives the next order for all $\eta_j$.

To pass the estimates for $\Lambda$ and $\Sigma$ to the next order, use the two differential identities above. Indeed both $J_*[x,z]$ and $J_*(x)g[x,z]$ have polynomial bounds with all fixed logarithmic derivatives, since $J_*(x)$ is $x$ times such a function. For comparable positive arguments use the integral of the derivative on the segment, and for separated arguments differentiate the quotient. The bounds extend to the axes by continuity. They apply in each variable in succession, including after differentiation in the other. Consequently the factor $1/p$ controls the change of $\Lambda$. In the last two terms of $\partial_u\Sigma(g)$, replacing each $\Sigma$ by the unit mass at zero costs $O(1/p)$ and gives zero. This proves the induction.

Finally $\partial_u\log B(u/p^3)=\Gamma$. Integrating and exponentiating gives the claimed coefficients.

\smallskip\noindent
\emph{Continuity.}
On any compact interval of positive exponents the functions $B_n(p)$ for large $n$ are uniformly Lipschitz. To see this, discard the Fourier modes through $n$ in Section~2 and differentiate the remaining coefficients, including the factor $n^p$. The sum of the absolute derivatives is bounded by a constant times
\[
 \int_0^\infty
 (2n\sinh(v/2))^p\,|\log(2n\sinh(v/2))|\,
                 \frac{e^{-nv}}{e^v-1}\dd v .
\]
The substitution $w=nv$ bounds this uniformly by $w\le2n\sinh(w/(2n))\le we^{w/(2n)}$. Distance to the discarded subspace is Lipschitz in the uniform norm. Thus $B(p)$ is continuous.

Near $p=2k$ replace $H_p$ by $H_p-H_p(1)z^{2k}$ and subtract the same polynomial from $P$ for $p\ne2k$. These targets tend to $H_{2k}$ and have uniform polynomial growth on the real line by the mean value theorem. The proof of \eqref{p1:growth} therefore gives a locally bounded family of adjusted entire approximants of type at most one. At any limiting exponent a compact limit has error at most the corresponding $B$, so Theorem~\ref{p1:uniq} identifies it uniquely. Away from even integers no adjustment is needed. Hence every $a_j$ varies continuously by the simple stationary points and the brackets in \eqref{p1:bracket}, or directly by ordered alternation and local convergence of the derivatives away from zero.

The product in \eqref{p1:D} and its normalization now vary continuously by domination. So do $t$ and $a$, using $\coth u-1\le B/y^p$ near zero and \eqref{p1:D} at infinity. This proves continuity of $b_1$ by \eqref{p1:b1}. Theorem~\ref{p1:motion} at $p=2$ and the opposite sign at $p=6$ give the asserted exponent.
\end{proof}

\section{When the power grows with the degree}\label{p1:sec10}
Each fixed term in Theorem~\ref{p1:reversal} gives the corresponding term of $\exp(p^3/(24n^2))$. To take a joint limit we need an error bound uniform in $p$.

\begin{maintheorem}\label{p1:joint}
Suppose $p\to\infty$ and $2n\ge p$. Then
\begin{equation}\label{p1:jointlim}
    \frac{B_n(p)}{B(p)}\longrightarrow \exp(\lambda/24)
          \quad\text{if}\quad p^3/n^2\longrightarrow\lambda\in[0,\infty].
\end{equation}
The value at infinity means divergence to $+\infty$. More generally put
\[
 A_0=n+1-p/2,\qquad r=\frac{A_0}{A_0+p+1},\qquad
 c=\frac{2n^p}{\pi}\frac{\Gamma(A_0)\Gamma(p+1)}{\Gamma(A_0+p+1)} .
\]
Uniformly in this range, there is an expansion to every order
\begin{equation}\label{p1:jointas}
 \frac{(1-r^2)B_n(p)}{c}
     =1+\frac{3r^3}{(1+r)^2p}+\sum_{k=2}^d \frac{c_k(r)}{p^k}
           +O_d(p^{-d-1}),\qquad d\ge1 ,
\end{equation}
where the $c_k$ are rational functions regular on $[0,1]$. In particular
\begin{equation}\label{p1:largep}
     B(p)=\frac{\Gamma(p)}{\pi}
          \left(1-\frac1{4p}+\frac1{16p^2}-\frac7{256p^4}+O(p^{-5})\right)
\end{equation}
with an expansion to every order.
\end{maintheorem}

\subsection*{A positive Hankel matrix}
Use the Carath\'eodory--Fej\'er method for real polynomial approximation \cite{gt}. The poles approach the circle in the joint limit.

For a positive measure $\mu$ on $[0,1)$ with $\int(1-t)^{-1}\dd\mu<\infty$, let $M_j=\int t^j\dd\mu(t)$. Denote by $e$ the distance of $\sum_{j\ge0}M_j\cos((n+1+j)s)$ to cosine polynomials of degree $n$. Put $\Lambda=\|[M_{i+j}]_{i,j\ge0}\|_{\ell^2\to\ell^2}$. This is also the norm of the operator on $L^2(\mu)$ with kernel $(1-tu)^{-1}$, by factoring through the monomials.

\begin{lemma}\label{p1:hankel}
If $\mu$ is supported on $[0,R]$ with $R<1$, then
\[
             |e-\Lambda|\le R^{2n+1}\int\frac{\dd\mu(t)}{1-t}.
\]
\end{lemma}
\begin{proof}\markpf{p1:hankel}
For a positive measure $m$ on $[0,1)$ with $\int(1-t)^{-1}\dd m<\infty$ write $H_m$ for its Hankel matrix, $\Lambda(m)$ for the norm and $D(m)=\int(1-t^2)^{-1}\dd m(t)$ for its trace. Denote the distance by $e_n(m)$. The finite trace condition also permits the calculation of the correction in Section~13.
 
Start with any $m\ne0$ of finite trace. Write $l=\Lambda(m)$ and normalize the positive top eigenfunction by
\[
 h(z)=\frac1l\int\frac{h(t)}{1-tz}\dd m(t),\qquad h(0)=1.
\]
The kernel is strictly positive, so taking absolute values in the Rayleigh quotient gives positivity and simplicity. The eigenfunction is continuous on the closed disk. Indeed the part of the integral over $t>R$ has norm at most $\int_R^1(1-t)^{-1}\dd m/l$ on continuous functions. On $L^2(m|_{(R,1)})$ its compression has norm at most the tail trace divided by $l$ by the monomial factorization. For $R$ close to one, solve by a geometric series with the continuous integral over $[0,R]$ as inhomogeneous term. Uniqueness on the tail identifies the two solutions.

Set $\dd\alpha=h\dd m/l$. This is a probability. On $L^2(\alpha)$ let $X$ be multiplication by $t$, $u=\sqrt t$ and $C=X-u\otimes u$. Then $0\le C\le X$ and the rank-one resolvent formula gives
\[
 1/h(z)=1-z\int\frac{\dd\sigma(t)}{1-tz},
 \qquad \sigma=\text{spectral measure of $C$ at $u$}.
\]
The coefficients of $h$ are nonnegative, those of $1/h$ after the constant term nonpositive. Evaluation at $1$ gives absolute summability of both series. Put $\dd b=l h\dd\sigma$, so $D(b)<\infty$. Multiplication gives
\begin{equation}\label{p1:twohalves}
 q(z)=l\frac{h(z)}{h(1/z)}
     =\int\frac{\dd m(t)}{1-tz}-\int\frac{\dd b(t)}{z-t},\qquad |z|=1 .
\end{equation}
Indeed the coefficient at $j\ge0$ comes from evaluating $1/h$ at $t$, and that at $-1-j$ from evaluating $h$ there.

The real part of $z^{n+1}q$ alternates between $\pm l$ at least $n+2$ times on the upper semicircle, counting the endpoints. Indeed $\Rea h>0$ and $h(\pm1)>0$, so the argument of $z^{n+1}q$ changes by $(n+1)\pi$. The negative Fourier coefficients return to frequencies above $n$ starting at $-2n-2$ before the shift. Thus
\begin{equation}\label{p1:fold}
 e_n(m-t^{2n+1}b)=l,\qquad D(tb)=D(m)-l,
\end{equation}
where the second equality averages \eqref{p1:twohalves} at $\pm1$. Here the distance is defined for signed tails by the same cosine series. For $m=\mu$ supported on $[0,R]$, $C\le X$ puts $b$ there too. Hence
\[
   |e-\Lambda|\le\int\frac{t^{2n+1}}{1-t}\dd b(t)
       \le R^{2n+1}\left(\int\frac{\dd\mu(t)}{1-t}-\Lambda\right)
\]
by evaluating \eqref{p1:twohalves} at $1$. The zero measure is immediate.
\end{proof}

\subsection*{Concentration of the beta distribution}
\begin{proof}[Proof of Theorem~\ref{p1:joint}]\markpf{p1:joint}
In the Fourier integral of Section~2 put $t=e^{-v}$. The coefficients beginning at $n+1$ are $cM_j$, with $\mu$ the beta probability measure of parameters $A_0,p+1$. Thus $B_n(p)=ce$. At equality $p=2n$ the extra term in scaling the logarithm is still a polynomial of admissible degree.

Take $R=(1+r)/2$. We claim
\begin{equation}\label{p1:cutmass}
 (1-r)\int_R^1 \frac{\dd\mu(t)}{1-t}=O(e^{-\eta p})
\end{equation}
for an absolute $\eta>0$. After reweighting, $1-t$ has the beta law of parameters $p,A_0$, and the total rescaled mass is $(1-r)(A_0+p)/p=O(1)$. With independent gamma variables $X,Y$ of shapes $p,A_0$ and rate one, the event is $X<\delta Y$, $\delta=(p+1)/(2A_0+p+1)$. Its probability is at most
\[
 \mathbb E e^{(\delta Y-X)/2}=(3/2)^{-p}(1-\delta/2)^{-A_0}
                     \le(3/2)^{-p}e^{(p+1)/4}.
\]
Removing this tail costs at most its weighted mass in both $e$ and $\Lambda$, by absolute summation and the trace bound respectively. Since $R^{2n+1}\le e^{-n(1-r)}$ and $n(1-r)\gtrsim p$, Lemma~\ref{p1:hankel} gives
$(1-r^2)|e-\Lambda|=O(e^{-\eta' p})$.

To approximate $\Lambda$, center the kernel at the mean $r$. Put
\[
 U=\frac{t-r}{1-r},\qquad x=\frac{t-r}{1-rt}=\frac{U}{1+r-rU}.
\]
Writing $y$ for the analogous transform of $u$, we have
\[
 \frac{1-r^2}{1-tu}
       =\frac{(1+rx)(1+ry)}{1-xy}.
\]
The first $d+1$ terms of the geometric series have the same nonzero eigenvalues as the matrix
\begin{equation}\label{p1:finite}
            [\mathbb E(1+rx)^2 x^{i+j}]_{0\le i,j\le d}.
\end{equation}
The remaining positive operator has trace
$\mathbb E[(1-r^2)x^{2d+2}/(1-t^2)]$. On $t>R$ use \eqref{p1:cutmass}, and elsewhere the trace is bounded by $4\mathbb E U^{2d+2}$. Integration by parts in the beta density gives, with $m_j=\mathbb E U^j$, $m_0=1$, $m_1=0$,
\begin{equation}\label{p1:momrec}
 m_j=\frac{(j-1)(r m_{j-2}+(1-2r)m_{j-1})}{p+1+(j-1)(1-r)} .
\end{equation}
Hence $m_j=O_j(p^{-\lceil j/2\rceil})$ and the trace is $O_d(p^{-d-1})$.

Taylor expand the entries of \eqref{p1:finite} in $U$ through degree $2d+1$ before averaging. The remainder is bounded by $C_d|U|^{2d+2}$ uniformly, since $1+r-rU\ge1$, $|x|\le1$ and every fixed derivative is bounded on the permitted interval. Formula \eqref{p1:momrec} now gives the expansion of the matrix. Its limit has the single nonzero entry $1$ at $(0,0)$, so expansion of its simple top eigenvalue is uniform. Only that entry contributes at first order. Indeed $(1+rx)^2=(1-rU/(1+r))^{-2}$, giving \eqref{p1:jointas}.

Let $n\to\infty$ at fixed large $p$. Then $r\to1$ and $c/(1-r^2)\to\Gamma(p+1)/(\pi(p+1))$. At $r=1$, writing $w=1/(p+1)$, the first row of \eqref{p1:finite} for $d=2$ is
\[
    (1+3w/4-w^2/16+O(w^3),\quad 3w/4+O(w^2),\quad w/4+O(w^2)).
\]
The top eigenvalue is $1+3w/4+9w^2/16+O(w^3)$ by the Schur complement. At $d=4$, write the matrix as $\sum H_j w^j$ through order four. The entry at $(i,j)$ before extracting coefficients is
$\sum_{k=i+j}^{8}2^{-k}\binom{k+1}{i+j+1}m_k$ by expanding in $U$. With $v_0=e_0$ set
\[
   z_k=\sum_{i=1}^k H_i v_{k-i}-\sum_{i=1}^{k-1}\lambda_i v_{k-i},
       \qquad\lambda_k=e_0^Tz_k,\qquad v_k=z_k-\lambda_k e_0 .
\]
These are the coefficient equations for the eigenvector with first entry one. They give $(\lambda_1,\ldots,\lambda_4)=(3/4,9/16,7/16,89/256)$.
Multiplying the eigenvalue by $1-w$ and expanding in $1/p$ gives \eqref{p1:largep}.

Finally, up to a relative $O(1/p)$, the ratio in \eqref{p1:jointlim} is
\[
 \frac{2p}{(n+1+p/2)(1-r^2)}
       \frac{n^p\Gamma(n+1-p/2)}{\Gamma(n+1+p/2)} .
\]
The first factor stays between absolute positive constants and tends to one for $p=o(n)$. The logarithm of the second is
$\int_{-p/2}^{p/2}(\log n-\psi(n+1+t))\dd t$, where $\psi=\Gamma'/\Gamma$.
If $p^3/n^2$ is bounded, $\psi(x)=\log x+O(1/x)$ and Taylor expansion give $p^3/(24n^2)+o(1)$. In general $\psi(x)\le\log x$ by Jensen's inequality for a gamma variable. Pairing $t$ and $-t$ gives the lower bound
\[
             -p\log(1+1/n)+p^3/(24(n+1)^2),
\]
which diverges when $p^3/n^2\to\infty$. This proves the theorem.
\end{proof}

\begin{corollary}\label{p1:hankelconst}
For $p>0$ let $\mathcal K_p$ act on $L^2(0,\infty)$ with kernel $2p/(1+x+y)^{p+1}$. It is positive of trace one, and
\begin{equation}\label{p1:opbound}
          \left|\frac{\pi B(p)}{\Gamma(p)}-\|\mathcal K_p\|\right|
                       \le 6e^{-p/2}.
\end{equation}
\end{corollary}
\begin{proof}\markpf{p1:hankelconst}
The kernel equals $2p\int e^{-tx}e^{-ty}\dd\gamma_{p+1}(t)$ for the unit-rate gamma law of shape $p+1$. Integrating the rank-one traces gives $p\int t^{-1}\dd\gamma_{p+1}(t)=1$.

Take $n\to\infty$ at fixed $p$. The matrix $(\pi c/\Gamma(p))[M_{i+j}]$ on step functions with mesh $1/n$ has kernel, for $k=\lfloor nx\rfloor+\lfloor ny\rfloor$,
\[
  \frac{\pi nc}{\Gamma(p)}M_k
       =2pn^{p+1}\frac{\Gamma(A_0+k)}{\Gamma(A_0+p+1+k)}
             \longrightarrow\frac{2p}{(1+x+y)^{p+1}}.
\]
The gamma ratio is $O_p((n+k)^{-p-1})$, so convergence holds in Hilbert--Schmidt norm.

Apply Lemma~\ref{p1:hankel} with cutoff $R=1-p/(4n)$. After multiplying by $\pi c/\Gamma(p)$ the total mass of $(1-t)^{-1}\dd\mu$ tends to two. Under this reweighting, $n(1-t)$ tends in law to $X\sim\gamma_p$, by the gamma ratio representation. Therefore the retained error in the lemma is at most $2e^{-p/2}$ in the limit. Removing the tail from both the distance and the matrix norm costs at most $4\Pr(X\le p/4)$. Finally $\Pr(X\le p/4)\le e^{3p/4}\mathbb E e^{-3X}=(e^{3/4}/4)^p\le e^{-p/2}$.
\end{proof}

\section{The Fourier transform of the alternating measure}\label{p1:sec11}\label{p1:sec:odd}
Give the origin mass $1/F(0)$ and each of $\pm a_j$ mass $1/(a_jF'(a_j))$. Write $\omega_p$ for this measure and $W(s)=\int e^{ist}\dd\omega_p(t)$.

\begin{maintheorem}\label{p1:odd}
For every $p>0$, $\|\omega_p\|_{\rm TV}=1$ and $W$ vanishes on $[-1,1]$. It is real analytic between consecutive odd integers, with analytic extensions from each side. At each positive odd integer $r$ put $d_k(r)=(W^{(k)}(r+)-W^{(k)}(r-))/(2p)$. Then
\[
        d_1(r)=1,\qquad d_2(r)=-rm,\qquad d_3(r)=a+r^2m^2/2 .
\]
At each odd integer the slope increases by $2p$. At positive odd integers the jumps alternate strictly in every order, $(-1)^k d_{k+1}(r)>0$ for $k\ge0$. The Taylor series at $1+$ has radius one and determines the phase and every coefficient in \eqref{p1:exp}. In particular
\[
        \frac{6b_1}{pB}=-3d_2(1)-d_3(1)+d_2(1)^2/2 .
\]
\end{maintheorem}

\begin{figure}[H]\centering
\begin{tikzpicture}[x=1.71cm,y=2.8cm]
\draw[ax](-.10,0)--(8.31,0)node[right]{$s$};
\draw[ax](0,-.2)--(0,1.04)node[above]{$W(s)$};
\foreach \y/\val in {.5/{1/2},1/1}{
 \draw[coord,ink!19](0,\y)--(8,\y);
 \node[ink,left] at(0,\y){$\val$};}
\foreach \x/\y in {1/0,3/.67597,5/.00473,7/.64004}{
 \draw[rust,thin,dashed] (\x,-.12)--(\x,1);
 \node[below,rust] at(\x,-.11){$\x$};}
\draw[arcplot]plot coordinates{\edgecurve};
\foreach \x/\y in {1/0,3/.67597,5/.00473,7/.64004}{
 \draw[rust,fill=white,line width=.85pt] (\x,\y)circle(1.95pt);}
\node[sea] at (.48,.29){$W=0$};
\draw[sea,->] (.45,.19)--(.45,.03);
\node[sea] at (5.5,.73){$W'(r+)-W'(r-)=2$};
\draw[sea,->] (5.17,.61)--(5.02,.08);
\end{tikzpicture}
\caption{The Fourier transform for $|x|$. The same jump in slope occurs at different heights. The plot uses the alternating weights at the scaled angles for $n=512$.}
\label{p1:fig:fourier}
\end{figure}

\begin{proof}\markpf{p1:odd}
The masses are the residues of $1/(zF(z))$. Integrate $\cos\theta(z)/(zF(z))$ on the circles in the proof of Theorem~\ref{p1:uniq}, extending the cosine evenly into the left half-plane and cutting along the imaginary axis. The outer integral tends to zero by \eqref{p1:A}. Each nonzero residue is the absolute mass there. The small circle at zero contributes $-1/F(0)$ after division by $2\pi i$. The two banks together give
\[
            \frac2{\pi B}\int_0^\infty\frac{y^{p-1}}{F(iy)}\dd y=1
\]
by \eqref{p1:boundary}. This proves the variation assertion. It also justifies Figure~\ref{p1:fig:fourier}. By partial fractions the symmetric weights in Theorem~\ref{p1:motion} are the residues of $\nu_0/(z\prod_{j=1}^{n+1}(1-z^2/x_j^2))$. Since $\nu_0\to1/F(0)$, each fixed residue converges, and equality of total variations prevents loss of mass. The scaled angles have the same fixed-index limits as the contacts.

The same circles applied to $e^{isz}/(zF(z))$ give the gap. Applied to $1/((w-z)zF(z))$ they give the Cauchy transform $1/(wF(w))$ of $\omega_p$. Hence for $\Rea y>0$
\[
                 \int_0^\infty e^{-ys}W(s)\dd s=\frac1{yF(iy)}.
\]

\smallskip\noindent
\emph{Separating the odd integers.}
In the lower half-plane put $U(y)=G(y)-y$ as in \eqref{p1:XY} and extend by conjugation to the upper half-plane. Write $Q(y)=\mathcal A(y^2)$. By \eqref{p1:Lzero}, \eqref{p1:A} and \eqref{p1:aexp}, $U=O(1/y)$ and $Q=1+O(1/y^2)$ uniformly at infinity. The jumps of both across the real line are $O((1+|y|)^C e^{-|y|})$ there, by the bounds on $\rho$ and $\Rea A(iy)$ and the odd and even symmetries, respectively. On a vertical line $\Rea y=c$ with $c$ large, expand $1/\sinh G$ to obtain
\begin{equation}\label{p1:oddseries}
 \frac1{yF(iy)}
      =\frac{2p}{y^2}\sum_{r=1,3,\ldots}e^{-ry} Q(y)e^{-rU(y)} .
\end{equation}
Each term can give a singularity only at its own $r$. Indeed the sum is absolutely integrable on the line, so we can invert each term. For real $s<r$ close the two halves of the line to the right. Only the jump on $[c,\infty)$ contributes. The exponential decay of the jump of $Qe^{-rU}$ extends the integral analytically to $\Rea s<r+1$. The sum over larger odd integers converges locally uniformly there, since the jump after multiplication by $e^{sy}$ is bounded on $y\ge c$ by
\[
           C(1+r)(1+y)^C e^{(\Rea s-r-1)y+Cr/y}.
\]
For $s>r$ turn both halves to the left, staying outside $|y|<c$. The two semicircles give entire functions and the jump on $(-\infty,-c]$ gives an analytic function for $\Rea s>r-1$. The closing arcs at infinity vanish in both deformations by the factor $1/y^2$. This proves the assertions on analyticity.

\smallskip\noindent
\emph{Reading the jumps.}
Expand $Qe^{-rU}$ in inverse powers of $y$ through order $N$. In \eqref{p1:oddseries} the remainder for this $r$ is $O_r(|y|^{-N-3})$, whose inverse has $N+1$ continuous derivatives. The inverse of $e^{-ry}/y^{k+2}$ is $(s-r)_+^{k+1}/(k+1)!$. Thus, as a formal identity,
\[
  \sum_{k\ge0}d_{k+1}(r)x^k
    =\mathcal A(x^{-2})\exp\left(-r\sum_{j\ge0} h_j(0)x^{2j+1}\right).
\]
The first terms give the stated jumps. Since $a=t+m$, \eqref{p1:b1} gives the formula for $b_1$. At $r=1$ take the odd part of the formal logarithm. It recovers every $h_j(0)=(2/\pi)\int_0^\infty y^{2j}\rho(y)\dd y$. These moments determine $\rho$ since its cosine transform is analytic in a strip. Now \eqref{p1:Lzero} gives $\theta$, \eqref{p1:boundary} gives $B$ and \eqref{p1:recur} gives all the coefficients.

\smallskip\noindent
\emph{Signs and size of the jumps.}
Replace $x$ by $-x$. The odd series in the exponent now has positive coefficients at every odd index. The coefficients of $\mathcal A(x^{-2})$ at even indices are moments of the positive measure $y\coth u\,\dd\lambda/p$ by Section~9. This proves strict alternation. In fact, for fixed $r$ and $k\to\infty$,
\[
 (-1)^k d_{k+1}(r)=\frac{4\Gamma(k+p)}{\pi B}
 \begin{cases}1+O(1/k),& k\text{ even},\\ r+O(1/k),&k\text{ odd}.\end{cases}
\]
Indeed $u=y+O(1/y)$ and $F(iy)=(1+O(1/y))ye^y/(2p)$ by \eqref{p1:aexp}. Thus
\[
   \rho(y)=\frac{2y^pe^{-y}}B(1+O(1/y)),\qquad
   \frac{y\coth u}p\frac{\dd\lambda}{\dd y}
          =\frac{4y^{p-1}e^{-y}}{\pi B}(1+O(1/y)).
\]
Their moments give the displayed leading terms from the exponent and the even factor, respectively. To bound all cross terms put $g_k=\Gamma(k+p)$. Then $\sum_{i=1}^{k-1}g_i g_{k-i}=O(g_k/k)$ by isolating the two ends and bounding the other terms by $g_2g_{k-2}$ by log-convexity. Writing the exponential as $Z=\exp L$ and denoting coefficients by $[\,\cdot\,]_k$, the recursion $k[Z]_k=\sum_{i=1}^k i[L]_i[Z]_{k-i}$ gives $[Z]_k=O(g_k)$ by induction, since the terms $i<k$ cost $O(1/k)$ times the induction bound after normalization. Thus $[Z]_k=[L]_k+O(g_k/k)$, and the same convolution estimate applies to the product. At $r=1$ the left derivatives vanish, so the radius follows by the root test.
\end{proof}

\section{The coefficients at large order}\label{p1:sec12}\label{p1:sec:bounds}
To estimate the coefficients in Theorem~\ref{p1:expan} as $j\to\infty$, put $c_j=\pi^{2j}b_j(p)$ for every $p>0$. For $p>1/2$ put
\[
 I_p=\int_0^1\left(\frac{\sin\pi t}{\pi}\right)^{2p-2}\dd t,\qquad
 C_p=\frac{16p I_p}{\pi^2 B(p)}.
\]
For $p=1$ we have $I_1=1$ and $c_j=(2\pi)^{2j}K_j$. The transition at $p=1/2$ occurs when the integral first diverges at its endpoints.

\Needspace{7\baselineskip}
\begin{maintheorem}\label{p1:factorial}
As $j\to\infty$ the coefficients of \eqref{p1:exp} satisfy
\begin{equation}\label{p1:growthK}
\begin{aligned}
 c_j &\sim C_p\,\Gamma(2j+2p-1) &&(p>1/2),\\
 c_j &\sim \frac{16}{\pi^2 B(1/2)}\Gamma(2j)\log(2j) &&(p=1/2),\\
 c_j &\sim H_p^*\,\Gamma(2j) &&(0<p<1/2).
\end{aligned}
\end{equation}
Here $H_p^*$ in \eqref{p1:boundaryconstant} is strictly positive for $0<p<1/2$. If $p=p_j$ varies so that $(2p-1)\log(2j)\to z\in\mathbb R$, then
\begin{equation}\label{p1:crossscale}
 \frac{c_j}{\Gamma(2j)\log(2j)}\ \longrightarrow \frac{16}{\pi^2 B(1/2)}\,\frac{e^z-1}{z},
\end{equation}
with the quotient equal to one at zero.

For every fixed $p>0$, $c_j>0$ for all sufficiently large $j$. Put $X=2\pi n$. For all sufficiently large $n$ and $N$, with independent thresholds,
\begin{equation}\label{p1:strictrest}
 0<(-1)^N\left(B_n(p)-\sum_{j=0}^{N-1}(-1)^j c_j X^{-2j}\right)<c_N X^{-2N}.
\end{equation}
If $2N/X\to\tau\in(0,\infty)$ as $n\to\infty$, the ratio of the middle expression to the upper bound tends to $1/(1+\tau^2)$. For $2N=X+O(1)$ the absolute error is asymptotic to
\begin{equation}\label{p1:opti}
 \frac{e^{-X}}{2\sqrt n}
 \begin{cases}
  H_p^*,&0<p<1/2,\\
  \displaystyle\frac{16\log X}{\pi^2 B(1/2)}\frac{e^z-1}{z},
      &(2p-1)\log X\to z\in\mathbb R,\\
  C_p X^{2p-1},&p>1/2.
 \end{cases}
\end{equation}
The first and last lines are for fixed $p$. In particular at $p=1$ the equivalent is
\[
                 \frac{16}{\pi\beta}\sqrt n\,e^{-2\pi n}.
\]
\end{maintheorem}

The proof uses an analytic function of $w$ whose values at $w=i/(2\pi n)$ give $B_n(p)$. Its jump across the real axis determines the coefficients. At the points $x$ and $L-x$ in Figure~\ref{p1:fig:period}, with $L=1/w$ large and positive, the exponential factors multiply to $e^{-L}$ throughout the interval. The two powers of the sine give exponent $2p$. The derivative of the cotangent kernel subtracts two.

\subsection{Changing the period}\label{p1:sub12.1}
Set
\[
 \xi_w(x)=\frac{\sin(\pi w x)}{\pi w},\qquad
 K_w f(x)=\pv\int_{\mathbb R} w\cot(\pi w(x-t)) f(t)\dd t .
\]
At $w=0$ use $\xi_0(x)=x$ and the Hilbert transform $H=K_0$ with kernel $1/(\pi x)$. For $\Ima w>0$ and $x>0$ take the power of $\xi_w(x)$ continued from positive imaginary $w$. We seek a height $b$ and an even function $f$ satisfying
\begin{equation}\label{p1:period}
         b\sinh(x+K_w f(x))\sin f(x)=\xi_w(x)^p,\qquad x>0.
\end{equation}
At zero the solution is $b=B$, $f=\rho$ by \eqref{p1:hilb}. The kernel comes from a change of variable on the cut. Indeed
\[
 \frac{\xi_w'(z)}{\xi_w(z)-\xi_w(t)}
 =\frac{\pi w}2\left(\cot\frac{\pi w(z-t)}2-\tan\frac{\pi w(z+t)}2\right).
\]
Against an even density the two terms combine into the cotangent of the full angle.

\begin{lemma}\label{p1:deform}
For small $w$ in the upper half-plane there is a solution $b(w),f_w$ of \eqref{p1:period}, holomorphic there and continuous up to both banks in the sense of pointwise limits. It satisfies $b(-\bar w)=\overline{b(w)}$, $f_{-\bar w}=\overline{f_w}$ and
\[
           b(w)=B+O(|w|^2),\qquad f_w=\rho+O(|w|^2)
\]
in the norms below. For large integers $n$, $b(i/(2\pi n))=B_n(p)$.
\end{lemma}

\begin{proof}\markpf{p1:deform}
The kernel has poles approaching the contour as $w$ tends to zero.

\smallskip\noindent
\emph{Spaces.}
Near zero take norms on $[r,2r]$ rescaled to $[1,2]$, and at infinity on $[r,r+1]$. We use $C^{p/2}$ for $p<2$, $C^{1,1/2}$ for $p=2$, and $C^{1,\alpha}$ with $0<\alpha<\min(1,p-2)$ for $p>2$. Put
\[
 d(r)=r^{\min(1,p/2)}\begin{cases}\sqrt{\log(3/r)},&p=2,\\1,&p\ne2.\end{cases}
 \qquad (0<r\le1).
\]
The spaces for the even change $h=f-\rho$ and the equation $g$ use the supremum of the local norms divided by the following weights:
\[
\begin{array}{c|cc}
 & r\le1 & r\ge1\\\hline
 h\in\mathcal X&r^p/d(r)&e^{-r/2}\\
 g\in\mathcal Y&r^p&e^{-r/2}/r
\end{array}
\]
On the positive axis $u\asymp d$ and $\pi-\rho\asymp r^p/d$ at zero by \eqref{p1:near} and \eqref{p1:boundary}. For $p<2$ the leading term in $\theta(ir)$ has argument $\pi p/4$. These upper bounds hold in the indicated norms by the local expansion of the cosine. Also $Hh=O(d)$ at zero. Indeed pair the two half-lines and rescale at the singularity. The contribution from $2r$ to one, outside a fixed enlargement of the local interval, is bounded by a constant times
$r\int_r^1 t^{p-2}/d(t)\dd t=O(d(r))$.

\smallskip\noindent
\emph{The inverse at zero.}
Divide the equation, left side minus right side, by $BF(ix)$ and linearize at $(B,\rho,0)$. For a change $(a,h)$ in the height and density the result is
\begin{equation}\label{p1:linear}
 \mathcal T(a,h)=\Ima(M\psi)+\frac{a x^p}{B^2F(ix)},\quad
 M(z)=iA(-iz),\quad
 \psi(x)=Hh(x)-ih(x).
\end{equation}
Here $M(z)=\sinh\phi(z)/F(-iz)$. First take real variations, then complexify the real linear operator. To solve $\mathcal T(a,h)=g$, require the odd extension $G$ of $g-a x^p/(B^2F(ix))$ to satisfy $\int_0^\infty G(x)\dd x/x=0$. This determines $a$ continuously since $\int_0^\infty x^{p-1}\dd x/F(ix)=\pi B/2$. In the upper half-plane set
\[
 M(z)\psi(z)=\frac1\pi\int_{\mathbb R}\frac{G(t)}{t-z}\dd t
       =\frac{2z^2}\pi\int_0^\infty\frac{G(t)}{t(t^2-z^2)}\dd t .
\]
The last integral including its prefactor is $O(d(r)^2)$ for $|z|\asymp r\le1$. Its tails cost $O(r^p)$ and $O(r^2(1+\int_r^1 t^{p-3}\dd t))$. At infinity the first integral is $O(r^{-2})$ by oddness. These estimates hold in the stated local norms up to the boundary. For the local part use a smooth cutoff and the Hilbert transform on compactly supported H\"older functions after rescaling, commuting one derivative when needed. On the two tails differentiate the kernel.

By \eqref{p1:A}, $M$ has no interior zero. Its modulus is comparable to $d(r)$ at zero and to $1/r$ at infinity, with the corresponding reciprocal bounds. Its imaginary part on the line is $O(r^p/d(r))$ at zero and exponentially small up to powers at infinity. Division gives $\psi=O(d(r))$ at zero and $O(1/r)$ at infinity, with $h=-\Ima\psi\in\mathcal X$. Reflection gives $\psi=Hh-ih$ on the line. Conversely $M\psi$ for any solution decays at infinity and vanishes at zero, so the Cauchy formula and the moment condition are necessary. This proves bounded invertibility.

\smallskip\noindent
\emph{Moving the poles.}
Use $D_w=K_w-H$. For $Z=1/w$ and $\mathcal C f(z)=\pi^{-1}\int f(t)/(z-t)\dd t$ the paired partial fractions of the cotangent give
\[
 D_w f(x)=\sum_{k\ge1}\{\mathcal C f(x-kZ)+\mathcal C f(x+kZ)\}.
\]
For $f$ in a fixed ball about $\rho$, the Cauchy integral is uniformly bounded, and is $O(1/|z|)$ at infinity. On $0<x\le |Z|/4$ the paired sum is $O(|w|^2 x)$, with $x$ replaced by $d(x)$ for $x<1$. For the local norms at zero this follows by splitting the density at $|kZ|/2$. The inner part uses oddness and differentiation away from its support. The outer part has exponentially small H\"older norm and its odd pair vanishes at zero. On unit intervals up to $|Z|/4$ the same bounds follow without rescaling. All these bounds hold for variations of $f$ with their norm as a factor.

For $x>|Z|/4$ the sum is $O(1+\log(2+x))$. Indeed pair $k>2x/|Z|$ as before and sum the reciprocal distances for the others, separating the nearest translate. The same estimates hold in the local norms for that translate when $p\ne2$, since $f$ is then globally of the indicated H\"older class. For $p=2$ the nearest translate can have the singularity at zero of the original Cauchy integral. At distance $h_0=|x-kZ|<1/2$ from that pole, on intervals of length $h_0/4$ its variation in the rescaled $C^{1,1/2}$ norm is $O(d(h_0))$. This follows from the estimate for $Hh$ above, subtracting the constant at zero for the unperturbed density, or by the same split for the Cauchy kernel off the line. In the tail equation below this translate occurs inside an analytic function multiplied by $\xi_w(x)^2=O(h_0^2)$ in this norm. The product has a uniform $C^{1,1/2}$ bound on the unit interval. Indeed the first derivative is $O(h_0)$ and its local half-H\"older seminorm is $O(h_0^{1/2})$, apart from the common bounds on the analytic function. For two points farther apart than half the larger distance use the first derivative bound directly.

\smallskip\noindent
\emph{Solving the equation.}
For $x\ge T$, with $T$ fixed sufficiently large, write the equation as
\begin{equation}\label{p1:tailnew}
  \frac{\sinh u(x)\cos\rho(x)}{F(ix)}
  \left[f(x)-\arcsin\frac{\xi_w(x)^p}{b\sinh(x+K_w f(x))}\right]=0
\end{equation}
with the branch at zero. Blend this with the divided equation by a smooth cutoff from $T$ to $2T$. On the overlap the two left sides differ by a nonvanishing factor close to one, by the sine subtraction formula. They have the same linearization \eqref{p1:linear} at zero. The choice \eqref{p1:tailnew} keeps the coefficient of the local unknown fixed even near a moving pole.

The resulting map into $\mathcal Y$ is analytic in the unknowns. Near zero use $\sin f=O(r^p/d)$ and $x+K_w f=O(d)$. In the tail the argument of the inverse sine and its variations are bounded in local norm by $C(1+x)^C e^{-x+\pi p |w|x}$. Here for nonintegral powers one uses the continuous branch on each bank. Near $x=kZ$ the power has size $O(|x-kZ|^p)$ on the rescaled intervals just used, giving uniform H\"older bounds by the same two-point argument. Away from the zeros use the sine formula directly. Thus the map and its first derivative differ from those at $w=0$ by $O(|w|^2)$ uniformly on a small ball. For $x\le |Z|/4$ use the paired estimate and $(\xi_w(x)/x)^p=1+O(|w|^2 x^2)$. For larger $x$ the exponential weight absorbs every power.

The contraction with the fixed inverse of $\mathcal T$ now gives a unique solution in that ball with the asserted bound. It depends holomorphically on $w$ above the real axis by the same estimates locally there. Conjugation gives the symmetry. As $w$ tends to a nonzero real point from above, compactness on bounded intervals gives subsequential limits in weaker H\"older norms. The Cauchy integrals converge by local subtraction and the exponential tail. The limiting functions retain the original norm bounds and solve the boundary equation with the corresponding lateral Cauchy values. Uniqueness of the same contraction there gives continuity.

\smallskip\noindent
\emph{Identifying the polynomial.}
For $w=i/(2\pi n)$ the solution is real. In the strip $0<\Ima z<2\pi n$ set
\[
 \Phi(z)=z+i\pi+\frac1{2\pi n}\int_{\mathbb R}
          \coth\left(\frac{z-t}{2n}\right) f_w(t)\dd t,
 \qquad X(z)=-2ni\sinh(z/(2n)).
\]
The bottom boundary value is $x+K_w f_w+i(\pi-f_w)$, so \eqref{p1:period} matches the imaginary parts of $b(w)\cosh\Phi$ and $H_p(X)$ there for $x>0$. On the imaginary axis $\Phi$ is imaginary. On $\Ima z=n\pi$ its imaginary part is $(n+1)\pi$ by the hyperbolic tangent formula. The quadrant strip $\Rea z>0$, $0<\Ima z<n\pi$ maps bijectively onto the fourth quadrant under $X$. Thus $H_p(X)-b(w)\cosh\Phi$ extends by reflection to an even entire function of $X$, including the two corners by boundedness. The integral term is bounded throughout the closed half-strip by local subtraction. Since $\Rea z=2n\log |X|+O_n(1)$ at infinity, the function is a polynomial of degree at most $2n$ when $2n>p$. The phase on $z=i[0,n\pi]$ runs continuously from $0$ to $(n+1)\pi$. Alternation in $X^2$ proves the claim.
\end{proof}

\subsection{The two ends of a period}\label{p1:sub12.2}
Put $w=1/L+i0$, $E=e^{-L}$ and $\xi(x)=L\sin(\pi x/L)/\pi$. Write $H_L$ for the real periodic Hilbert transform, with kernel $L^{-1}\cot(\pi x/L)$. On densities on the line we first sum the translates by $L$. The boundary value of $K_w$ is $H_L-i\Delta_L$, where
\[
 \Delta_L f(x)=\sum_{k\ge1}\big(f(kL-x)-f(kL+x)\big).
\]
Indeed $1/w$ approaches $L$ from below. On crossing $L$ the power $\xi_w^p$ acquires the factor $e^{-i\pi p}$ in front of $|\xi|^p$. This factor will enter the leading term for small powers.

Write $G_p(L)=2e^L\Ima b(w)/\pi$, $r=2p-1$ and $D_p=16p/(\pi^2B)$. For $0<p<1/2$ use the continuation
\[
 I_p=\pi^{2-2p}\frac{\Gamma(p-1/2)}{\sqrt\pi\,\Gamma(p)}<0
\]
of the beta integral above. With $g=x^p/B$ and expectation for $x$ under $\lambda$ in Section~2 define
\begin{equation}\label{p1:boundaryconstant}
\begin{split}
 V_p&=(2-e^{-2u})\sin(2\rho)-e^{-2u}\sin(2\rho-\pi p)-\sin(\pi p),\\
 H_p^*&=\frac{2B}\pi\mathbb E\big[V_p+8\tan(\pi p)g^2\coth u\big]
                 \qquad(0<p\le1,\ p\ne1/2).
\end{split}
\end{equation}
At $p=1/2$ replace $8\tan(\pi p)$ inside the expectation by $-(16/\pi)\log x$.

\begin{lemma}\label{p1:jumplemma}
For $0<p\le1$ the jump satisfies
\begin{equation}\label{p1:jumpvalue}
 G_p(L)=H_p^*+
 \begin{cases}
 D_p I_p L^r,&p\ne1/2,\\
 2D_p\log(2L/\pi),&p=1/2
 \end{cases}
 \quad+O_p\big((1+L^r)(1+\log L)L^{-2}\big).
\end{equation}
The logarithm in the error can be dropped at each fixed $p\ne1/2$. For $p>1$, $G_p(L)\sim D_p I_p L^r$. For each fixed $p>0$ the full expansion has powers $L^{r-2k}$ and $L^{-2k}$, $k\ge0$, allowing one factor $\log L$ at coincidences.
\end{lemma}

\begin{figure}[H]\centering
\begin{tikzpicture}[x=1.04cm,y=1cm]
\begin{scope}
\draw[ax](-.1,0)--(6.61,0)node[right]{$x$};
\draw[coord](0,0)--(0,1.94);
\draw[ink,very thick,domain=0:6,samples=65]plot(\x,{1.78*exp(-.70*\x)});
\draw[rust,dashed,very thick,domain=0:6,samples=65]plot(\x,{1.78*exp(-.70*(6-\x))});
\draw[coord,densely dotted](6,0)--(6,1.8);
\draw[sea,line width=.92pt,<->](1.4,1.10)--(4.6,1.10)node[midway,above]{$x\longleftrightarrow L-x$};
\draw[coord,densely dotted](1.4,0)--(1.4,1.06) (4.6,0)--(4.6,1.06);
\node[below] at (0,0){$0$};\node[below]at(6,0){$L$};
\node[ink]at(.76,1.76){$e^{-x}$};
\node[rust]at(5.03,1.76){$e^{-(L-x)}$};
\node[ink]at(3,-.68){$e^{-x}e^{-(L-x)}=e^{-L}$};
\end{scope}
\begin{scope}[shift={(7.83,0)}]
\draw[ax](-.12,0)--(6.56,0)node[right]{$x$};
\draw[coord](0,0)--(0,1.95);
\fill[mist,domain=0:6,samples=61] (0,0)--plot(\x,{1.62*sin(30*\x)^2})--cycle;
\draw[ink,line width=1.15pt,domain=0:6,samples=61]plot(\x,{1.62*sin(30*\x)^2});
\draw[sea,dashed,thick] (0,1.62)--(6,1.62)node[pos=.84,above]{$1$};
\node at (3,.76){$\sin^2(\pi x/L)$};
\node[below]at (0,0){$0$};\node[below]at(6,0){$L$};
\node[ink]at(3,-.68){$\xi(x)^{2p}\,\xi(x)^{-2}=1\quad(p=1)$};
\end{scope}
\end{tikzpicture}
\caption{The first translated pole pairs two exponential tails. At $p=1$ their remaining product is proportional to the solid curve at right. The derivative of the cotangent kernel cancels its squared sine, leaving a constant across the period. The left panel uses $L=4.2$.}
\label{p1:fig:period}
\end{figure}

\begin{proof}\markpf{p1:jumplemma}
We first find the forcing on the limiting equation. The product of the two exponentials in Figure~\ref{p1:fig:period} makes an imaginary correction of order $E$ persist along the whole period. We can take its Hilbert transform before passing to the limit.

\smallskip\noindent
\emph{A preliminary bound.}
Write $f_w=R+iS$, $b_0=\Rea b(w)$, $Y=x+H_LR$, $g_L=\xi^p/b_0$ on $(0,L)$. In this proof $O_*(a)$ allows a fixed polynomial in $L$ multiplying $a$ in the local norms of Lemma~\ref{p1:deform}. We first claim
\begin{equation}\label{p1:rough}
 \Ima b,\ S,\ H_LS,\ \Delta_L S=O_*(E) \qquad (0\le x\le 2L).
\end{equation}
The inverse sine equation gives $f_w(x)=O((1+x)^C e^{-x})$ for $x\ge T$ by the logarithmic bound on the kernel. Let $q$ be the even extension of
\[
 \chi(x)\Ima\arcsin\frac{\xi_w(x)^p}{b_0\sinh(Y-i\Delta_L R)},
\]
where $\chi$ is zero through $2T$ and one beyond $3T$, with a smooth transition. On $[3T,L]$ the numerator is real and $\Delta_L R=O_*(e^{x-L})$. Taking the imaginary part therefore gives $q=O_*(E)$. Beyond $L$ we have $q=O((1+x)^C e^{-x})$. Periodization and local subtraction give $H_L q,\Delta_L q=O_*(E)$, with the extra weight $d(x)$ at zero for the odd terms. Here and below, for $p=2$ near a translated origin the squared sine gives the local derivative bound in Lemma~\ref{p1:deform}.

At $(b_0,R+iq)$ the imaginary residual in \eqref{p1:tailnew} beyond $3T$ comes only from restoring $K_w(iq)$ and is $O_*(E)(1+x)^C e^{-x}$, using a polynomial bound in $x$ for translates beyond $2L$. On the fixed initial interval it is $O_*(E)$ in $\mathcal Y$, since $\Delta_LR$ there is odd and $O_*(E)$ with the same weight. The derivative in the imaginary unknowns, averaged along the segment to the solution, tends to $\mathcal T$ in operator norm. Indeed $\|q\|_{\mathcal X}=O_*(E^{1/2})$ and both ends tend to $(B,\rho)$. Thus $\Ima b,S-q=O_*(E)$ in $\mathbb R\times\mathcal X$, proving \eqref{p1:rough}.

\smallskip\noindent
\emph{Folding at $L$.}
For $0<x\le L/2+1$ we obtain
\begin{equation}\label{p1:foldends}
\begin{aligned}
 \sinh Y\sin R&=g_L+O_*(E),\\
 f_w(L-x)&=2E g_L e^{Y+iR}+O_*(E^2 e^x),\\
 f_w(L+x)&=2E g_L e^{-Y+iR-i\pi p}+O_*(E^2 e^x).
\end{aligned}
\end{equation}
For the first line take real parts. The real shift of $Y$ is $\Delta_L S=O_*(E)$ and the imaginary shift $H_LS-\Delta_LR$ is $O_*(Ee^x)$. Its square costs $O_*(E)$ here. For the other lines use $H_L R(L\mp x)=\mp H_L R(x)$ and $\Delta_LR(L\mp x)=R(x)+O_*(Ee^x)$ in the tail equation. The cubic error costs $O_*(E^3e^{3x})$. At $x<1$ the first error has an extra $x^p$ by the local weights, and both tail errors have this factor from the numerator. The last two lines give the same estimates for $q(L\mp x)$ on taking imaginary parts, by \eqref{p1:rough}.

Use instead the trial imaginary part $\widetilde q=4E g_L^2$ on $[0,L/2]$, joining smoothly to $q$ on the next unit interval and extending evenly. Put
\[
 D_L=2g_L(e^Y\cos R-e^{-Y}\cos(R-\pi p)),\qquad
 P_L=2g_L e^{-Y}(\sin R+\sin(R-\pi p)).
\]
On the first half-period $\Delta_LR/E=D_L+O_*(E e^x)$. The two reflected imaginary parts in \eqref{p1:foldends}, divided by $E$, add to $4g_L^2+P_L+O_*(E^{1/2})$. Near the midpoint the term from $L+x$ and $P_L$ are already $O_*(E^{1/2})$, so the two trials agree there to $O_*(E^{3/2})$. The periodization of $\widetilde q/E$ is therefore
\begin{equation}\label{p1:foldsum}
               8 b_0^{-2}|\xi|^{2p}+P_L+O_*(E^{1/2}).
\end{equation}
Here $P_L$ is reflected and continued periodically. It can be cut off smoothly near the midpoint within the error. The error keeps its bound under $H_L$ by local subtraction and integration over a period, with weight $d(x)$ for the odd result near zero.

\smallskip\noindent
\emph{Projecting onto the height.}
Let $h_L=H_L\widetilde q/E$. On the first half-period the imaginary residual at $(b_0,R+i\widetilde q)$, divided by $E$, is
\begin{equation}\label{p1:forcer}
 W_L\{h_L\cosh Y\sin R-4g_L\sin R\cos R+
       2g_L e^{-Y}\cosh Y\sin R(\cos R+\cos(R-\pi p))\}
\end{equation}
up to an exponentially small error in $\mathcal Y$. The factor is $W_L=b_0/(BF(ix))$ in the divided equation and $W_L=(\sinh u\cos\rho/F(ix))/(\sinh Y\cos R)$ in \eqref{p1:tailnew}, blended as before. In fact the last two terms in braces come from
\[
   -D_L\cosh Y\sin R+4g_L^2\sinh Y\cos R
\]
by replacing $g_L$ once by $\sinh Y\sin R$. In the tail first replace $R$ by $\arcsin(g_L/\sinh Y)$, at cost $O_*(E e^{-x})$ in the angle. In the inverse sine the cubic imaginary error after division by $E$ costs $O_*(E^2e^{2x})$, and the real shift costs $O_*(E)$. These errors remain exponentially small after applying the weight $e^{x/2}(1+x)$ up to $L/2$. At zero the errors retain the factor $x^p$. Beyond the midpoint use the preliminary trial estimate, with $K_w(i\widetilde q)=O_*(E)$ and the joining error just proved.

Write $P_\infty$ for $P_L$ with $(g_L,Y,R)$ replaced by $(g,u,\rho)$, and $T_L=H_L|\xi|^{2p}$. To leading order $W_L=1/F(ix)$ and $h_L=8B^{-2}T_L+HP_\infty$. By \eqref{p1:linear} the negative residual gives the change of height after application of $(2B/\pi)\int_0^\infty(\cdot)\,\dd x/x$. The Schwarz formula for $M$ gives
\[
  \int_0^\infty\Ima M\,HP_\infty\,\frac{\dd x}x
       =\int_0^\infty\Rea M\,P_\infty\,\frac{\dd x}x .
\]
Indeed $H(\Ima M/x)=-\Rea M/x$ since $M(0)=0$. Equivalently pair the kernels and truncate at zero and infinity, where the local powers and exponential decay give convergence. Combining the last two terms of \eqref{p1:forcer} with this identity gives $gV_p/F(ix)$ after changing sign. Hence, with $J=1+\int_1^{L/2} \xi(t)^{2p-2}\dd t$,
\begin{equation}\label{p1:projected}
 G_p(L)=\frac{2B}\pi\mathbb E V_p-
       \frac{32}{\pi^2B}\int_0^{L/2}\Ima M(x)\,T_L(x)\frac{\dd x}x
                   + O_p(J L^{-2}).
\end{equation}
The integral of $\Ima M$ on the positive axis is $p\pi/2$ by the Schwarz formula for $A$ in Section~9.

\smallskip\noindent
\emph{The periodic transform.}
Put $t=\pi x/L$ and $m_p=\pi^{-1}\int_0^\pi\sin^{2p}v\dd v$. Then
\begin{equation}\label{p1:transform}
       T_L(x)=-2p m_p\,\xi(x)^{2p}\int_t^{\pi/2}(\sin v)^{-2p}\dd v .
\end{equation}
Indeed $f(t)=|\sin t|^{2p}$ satisfies $\sin(2t) f'=2p(1+\cos(2t))f$. Applying the periodic Hilbert transform gives $(Hf)'-2p\cot(t)Hf=2p m_p$. Only the constant Fourier coefficient contributes to the commutator, as one sees on the cosine modes. The value at $\pi/2$ is zero.

For $0<p\le1$, $p\ne1/2$, the first terms of \eqref{p1:transform} are
\[
    T_L(x)=-\frac{I_p}\pi L^r x-\tan(\pi p)x^{2p}
           + O_p\big((1+L^r)L^{-2}(x^3+x^{2p+2})\big)
       \qquad(0<x\le L/4).
\]
The constant term of the integral after subtracting $t^{1-2p}/(2p-1)$ is $\sqrt\pi\,\Gamma(1/2-p)/(2\Gamma(1-p))$, first by the beta integral and then by subtraction at zero. At $p=1/2$ the integral is $\log\cot(t/2)$, giving $-(2/\pi)x\log(2L/(\pi x))$ as the leading term of $T_L$. Substituting in \eqref{p1:projected} gives \eqref{p1:jumpvalue}. For $p>1$ the leading term $-I_p L^r x/\pi$ still follows from \eqref{p1:transform}.

\smallskip\noindent
\emph{Error bounds and further orders.}
We justify the replacements in \eqref{p1:projected} and the expansion to arbitrary order. Expand $(v/\sin v)^{2p}$ at zero in \eqref{p1:transform}. Each integrated monomial gives a power $L^{r-2k}$ and the integration constant gives a term of order one. When $2k=r$ the primitive is a logarithm. Multiplication by $(\sin t/t)^{2p}$ gives the two stated families. Taylor's bound on $0<t\le\pi/4$ holds also in rescaled local norms. Thus $T_L=O(J)$ up to fixed powers of $1+x$ with weight $d(x)$ near zero. After cutting both families beyond order $L^{-2l}$ relative to their respective first terms the error is bounded by
$C_l(1+x)^{C_l}d(\min(x,1)) L^{-2l-2}(1+L^r)(1+\log L)$, taking enough terms in the primitive. At a coincidence retain the logarithm and the constant together.

All other factors admit expansions in $L^{-2}$. On $x<L/8$, split the Cauchy integral at $|t|=L/4$ with a smooth cutoff. On the inner part the Taylor remainder for $L^{-1}\cot(\pi(x-t)/L)-1/(\pi(x-t))$ after $l$ terms is bounded by $C_l L^{-2l-2}|x-t|^{2l+1}$. On even inputs of bounded $\mathcal X$ norm the integrated estimate gains $x$ at zero by pairing and differentiation. On the outer part exponential decay and the translated-pole estimates of Lemma~\ref{p1:deform} give an exponentially small bound with weight $d(x)$. The same argument applies to $\rho$ and to $P_L$, which decays exponentially up to powers. The sine factor divided by $x$ has the usual even Taylor expansion. Beyond $L/8$ the parameter-dependent terms of the tail map and its derivatives are exponentially small in $\mathcal Y$, by \eqref{p1:tailnew}. The term linear in $f$ there is independent of $L$.

Consequently the equation map and its first derivative have expansions to each order in these norms on a small ball. Inserting successive coefficients and solving with $\mathcal T^{-1}$ leaves residual $O(L^{-2l-2})$ after order $l$ and hence the same error in the unknowns by the uniform inverse bound. The coefficients are real. The averaged derivative for the second trial has the same expansion as the derivative at $(b_0,R)$ up to exponentially small errors, and its inverse expands by finite geometric division. In \eqref{p1:forcer} on the tail use $\sin R=g_L/\sinh Y$ within exponential error before expanding. The coefficients of $h_L$ and the other terms then decay as $e^{-x}$ up to powers. Thus each polynomial loss above is absorbed by the weight of $\mathcal Y$. These bounds give the error in \eqref{p1:projected} already at $l=0$, and preserve both families to every order.

For $p$ near $1/2$ the estimates through the leading order are uniform. Indeed $B$, the contacts and the boundary functions vary continuously there by the compactness argument of Section~2 and uniqueness in Theorem~\ref{p1:uniq}. In more detail the divided differences and growth bounds there are uniform on a closed interval about $1/2$. Any subsequential limit has positive height since its power is nonanalytic, and satisfies the limiting phase problem. The contacts are simple stationary points, and the product tails are uniform by \eqref{p1:bracket}. The zero estimates follow uniformly from the leading power of $B-R(z)$, and the estimates at infinity from \eqref{p1:der} and \eqref{p1:D}. In Lemma~\ref{p1:deform} the H\"older exponents stay in a compact subinterval of $(0,1)$ and the powers in the two tail integrals stay away from their borderline exponents. In \eqref{p1:transform} integrate the constant term from $t$ to a fixed point before expanding in $p$. This keeps $(L^r-1)/r$ intact and gives, uniformly for $|r|\le1/4$,
\begin{equation}\label{p1:transition}
          G_p(L)=2D_p\frac{L^r-1}{r}+O(1+L^r),
\end{equation}
with the logarithm at $r=0$.
\end{proof}

\subsection{Positivity below the transition}\label{p1:sub12.3}
For $0<p<1/2$ the two terms in \eqref{p1:boundaryconstant} can cancel to first order. We use two vanishing Mellin integrals to turn their sum into an inequality for a decreasing density.

\begin{lemma}\label{p1:smallpos}
For $0<p<1/2$ we have $H_p^*>0$.
\end{lemma}
\begin{proof}\markpf{p1:smallpos}
Set $h=\pi p/2$, $s=\sin h$, $c=\cos h$, $y=x^p/(s B)$,
$q=(P(ix)+B)/B$, $Z=\cosh\phi(x)=1-e^{-ih}y-q$, $w=e^{-\phi(x)}$.
All expectations use $x$ with law $\lambda$. Denote $a_1$ by $a$ and $F(0)$ by $f$. As in \eqref{p1:Q}, subtracting the unweighted cut integral from \eqref{p1:der} gives
\begin{equation}\label{p1:qsmall}
 \frac{q'(x)}x=p\int\frac{F(ix)-F(it)}{x^2-t^2}\dd\lambda(t).
\end{equation}
Indeed in the divided difference of $F$ the term with $F(it)$ integrates against $2t^{p-1}/(\pi B)$ in principal value, giving the derivative of $cy$. The product has positive coefficients in $x^2$, so $q/x^2$ increases and $q\ge pf x^2/(2a^2)$. Also $q/F(ix)=O(1/x)$ at infinity by \eqref{p1:A}. Thus $yq$ is integrable for $2p<1$.

For $k=1,2$, rotate the integral of $x^{kp-1}M(x)$ to the positive imaginary axis. By \eqref{p1:A}, $M(it)=iA(t)$ is purely imaginary and the outer arc costs $O(R^{kp-1})$. It follows that
\begin{equation}\label{p1:rotation}
 \mathbb E\big[y^{k-1}\Rea(e^{-ikh}\sinh\phi)\big]=0.
\end{equation}
For $k=2$ this replaces the term $8\tan(\pi p)g^2\coth u$ in \eqref{p1:boundaryconstant}, inside the expectation, by $-8g\sinh u\cos v$. Hence
\[
 \frac{\pi H_p^*}{4s B}=\mathbb E J,\qquad
 J=-4y\Rea Z+\Rea(e^{-ih}(w^2-1)).
\]
To remove the square root, write $w^2-1=2(Z^2-1)-2Z\sinh\phi$. In the last product the part $1-e^{-ih}y$ of $Z$ disappears by \eqref{p1:rotation}. Substituting $\sinh\phi=Z-w$ gives
\begin{equation}\label{p1:simplequadratic}
 \mathbb E J=\mathbb E\big[2c(4c^2-1)y^2-8c^2y+
          2q\{(1+2c^2)y-c-\Rea(e^{-ih}w)\}\big].
\end{equation}

\smallskip\noindent
\emph{The moment bounds.}
The density of $y$ is $s/(h F(ix))$, decreasing from $1/(2m)$ with $m=hf/(2s)$. Any decreasing density on the positive half-line is a mixture of uniforms on $[0,t]$, by integrating its negative differential against $t$. Thus
\[
 \mathbb E y\ge m,\qquad
 R_2:=\frac{\mathbb E y^2}{\mathbb E y}\ge\frac43\mathbb E y,\qquad
 \frac{\mathbb E yq}{\mathbb E q}\ge\frac{2+p}{1+p}\mathbb E y.
\]
The first bound follows by filling $[0,2m]$ at the density cap. For the others, $\mathbb E y^b=\mathbb E t^b/(b+1)$ in the mixture. Apply positive covariance to $t,t^b$ at $b=1,2/p$, and at the latter exponent use that $q/y^{2/p}$ increases.

The Fourier gap in Theorem~\ref{p1:odd} improves the cap. The positive and negative parts of $\omega_p$ have mass $1/2$ each. The two atoms at $\pm a$ have total absolute mass
$1/(f\prod_{j>1}(1-a^2/a_j^2))\ge1/f$. Integrate $1-\cos t$ against both parts. The positive part has its atom $1/f$ at zero. Hence
\begin{equation}\label{p1:fcap}
             f\ge 3-\cos a .
\end{equation}
In particular $m\ge1$. Since $|w|\le1$, \eqref{p1:simplequadratic} implies, with $U=\mathbb E(yq)/\mathbb E y$,
\begin{equation}\label{p1:certificate}
 \frac{\mathbb E J}{\mathbb E y}
 \ge 2c(4c^2-1)R_2-8c^2+D U,\qquad
 D=2+4c^2-\frac{(1+c)(1+p)s}{(1+p/2)h}.
\end{equation}
We have $D\ge4c^2-1/6$. Indeed $(1+c)s/h\le 2-2h^2/3$ by the Taylor bounds for $\sin h$ and $\sin(2h)$. Use $(1+p)/(1+p/2)\le1+p/2$ and $p-\pi^2 p^2/6\le3/(2\pi^2)$.

\smallskip\noindent
\emph{The range $3/10\le p<1/2$.}
By \eqref{p1:rotation} with $k=2$,
\[
 \mathbb E[y(cy-1+q)\tanh u]=s\tan(2h)\mathbb E[y^2\coth u].
\]
On removing $\tanh u$ the possible loss is at most $\mathbb E[y(1-cy)_+]\le1/(12c^2)$ by the density cap. Thus
\[
 U\ge 1-1/(12c^2)+c\frac{3-4c^2}{2c^2-1}R_2 .
\]
Use $D\ge 7c^2/2$ in \eqref{p1:certificate} before substituting. The new coefficient of $R_2$ is positive, since after multiplication by $2(2c^2-1)/c$ it is $4c^4-3c^2+4$. Use $R_2\ge4/3$. After multiplication by $24(2c^2-1)$ the bound becomes
\[
       64c^5-216c^4-48c^3+94c^2+64c+7>0.
\]
Indeed substitution of $c=(9+7t)/(10+10t)$ and clearing denominators gives strictly positive coefficients, and $7/10<c<9/10$.

\smallskip\noindent
\emph{The range $0<p\le3/10$.}
Retaining the first contact in both bounds on $F$ gives
\[
 1+x^2/a^2\le F(ix)/f\le(1+x^2/a^2)e^{x^2/6}
\]
by $a_{j+1}\ge j\pi$. Use the lower bound on $q$ in \eqref{p1:qsmall}, then put $x=at$. Integration of $t^{2p-1}/(1+t^2)$ gives
\begin{equation}\label{p1:convexint}
 U\ge pf\frac{\sin(\pi p)}\pi\,J_0(p,a^2),\qquad
 J_0(p,b)=\int_0^\infty\frac{t^{2p+1}}{1+t^2}e^{-bt^2/6}\dd t .
\end{equation}
A tangent plane to this convex function at $(0,1/5)$ gives
\begin{equation}\label{p1:plane}
           J_0(p,b)\ge 19/10+p-23b/10 .
\end{equation}
In fact $J_*=J_0(0,1/5)=\tfrac12 e^{1/30}\int_{1/30}^\infty e^{-z}\dd z/z>1.45$ and $\partial_b J_0=-5/2+J_*/6$ there. For the first inequality use $\log30>3.4$, Euler's constant below $0.58$ and the first two terms $1/30-1/3600$ after the logarithm and constant in the exponential integral. In $\partial_p J_0$ the part below one is at least $-1/2$. On the intervals $[j,j+1]$, $1\le j\le9$, the lower sum is
\[
 \sum_{j=1}^9 \frac{j^2 e^{-(j+1)^2/30}}{1+j^2}
       (\log^2(j+1)-\log^2 j)>1.6 .
\]
This proves \eqref{p1:plane}.

On dividing \eqref{p1:certificate} by $4fc^2$ and using $R_2\ge4m/3$, it suffices by \eqref{p1:fcap} and \eqref{p1:convexint} to show
\begin{equation}\label{p1:finishsign}
 \frac{1-\cos a}{3-\cos a}
 +\frac{D}{4c^2}\frac{\sin(\pi p)}{\pi p}\,p^2 J_0(p,a^2)
 > 1-h\cot h+\frac h3\tan h .
\end{equation}
The right side is below $7p^2/4$. Its ratio to $p^2$ increases by the positive Taylor coefficients of $1-h\cot h$ and $h\tan h$, and at $p=3/10$ the ratio is below $1.73$. If $a\ge1$ the first term alone exceeds $0.18$. For $a\le1$ it is at least $0.18a^2$ by $1-\cos a\ge11a^2/24$. The coefficient of $p^2 J_0$ is at least $0.94(1-5p^2/3)$ by the bound for $D$ and $c^2>3/4$. With this lower coefficient, \eqref{p1:plane} costs at most $0.94(1-5p^2/3)p^2\cdot 2.3a^2<0.18a^2$. Finally $0.94(1-5p^2/3)(1.9+p)>7/4$ by concavity and the two endpoint values. This proves \eqref{p1:finishsign}.
\end{proof}

\subsection{From the jump to the error}\label{p1:sub12.4}
\begin{proof}[Proof of Theorem~\ref{p1:factorial}]\markpf{p1:factorial}
Use $z=w^2$, with the square root in the upper half-plane. The function $b(\sqrt z)$ is holomorphic on a small disc slit along the positive axis. Its boundary values are conjugate. Cauchy's formula around the slit gives, for a sufficiently large fixed $L_0$,
\begin{equation}\label{p1:dispersion}
 b(\sqrt z)=A_0(z)+\int_{L_0}^\infty\frac{\mu(L)}{1-zL^2}\dd L,
 \qquad
 \mu(L)=\frac{2}{\pi L}\Ima b(L^{-1}+i0).
\end{equation}
Here $A_0$ comes from the circle of radius $L_0^{-2}$, hence its coefficients are $O(L_0^{2j})$. The inner circle tends to zero for fixed $z\ne0$ by boundedness. The integral follows on substituting $t=L^{-2}$ on the two banks.

At $z=-X^{-2}$, Lemma~\ref{p1:deform} gives $B_n(p)$. Expand the fraction by finite geometric division. By uniqueness of the coefficients in \eqref{p1:exp},
\begin{equation}\label{p1:momentlarge}
 c_j=[z^j]A_0+\int_{L_0}^\infty L^{2j}\mu(L)\dd L .
\end{equation}
For fixed $p>0$ formula \eqref{p1:momentlarge} integrates $e^{-L}L^{2j-1} G_p(L)$. Thus each $L^a$ in Lemma~\ref{p1:jumplemma} gives $\Gamma(2j+a)$ up to a term of geometric growth. A factor $\log L$ differentiates this gamma factor. The same integral estimate applies to the absolute value of any truncated remainder, so the expansion passes to every order. In particular, for $k=2j$ and $0<p\le1$,
\begin{equation}\label{p1:twoorders}
 \frac{c_j}{\Gamma(k)}=H_p^*+
 \begin{cases}
 D_p I_p\,\Gamma(k+r)/\Gamma(k), &p\ne1/2,\\
 2D_p\big(\Gamma'(k)/\Gamma(k)+\log(2/\pi)\big),&p=1/2
 \end{cases}
 +O_p\left(\frac{(1+k^r)\log k}{k^2}\right).
\end{equation}
The logarithm in the bound is needed only at $p=1/2$. This proves \eqref{p1:growthK} by Lemma~\ref{p1:smallpos} and Stirling's formula.

For varying $p$ near $1/2$ the circle in \eqref{p1:dispersion} can be fixed by the uniform estimates following \eqref{p1:projected}. By \eqref{p1:transition}, the two terms to integrate together are $2D_p(L^r-1)/r$. The mean of $L^r$ for the gamma law of shape $k$ is $k^r(1+O(|r|/k))$ uniformly for $|r|\le1/4$, by integration of the logarithmic derivative of $\Gamma$. This proves \eqref{p1:crossscale}, including $r=0$.

For every fixed $p>0$ take $L_0$ large enough that $\mu>0$ throughout the integral. After multiplication by $(-1)^N X^{2N}$ the remainder in \eqref{p1:strictrest} is
\begin{equation}\label{p1:posremain}
           \int_{L_0}^\infty\frac{L^{2N}}{1+L^2/X^2}\mu(L)\dd L
               +O(L_0^{2N})\qquad (X\ge2L_0).
\end{equation}
Even the integral over $[2L_0,3L_0]$ dominates the error uniformly for large $N$. The same positivity at $N+1$ gives the strict upper bound at $N$. Under the probability measure proportional to $L^{2N}\mu(L)\dd L$, $L/(2N)\to1$ in mean square by the ratios in \eqref{p1:growthK}. Thus if $2N/X\to\tau\in(0,\infty)$, the fraction retained in \eqref{p1:posremain} tends to $1/(1+\tau^2)$. The same argument holds along the transition. Indeed $(L^r-1)/(r(1+L^r))=\tanh(r\log L/2)/r$ tends to infinity as $L\to\infty$ and $r\to0$. By \eqref{p1:transition} we can take a common $L_0$ near $p=1/2$ with $G_p(L)\ge1$ for $L\ge L_0$. Apply \eqref{p1:crossscale} also at $N+1,N+2$ to obtain the same concentration. Finally $\Gamma(2N)X^{-2N}\sim e^{-X}/\sqrt n$ for $2N=X+O(1)$ by Stirling's formula.
\end{proof}

\begin{figure}[H]\centering
\begin{tikzpicture}[x=1.066cm,y=1.00cm]
\begin{scope}
\draw[ax](-2.6,0)--(2.54,0)node[right]{$z$};
\draw[ax](0,0)--(0,3.66);
\foreach \j in {-2,-1,1,2}{\draw[coord](\j,0)--(\j,-.08)node[below]{$\j$};}
\foreach \j in {1,2,3}{\draw[coord](0,\j)--(-.08,\j)node[left]{$\j$};}
\draw[sea,dashed](-2.34,1)--(-.32,1);
\draw[sea,very thick,domain=-2.42:-.04,samples=70]plot(\x,{(exp(\x)-1)/\x});
\draw[ink,very thick,domain=.04:2.13,samples=70]plot(\x,{(exp(\x)-1)/\x});
\draw[ink,very thick](-.04,.98026)--(.04,1.02027);
\fill[rust](0,1)circle(2pt);
\node[ink] at (-1.30,2.61){$\displaystyle\frac{e^z-1}z$};
\node at (0,-.70){$z=(2p-1)\log(2j)$};
\end{scope}
\begin{scope}[shift={(6,0)}]
\begin{scope}[x=.061cm,y=9cm]
\draw[ax](0,0)--(87,0)node[right]{$2j$};
\draw[ax](0,0)--(0,.404);
\foreach \j in {20,40,60,80}{\draw[coord](\j,0)--(\j,-.008)node[below]{$\j$};}
\foreach \j/\lab in {.08/{1.90},.20/{2.02},.32/{2.14}}{\draw[coord](0,\j)--(-1,\j)node[left]{$\lab$};}
\draw[sea,dashed](0,.36950)--(83,.36950);
\node[sea,below left]at(83,.3695){$H_{1/4}^*$};
\draw[ink,very thick]plot coordinates{\powercurve};
\foreach \x/\y in \powerpoints {\draw[rust,fill=white,line width=.9pt](\x,\y)circle(1.9pt);}
\node[ink] at (46,.060){$p=1/4$};
\node at (43,-.078){$c_j/\Gamma(2j)$};
\end{scope}
\end{scope}
\end{tikzpicture}
\caption{The transition in \eqref{p1:crossscale} and the approach to a finite limit below it. At right the line gives the first two terms in \eqref{p1:twoorders}. Circles use the alternating equations at degrees $2n$, $36\le n\le186$, followed by interpolation in $-1/n^2$. The vertical scale starts at $1.82$.}
\label{p1:fig:cross}
\end{figure}

\begin{corollary}\label{p1:borel}
For $p>0$ put $X=2\pi n$. The series
\[
                  \mathcal B_p(t)=\sum_{j\ge0}(-1)^j c_j\,\frac{t^{2j}}{(2j)!}
\]
extends holomorphically to $|\Ima t|<1$, and for all sufficiently large $n$,
\[
                B_n(p)=X\int_0^\infty e^{-Xt}\mathcal B_p(t)\dd t .
\]
The Taylor radius is one. Write $T=\log(1/(1-y))$. As $y\uparrow1$,
\begin{equation}\label{p1:boreledge}
  2\mathcal B_p(iy)\sim
 \begin{cases}
 H_p^* T,&0<p<1/2,\\
 D_{1/2}T^2,&p=1/2,\\
 C_p\Gamma(2p-1)e^{(2p-1)T},&p>1/2.
 \end{cases}
\end{equation}
More generally if $(2p-1)T\to z\in\mathbb R$ then
\[
 \frac{\mathcal B_p(iy)}{T^2}\longrightarrow
 D_{1/2}\int_0^1\frac{e^{zs}-1}{z}\dd s
 = D_{1/2}\frac{e^z-1-z}{z^2},
\]
with value $D_{1/2}/2$ at zero. All derivatives extend continuously to the boundary away from $\pm i$.
\end{corollary}
\begin{proof}\markpf{p1:borel}
The circle term in \eqref{p1:momentlarge} gives an entire function bounded by $Ce^{L_0|t|}$. The integral gives $\int\cos(Lt)\mu(L)\dd L$ in the strip. Laplace integration gives \eqref{p1:dispersion}. At $iy$ the growing exponential in the cosine contributes
\[
       \frac12\int_{L_0}^\infty e^{-L e^{-T}}G_p(L)\frac{\dd L}L .
\]
For $r>0$ fixed, scale $L$ by $e^T$ to obtain the gamma integral. For $r\le0$ or bounded $rT$, put $L=e^{sT}$. The exponential tends to the indicator of $s<1$. In the varying case \eqref{p1:transition} gives $G_p(e^{sT})/T\to 2D_{1/2}(e^{zs}-1)/z$, dominated after multiplication by the exponential by $C(1+s)e^{C s}$ on $[0,1]$ and $C(1+s)e^{C s-e^{s-1}}$ beyond. This proves both limits, using \eqref{p1:jumpvalue} for fixed $r\le0$.

For any prescribed derivative order, subtract enough terms of Lemma~\ref{p1:jumplemma} for absolute convergence on the closed strip. Each subtracted term reduces to the Laplace transform of $L^a$ or $L^a\log L$ on $[L_0,\infty)$ at $1\pm it$. Repeated integration by parts gives continuity of each derivative up to the imaginary axis away from zero. This proves the boundary assertion. The radius follows from \eqref{p1:boreledge}.
\end{proof}

In particular the series $\sum_{j\ge0}K_j z^{2j}/(2j)!$, with $K_0=\beta$, has radius $2\pi$ and extends to $|\Rea z|<2\pi$.

For $p=1$, Theorem~\ref{p1:odd} and \eqref{p1:growthK} give a second form of the large-order law,
\[
            K_j\sim\frac{2}{\pi}\frac{W^{(2j+1)}(1+)}{(2\pi)^{2j}}.
\]
The coefficients of the error and the derivatives at the end of the Fourier gap therefore have the same leading growth after rescaling.

\subsection{Hankel determinants of the remainders}\label{p1:sub12.5}
The jump also controls determinants involving widely separated coefficients. For $0<x<L_0^{-2}$ define
\[
 U_N(x)=(-x)^{-N}\left(b(i\sqrt x)-\sum_{j<N}c_j(-x)^j\right),
 \qquad U_N(0)=c_N .
\]
By \eqref{p1:dispersion} these functions are smooth from the right at zero.

\begin{maintheorem}\label{p1:hankelpos}
Fix $p>0$. There are $\delta,x_0>0$ such that for all sufficiently large $N$ every minor of order $m\le e^{\delta N}$ of the Hankel matrix
\[
                  \big(U_{N+i+j}(x)\big)_{i,j\ge0}
\]
is strictly completely monotone on $[0,x_0]$. Thus its derivative of each order $k\ge0$ has strict sign $(-1)^k$. In particular all these minors of $(c_{N+i+j})_{i,j\ge0}$ are positive.
\end{maintheorem}

\begin{proof}\markpf{p1:hankelpos}
Put $M=L_0^2>1$, $x_0=1/(4M)$. Under $t=L^2$ the positive measure $\mu(L)\dd L$ in \eqref{p1:dispersion} becomes a measure $\sigma$ on $[M,\infty)$. We may take $M$ so large that its density is at least $e^{-2\sqrt t}$. The outer circle in Cauchy's formula gives a finite complex measure $\tau$ on $|t|=M$ by $t=1/z$ on the circle. Geometric division gives
\[
                  U_N(x)=\int\frac{t^N}{1+xt}\dd(\sigma+\tau)(t).
\]

Choose increasing row and column indices $i_a,j_a$, $1\le a\le m$. Expand both determinants and integrate term by term. The minor after $k$ differentiations and multiplication by $(-1)^k m!/k!$ is the integral against $(\sigma+\tau)^{\otimes m}$ of
\begin{equation}\label{p1:vandermonde}
 \prod_{a<b}(t_a-t_b)^2\, S_i(t)S_j(t)\,
 h_k\left(\frac{t_1}{1+xt_1},\ldots,\frac{t_m}{1+xt_m}\right)
 \prod_{a=1}^m\frac{t_a^N}{1+xt_a}.
\end{equation}
Indeed the alternant $\det(t_b^{i_a})$ divided by $\prod_{a<b}(t_b-t_a)$ is the Schur polynomial $S_i$ for the partition $(i_m-m+1,\ldots,i_1)$, and $h_k$ is the complete homogeneous symmetric polynomial. All three polynomials have nonnegative coefficients by their tableau formulas. The term using only $\sigma$ is positive.

We compare an integral in one circle variable $z$ with one in a real variable $t\ge4M$, holding all other variables $y$ fixed. Take absolute values in the Vandermonde factors and replace each polynomial argument by its modulus for an upper bound. On the circle, $|z|=M$ and $|z/(1+xz)|\le 4M/3$. Both are bounded by their real counterparts even at $t=4M$. For each other circle variable $y$, $|t-y|\ge3M\ge|z-y|$. For the real variables put $P(t)=\prod_y(t-y)$, using the variables integrated against $\sigma$ or already moved to the ray. Then $|P(z)|\le |P(-M)|$. The estimate needed for this factor is
\begin{equation}\label{p1:ray}
 \int_{4M}^\infty |P(t)|^2\,\frac{\dd\sigma(t)}{1+xt}
             \ \ge\ C^{-1}(m+1)^{-C}|P(-M)|^2 .
\end{equation}

To prove it let $R=m+4\sqrt M$ and map the unit circle onto $[4M,R^2]$ by
\[
 t(\zeta)=4M+\frac{R^2-4M}{4}(2-\zeta-\zeta^{-1}).
\]
There is $0<r<1$ with $t(r)=-M$ and $1-r\asymp_M1/R$. Take the image $\nu$ of Poisson measure at $r$. The submean inequality for the logarithm of $|\zeta^{\deg P}P(t(\zeta))|$ gives
\[
             \int\log |P|\,\dd\nu\ \ge\
            \log |P(-M)|+(\deg P)\log r\ \ge\ \log |P(-M)|-C .
\]
On $0<\theta<\pi$ the folded Poisson density is at most $CR/(1+R^2\theta^2)$ and $\sqrt{t(e^{i\theta})}\le C(1+R\theta)$. Hence $\int\sqrt t\,\dd\nu\le C\log R$. Also $\int\log^+(\dd\nu/\dd t)\dd\nu\le C\log R$, since the Jacobian is $(R^2-4M)\sin\theta/2$ and the density in $\theta$ is bounded by $CR$. For the last estimate split at distance $1/R$ from either endpoint. Jensen's inequality applied to the integral in \eqref{p1:ray} with respect to $\nu$ now proves \eqref{p1:ray}, using the density bound for $\sigma$.

Thus moving one circle integration to $[4M,\infty)$ bounds its contribution by $C(m+1)^C4^{-N}$ times the new integral. The factor $4^{-N}$ comes from $|z|^N/t^N$. This comparison works on the positive majorant throughout, which equals \eqref{p1:vandermonde} once all variables are real on the ray. Relative to the pure $\sigma$ term, the sum of the remaining terms is bounded in modulus by
\[
             (1+C(m+1)^C4^{-N})^m-1.
\]
For $\delta$ sufficiently small this tends to zero uniformly in the range stated, independently of the indices and of $k$.
\end{proof}

\subsection{How the coefficients approach their limit}\label{p1:sub12.6}
At $p=1$ the integrand in $I_p$ is constant. The first correction then comes from the ends of the period. The sign of this correction is sensitive to the shape of the conformal map in Figure~\ref{p1:fig:map}.

\begin{maintheorem}\label{p1:increasing}
Put
\[
       d=\beta\int_0^\infty\frac{\sin v(x)\cos v(x)}{F(ix)}\dd x,
 \qquad A_j=\frac{\pi^2\beta}{16}\frac{(2\pi)^{2j}K_j}{(2j)!}.
\]
Then $d>0$ and
\[
       A_j=1-\frac{d}{2j}+O(j^{-2}),\qquad
       A_{j+1}-A_j\sim\frac{d}{2j^2}.
\]
In particular the normalized coefficients eventually increase strictly to their limit. On the Borel side the function
\[
      \mathcal B_1(t)-\frac{16}{\pi^2\beta}
        \left(\frac1{1+t^2}+\frac d2\log(1+t^2)\right)
\]
extends continuously to $|\Ima t|\le1$, with the logarithm real at zero.
\end{maintheorem}

\begin{proof}\markpf{p1:increasing}
For $p=1$, $V_p=2\sin(2\rho)=-4\sin v\cos v$. Hence \eqref{p1:boundaryconstant} gives $H_1^*=-16d/(\pi^2 B)$. By \eqref{p1:jumpvalue} and \eqref{p1:dispersion},
\begin{equation}\label{p1:endpointjump}
      \mu(L)=\frac{16}{\pi^2 B}e^{-L}\left(1-\frac{d}{L}+O(L^{-2})\right).
\end{equation}

In the cosine integral of Corollary~\ref{p1:borel}, $e^{-L}$ gives $1/(1+t^2)$ up to an entire function. For the second term use
\[
 \int_0^\infty e^{-L}\frac{\cos(Lt)-1}{L}\dd L=-\tfrac12\log(1+t^2),
\]
by differentiation. The remaining integral converges locally uniformly on the closed strip since $L^{-2}$ is integrable at infinity.

Integration in \eqref{p1:momentlarge} gives the expansion of $A_j$. To difference its error, let $V$ have the gamma law of shape $2j+1$ and rate one. Passing from $j$ to $j+1$ multiplies the density by $V^2/((2j+1)(2j+2))$. The difference of this factor from one has $L^2$ norm $O(j^{-1/2})$, whereas $V^{-2}$ has $L^2$ norm $O(j^{-2})$. Thus the differenced error is $O(j^{-5/2})$ by Cauchy--Schwarz, with exponentially smaller errors from bounded intervals and the circle. This gives the asserted equivalent once $d>0$.

\smallskip\noindent
\emph{The sign.}
The enclosure starts from $0.278<\beta<0.286$ from \cite[(1.11)]{vc}. Put $D_+(y)=F(iy)/F(0)$ and $Q(y)=P(iy)+\beta$ as in \eqref{p1:Q}. We show that
\[
      \int_0^\infty \frac{\sin v(y)\cos v(y)}{D_+(y)}\dd y>1/100 .
\]
Figure~\ref{p1:fig:signed} shows the cancellation. The sign changes once, so it matters how we enclose the first few contacts. From $\theta(a_j)=j\pi$ and \eqref{p1:Lzero}, the decreasing function
\begin{equation}\label{p1:contactbox}
     a\longmapsto\frac{(j-1)\pi}a
             +\frac2\pi\int_0^\infty\frac{\rho(y)}{a^2+y^2}\dd y
\end{equation}
takes the value one at $a_j$. Conversely the contacts bound $Q$ by \eqref{p1:Q}, hence $\rho$ by
\[
      \cos\rho(y)=\frac{\sqrt{Q(y)^2+y^2}-\sqrt{(Q(y)-2\beta)^2+y^2}}{2\beta}.
\]
This expression is increasing in $Q$ and decreasing in $\beta$, being the average of $s/\sqrt{s^2+y^2}$ from $Q-2\beta$ to $Q$.

For the enclosure take $J=32$ contacts and $0\le y\le8$. With $D_i(y)=\prod_{h\le i}(1+y^2/a_h^2)$, telescope the product in \eqref{p1:Q} to get
\[
 \frac{Q'(y)}y=\sum_{i\ge1}\frac{D_{i-1}(y)}{a_i^2}I_i,\qquad
 I_i=\frac2\pi\int_0^\infty\frac{\dd t}{D_i(t)}
     =\sum_{h\le i}\frac{a_h}{\prod_{\ell\le i,\ \ell\ne h}(1-a_h^2/a_\ell^2)}.
\]
The last equality is partial fractions. Each partial sum decreases in every contact it contains. Indeed in the finite version of \eqref{p1:Q}, the derivative of a factor $(a^2+y^2)/(a^2+t^2)$ with respect to $a^2$ has sign $t^2-y^2$. Evaluate at the upper and lower endpoints, then integrate the polynomials for $Q'$. For the upper bound add $a_1 cD_J(y)$ to the bound for $Q'/y$, with $c=1/(9(J-1)-64)$ and all of the first $J$ contacts set to their lower endpoints before bounding the tail. Indeed $I_i\le a_1$ and $\sum_{i>J}a_i^{-2}\le1/(9(J-1))$. This also gives $D_J\le D_+\le D_J(1+cy^2)$.

Start with \eqref{p1:bracket} in the limit and $a_1\ge4\beta$. Round contact intervals outwards to multiples of $10^{-5}$. On the mesh $y=h/256$ enclose $\rho$ between consecutive multiples of $1/2048$ by comparing cosines, retaining both adjacent cells at an ambiguous boundary. Use monotonicity of $\rho$ for upper and lower rectangles in \eqref{p1:contactbox}, then bisect to update the contacts. Beyond eight the integral in \eqref{p1:contactbox} before the factor $2/\pi$ is below $1/1000$. Indeed $u\ge y$ by \eqref{p1:hilb} and monotonicity of $\rho$, and $Q>\beta$ there, so $\rho\le20ye^{-y}$. For the signed integral take the minimum of $-\sin(2\rho)/2$ on the enclosed angle grid and subtract $1/2048$. Divide a positive lower bound by the upper endpoint of $D_+$ on the cell, a negative one by the lower endpoint. Subtract $0.0031$ for the tail by \eqref{p1:D}. The resulting bounds, rounded down, are
\begin{center}\small
\begin{tabular}{@{}cccc@{}}
\toprule
Updates & $10^5 a_1$ & $10^5 a_2$ & Lower bound for the integral\\\midrule
1 & $[117587,137776]$ & $[371032,396622]$ & $-0.035$\\
2 & $[119408,123512]$ & $[373289,377817]$ & $0.006$\\
3 & $[119686,121509]$ & $[373604,375466]$ & $0.012$\\
\bottomrule
\end{tabular}
\end{center}
The accompanying \texttt{endpoint.py} uses rational arithmetic, integer square roots and Taylor polynomials through degree at least 60 on $[0,2\pi]$. It bounds each trigonometric value to within $10^{-21}$. This proves the sign.
\end{proof}

\begin{figure}[H]
\centering
\begin{tikzpicture}
\begin{scope}[x=1.47cm,y=5.3cm]
\begin{scope}\clip(0,0)rectangle(4,.55);
\fill[sea!22] (0,0)--plot coordinates{\signedprofile}--(4,0)--cycle;
\draw[sea,very thick]plot coordinates{\signedprofile};\end{scope}
\begin{scope}\clip(0,-.18)rectangle(4,0);
\fill[rust!22] (0,0)--plot coordinates{\signedprofile}--(4,0)--cycle;
\draw[rust,very thick]plot coordinates{\signedprofile};\end{scope}
\draw[ax](-.03,0)--(4.22,0)node[right]{$y$};
\draw[coord](0,-.18)--(0,.55);
\foreach \i in {1,2,3,4}{\draw[coord](\i,0)--(\i,-.014);\node[below]at(\i,-.17){$\i$};}
\foreach \j in {0.5,0.25,0,-0.15}{\node[left]at(0,\j){$\j$};}
\node[sea] at (1.02,.32){$+$};
\node[rust] at (1.63,-.055){$-$};
\node at (2.55,.425){$\displaystyle f(y)=\frac{\sin v(y)\cos v(y)}{D_+(y)}$};
\end{scope}
\begin{scope}[shift={(8.08cm,-.82cm)},x=.70cm,y=15.0cm]
\fill[sea!20] (0,0)--plot coordinates{\signedlower}--plot coordinates{\signedback}--cycle;
\draw[ink,very thick] plot coordinates{\signedlower};
\draw[sea,thick,dashed] plot coordinates{\signedupper};
\draw[ax](-.03,0)--(8.45,0)node[right]{$y$};
\draw[coord](0,0)--(0,.245);
\foreach \i in {2,4,6,8}{\draw[coord](\i,0)--(\i,-.004);\node[below]at(\i,-.005){$\i$};}
\foreach \j in {0,0.1,0.2}{\node[left]at(0,\j){$\j$};}
\node at (5.46,.196){$\displaystyle \int_0^y f(t)\dd t$};
\draw[ink,<-] (7.94,.01513)--(7.2,.112) node[above left]{$>0.015$};
\end{scope}
\end{tikzpicture}
\caption{The positive part lies close to the origin. At right the two cumulative bounds enclose the integral, with the lower bound solid. At eight it exceeds $0.015$ and the remaining loss is below $0.0031$. The plots sample the third enclosure.}
\label{p1:fig:signed}
\end{figure}

\subsection{Differences and minors after normalization}\label{p1:sub12.7}
The two normalizations below put a finite limit at the small powers and at the absolute value. Write $\Delta f_j=f_{j+1}-f_j$, and $(a)_k=a(a+1)\cdots(a+k-1)$, with $(a)_0=1$.

\begin{maintheorem}\label{p1:laguerre}
Set $R_j=c_j/\Gamma(2j)$ if $0<p<1$, and $R_j=A_j$ of Theorem~\ref{p1:increasing} if $p=1$. For every fixed $k\ge0$ and $m\ge1$, all order-$m$ minors of
\[
             \big((-1)^k\Delta^{k+1}R_{N+i+j}\big)_{i,j\ge0}
\]
are positive for sufficiently large $N$. All order-$m$ minors of $(R_{N+i+j})_{i,j\ge0}$ then have strict sign $(-1)^{m-1}$, increasing the threshold if necessary.

More generally take any $p>0$, $\eta\in\mathbb R$, $a=\eta-\max(2p-1,0)$. If $a\notin\{0,-1,-2,\ldots\}$, the eventual sign of every order-$m$ minor formed from $c_j/\Gamma(2j+\eta)$ is the sign of $\prod_{i=0}^{m-1}(a)_i$.
\end{maintheorem}

\begin{proof}\markpf{p1:laguerre}
The change to differences separates nearly proportional columns. By \eqref{p1:twoorders}, for $0<p<1$,
\[
  \Delta R_j\sim C j^{-\alpha},\qquad
  \alpha=2-2p,\qquad
  C=\begin{cases}2^r r D_p I_p,&r\ne0,\\ 2D_p,&r=0.\end{cases}
\]
Here $r=2p-1$ and $C>0$ on both sides of zero. For $p=1$ the corresponding pair is $\alpha=2$, $C=d/2$. In each case
\begin{equation}\label{p1:increment}
        (-1)^k\Delta^{k+1}R_j\sim C(\alpha)_k j^{-\alpha-k}.
\end{equation}
Indeed Lemma~\ref{p1:jumplemma} and \eqref{p1:momentlarge} give expansions through arbitrarily many further powers. Expand beyond the desired difference order, then difference the finite sum. The leading term at $r=0$ comes from $\log j$.

For a sequence $v_j$ with $\Delta^l v_j\sim (-1)^l(a)_l v_j j^{-l}$ at every fixed order and $v_j>0$ eventually, triangular differences of the rows and columns give
\begin{equation}\label{p1:lagdet}
 \det(v_{N+i+j})_{0\le i,j<m}
 \sim v_N^m N^{-m(m-1)}\prod_{i=0}^{m-1}i!\,(a)_i .
\end{equation}
In fact after extracting the powers of $N$ and the signs, the limiting determinant has entries $(a)_{i+j}$. Extract $(a)_i$ from row $i$ and take the Vandermonde determinant of the monic polynomials $(a+i)_j$ in $i$. This is the moment determinant of the gamma distribution for $a>0$. Equation \eqref{p1:increment} gives $a=\alpha+k$ for the first matrix. The general assertion follows from the expansion in powers and logarithms with leading term proportional to $j^{-a}$, times $\log j$ at $p=1/2$.

For $R_j$ itself with $1/2<p<1$ the general formula gives $-1<a<0$. In the other cases, after taking the differences the term from the top left entry dominates. Its cofactor is a Hankel determinant for $\Delta^2 R_j$ by undoing the differences within the cofactor. Applying \eqref{p1:lagdet} to $-\Delta^2 R_j$ by \eqref{p1:increment} gives the cofactor sign $(-1)^{m-1}$. Every permutation missing the top left entry costs an extra factor $O(N^{1-\alpha}/R_N)=o(1)$ relative to this term, including $R_N\asymp\log N$ at $p=1/2$.

Finally, fixed strict signs by size on contiguous minors through order $m$ extend to arbitrary minors of those sizes. Fix consecutive rows and proceed by induction on their number. Divide the columns by their first entries, taken positive by a common sign change if needed. Subtract successive columns and delete the first row. Contiguous minors of the top rows of this difference matrix have the prescribed signs of the corresponding minors one size larger, by adjoining the row of ones. Induction gives the signs for arbitrary columns of the top rows. Differences over any disjoint successive gaps are sums of consecutive differences, so multilinearity gives the original signs. Apply the same argument to the transpose with any selected columns fixed. This uses only finitely many contiguous sizes, independently of the gaps.
\end{proof}

\subsection{The first coefficients by integration}\label{p1:sub12.8}
Subtracting the preceding terms from a finite-degree error loses precision rapidly with $j$. We integrate on the positive half-line. The change of variable that fixes the jump in \eqref{p1:XY} also fixes the poles needed in the calculation.

\begin{theorem}\label{p1:firsteleven}
For $p=1$ we have $K_j>0$ for $1\le j\le11$. With the normalization in Theorem~\ref{p1:increasing}, $0<A_1<\cdots<A_{10}<1$.
\end{theorem}
\begin{proof}\markpf{p1:firsteleven}
Put $\kappa=(B(s)/\beta)^2$. In this proof a tilde on a function of $w$ denotes evaluation at $\kappa w$. All identities in $s$ are coefficientwise. Write
\[
 \widetilde T=\int\frac{w}{w-v}\dd\nu(v),\qquad
 1-1/\widetilde T=\mathcal C[\eta],\qquad U=\partial_s\log\widetilde{\mathcal F}.
\]
At zero the two measures are $\lambda,\sigma$. The first representation follows by integrating the jump of $\widetilde T/w$ around its cut. The small circle contributes zero by the bounds after \eqref{p1:flow}. In the jump of $\widetilde X$ the factor $\sqrt\kappa/B(s)$ is constant. Thus $\dd\nu=\mathcal F\,\dd\lambda/\widetilde{\mathcal F}$. By \eqref{p1:flow} and \eqref{p1:splitflow}, writing $H=\widetilde{H^*}$, we obtain
\begin{equation}\label{p1:fixedflow}
\begin{aligned}
 U(w)&=H(w)-\int H[w,v]\dd\eta(v),\qquad \partial_s\nu=-U\nu,\\
 \partial_s\widetilde{\mathcal L}&=2w\partial_w U,\qquad
 \partial_s\int v\dd\nu=-\int H\dd\eta .
\end{aligned}
\end{equation}
The last identity follows at infinity. Now $H=\widetilde{\mathcal L}\widetilde{P^*}+2w\partial_w\widetilde{P^*}$. Since $\mathcal L=\sum 2zw/(1+zw)$, $z=a_i^{-2}$, every step uses only polynomials and sums of
\[
                    g_{ab}(w,z)=\frac{w^a}{(1+zw)^b}
\]
with a factor $z$ in each weight. Indeed divided differences telescope over the factors $w$, $w/(1+zw)$ and $1/(1+zw)$. Also $w\partial_w g_{ab}=(a-b)g_{ab}+bg_{a,b+1}$. These operations preserve absolute summability at each order by $\sum z<\infty$ and the moment bounds. 

To compute the integrals against $\eta$, put $l_a(z)=\int g_{a1}\dd\nu$ and $m_a(z)=\int g_{a1}\dd\eta$. The identity $\widetilde T-1=\widetilde T\mathcal C[\eta]$ gives
\begin{equation}\label{p1:quotient}
          l_0(z)m_a(z)=l_{a+1}(z)-\sum_{i<a}m_i(0)l_{a-i}(z)
\end{equation}
by subtracting the first $a$ moments at $w=-1/z$. Differentiate in $-z$ for higher denominators, using $g_{ab}=g_{a,b-1}-zg_{a+1,b}$ when $a<b-1$. Thus the only quadrature uses $\lambda$ and the initial phase moments. At order $i$ of $s$ the moments of $\nu$ give the Laurent coefficients of $T_s$ after multiplication by the corresponding powers of $\kappa$. Use \eqref{p1:S}, \eqref{p1:flow} and $D_s=P_s^*/\mathcal A_s-\gamma_s S_s$ to obtain $[s^i]\gamma_s$ from the constant term, then $[s^{i+1}]h_j$ from $w^{-j-1}$. This determines the next coefficient of $B(s)$ and completes the recursion.

\smallskip\noindent
\emph{The initial data.}
We describe the interval calculation in \texttt{coefficients.cpp}. It uses the contact equation \eqref{p1:contactbox} and the product formula for $Q'$ in Theorem~\ref{p1:increasing}. We also update $2\beta=a_1+Q(ia_1)$. This expression increases with the contacts. Indeed it integrates $-R'$ up to the first contact, and on the common interval each ratio $(a_i^2-x^2)/(a_i^2+y^2)$ in \eqref{p1:der} increases with $a_i$. To bound the tail of the contact list use
\[
 0\le 2m+(j\pi)^2-a_{j+1}^2
    \le (2h_1(0)+36)/(j\pi)^2.
\]
This follows from $a_{j+1}=j\pi+L_0(a_{j+1})$, $m<6$ and $m-h_1(0)/a^2\le aL_0(a)\le m$.

We sum the omitted contacts together. Write $D_+(y)=D_J(y)P(y^2)$, where $P(v)=\prod_{i>J}(1+z_i v)=\sum e_k v^k$ and $J=384$. In the formula for $Q'/y$ the part beyond $J$, divided by $D_J(y)$, is
\begin{equation}\label{p1:tailidentity}
 \frac2\pi\int_0^\infty\frac{P(y^2)-P(t^2)}{y^2-t^2}
             \frac{\dd t}{D_+(t)}
       =\sum_{n\ge1} y^{2n-2}\sum_{r\ge0}e_{n+r}F_r,\qquad
 F_r=\frac2\pi\int_0^\infty\frac{t^{2r}\dd t}{D_+(t)}.
\end{equation}
This follows by telescoping the product, then using nonnegativity. Let $M_r$ be the same moment with denominator $D_J$. Since $e_{n+7+j}\le e_{n+7}e_j$, terms $r\ge7$ in the inner sum cost at most $e_{n+7}M_7$. The reciprocal product at $t^2$ has Taylor coefficients $(-1)^i h_i$, where $h_i$ are the complete homogeneous symmetric functions of the omitted $z_i$. Its derivatives alternate in sign and decrease in modulus, so
\[
           \left|F_r-\sum_{i=0}^{6-r}(-1)^i h_i M_{r+i}\right|
                      \le h_{7-r}M_7,\qquad 0\le r\le6 .
\]
Partial fractions give the $M_i$. We retain $n\le46$ and use $e_n\le e_1^n/n!$ for the rest. The same bounds apply after setting the first $J$ contacts at either end of their brackets.

In \eqref{p1:contactbox} and $h_j(0)=(2/\pi)\int_0^\infty y^{2j}\rho(y)\dd y$ put $y=t^2$. Integrate the two bounding curves on $0\le t\le11$ by four-point Gauss quadrature. The substitution removes the square root at zero. Interval Taylor coefficients through degree eight bound the error on a panel of half-width $h$ by $4h^9$ times the bound on the eighth coefficient, by positivity and exactness through degree seven. The remaining tail uses $\rho(y)\le20ye^{-y}$.

\smallskip\noindent
\emph{Quadrature for the recursion.}
After the first $102$ poles use
\[
 \frac{zw}{1+zw}=\sum_{j=1}^4(-1)^{j-1}(zw)^j+\frac{(zw)^5}{1+zw}.
\]
Sum the polynomial coefficients first. For the last term retain the interval of possible $z$ and the sum of the fifth powers. This works because the operations in \eqref{p1:fixedflow} on one pole are linear in its weight once the common moments and $P^*$ are fixed.

Write $\dd\nu=(\sum f_i(y)s^i)\dd\lambda$, $v=y^2$. Use the even trapezoidal sum of mesh $1/146$ for $f_i g_{ab}/D_+$, with half weight at zero. On $|\Ima y|\le1$, $x=|\Rea y|$,
\[
 |1+zy^2|\ge(1-z)(1+zx^2),\qquad |D_+(y)|^{-1}\le10(1+x)e^{-x}
\]
by \eqref{p1:D}, $z_1<3/4$ and $\sum_{i>1}z_i\le1/6$. For $i\le8$ the code checks at most $20800$ terms in $[s^i]U$, coefficients of modulus below $10^{4(i+1)}$, $a\le i+6$, $b\le i+2$. Thus $|[s^i]U|\le10^{10(i+1)}(1+x)^{2i+12}$, and \eqref{p1:fixedflow} gives $|f_i|\le10^{10i}(1+x)^{12i}$ through $i=9$. With $a\le16-i$, $b\le10$, the absolute integral on either boundary line is below $10^{315}$ even after normalization, by integrating $(1+x)^{123}e^{-x}$. Shift the Fourier integral to these lines and sum the nonzero frequencies. The error is below $2\cdot10^{315}/(e^{292\pi}-1)<10^{-45}$.

Beyond $y=156$ divide $f_i$ and $[s^i]U$ by $(y/156)^{12i}$ and $(y/156)^{12i+12}$, respectively. Each scaled monomial is bounded by its value at $156$. The omitted weight including the mesh factor is at most the integral of $3ye^{-y}(y/156)^{122}$ from $156$ to infinity, below $6\cdot10^{-63}$. The file \texttt{CERTIFICATE.md} gives the power sums, the rounding bounds and the reproduction command. The resulting bounds for $K_j$ are
\begin{center}\small
\begin{tabular}{@{}crr@{\qquad}crr@{}}
\toprule
$j$&Lower bound&Upper bound&$j$&Lower bound&Upper bound\\\midrule
1&0.04396752888037&0.04396752888038&7&2.9259150&2.9259160\\
2&0.02640716877563&0.02640716877565&8&18.49407&18.49421\\
3&0.03125342646879&0.03125342646897&9&146.929&146.957\\
4&0.058890016569&0.058890016574&10&1434.12&1441.94\\
5&0.16010699708&0.16010699725&11&15484&18569\\
6&0.595435310&0.595435321&&&\\
\bottomrule
\end{tabular}
\end{center}
These intervals give the claimed inequalities by multiplication by $(2\pi)^{2j}/(2j)!$ and comparison with $16/(\pi^2\beta)$.
\end{proof}

\section{The exponentially small gap in the Hankel bound}\label{p1:sec13}
\subsection*{The limiting operator}
The phase in Theorem~\ref{p1:map} gives the half-line analogue of \eqref{p1:twohalves}. For a density $g$ on $(0,\infty)$ let $\mathcal H_g$ have kernel $\int_0^\infty e^{-y(s+t)}g(y)\dd y$ on $L^2(0,\infty)$.

\begin{corollary}\label{p1:halfline}
For every $p>0$, put $g(y)=2y^p e^{-y}/\pi$ and
\[
 m_+(y)=\frac B\pi e^{u(y)-y}\sin v(y),\qquad
 m_-(y)=\frac B\pi e^{y-u(y)}\sin v(y).
\]
Then $m_+=g+e^{-2y}m_-$ and
\begin{equation}\label{p1:contspec}
 \operatorname{spec}_+\mathcal H_{m_+}=\{B\}\sqcup\operatorname{spec}_+\mathcal H_{m_-},
 \qquad \|\mathcal K_p\|<\frac{\pi B}{\Gamma(p)}<1.
\end{equation}
\end{corollary}
\begin{proof}\markpf{p1:halfline}
The density identity is \eqref{p1:boundary}. Both traces $\int m_\pm(y)\dd y/(2y)$ are finite by \eqref{p1:near} and \eqref{p1:Lzero}. On the right half-plane set $q(z)=B\exp(i\theta(z)-iz)$ and extend to the left by $q(z)=\overline{q(-\bar z)}$. Integrating around the two cuts on the imaginary axis gives
\[
 q(z)=-B+\int_0^\infty\left(\frac{m_+(y)}{y-iz}-\frac{m_-(y)}{y+iz}\right)\dd y .
\]
Indeed $q+B=O(1/z)$ at infinity by \eqref{p1:Lzero}, $q$ is bounded at zero and the imaginary parts on the right banks at $\mp iy$ are $\pi m_\pm(y)$. In the Fourier convention $\widehat f(x)=\int e^{ixt}f(t)\dd t$, the map $\widehat f(x)\mapsto q(x)\widehat f(-x)$ therefore has diagonal blocks $\mathcal H_{m_+},-\mathcal H_{m_-}$ on the two half-lines, identifying the negative half by reflection. The constant term exchanges the halves. The square is $B^2 I$, and evaluation at zero gives trace difference $B$. Writing the off-diagonal block as $V$ and the two positive operators as $A,D_*$ gives $AV=VD_*$, $VV^*=B^2I-A^2$ and $V^*V=B^2I-D_*^2$. Thus the eigenspaces below $B$ pair via $V$, and the trace difference counts the unpaired eigenvalue. This proves \eqref{p1:contspec}, since the two norms are at most $B$ and the top eigenvalue is simple. Finally $\mathcal H_g=\Gamma(p)\mathcal K_p/\pi$. Testing $\mathcal H_{m_+}$ on the positive top eigenfunction of $\mathcal H_g$ gives the strict lower bound, and
\[
 \frac{\Gamma(p)}\pi-B=\int_0^\infty (1-e^{-2y})m_-(y)\frac{\dd y}{2y}>0
\]
gives the upper bound.
\end{proof}

\subsection*{The exponentially small difference}
Theorem~\ref{p1:return} sharpens \eqref{p1:opbound} to
\begin{equation}\label{p1:mainexp}
        \frac{\pi B(p)}{\Gamma(p)}-\|\mathcal K_p\|\sim\frac3{16}\,3^{-p}.
\end{equation}
The same constant works at finite degree, even at $2n=p$. There are further terms on the scales $5^{-p}$ and $7^{-p}$ in the limit problem. At $9^{-p}$ two contributions coincide. To distinguish them we keep the integrals at the preceding scales unexpanded.

Use the beta probability $\mu$ from the proof of Theorem~\ref{p1:joint}. For $p\le2n$ set
\[
 a=\frac{p}{2n},\qquad r_*=\frac{1-a}{1+a},\qquad
 x=\frac{t-r_*}{1-r_*t},\qquad \xi=\frac{1-x}{1+x},\qquad
 w=-\frac{\log t}a=\frac2a\operatorname{arctanh}(a\xi).
\]
Here $r_*$ is the mode, whereas $r$ in Section~10 is the mean. Normalize by the trace and put
\begin{equation}\label{p1:scaledtail}
 \mathcal E=\frac{B_n(p)}{cD(\mu)},\qquad
 \frac{\dd\lambda(x)}{1-x^2}=\frac{\dd\mu(t)}{D(\mu)(1-t^2)},\qquad
 W=e^{-pw},\qquad D_k=\int\frac{W^k}{1-x^2}\dd\lambda(x).
\end{equation}
From here on $\lambda$ denotes this measure on $[-r_*,1]$. At $a=0$ put $\mathcal E=\pi B(p)/\Gamma(p)$, $w=2\xi$ and take $\dd\lambda/(1-x^2)$ to be the law of $x=(p-y)/(p+y)$ for $y$ of density $y^{p-1}e^{-y}/\Gamma(p)$. Thus $D_k=(2k+1)^{-p}$ there.

For a measure $\nu$ in the $x$ coordinate write $l_\nu=\|H_\nu\|$, and let $v_\nu$ be the top eigenvector with first entry one. Write $f_\nu(x)=\sum_{j\ge0}(v_\nu)_j x^j$. Where $\nu$ has a positive H\"older density $\nu'$ define
\begin{equation}\label{p1:ratioG}
 F_\nu(x)=l_\nu f_\nu(x),\qquad
 P_\nu(x)=\pv\int\frac{f_\nu(y)}{x-y}\dd\nu(y),\qquad
 G_\nu(x)=\frac{F_\nu(x)^2}{P_\nu(x)^2+\pi^2 f_\nu(x)^2\nu'(x)^2}.
\end{equation}
The weight of the returning negative coefficients in \eqref{p1:fold} will be $W G_\nu$.

\begin{maintheorem}\label{p1:return}
As $p\to\infty$, uniformly for $0\le a\le1$ in \eqref{p1:scaledtail} and its limit,
\begin{align}
 \mathcal E-l_\lambda&=\sum_{k=1}^{7} J_k+
                   \left(\frac9{128}+o(1)\right)D_1^2,\label{p1:collision}\\
 J_k&=\int_{10^{-3}\le w\le4}
       \frac{f_\lambda(x)^2}{\|v_\lambda\|^2}
       \big(WG_\lambda(x)\big)^k\dd\lambda(x)
       \sim (1-x_k^2)x_k^{2k}D_k,\qquad x_k=\frac{k}{k+1} .\label{p1:returnterms}
\end{align}
In particular $B_n(p)/c-\Lambda(\mu)\sim 3D(t^{2n}\mu)/16$. At $a=0$ we have $l_\lambda=\|\mathcal K_p\|$, \eqref{p1:mainexp} holds and
\begin{equation}\label{p1:ninth}
 9^p\left(\frac{\pi B(p)}{\Gamma(p)}-\|\mathcal K_p\|-J_1-J_2-J_3\right)
       \ \longrightarrow\ \frac9{25}\left(\frac45\right)^8+\frac9{128}.
\end{equation}
For any fixed $A\ge4$ the iteration \eqref{p1:iterate} below gives $\mathcal E$ with absolute error $O_A(e^{-Ap})$ in a bounded number of steps depending only on $A$.
\end{maintheorem}

\begin{proof}\markpf{p1:return}
We first identify the density in \eqref{p1:fold}. With $m$ there of positive H\"older density on an open interval, the Cauchy transform of $\sigma$ is $1-1/h(1/z)$. Taking its boundary imaginary part gives
\[
 \frac{t\dd b}{\dd m}(t)
  =\frac{l^2 h(t)^2}{\big|\int h(u)\dd m(u)/(t-u+i0)\big|^2}.
\]
Indeed $h(1/z)=(z/l)\int h(u)\dd m(u)/(z-u)$, whose boundary imaginary part is nonzero there. The continuous boundary values give the density by Stieltjes inversion. Replace $\mu$ by $m$ in the numerator of \eqref{p1:scaledtail}, keeping $D(\mu)$ fixed, and call the resulting measure $\nu$. Then
\begin{equation}\label{p1:mobius}
  \frac{\Lambda(m)}{D(\mu)}=l_\nu,\qquad
  h(t)\ \text{is proportional to } (1+r_*x)f_\nu(x),\qquad
  \frac{t\dd b}{\dd m}(t)=G_\nu(x).
\end{equation}
For the first two identities substitute
\[
  1-tu=\frac{(1-r_*^2)(1-xy)}{(1+r_*x)(1+r_*y)}
\]
in the eigenfunction equation. Replacing $1-tu$ by $t-u$ replaces $1-xy$ by $x-y$ in this formula, giving the third. The kernel $(1-xy)^{-1}$ is strictly positive even when $x,y$ have opposite signs.

\smallskip\noindent
\emph{Where the measures concentrate.}
Write $\dd\lambda=Z^{-1}e^{pL(x)}\dd x$ on $(-r_*,1)$, where
\[
 L=\frac{r_*}{1-r_*}\log\frac t{r_*}+\log\frac{1-t}{1-r_*}.
\]
The limiting expressions at $r_*=0,1$ are $\log(1-x)$ and $1-\xi+\log\xi$. The Jacobian cancels the two linear factors from the change of kernel. Now
\begin{equation}\label{p1:saddles}
 (L-kw)'=\frac{(1+r_*)^2}{(r_*+x)(1+r_* x)}
                 \left(k-\frac{x}{1-x}\right).
\end{equation}
The density of $W^k\lambda$ peaks at $x_k$ for every degree, as Figure~\ref{p1:fig:tilts} illustrates.

\begin{figure}[H]\centering
\begin{tikzpicture}[x=1cm,y=1cm]
\foreach \s/\mode/\head in {0/0/{2n=p},7.45/1/{n=\infty}}{
 \begin{scope}[shift={(\s,0)},x=6.45cm,y=2.25cm]
 \draw[ax](-.025,0)--(1.04,0)node[right]{$x$};
 \draw[coord](0,0)--(0,1.06);
 \node[anchor=west,ink]at(.025,1.02){$\head$};
 \foreach \j/\t/\col/\lab in {1/.5/ink/{\frac12},2/.6666667/sea/{\frac23},3/.75/rust/{\frac34},4/.8/black!73/{\frac45}}{
   \draw[\col,opacity=.65,densely dashed,thin](\t,0)--(\t,1);
   \ifnum\mode=0
     \draw[\col,line width=.95pt] plot[domain=.075:.975,samples=108] (\x,{exp(min(0,14*(\j*ln(\x/\t)+ln((1-\x)/(1-\t)))))});
   \else
     \draw[\col,line width=.95pt] plot[domain=.075:.975,samples=108] (\x,{exp(min(0,14*(1-(2*\j+1)*(1-\x)/(1+\x)+ln((2*\j+1)*(1-\x)/(1+\x)))))});
   \fi
   \fill[\col](\t,1)circle(1.55pt);
   \node[above,\col]at(\t,1){$\j$};
   \node[below]at(\t,0){$\lab$};
 }
 \node[below]at(0,0){$0$};
 \node[below]at(1,0){$1$};
 \end{scope}
}
\end{tikzpicture}
\caption{Densities of $W^k\lambda$ for $p=14$, divided by their maxima. The numbers above the curves give $k$. The maxima agree at both ends of the degree range and throughout it by \eqref{p1:saddles}.}
\label{p1:fig:tilts}
\end{figure}

Let $I_k=-\max(L-kw)$, temporarily allowing $k$ real and positive. Differentiating the maximum gives
\[
 \frac{\partial I_k}{\partial k}=\frac2a\operatorname{arctanh}\frac a{2k+1},
 \qquad \log(2k+1)\le I_k\le(k+1)\log(k+1)-k\log k ,
\]
by integration from $I_0=0$ and comparison at $a=0,1$. For each fixed integer $k\ge1$,
\begin{equation}\label{p1:tiltbound}
 C_k^{-1}p^{-C_k}e^{-pI_k}\le D_k\le C_k p^{C_k}e^{-pI_k}.
\end{equation}
The probabilities $W^k\dd\lambda/((1-x^2)D_k)$ give exponentially small mass to the complement of every fixed neighbourhood of $x_k$. Indeed $L\le-c_0 x^2$ by \eqref{p1:saddles} and $L\le1+\log(1-x)$ near $1$. Near $-1$, for $r_*\ge1/2$, put $s=(1-t)/(1-r_*)=(1-x)/(1+r_*x)$. Then $L\le1-s+\log s$ by $\log(t/r_*)\le t/r_*-1$ and $s\ge (1-x)/(1-x^2)$ since $r_*\ge-x$. Thus $\int e^{2L}\dd x/(1-x^2)$ is uniformly bounded. The normalizer satisfies $c_0/p\le Z\le C/\sqrt p$, using $0\le x\le1/p$ for the lower bound. At $x_k$ the second derivatives of $L-kw$ are uniformly bounded on a fixed neighbourhood. Integration over a length $p^{-1/2}$ proves the lower estimate. For the upper bound retain $e^{2L}$ for integrability and use the maximum on the rest. The same argument with \eqref{p1:saddles} gives exponential concentration, also at $k=0$.

At $a=0$ these changes of variable follow by passage to the limit at fixed $p$. The preceding endpoint bounds give convergence in weighted $L^1(\dd x/(1-x^2))$ of the densities for $p\ge4$, hence trace norm convergence. By Section~10, $cD(\mu)\to\Gamma(p)/\pi$ and $c\Lambda(\mu)\to\Gamma(p)\|\mathcal K_p\|/\pi$. The first limit also follows by putting $y=n(1-t)$ under the beta law weighted by $(1-t)^{-1}$. All formulas below for fixed $p$ and a bounded number of steps are continuous at $a=0$ by these bounds and local smooth convergence on the intervals used there.

\smallskip\noindent
\emph{Recovering the measure from the prescribed tail.}
For a fixed $A\ge4$ take a smooth function $0\le\chi\le1$ of $w$, equal to one on $[b_A,A]$ and supported in $[b_A/2,A+1]$, where $b_A=10^{1-A}$. Starting at $\nu_0=\lambda$, put
\begin{equation}\label{p1:iterate}
       \dd\nu_{j+1}=\frac{\dd\lambda}{1-\chi W G_{\nu_j}} .
\end{equation}
At points where $\chi=0$ keep the original density. On the slightly larger interval $b_A/4\le w\le A+2$, both $1-|x|$ and $x+r_*$ are bounded below by positive constants depending only on $A$. Indeed $t\ge e^{-A-2}$, $\xi=\tanh(aw/2)/a$, and $x+r_*=t(1+r_*x)$.

The small factor in \eqref{p1:iterate} is the density $W\lambda'$, of total mass at most $D_1$. We need a lower bound for the denominator of \eqref{p1:ratioG}. All changes of density from $\lambda$ have support in the smaller interval. Use the $C^{1/2}$ norm there after extension by zero. Write $p^{O(1)}$ for bounds with constants and powers allowed to depend on $A$. As $p\to\infty$ the operator $H_\lambda$ converges in trace norm to $e_0\otimes e_0$ uniformly, by concentration and the rank-one kernels $k_x\otimes k_x$, $k_x=(1,x,\ldots)$. A density change $d$ costs $O_A(\|d\|_{C^{1/2}})$ in trace norm. The simple eigenvalue and normalized vector therefore depend analytically on $d$ in a fixed ball, by expanding the resolvent on $|z-1|=1/3$ and applying the spectral projection to $e_0$. On compact subintervals of $(-1,1)$ this controls all fixed derivatives of $f_\nu$, with $f_\lambda\to1$.

The two Cauchy boundary values $P_\nu\pm i\pi f_\nu\nu'$ have $C^{1/2}$ norms at most $p^{O(1)}$ on the smaller interval, also for complex changes in that ball. Use a smooth cutoff in the larger interval, the H\"older estimate for the Hilbert transform and \eqref{p1:saddles}. Outside the cutoff use $|f_\nu(y)|\le C(1-y^2)^{-1/2}$. At $\nu=\lambda$ both moduli are bounded below by a positive constant. To see this, when $|x|\le C_0/\sqrt p$ in the smaller interval we have $r_*\ge c_A>0$ for large $p$. Thus $L(x)\ge-C_A x^2$ and $\lambda'(x)\gtrsim_{A,C_0}\sqrt p$. For $|x|>C_0/\sqrt p$ the interval $|y-x|<|x|/2$ contributes $o(1)/|x|$ to $P_\lambda$ as $C_0\to\infty$, uniformly for large $p$. Indeed on $|y-x|<c_A|x|$ subtract the value at $x$ and use
\[
 |(f_\lambda\lambda')'(y)|\le C_A Z^{-1}(1+p|x|)e^{-c p x^2}.
\]
When $r_*$ is bounded below, $Z\gtrsim_A p^{-1/2}$ by integration near zero. Otherwise the smaller interval stays away from zero and $Z\gtrsim p^{-1}$ suffices. On the rest use the Gaussian tail and separation. The part $|y|\le |x|/2$ has the sign of $x$ and magnitude at least $c/|x|$ for large $C_0$, and the remaining separated tail is negligible by the same estimates. This proves the lower bound. On fixed neighbourhoods of $x_k$ away from zero we also have
\begin{equation}\label{p1:outer}
 F_\lambda\longrightarrow1,\qquad P_\lambda\longrightarrow 1/x,
 \qquad G_\lambda\longrightarrow x^2
\end{equation}
with any fixed number of derivatives, by exponential smallness of the local density and its derivatives.

It follows that $G_{\lambda+d}$ is analytic on a ball of radius $p^{-C_A}$ in the density norm, with norm and each fixed derivative bounded by $p^{O(1)}$. For complex $d$ use the product of the two boundary values in the denominator. On the support of $\chi$, $W\le e^{-b_A p/2}$ and $\|\chi W\lambda'\|_{C^{1/2}}\le p^{O(1)}D_1$ by \eqref{p1:saddles} and \eqref{p1:tiltbound}. Consequently \eqref{p1:iterate} maps that ball into itself with Lipschitz constant at most $p^{O(1)}D_1$. Its fixed point $\nu$ is positive and $\nu-\lambda$ has density of norm at most $p^{O(1)}D_1$.

 \smallskip\noindent
\emph{The two omitted ends.}
For $a>0$ return to $m$ by \eqref{p1:mobius}. Equation \eqref{p1:iterate} at the fixed point gives $m-t^{2n+1}b-\mu=-(1-\chi)t^{2n+1}b$ on the whole interval. Where $w>A$ its trace in absolute value is at most $e^{-Ap}D(m)$ by \eqref{p1:fold}. Where $w<b_A$ we have $1-x\le w$ and $L\le 1+\log(1-x)$. On this last interval $G_\nu$ stays bounded up to $1$. Indeed the local density divided by $(1-x)^3$ is exponentially small in $C^{1/2}$ by \eqref{p1:iterate} and the formula for $L$. The derivatives of $f_\nu$ of orders $j\le2$ are $O((1-x)^{-j-1/2})$ by Cauchy--Schwarz. Hence the local Cauchy integral tends uniformly to zero after a smooth cutoff at $2b_A$ in $w$, while the separated part gives $P_\nu=1/x+o(1)$ and $F_\nu=1+o(1)$ by concentration. The trace of the omitted measure divided by $D(\mu)$ is therefore $O_A(e^{-Ap})$, since $1+\log b_A<-A$. Absolute summation costs at most twice the trace. We conclude that
\[
   \mathcal E=l_{\nu_j}+O_A(e^{-Ap})\qquad(j\ge\lceil A\rceil+1)
\]
by contraction and $I_1\ge\log3$. This also proves the assertion at $a=0$ by taking the limit.

\smallskip\noindent
\emph{The quadratic term.}
Take $A=4$. In the following variations all derivatives are taken at $\lambda$. Put
\[
 \dd\eta_k=(\chi W)^k\dd\lambda,\qquad \dd\kappa=G_\lambda\dd\eta_1 .
\]
Each density has $C^{1/2}$ norm bounded by $p^{O(1)}D_k$ for the corresponding $k$. Expanding the fixed point equation and the simple eigenvalue gives
\begin{equation}\label{p1:secondvar}
 \mathcal E-l_\lambda=
 \sum_{k=1}^7 l'[G_\lambda^k\eta_k]+
 l'[\eta_1 G'[\kappa]]+\tfrac12 l''[\kappa,\kappa]+o(D_1^2).
\end{equation}
Indeed the geometric tail is bounded by $p^{O(1)}D_8$ in the density norm. In the first variation of the fixed point map only the term with $k=1$ is needed, and there $\nu-\lambda$ may be replaced by $\kappa$. The total omitted terms are
\[
 O(e^{-4p})+p^{O(1)}O(D_8+D_1D_2+D_1^3)=o(D_1^2),
\]
since $I_8\ge\log17$, $I_1\le\log4$ and $I_2\ge\log5$. The first derivative is
$l'[\tau]=\int f_\lambda^2\dd\tau/\|v_\lambda\|^2$ by the eigenvalue equation. Removing the cutoff outside $[10^{-3},4]$ in the sum costs $p^{O(1)}O(e^{-4p})$ by the endpoint estimates. This gives exactly the integrals $J_k$. Each $x_k$, $1\le k\le7$, lies in the interior of the retained range uniformly in $a$. Concentration and \eqref{p1:outer} give \eqref{p1:returnterms}.

For the last two terms put $z=1/2$ and $M=(1-z^2)z^2=3/16$. Then $\kappa/D_1$ tends weakly to $M\delta_z$ with exponentially small tails outside any fixed neighbourhood of $z$. This also gives convergence of the Hankel operators in trace norm. At the limiting operator $e_0\otimes e_0$ the reduced resolvent at one is $I-e_0\otimes e_0$. Thus
\[
 \frac{l''[\kappa,\kappa]}{2D_1^2}
       \longrightarrow M^2\frac{z^2}{1-z^2}.
\]
Indeed the coefficient of the square of a perturbation $H$ is the squared norm of the projection of $He_0$ off $e_0$.

One must take the principal value before replacing $\kappa$ by a mass in $G'$. Differentiate $F_\nu(x)=\int f_\nu(y)\dd\nu(y)/(1-xy)$ and $P_\nu$ in \eqref{p1:ratioG}. On a fixed small neighbourhood of $z$, after division by $D_1$, the terms involving $f'[\kappa]$ tend uniformly to zero. This follows from normalization at zero, the uniform analytic bounds on the eigenvector variation in trace norm and exponential decay of $\lambda'$ near $z$. Terms involving the local density in the squared denominator also vanish, since one factor is exponentially small and $\kappa'/D_1$ is polynomially bounded. Away from this neighbourhood exponentially small tails can be discarded using smooth cutoffs and the preceding H\"older estimates. On the neighbourhood we obtain
\[
 \frac{G'[\kappa](x)}{G_\lambda(x)}
 =2\int\frac{f_\lambda(y)}{F_\lambda(x)(1-xy)}\dd\kappa(y)
  -2\pv\int\frac{f_\lambda(y)}{P_\lambda(x)(x-y)}\dd\kappa(y)+o(D_1).
\]
Integrate against $f_\lambda(x)^2\dd\kappa(x)/\|v_\lambda\|^2$. In the singular term interchange $x,y$ on $|x-y|>\varepsilon$ and average. The divided difference has numerator $U(x,y)-U(y,x)$ with $U(x,y)=f_\lambda(x)^2 f_\lambda(y)/P_\lambda(x)$, which tends to $x$ in $C^1$ by \eqref{p1:outer}. Hence the symmetrized kernel including the factor $2$ tends uniformly to $1$. We get
\[
  \frac{l'[\eta_1G'[\kappa]]}{D_1^2}
      \longrightarrow M^2\left(\frac2{1-z^2}-1\right).
\]
The two limits add to $M^2(1+2z^2)/(1-z^2)=9/128$. This proves \eqref{p1:collision}. At $a=0$ the term $J_4$ has the same exponential order as $D_1^2$, giving \eqref{p1:ninth}.
\end{proof}

\subsection*{Numerical values of the normalized coefficients}

\begin{center}\small
\begin{tabular}{@{}lrrrrrrr@{}}
\toprule
$j$ &1&3&10&20&40&80&100\\\midrule
$(2\pi)^{2j}K_j/(2j)!$&0.86788&2.67082&5.43553&5.70157&5.76526&5.78101&5.78289\\
\bottomrule
\end{tabular}
\end{center}
We obtained these estimates by interpolating the scaled errors in $-1/n^2$ at consecutive integers $32\le n\le210$, then $48\le n\le252$, using the alternating equations in $x^2$ with 1920 and 2240 bits of precision respectively. Both fits give the displayed digits. The limit is about $5.78628$. As a check on the smaller correction, fitting the ratios $A_j$ on $73\le j\le86$ in the basis $(2j-k)!/(2j)!$, $1\le k\le14$, with constant term one, gives $d\simeq0.00282123424$. Quadrature in Theorem~\ref{p1:increasing}, extrapolating from degrees $512$ and $1024$, gives the same digits.

\Needspace{10\baselineskip}
\part{Hankel minors of high differences}
\section{Normalized coefficients}\label{p2:sec1}
Write $E_m(f)$ for the best uniform error of degree at most $m$ on $[-1,1]$. Varga and Carpenter \cite[(1.19)]{vc} conjectured that
\[
  2n E_{2n}(|x|)\sim\beta+\sum_{j\ge1}(-1)^j K_j n^{-2j},
  \qquad K_j>0 .
\]
The expansion, the first eleven signs and positivity for all sufficiently large $j$ follow from Theorems~\ref{p1:expan}, \ref{p1:factorial} and \ref{p1:firsteleven}. We study the approach to the limit in
\[
 C=\frac{16}{\pi^2\beta},\qquad
 A_j=\frac{(2\pi)^{2j}K_j}{C(2j)!}=1-\frac d{2j}+O(j^{-2}),
 \qquad d>0 .
\]
Here $d$ is the integral in Theorem~\ref{p1:increasing}. Put $\Delta v_j=v_{j+1}-v_j$. At fixed $k$ the full expansion gives
$(-1)^k\Delta^{k+1}A_j\sim d(k+1)!/(2j^{k+2})$. Each additional difference can double the error. To allow $k$ to grow with $j$ we use one positive density on a fixed interval.

\begin{maintheorem}\label{p2:mom}
There are $0<a<1$, $\epsilon>0$ and a positive real analytic function $W$ on a neighbourhood of $[a,1]$, with $W(1)=d/2$, such that
\begin{equation}\label{p2:local}
              A_j=1-\int_a^1 u^j W(u)\dd u+O(e^{-\epsilon j}).
\end{equation}
The germ of $W$ at one is unique. For some $\delta>0$ and every sufficiently large $N$, the functional
\[
             u^j\longmapsto 1-A_{N+j},\qquad 0\le j\le\delta N ,
\]
is strictly positive on every nonzero polynomial of this degree that is nonnegative on $[a,1]$. The same holds with $1-A_{N+j}$ replaced by $\Delta A_{N+j}$.
\end{maintheorem}

\begin{figure}[t]\centering
\begin{tikzpicture}[x=1.29cm,y=1.34cm]
\fill[mist](-2.28,-1.5)rectangle(2.28,1.5);
\fill[white](-2.28,-1)rectangle(2.28,1);
\draw[ax](-2.35,0)--(2.48,0)node[below]{$\Rea t$};
\draw[ax](0,-1.62)--(0,1.8)node[right]{$\Ima t$};
\foreach \s in {1,-1}{
 \draw[sea,dashed](-2.28,\s)--(2.28,\s);
 \draw[rust,very thick](0,\s)--(0,1.5*\s);
 \fill[rust](0,\s)circle(2pt);
}
\node[below left]at(0,1){$i$};\node[above left]at(0,-1){$-i$};
\node[sea]at(1.22,1.25){$1<\Ima t<1+b_*$};
\begin{scope}[shift={(3.27,-1.15)},x=4.8cm,y=3.15cm]
 \draw[ax](-.035,0)--(1.095,0)node[below]{$u$};
 \draw[ax](0,-.04)--(0,1.14);
 \fill[mist] (.444444,0)rectangle(1,1.04);
 \draw[sea,dashed] (.444444,0)--(.444444,1.04) (1,0)--(1,1.04);
 \draw[ink,thick]plot[domain=0:1,samples=100](\x,{\x^8});
 \draw[rust,line width=1.1pt]plot[domain=0:1,samples=100](\x,{(\x/.8)^8*((1-\x)/.2)^2});
 \node[below]at(.444444,0){$a$};\node[below]at(1,0){$1$};
 \node[above]at(.8,1){$\widehat P$};
 \draw[ink,thin](.925,.536)--(.85,.45)--(.62,.45)node[left,fill=white,inner sep=1pt]{$u^8$};
 \node[align=center]at(.21,.84){$u=(1+s)^{-2}$};
\end{scope}
\end{tikzpicture}
\caption{The cut $t=i(1+s)$, $0\le s\le b_*$, becomes the moment interval $[a,1]$. The curves at right show how two differences replace $u^8$ by $u^8(1-u)^2$, plotted as $\widehat P$ after division by its maximum. The drawing uses $b_*=1/2$ to illustrate the substitution.}
\label{p2:fig:local}
\end{figure}

\begin{maintheorem}\label{p2:signs}
For all sufficiently large $N$ and integers $k\ge0$, $m\ge1$ with $k+2m\le\delta N$, both matrices below have positive minors of order $m$.
\[
 \big((-1)^k\Delta^k(1-A)_{N+i+j}\big)_{i,j\ge0},\qquad
 \big((-1)^k\Delta^{k+1}A_{N+i+j}\big)_{i,j\ge0}.
\]
Every order-$m$ minor of $(A_{N+i+j})_{i,j\ge0}$ has sign $(-1)^{m-1}$ in the same range. The row and column gaps are unrestricted.
\end{maintheorem}

\section{The jump to exponential accuracy}\label{p2:sec2}
Use $H_p=-|x|^p/\sin(\pi p/2)$ when $p>0$ is not an even integer. At $p=2k$ put $H_{2k}=2(-1)^{k+1}x^{2k}\log|x|/\pi$. Write
\[
 B_n(p)=(2n)^p E_{2n}(H_p)\sim\sum_{j\ge0}(-1)^j c_j X^{-2j},
 \qquad X=2\pi n,\quad r=2p-1 .
\]
Thus $c_0=B(p)$ and $c_j=C(2j)! A_j$ for $p=1$, $j\ge1$. The dispersion formula in Section~\ref{p1:sub12.4} gives, for $L_0$ sufficiently large,
\begin{align}
 B_n(p)&=A_0^*(-X^{-2})+
     \int_{L_0}^\infty\frac{e^{-L}G_p(L)}{1+(L/X)^2}\frac{\dd L}L,\label{p2:disp}\\
 c_j&=[z^j]A_0^*+\int_{L_0}^\infty e^{-L}L^{2j-1}G_p(L)\dd L .\label{p2:coeff}
\end{align}
Here $A_0^*$ is holomorphic near zero and the first identity holds for all sufficiently large $n$. The jump is $G_p(L)=(2/\pi)e^L\Ima b(1/L+i0)$, where $b$ is the height in the period equation.

For $f$ analytic near $[0,b_*]$ use the notation
\[
             \mathcal L(f_0,f)(L)= f_0+\int_0^{b_*}e^{-Lt} f(t)\dd t .
\]
The upper limit $b_*>0$ may be decreased at the cost of an exponentially small error.

\begin{maintheorem}\label{p2:jump}
For each $p>0$ and some $\epsilon>0$,
\begin{equation}\label{p2:forms}
  G_p(L)=L^r U(L)+V(L)+(\log L)Z(L)+O(e^{-\epsilon L}),
\end{equation}
where $U,V,Z$ are of the form $\mathcal L(f_0,f)$ with real $f_0$ and odd real analytic $f$. We can take $Z=0$ unless $r$ is a nonnegative even integer. At $p=1$ this gives
\begin{equation}\label{p2:model}
 \frac{G_1(L)}{CL}=1-\int_0^{b_*}e^{-Lt}D(t)\dd t+O(e^{-\epsilon L}),
                    \qquad D(0)=d ,
\end{equation}
with $D$ analytic.
\end{maintheorem}

\subsection*{A cutoff and a Laplace integral}
On an interval much shorter than the period $L$, the parameter $1/L$ can move in a complex disc. Doubling the interval halves the radius of the disc, but changes the equation by an exponentially small quantity.

\begin{lemma}\label{p2:dyadic}
Let $M$ run through $M_0,2M_0,4M_0,\ldots$. Suppose $F_M(w)$ is even, holomorphic and uniformly bounded on $|w|\le b/M$, with
\[
            |F_{2M}(w)-F_M(w)|\le C_0 e^{-cM}
                   \qquad (|w|\le b/(2M)).
\]
If $M$ is the largest scale with $M\le bL/8$, then
$F_M(1/L)=\mathcal L(f_0,f)(L)+O(e^{-\epsilon L})$ for some odd analytic $f$ and some $\epsilon>0$.
\end{lemma}
\begin{proof}
Expand $F_{M_0}$ and the successive differences in series $\sum h_j w^j$. For a difference at scale $m$, Cauchy's estimate gives $|h_j|\le C_0 e^{-cm}(2m/b)^j$. Replace the series by its constant and the function
\[
         \sum_{j\ge1}\frac{h_j t^{j-1}}{(j-1)!},
        \qquad\text{bounded by}\quad C_0 e^{-cm}(2m/b)e^{2m|t|/b}.
\]
The initial function satisfies the same estimate at $m=M_0$ with a larger constant. The functions sum normally in a disc about zero and are odd. Up to the chosen scale their integrals against $e^{-Lt}$ over $[0,\infty)$ give the nonconstant terms at $1/L$. Truncating at a fixed small $b_*$ costs $O(e^{-b_*L/2})$ in total since $2M/b\le L/4$. Differences at $m\ge M$ cost $O(e^{-cM/2})$ on this shorter interval, including their constants.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{p2:jump}]\markpf{p2:jump}
We use the spaces $\mathcal X,\mathcal Y$ of Lemma~\ref{p1:deform} for the density change and the equation. At infinity they require decay $e^{-x/2}$ and $e^{-x/2}/x$, respectively, in local H\"older norms. At zero we keep the rescaled norms and weights of that lemma. The exponent $p$ is fixed. The constant $c>0$ in errors $O(e^{-cM})$ may decrease to absorb powers of $M$.

\smallskip\noindent
\emph{The equation on a bounded interval.}
With $\xi_w(x)=\sin(\pi wx)/(\pi w)$ and $K_w$ the cotangent transform of Section~\ref{p1:sub12.1}, the equation is
\[
       b\sinh(x+K_w f)\sin f=\xi_w^p .
\]
Use its divided form near zero and its inverse sine form for $x$ large, with the same fixed overlap as in that paper. In the latter form the coefficient of the linear $f$ is independent of $w$. Choose an even smooth cutoff $\chi_M$ equal to one up to $M$ and zero past $2M$, obtained by dilation. Multiply the inverse sine term alone by $\chi_M$. In the transform replace $f$ by $\chi_M f$. Write $b'$ for the radius constant in Lemma~\ref{p2:dyadic}. Wherever the transform is needed, $|x-t|\le4M$. For $|w|\le b'/M$ and $b'$ small the correction to the Hilbert kernel is holomorphic, with
\[
 \left|w\cot(\pi w(x-t))-\frac1{\pi(x-t)}\right|\le C_p |w|^2 |x-t|.
\]
Its first derivative in $x$ is $O(|w|^2)$. These estimates hold on slightly larger discs, and the sine quotient $\xi_w(x)/x$ has a holomorphic logarithm there.

The resulting map and its first derivative on a fixed ball about the limiting pair differ from those at $w=0$ without cutoff by $O(M^{-2})$. Indeed the kernel estimate integrates to $O(M^{-2}(1+x))$, with a factor $x$ at zero by pairing. The change of the sine quotient is $O(|w|^2 x^2)$. In the inverse sine term these polynomial losses multiply $O((1+x)^{C_p} e^{-x})$. Removing the input beyond $M$ costs $O(e^{-cM})$ on $x<M/2$ by separation, with the same factor at zero. Beyond $M/2$ the inverse sine and its variations already have that bound in $\mathcal Y$. The singular part is the ordinary Hilbert transform, bounded locally by subtraction as in Lemma~\ref{p1:deform}. Analyticity in the unknowns gives a uniform second derivative on a smaller ball.

The bounded inverse at zero in that lemma gives an even holomorphic solution $(b_M,f_M)$ and a uniformly bounded inverse $J_M$ of the derivative at the solution. At scales $M,2M$ the kernels agree wherever both cutoffs are one. The tail estimates give
\begin{equation}\label{p2:dyadest}
 \|(b_M,f_M)-(b_{2M},f_{2M})\|+\|J_M-J_{2M}\|=O(e^{-cM})
                   \quad (|w|\le b'/(2M)).
\end{equation}
Use the common contraction for the solutions and the resolvent identity for the inverses. On the positive bank at $w=1/L$ with $M\asymp L$ as in Lemma~\ref{p2:dyadic}, the same comparison holds with the full solution and its inverse. On $x<M/2$ the omitted input at a translated pole lies in the exponential tail. Beyond $M/2$ the translated-pole estimates in Lemma~\ref{p1:deform} apply to the inverse sine term. Taking real parts therefore gives the same accuracy for $b_0,R$ of Section~\ref{p1:sub12.2}.

\smallskip\noindent
\emph{The equation for the jump.}
An error of size $e^{-cM}$ in $b$ alone cannot control $e^L\Ima b$. We apply the cutoff after dividing the imaginary residual by $e^{-L}$. Use the second trial imaginary part $\widetilde q$ in the proof of Lemma~\ref{p1:jumplemma}. Its periodization after division is $8b_0^{-2}|\xi|^{2p}+P_L$ up to an exponentially small error. The residual in the projection step of that proof is
\begin{equation}\label{p2:forcing}
 \begin{split}
  \mathcal R={}&W_L\{(8b_0^{-2}T_L+H_LP_L)\cosh Y\sin R-4g\sin R\cos R\\
       &\hspace{17mm}{}+2g e^{-Y}\cosh Y\sin R(\cos R+\cos(R-\pi p))\},
 \end{split}
\end{equation}
where $g=\xi^p/b_0$, $Y=x+H_LR$, $P_L=2g e^{-Y}(\sin R+\sin(R-\pi p))$ and $H_L$ is the real periodic Hilbert transform. Here $P_L$ is reflected evenly from the first half-period and $T_L=H_L|\xi|^{2p}$. The factor $W_L$ is $b_0/(BF(ix))$ near zero and $(\sinh u\cos\rho/F(ix))/(\sinh Y\cos R)$ on the tail, with the fixed blend of Section~\ref{p1:sub12.2}. The formula holds on the first half-period up to $O(e^{-cL})$ in $\mathcal Y$, and the residual beyond has that bound. Use a smooth cutoff at the midpoint. The averaged derivative in the imaginary variables differs from $J_M^{-1}$ by $O(e^{-cM})$ because the imaginary parts of both densities are $O(e^{-cL})$ in $\mathcal X$ by the trial estimates there. Consequently
\[
         G_p(L)=-\frac2\pi\,\operatorname{pr}_1 J_M\mathcal R+O(e^{-cM})
\]
with the first projection taking the height. This step precedes the finite-order expansion of the inverse in Section~\ref{p1:sec12}.

On the tail put $\sin R=g/\sinh Y$ for the outside factor $\sin R$ of each term in \eqref{p2:forcing}. The original inverse sine equation permits this with an exponentially small error in the weighted residual, as shown in the projection step. Now use the cutoff solution, replace $H_L$ by the cutoff cotangent transform on $R,P_L$ and multiply the output by $\chi_M$. The substitution for $\sin R$ ensures that each term beyond $M/2$ is bounded by a polynomial times $e^{-x}$, also for complex $w$ after separating the powers of $L$ below. The input $P_L$ has that decay already. Near zero $g=O(x^p)$ and the odd transforms have the weight of Lemma~\ref{p1:deform}. Thus these changes cost $O(e^{-cM})$ at $1/L$.

\smallskip\noindent
\emph{The transform across the full period.}
We kept $T_L$ intact. By Section~\ref{p1:sub12.2}, for $t=\pi x/L$ and $m_p=\pi^{-1}\int_0^\pi\sin^{2p}s\dd s$ it equals
\[
        -2p m_p \xi^{2p}\int_t^{\pi/2}(\sin s)^{-2p}\dd s .
\]
Expand $(s/\sin s)^{2p}$ in its convergent even series at zero and integrate there. The constant of integration gives $x^{2p}$ times an even holomorphic function of $wx$. The terms of the primitive give $L^r x$ times another such function. When $2k=r$ the corresponding primitive gives $x^{2p}(\log L-\log(\pi x))$ times an even holomorphic function. The series and the local estimates are uniform on $x\le2M$ after decreasing $b'$. The logarithm occurs only with $2p\ge1$, and $x^{2p}\log x$ then satisfies the required weight.

Separate the factors $L^r,1,\log L$ before applying $J_M$. Each remaining term of the projected residual is even holomorphic on $|w|\le b'/M$ and satisfies \eqref{p2:dyadest}. The series are independent of $M$ on the common interval, and their polynomial growth is absorbed by the exponential in \eqref{p2:forcing}. Lemma~\ref{p2:dyadic} proves \eqref{p2:forms}. At $p=1$ divide by $CL$ and use
\[
 \frac1L\mathcal L(f_0,f)(L)
 =\int_0^{b_*} e^{-Lt}\left(f_0+\int_0^t f(s)\dd s\right)\dd t+O(e^{-cL}) .
\]
The first two terms in Theorem~\ref{p1:increasing} give the constant one and $D(0)=d$.
\end{proof}

\section{Continuation and truncation}\label{p2:sec3}
Write $\mathcal B_p(t)=\sum_{j\ge0}(-1)^j c_j t^{2j}/(2j)!$ for the Borel transform. The two singularities on the circle of convergence control the exponential rate in Theorem~\ref{p1:factorial}.

\begin{maintheorem}\label{p2:borel}
For every $p>0$ the transform continues to $|\Ima t|<1+\epsilon$ cut along $i[1,\infty)$ and $-i[1,\infty)$, for some $\epsilon>0$. For $p=1$ put $z=1+it$ near $i$ or $z=1-it$ near $-i$. Then
\begin{equation}\label{p2:germ}
     \mathcal B_1(t)=\frac C2\left(\frac1z+D(-z)\log z\right)
                              +\text{a holomorphic function of $z$}.
\end{equation}
For $x>0$ put $P(x)=\int_0^\infty e^{-s}/(1+(s/x)^2)\dd s$. Define
\[
 M(X)=C\left(P(X)-\int_0^{b_*}D(t)P((1+t)X)\frac{\dd t}{1+t}\right),
 \quad
 m_j=C(2j)!\left(1-\int_0^{b_*}\frac{D(t)\dd t}{(1+t)^{2j+1}}\right).
\]
For some $\lambda>1$ and $2N=\lambda X+O(1)$,
\begin{equation}\label{p2:accelerate}
 2nE_{2n}(|x|)=M(X)+\sum_{j<N}(-1)^j(c_j-m_j)X^{-2j}
                 +O(\sqrt X e^{-\lambda X}).
\end{equation}
\end{maintheorem}

\begin{proof}\markpf{p2:borel}
By \eqref{p2:coeff} the transform is entire up to the integral of $\cos(Lt)e^{-L}G_p(L)/L$ over $[L_0,\infty)$. The exponential error in \eqref{p2:forms} gives a holomorphic function on the larger strip. The other integrals are linear combinations and finite averages of
\[
         \int_{L_0}^\infty e^{-(z+s)L}L^{q-1}(\log L)^h\dd L,
        \qquad q\in\{0,r\},\quad h\in\{0,1\},\quad s\in[0,b_*].
\]
For $h=0$ continue in $z+s$ off the negative real axis by subtracting the integral up to $L_0$ from $\Gamma(q)(z+s)^{-q}$, first for $q>0$. The expansion of the subtracted exponential gives meromorphic continuation in $q$ with the same principal parts, so the difference is entire in $q$. Differentiation gives $h=1$. The continuations are locally uniform away from the indicated cuts.

For $p=1$ extend the model integral in \eqref{p2:model} down to zero. Near either singularity this gives, modulo a holomorphic function,
\[
             \frac C2\left(\frac1z-\int_0^{b_*}\frac{D(s)}{z+s}\dd s\right).
\]
Subtracting $D(-z)$ in the numerator proves \eqref{p2:germ}. Substitution in \eqref{p2:disp} gives $M(X)$. After its removal the remaining density is bounded by $C' e^{-\lambda L}$ on $[0,\infty)$ for some $\lambda>1$. Finite geometric division bounds the remainder by
$C'(2N)!/(\lambda^{2N+1}X^{2N})$. The Taylor tail of $A_0^*$ is $O((C'/X)^{2N})$. Stirling's formula gives \eqref{p2:accelerate}.
\end{proof}

\subsection*{A formula using only the first coefficients}
To use only the first $N$ coefficients of $D$ in \eqref{p2:accelerate}, including the constant, map the Borel domain to a disk as in \cite{cd}. The factor $e^{-t^2}$ removes the growth at both ends of the strip.
Put
\[
 u(t)=\tanh(\pi t/4),\quad T_N=2+\pi^{-1}\log(N+1),\qquad
 e^{-t^2}\mathcal B_p(t)=\sum_{j\ge0}d_j u(t)^{2j}.
\]
As $u$ has a simple zero at zero, $d_j$ uses only $c_0,\ldots,c_j$. Define
\begin{equation}\label{p2:rule}
 S_N(X)=X\int_0^{T_N} e^{t^2-Xt}\sum_{j<N} d_j u(t)^{2j}\dd t,\qquad
 \phi_a(t)=t-a\log u(t),\quad t_a=\tfrac2\pi\asinh(\pi a/2).
\end{equation}

\begin{corollary}\label{p2:disk}
For each fixed $p>0$ and all sufficiently large $n$, $S_N(X)\to B_n(p)$ as $N\to\infty$. As $n\to\infty$ with $a=2N/X$ in a compact subinterval of $(0,\infty)$,
\begin{equation}\label{p2:discerror}
 B_n(p)-S_N(X)\sim
 d_N\frac{e^{t_a^2}}{1+u(t_a)^2}
 \sqrt{\frac{2\pi X}{\phi_a''(t_a)}}\,e^{-X\phi_a(t_a)} .
\end{equation}
In particular $d_N\sim(-1)^N e\pi C/2$ for $p=1$. At $N=\pi n+O(1)$ the rate $\phi_1(t_1)=1.38518029\ldots$ replaces one in the exponent. Any prescribed exponential rate in $n$ is attained with $N=O(n)$.
\end{corollary}
\begin{proof}\markpf{p2:disk}
Write $\sigma=\max(r,0)$ and $\nu=\mathbf1_{\{r=0\}}$. Define $g_p>0$ by
$G_p(L)\sim g_p L^\sigma(\log L)^\nu$ as in Lemma~\ref{p1:jumplemma}. We claim
\begin{equation}\label{p2:disccoef}
       d_j\sim (-1)^j \frac{e g_p}2\pi^\sigma j^{\sigma-1}(\log j)^\nu .
\end{equation}
The inverse $t=(4/\pi)\operatorname{arctanh} u$ maps the disk to the first strip. In $v=u^2$ the function is smooth on the closed disk away from $-1$. Indeed all derivatives of $\mathcal B_p$ on the closed strip for $|\Rea t|\ge1$ grow at most exponentially. Subtract finitely many powers and logarithms in the cosine integral until the desired derivatives converge absolutely, then integrate the subtracted terms by parts as in Corollary~\ref{p1:borel}. Thus $e^{-t^2}$ absorbs every derivative loss at $v=1$.

Near $u=i$ we have $1+it\sim(1+v)/\pi$. Put $y=(1+v)/\pi$. Up to lower singular orders the function at $v=-1$ is $e g_p/2$ times
\[
     \Gamma(r)y^{-r}\quad(r>0),\qquad
     \tfrac12\log^2 y\quad(r=0),\qquad -\log y\quad(r<0).
\]
Indeed integrating each term $L^{q-1}(\log L)^h$ as in Theorem~\ref{p2:borel} gives powers and logarithms of $1+it$. After sufficiently many subtractions the remainder has two continuous derivatives. Taylor expand the analytic multipliers to the same accuracy. The smooth part contributes $O(j^{-2})$ by two integrations by parts. The binomial formula and differentiation in the exponent give \eqref{p2:disccoef}, using $[z^j]\log^2(1-z)=2\sum_{k<j,\,k\ge1}k^{-1}/j$.

By Corollary~\ref{p1:borel} the full Laplace integral equals $B_n(p)$. Below $T_N$ we have $1-u(t)^2\gtrsim N^{-1/2}$. Hence the series tail is at most $N^{O(1)}u(t)^{2N}$ in modulus, with $u(T_N)^{2N}\le e^{-c\sqrt N}$. This proves convergence even after multiplication by $e^{T_N^2}$, since the omitted Laplace tail also tends to zero.

On bounded $t$-intervals the series tail divided by $d_Nu(t)^{2N}$ tends uniformly to $1/(1+u(t)^2)$ by \eqref{p2:disccoef} and geometric domination. The strictly convex phase $\phi_a$ has its minimum at $t_a$. Outside a fixed neighbourhood the loss in the exponent dominates $N^{O(1)}e^{T_N^2}$, and the omitted integral is $O(e^{-(X-O(1))T_N})$. Laplace's method gives \eqref{p2:discerror}. Finally $\phi_a(t_a)\ge t_a\to\infty$ as $a\to\infty$.
\end{proof}

\begin{proposition}\label{p2:strip}
For even analytic functions of modulus at most one on $|\Ima t|<1$, the smallest worst error for $X\int_0^\infty e^{-Xt}f(t)\dd t$ from the first $N$ even Taylor coefficients at zero is
\[
        J_N=X\int_0^\infty e^{-Xt}u(t)^{2N}\dd t
           \sim \sqrt{2\pi X/\phi_a''(t_a)}\,e^{-X\phi_a(t_a)}
\]
in the range of \eqref{p2:discerror}. One linear rule for the integrand is optimal for every positive finite integration measure on the real axis.
\end{proposition}
\begin{proof}\markpf{p2:strip}
More generally take the unit ball of bounded analytic functions $F$ on the disc, with values and successive derivatives at the zeros of a finite Blaschke product $B$ up to their multiplicities minus one. Let $\mathcal P$ denote Poisson extension from the circle. The linear estimate
\[
                F(z)-B(z)\mathcal P(\overline B F)(z)
\]
depends only on those data. Indeed a difference with zero data is $BG$ with $G$ bounded analytic, and the expression vanishes on $BG$. The pointwise error is at most $|B(z)|$. These statements also follow by taking radial limits in the Poisson integrals, which exist by the Taylor series in $L^2$. Thus for any positive finite measure on which $B$ has constant phase the integral error is at most $\int|B|$, attained in the minimax sense by the indistinguishable pair $\pm B$.

Take $z=u(t)$ and $B(z)=z^{2N}$. The odd data vanish and the map preserves evenness. For $F(z)=\sum_j f_j z^{2j}$ the estimate on the real diameter is $\sum_{j<N}f_j(z^{2j}-z^{4N-2j})$. Laplace's method gives the equivalent. The bounded class gives the same exponential rate as \eqref{p2:discerror}, although the transform there is singular at the edge of the strip.
\end{proof}

\section{Positive moments and differences}\label{p2:sec4}
We use the exponential error twice. First it gives a range of degrees on which positivity survives every nonnegative polynomial. It then controls a relative error in determinants whose values can be much smaller than the error of any one entry.

\begin{lemma}\label{p2:poly}
Suppose $v_j=\int_a^1 u^j w(u)\dd u+O(e^{-\epsilon j})$, where $0<a<1$, $w$ is integrable, continuous and positive in the interior. For some $\delta,c>0$, uniformly on polynomials $P(u)=\sum p_i u^i\ge0$ on $[a,1]$ of degree at most $\delta N$,
\begin{equation}\label{p2:compare}
 \left|\sum_i p_i v_{N+i}-\int_a^1 P(u)u^N w(u)\dd u\right|
 \le e^{-cN}\int_a^1 P(u)u^N w(u)\dd u
\end{equation}
for all sufficiently large $N$.
\end{lemma}
\begin{proof}
Fix an interval $I=[b,b+h]$ inside $(a,1)$ with $b>e^{-\epsilon/2}$. Divide it into $2l+2$ equal intervals for $l=\deg P$. Pick a point in each alternate interval with value at most $(2l+2)\int_I P/h$. In the Lagrange polynomial at point $j$, starting at zero, the denominator has modulus at least
$(h/(2l+2))^l j!(l-j)!$ and the numerator has coefficient sum in absolute value at most $2^l$. Consequently $\sum|p_i|\le C_I^{l+1}\int_I P$. Multiply by $O(e^{-\epsilon N})$ and compare with $b^N\min_I w\int_I P$, choosing $\delta$ small.
\end{proof}

Figure~\ref{p2:fig:local} shows the change of variables from the cut to the moment interval.

\begin{proof}[Proof of Theorem~\ref{p2:mom}]\markpf{p2:mom}
Equations \eqref{p2:coeff} and \eqref{p2:model} give $A_j=m_j/(C(2j)!)+O(e^{-\epsilon j})$, decreasing $\epsilon$ if necessary. Set $u=(1+t)^{-2}$. Then
\begin{equation}\label{p2:weight}
            W(u)=\frac{D(u^{-1/2}-1)}{2u},\qquad a=(1+b_*)^{-2}.
\end{equation}
The sign of $d$ allows us to take $W>0$. Two densities with different germs would have a first nonzero term $c(1-u)^s$ in their difference. Its moment is asymptotic to $c s!j^{-s-1}$, contradicting exponential accuracy. Apply Lemma~\ref{p2:poly} to $W$ and $(1-u)W$. The truncated functionals are moments of positive measures by finite-dimensional separation from the closed cone spanned by $(1,u,\ldots,u^l)$ for $u\in[a,1]$. This cone is closed by compactness of the convex hull in the hyperplane of first coordinate one.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{p2:signs}]\markpf{p2:signs}
Contiguous minors starting at any index $N'\ge N$ are Gram determinants. Test the two functionals at $N'$ on $(1-u)^k P^2$ for $\deg P<m$. For $A$ itself the contiguous matrix is the matrix of ones minus a positive definite matrix. It is negative definite on the hyperplane of coordinate sum zero and has a positive diagonal, giving one positive eigenvalue.

To pass from contiguous to arbitrary minors, start with consecutive rows and normalize each column by its first entry, after a common sign change if necessary. Difference successive columns and remove the first row. A contiguous minor in the top rows of the resulting matrix has the sign of the original minor one size larger by adjoining the row of ones. Induction now gives the signs in those top rows for arbitrary columns. Differences across successive gaps are sums over disjoint ordered intervals, so multilinearity gives the signs with the original consecutive rows. Apply the argument to the transpose with arbitrary columns fixed. This uses all contiguous sizes through $m$ at the same threshold.
\end{proof}

\subsection*{Other powers and normalizations}
The same proof applies to the change of scale at $p=1/2$. Put $\nabla=-\Delta$ and $(a)_h=\prod_{i=0}^{h-1}(a+i)$.

\begin{maintheorem}\label{p2:powers}
For $0<p<1$ the increments $\Delta R_j$ of $R_j=c_j/\Gamma(2j)$ satisfy the hypotheses of Lemma~\ref{p2:poly}. Thus the assertions of Theorem~\ref{p2:signs} about the increments and the undifferenced matrix hold for $R$ in place of $A$.

For any $p>0$ and $\eta\in\mathbb R$, put $v_j=c_j/\Gamma(2j+\eta)$ and $\alpha=\eta-\max(r,0)$. If $h\ge0$ is an integer with $\alpha+h>0$ and $(\alpha)_h\ne0$, then
\[
                     \operatorname{sgn}((\alpha)_h)\,\nabla^h v_j
\]
satisfies the hypotheses of Lemma~\ref{p2:poly}. In particular all its further signed differences $\nabla^k$ have positive minors of orders $m$ with $2m+k\le\delta N$ starting at indices at least $N$, for some $\delta>0$ and all large $N$.
\end{maintheorem}

\begin{proof}\markpf{p2:powers}
Let $Y$ have gamma law of shape $2j+\eta$ and rate one. Up to $O(e^{-cj})$, $v_j$ is the expectation of
\[
             F(Y),\qquad F(x)=x^{-\eta}(x^r U(x)+V(x)+Z(x)\log x).
\]
Indeed \eqref{p2:coeff} and \eqref{p2:forms} give this on $Y\ge L_0$, and on bounded intervals fixed powers and logarithms cost less than any geometric rate. Increasing $j$ by one adds an independent gamma variable of shape two. Integrating the derivative along that increment and using its survival probability, we get
\[
 \nabla^h v_j=\mathbb E\int_{[0,\infty)^h}(-1)^h F^{(h)}(Y+\textstyle\sum s_i)
               \prod_i(1+s_i)e^{-s_i}\dd s_i+O(e^{-cj}).
\]

To identify the sign, differentiating $x^{-\nu}\mathcal L(f_0,f)$ with a minus sign gives, modulo an exponential error,
\[
 x^{-\nu-1}\mathcal L\big(\nu f_0,\nu f+(tf)'\big)
\]
by integration by parts. A logarithm adds a term from its derivative. After $h$ steps the exponents $\nu+h$ are positive under the displayed assumptions. For $b>0$, $x^{-b}$ is the Laplace transform of $t^{b-1}/\Gamma(b)$. For an additional factor $\log x$ multiply this density by $\Gamma'(b)/\Gamma(b)-\log t$. Convolution with each analytic density raises the leading power by at least one. Truncations away from zero give exponentially small errors on $x\ge1$.

It follows that $(-1)^h F^{(h)}$ is, to exponential accuracy, the Laplace transform of a density with leading term
\[
       C_p(\alpha)_h\,t^{\alpha+h-1}/\Gamma(\alpha+h),
\]
where $C_p>0$ denotes the leading constant of $G_p$ in Theorem~\ref{p1:factorial}. At $r=0$ the term has the extra factor $\log(1/t)$. Integration in the $s_i$ multiplies the density by $((2+t)/(1+t)^2)^h$. Expectation contributes $(1+t)^{-2j-\eta}$. The substitution in \eqref{p2:weight} therefore gives the required sign and local integrability. The bounded part $Y<1$ remains negligible, since the differentiated expressions grow at worst by fixed powers and logarithms there.

For $\Delta R$ use $F'$ with $\eta=0$. At $r\ne0$ the leading differentiated term is $r D_p I_p x^{r-1}$ in the notation of Lemma~\ref{p1:jumplemma}, with $D_p=16p/(\pi^2 B(p))$ and $I_p=\pi^{2-2p}\Gamma(p-1/2)/(\sqrt\pi\,\Gamma(p))$. Its coefficient is positive on both sides of zero. The constant part differentiates away and the odd densities give derivative corrections of orders $x^{r-3}$ and $x^{-3}$. For $r=0$ the leading term is $2D_p/x$. The same Laplace calculation applies directly to the surviving terms. For the undifferenced matrix, test its form on polynomials $(1-u)P$. It is the negative of the form of $\nabla\Delta R$ on $P$, so the same inertia argument applies.
\end{proof}

\section{An asymptotic formula for growing determinants}\label{p2:sec5}
For $q=k+1$ define
\[
 H_{N,k,m}=\det\big[(-1)^k\Delta^{k+1} A_{N+i+j}\big]_{0\le i,j<m},
 \qquad
 J_{N,q,m}=\det\big[\mathrm B(N+i+j+1,q+1)\big]_{0\le i,j<m},
\]
where $\mathrm B$ is the beta integral. Extend $V=\log W$ smoothly from $[a,1]$ to $[0,1]$. Let $p_j$ be the orthonormal polynomials with positive leading coefficient for $w(u)=u^N(1-u)^q$ on $[0,1]$. Put
\[
       T_m(V)=\sum_{j<m}\int_0^1 V(u)p_j(u)^2w(u)\dd u .
\]
The following formula retains the variation of $W$ across the interval sampled by the determinant.

\begin{maintheorem}\label{p2:jac}
For $k+2m\le\delta N$ with $\delta>0$ sufficiently small, suppose $m/N\to s$ and $q/N\to t$. Put
\[
 B=\frac12+\frac{1-t^2}{2(1+t+2s)^2},\quad
 D_*=\frac{\sqrt{s(s+t)(s+1)(s+t+1)}}{(1+t+2s)^2},
\]\[
 v_l=\frac1{2\pi}\int_0^{2\pi}V(B+2D_*\cos x)e^{-ilx}\dd x.
\]
Then
\begin{equation}\label{p2:asyjac}
       \log\frac{H_{N,k,m}}{J_{N,q,m}}
          = T_m(V)+\frac12\sum_{l\ge1}l|v_l|^2+o(1).
\end{equation}
In particular, for $m+k=o(N^{2/3})$,
\begin{equation}\label{p2:scalejac}
  \frac{H_{N,k,m}}{(d/2)^m J_{N,q,m}}
      =\exp\left(-\frac{W'(1)}{W(1)}
                      \frac{m(m+q)}{N+q+2m}+o(1)\right).
\end{equation}
\end{maintheorem}

\begin{proof}\markpf{p2:jac}
Lemma~\ref{p2:poly} holds also with the integral over $[0,1]$ and density $e^V$, since the added moments are $O(a^j)$. Apply it to $(1-u)^q P^2$ for $\deg P<m$. Thus the two Gram matrices bound each other in the order of quadratic forms up to factors $1+O(e^{-cN})$. Their log determinants differ by $O(me^{-cN})$. The Vandermonde determinant formula now gives
\[
   H_{N,k,m}/J_{N,q,m}=(1+o(1))\,\mathbb E\exp\left(\sum_{j=1}^m V(U_j)\right),
\]
where the joint density is proportional to $\prod_{i<j}(u_i-u_j)^2\prod_i w(u_i)$ on the unit cube.

Write $Y=\sum_j V(U_j)$. At real tilt $z$ the weight becomes $e^{zV}w$. If $P$ denotes projection onto the first $m$ orthogonal polynomials for this weight, the mean and variance at tilt $z$ are
\[
         \operatorname{tr}(PVP),\qquad
         \|(I-P)VP\|_{\rm HS}^2 .
\]
Indeed they are the first two derivatives at zero of $\log\det(Pe^{hV}P)$ on the range of $P$, by the same Gram formula. In particular $\mathbb E Y=T_m(V)$. In the variance the squared Hilbert--Schmidt norm equals half the integral of $(V(x)-V(y))^2|P(x,y)|^2$ against the two copies of the tilted measure. Hence the variance is bounded by $\|V'\|_\infty^2$ times the variance for $V(u)=u$ in the same measure. The latter is at most one because multiplication by $u$ is a tridiagonal contraction. Integrating twice in $z$ gives
\[
       \mathbb E e^{z(Y-\mathbb E Y)}\le\exp(z^2\|V'\|_\infty^2/2).
\]
This gives uniform integrability at $z=1$.

For the untilted weight the diagonal entries $b_j$ of multiplication by $u$ and the entries $a_j$ between indices $j-1$ and $j$ are
\[
 b_j=\frac12+\frac{N^2-q^2}{2h_j(h_j+2)},\qquad
 a_j^2=\frac{j(j+q)(j+N)(j+q+N)}{h_j^2(h_j^2-1)},\qquad
 h_j=N+q+2j .
\]
For instance, apply $w^{-1}(d/du)^j$ to $u^{N+j}(1-u)^{q+j}$ and divide by the leading coefficient $(-1)^j h_j!/(h_j-j)!$. The coefficient of $u^{j-1}$ is $-j(N+j)/h_j$. Integration by parts gives the monic squared norm $j!(h_j-j)!\,\mathrm B(N+j+1,q+j+1)/h_j!$. Subtract successive coefficients and divide successive norms to obtain the formulas.

If $s>0$, the entries at each fixed offset from $m$ tend to $B,D_*$. Thus the right limit is the Laurent matrix of symbol $B+2D_*\cos x$. The central limit theorem of Breuer and Duits \cite[Corollary 2.2 and Theorem 2.3]{bd} gives convergence of $Y-\mathbb E Y$ to a centred Gaussian of variance $\sum_{l\ge1}l|v_l|^2$. Their support condition holds on $[0,1]$, and $V$ may be extended smoothly with compact support. Apply the result on subsequences of strictly increasing $m$, filling unused indices with arbitrary Jacobi weights on the same interval. If $s=0$ the variance is at most $\|V'\|_\infty^2 a_m^2=o(1)$. In both cases the exponential bound gives \eqref{p2:asyjac}.

Finally the diagonal telescopes to
\[
 T_m(1-u)=\frac{m(m+q)}{N+q+2m},\qquad
 T_m((1-u)^2)=\sum_{j<m}\big((1-b_j)^2+a_j^2+a_{j+1}^2\big)
                 =O\left(\frac{m(m+q)^2}{N^2}\right).
\]
Taylor's formula at one now gives \eqref{p2:scalejac}.
\end{proof}

\section{Ratios and arbitrary positive powers}\label{p2:sec6}
\begin{maintheorem}\label{p2:ratios}
Put $A_\infty=1$ and $r_j=A_{j+h}/A_j$. There are $N_0$ and $\delta>0$ such that for all $N\ge N_0$, $h\in\{1,2,\ldots,\infty\}$ and $\lambda>0$ the list $(r_{N+i}^{\lambda})_{0\le i\le\delta N}$ consists of moments of a positive measure on $[0,1]$. Dividing by $r_N^\lambda$ gives the moments of a product of a Poisson number of independent identically distributed factors in $[0,1]$. The law of a factor can be chosen independently of $\lambda$.

All order-$m$ minors of $(\nabla^k r_{N+i+j}^{\lambda})_{i,j\ge0}$ are positive if $k+2m\le\delta N$. For every $0<\lambda\le1$ the full sequence $(A_j^{-\lambda})_{j\ge2}$ cannot be a Hausdorff moment sequence, even if all $A_j$ are positive.
\end{maintheorem}
\begin{proof}\markpf{p2:ratios}
Put $b_j=1-A_j$. Along the indicated block each of $b_j,b_{j+h},b_j-b_{j+h}$ is a moment sequence. For the difference use Lemma~\ref{p2:poly} with $(1-u^h)W(u)$. The lower bound on the fixed interval $I$ there is uniform in $h$ since $1-u^h\ge1-u$, and the error in \eqref{p2:local} stays uniformly bounded by twice its majorant. Take $b_\infty=0$.

Products of moment lists correspond to products of independent variables, with the masses multiplied. Thus on this block
\[
           \log r_j=(b_j-b_{j+h})\sum_{l\ge1}\frac1l
                             \sum_{v=0}^{l-1} b_j^v b_{j+h}^{l-1-v}
\]
is represented by a finite positive measure $\nu$, since the masses sum to $\log r_N$. The first summand makes the functional strictly positive on nonzero nonnegative polynomials of the allowed degree. Exponentiating gives the claimed product law with parameter $\lambda\log r_N$ and factor distribution $\nu/\log r_N$. Indeed its $i$th moment is
$\exp(\lambda\int (u^i-1)\dd\nu)$. The term with one factor preserves strict positivity. Theorem~\ref{p2:signs} gives the argument for arbitrary minors.

For the obstruction take $P(u)=-2+16u-35u^2+22u^3$, $P^2=\sum c_i^* u^i$. If $A_j^{-\lambda}$ were moments starting at $j=2$, their limit one would give mass one at $1$. Integrating $P^2$ against the remaining measure would give
$\sum c_i^* A_{2+i}^{-\lambda}\ge1$ since $P(1)=1$.

Use $C<5.84$ from $\beta>0.278$. Put $L_j=\log(5.84/(C A_j))$ and $F(v)=\sum c_i^* e^{vL_{2+i}}$. The table in Theorem~\ref{p1:firsteleven} gives $F(1)<0.996$, $0<L_j<5/4$ for $2\le j\le8$, and
\[
 F''(0)>0.19,\quad F'''(0)>-0.03,\quad F^{(4)}(0)>-0.13,\quad
 F^{(l)}(0)>0\quad(5\le l\le12).
\]
The rational check in \texttt{obstruction.py} uses $3.14159265358979<\pi<3.14159265358980$ and the first 32 terms of $2\operatorname{arctanh}x$ with $x=\tanh(L_j/2)<3/5$, bounding the tail by $2x^{65}/(65(1-x^2))$. On $[0,1]$ the remainder after degree ten in $F''$ is at most $4(5/4)^{13}\sum|c_i^*|/11!<0.02$. Thus $F$ is convex and $F(0)=1$. For $0<\lambda\le1$ we obtain $\sum c_i^* A_{2+i}^{-\lambda}=(C/5.84)^\lambda F(\lambda)<1$, a contradiction.
\end{proof}
\begin{research}\label{question-1}
For $m/N\to s>0$ and $k/N\to t>0$, determine the region in which $H_{N,k,m}$ is eventually positive along every such sequence. Does its boundary occur when the limiting Jacobi interval first reaches a singularity or a zero of the continued density?
\end{research}

\Needspace{10\baselineskip}
\part{Variation of the phase}
\section{A recursion for the coefficients}\label{p3:sec1}
Write $E_m$ for the best uniform approximation error of $|x|$ on $[-1,1]$ by polynomials of degree at most $m$. Varga and Carpenter \cite[(1.19)]{vc} proposed
\begin{equation}\label{p3:vc}
 2n E_{2n}\sim \beta+\sum_{j\ge1}(-1)^j K_j n^{-2j},
                     \qquad K_j>0\quad(j\ge1).
\end{equation}
Put $C=16/(\pi^2\beta)$ and $A_j=(2\pi)^{2j}K_j/(C(2j)!)$. By Theorem~\ref{p1:increasing}, $A_j$ eventually increases to one.

\def\values{1/0.1499900,2/0.2963676,3/0.4615779,4/0.6131415,5/0.7312175,6/0.8133110,7/0.8669064,8/0.9013492,9/0.9239451,10/0.9393818,11/0.9504082,12/0.9586005,13/0.9648820,14/0.9698187,15/0.9737757,16/0.9769988,17/0.9796604,18/0.9818841,19/0.9837613,20/0.9853606,21/0.9867344,22/0.9879231,23/0.9889586,24/0.9898662,25/0.9906661,26/0.9913748,27/0.9920055,28/0.9925694,29/0.9930755,30/0.9935315,31/0.9939438,32/0.9943179}
\def\curve{(20,0.0000000)(21,0.0000000)(22,0.0000000)(23,0.0000000)(24,0.0000000)(25,0.0000000)(26,0.0000000)(27,0.0000000)(28,0.0000000)(29,0.0000000)(30,0.0000001)(31,0.0000003)(32,0.0000010)(33,0.0000029)(34,0.0000077)(35,0.0000191)(36,0.0000452)(37,0.0001014)(38,0.0002168)(39,0.0004429)(40,0.0008664)(41,0.0016263)(42,0.0029351)(43,0.0051026)(44,0.0085596)(45,0.0138775)(46,0.0217774)(47,0.0331249)(48,0.0489015)(49,0.0701532)(50,0.0979112)(51,0.1330911)(52,0.1763777)(53,0.2281056)(54,0.2881524)(55,0.3558583)(56,0.4299865)(57,0.5087344)(58,0.5897985)(59,0.6704932)(60,0.7479106)(61,0.8191091)(62,0.8813120)(63,0.9320945)(64,0.9695440)(65,0.9923761)(66,1.0000000)(67,0.9925280)(68,0.9707324)(69,0.9359589)(70,0.8900061)(71,0.8349854)(72,0.7731756)(73,0.7068832)(74,0.6383192)(75,0.5694994)(76,0.5021720)(77,0.4377728)(78,0.3774073)(79,0.3218548)(80,0.2715918)(81,0.2268268)(82,0.1875438)(83,0.1535494)(84,0.1245181)(85,0.1000355)(86,0.0796358)(87,0.0628329)(88,0.0491449)(89,0.0381125)(90,0.0293115)(91,0.0223599)(92,0.0169216)(93,0.0127064)(94,0.0094688)(95,0.0070035)(96,0.0051424)(97,0.0037489)(98,0.0027139)(99,0.0019512)(100,0.0013934)}
\begin{figure}[t]
\centering
\begin{tikzpicture}[x=.142cm,y=3.4cm]
\draw[ink!65,->] (0,0)--(35,0)node[right]{$j$};
\draw[ink!65,->] (0,0)--(0,1.13)node[above]{$A_j$};
\draw[ink!50,dashed](0,1)--(33,1);
\foreach \i in {8,16,24,32}{\draw[ink!65] (\i,0)--(\i,-.022) node[below]{$\i$};}
\foreach \i/\lab in {.5/\tfrac12,1/1}{\draw[ink!65] (0,\i)--(-.45,\i)node[left]{$\lab$};}
\foreach \x/\y in \values{\fill[sea](\x,\y)circle(1.15pt);}
\begin{scope}[shift={(49,0)},x=.07cm,y=3.4cm]
\fill[mist](26,0)rectangle(40,1.02);
\draw[ink!65,->](19,0)--(102,0)node[right]{$L$};
\draw[ink!60,dashed](66,0)--(66,1);
\draw[ink,line width=1.1pt]plot[smooth]coordinates{\curve};
\draw[rust,->](37,.53)--(33,.19);
\node[anchor=west,rust,align=left]at(24,.65){$<1/16000$};
\node[anchor=west,ink] at(75,.98){$L^{66} e^{-L}$};
\foreach \i in {26,40,66,96}{\draw[ink!65](\i,0)--(\i,-.021)node[below]{$\i$};}
\end{scope}
\end{tikzpicture}
\caption{At left, the bounds of Theorem~\ref{p3:finite}. At right, the density in \eqref{p3:cut} for $j=33$, scaled to peak at one. The shaded interval carries less than $1/16000$ of its mass.}
\label{p3:fig:cut}
\end{figure}

\begin{maintheorem}\label{p3:finite}
For the coefficients in \eqref{p3:vc},
\[
              0<A_1<A_2<\cdots<A_{32}<1 .
\]

\end{maintheorem}

In polynomial coordinates the initial phase $\arcsin(\sqrt s\,x)/\sqrt s$ contributes $x^3/6$ to the first variation. Angular coordinates remove the cubic term before integration.

\section{The phase in angular coordinates}\label{p3:sec2}
Use the formal variable $s$, evaluated asymptotically at $-1/(4n^2)$, and set
\[
 B(s)=\beta+\sum_{j\ge1}4^j K_j s^j,\qquad
 \gamma=\partial_s\log B,\quad
 \xi(x)=\frac{\sin(\sqrt s\,x)}{\sqrt s},\quad w=x^2 .
\]
Every integral and every expansion at infinity below is coefficientwise in $s$. The symbol $[\,\cdot\,]_{\ge0}$ keeps the nonnegative powers of $w$ at infinity.

We recall the phase input from \eqref{p1:Lzero}, \eqref{p1:formal}--\eqref{p1:recur}, Lemma~\ref{p1:bounds}. On $y>0$ take $G_s(y)=(\Theta_s(iy)-\pi)/i$ with $y$ approached from below. Write
\[
 g(x)=G_s(\xi(x)),\quad Z=\cosh g,\quad X=x\partial_x Z,\quad
 G=g/x,\quad S=\partial_x g=G+2w\partial_wG.
\]
The imaginary part on this bank is fixed by $\Ima Z=\xi/B$. In the variable $y$, $G_s$ is the sum of $\arcsin(\sqrt{s}\,y)/\sqrt{s}$ and $\sqrt{1-sy^2}$ times a Cauchy transform with odd inverse powers. Denote the negative powers of $G$ by $\sum_{j\ge0}h_j(s)w^{-j-1}$. Initially
\[
 h_j(0)=\frac2\pi\int_0^\infty x^{2j}\rho(x)\dd x,\qquad
             \rho(x)=\Ima G_0(x).
\]
Write $1-t\cot t=\sum_{k\ge1}c_k t^{2k}$. The equation for the other powers is
\begin{equation}\label{p3:cot}
 [G]_{\ge0}=1-\sum_{k\ge1} c_k s^k
       \sum_{l=0}^{k-1}\binom{2k-1}{2l}h_l(s)w^{k-1-l}.
\end{equation}
Indeed in the Cauchy integral substitute $y=\xi(x)$ and use the same substitution for the integration variable. Its kernel before division by $x$ becomes
\[
 \frac{\xi'(x)\xi'(t)}{\xi(x)^2-\xi(t)^2}\,\xi(x)
   =\frac{\sqrt s}{2}
      \{\cot(\sqrt s(x-t))+\cot(\sqrt s(x+t))\}\,\xi'(t)
\]
with $\xi'(t)$ absorbed into the new density.
The two simple fractions give the moments $h_l$ and the remaining odd powers give \eqref{p3:cot}. Equivalently one can compare Laurent coefficients, where the substitution is a formal change of variable in residues.

\subsection*{The factor for the contacts}
Factor $X=\mathcal F T$, where $\mathcal F$ is entire in $w$ at each order and $T$ is regular off $[0,\infty)$ with constant term one at infinity. At $s=0$ these are the factors of \eqref{p1:der},
\begin{equation}\label{p3:initial}
 \mathcal F_0(w)=F(i\sqrt w)=F(0)\prod_{j\ge1}(1+w/a_j^2),\qquad
 T_0(w)=\int\frac{w}{w-v}\dd\lambda(v),\qquad
 \dd\lambda(x^2)=\frac{2\dd x}{\pi\beta\mathcal F_0(x^2)} .
\end{equation}
Here $a_j$ are the positive contacts of the limiting residual, and the last formula denotes the image under $x\mapsto x^2$ on $x>0$.

For precision, in the factorization of Section~\ref{p1:sec4} substitute $y=\xi(x)$ and multiply the entire factor by $x\xi'/\xi$. The other factor has acquired nonnegative powers at infinity. Subtract the nonnegative powers from the logarithm of its ratio to $T_0$ and transfer their exponential to the entire factor. This gives the stated normalization, since the transferred coefficients are polynomials. On the two banks the jump of $X$ is given by $x\xi'/B$ as its imaginary part from below. Consequently
\begin{equation}\label{p3:T}
 T(w)=\int \frac{w\,c(v)}{w-v}\dd\ell(v),\qquad
 \dd\ell(x^2)=\frac{2\dd x}{\pi B\mathcal F(x^2)},\quad
 c(v)=\cos\sqrt{sv},\quad j(v)=\sinc\sqrt{sv},
\end{equation}
where $\sinc t=\sin(t)/t$ and $\int c\dd\ell=1$. To see this, integrate the jump of $T/w$ around the cut. The small circle vanishes since $X=O(\sqrt w)$ at zero and $\mathcal F(0)$ is invertible. The densities at infinity decay exponentially in $\sqrt v$ up to powers by the estimates for the original factors. The change of variable preserves these bounds at each fixed order.

\section{Two projections of the same derivative}\label{p3:sec3}
Write $\calC[\nu](w)=\int(w-v)^{-1}\dd\nu(v)$ and $f[w,v]=(f(w)-f(v))/(w-v)$. A dot denotes $\partial_s$ at fixed $w$. Put
\begin{equation}\label{p3:velocity}
 V=\frac{\dot G}{S},\quad D=\pospart V,\quad
 \La=2w\partial_w\log\mathcal F,\quad U=\partial_s\log\mathcal F.
\end{equation}

\begin{maintheorem}\label{p3:flow}
The polynomial $[s^n]D$ has degree at most $n$. There is a signed measure at each order, written collectively as $\nu$, for which
\begin{align}
 V&=D-\calC[\nu],\label{p3:V}\\
 U&=\La D+2w\partial_wD+\pospart{2wD\,\partial_w\log T}
              -\int\La[w,v]\dd\nu(v).\label{p3:U}
\end{align}
The evolution of the data is
\begin{equation}\label{p3:update}
 \dot G=SV,\qquad \dot\La=2w\partial_w U,\qquad
                \partial_s\dd\ell=-(\gamma+U)\dd\ell .
\end{equation}
\end{maintheorem}

\begin{maintheorem}\label{p3:entire}
Define
\begin{equation}\label{p3:R}
 R(v)=c(v)D(v)+\gamma j(v)+\frac{j(v)-c(v)}{2s}.
\end{equation}
Then
\begin{equation}\label{p3:driving}
 \boxed{\displaystyle\int R\dd\ell=0,\qquad
  T(w)\calC[\nu](w)=\int\frac{v R(v)}{w-v}\dd\ell(v).}
\end{equation}
In particular, $D$ and the previous densities determine $\gamma$ and $\nu$ at each step. All the elementary functions of $sv$ in \eqref{p3:R} are entire.
\end{maintheorem}

\begin{proof}[Proof of Theorems~\ref{p3:flow} and \ref{p3:entire}]\markpf{p3:flow}\markpf{p3:entire}
By \eqref{p3:cot}, $[s^i]S$ has degree at most $i-1$ at infinity for $i\ge1$, while $S_0=1+O(1/w)$. Divide $\dot G$ by $S$ in descending powers of $w$ at each order to obtain the asserted degree bound. The division uses the negative powers of $V$ only at earlier orders.

The jumps of $Z$ and $X$ differ by a derivative. Their ratio gives the polynomial at each order
\[
 Q=\frac{\dot\xi-\gamma\xi}{x\xi'}=
             \frac{1-j(w)/c(w)}{2s}-\gamma\frac{j(w)}{c(w)}.
\]
Consequently $Y=\dot Z-QX$ has zero jump, is regular at zero and vanishes there, since $Z(0)=-1$. In fact
\begin{equation}\label{p3:P}
 P=Y/\mathcal F=T(V-Q)
\end{equation}
is polynomial at each order with zero constant term. Away from the negative zeros of $\mathcal F_0$ one can use the first quotient. At those zeros one uses the second expression, since $S_0$ is nonzero there by strict positivity of the derivative of the real phase at every contact. At infinity take the circles $|w|=((l+1/2)\pi)^2$. The asymptotic expansions of the phase and of $T$ are uniform up to the cut on either side by Lemma~\ref{p1:bounds} and Section~\ref{p1:sec4}. They remain so coefficientwise after substitution, by the differentiated estimates there. Thus $S_0$ is bounded away from zero on these circles for large $l$, and $T(V-Q)$ grows at most polynomially. Cauchy's inequalities give the claim.

As in \eqref{p1:recip}--\eqref{p1:splitflow}, $1/T=1-\calC[\sigma]$ with signed measures at positive orders. Indeed $T_0$ has no zeros off the cut and has nonzero imaginary part on its open banks. Near zero $T$ is of order $\sqrt w$ with invertible leading coefficient, by $X$ and $\mathcal F$. Therefore the small circle vanishes in Cauchy's formula for $1/T-1$. At infinity its jump has exponential decay in $\sqrt v$ up to powers. Splitting $P(w)$ as $P(v)+(w-v)P[w,v]$ gives \eqref{p3:V} with $\dd\nu=P\dd\sigma$.

To eliminate $j/c$, use \eqref{p3:P} in the form
\[
              T(D-Q)=P+T\calC[\nu].
\]
In powers $w^k$ with $k\le0$ the left side equals $\int w R(v)/(w-v)\dd\ell(v)$. Indeed subtracting the value of the polynomial $D-Q$ at $v$ produces a polynomial divisible by $w$, and $c(v)(D(v)-Q(v))=R(v)$. Comparing constants and then the negative powers proves \eqref{p3:driving}. The equality of Cauchy transforms also follows directly, since the remaining polynomial in their difference vanishes at infinity. The coefficient multiplying $\gamma$ in the scalar equation is $\int j\dd\ell=1+O(s)$.

Finally $\dot Z=VX$ implies
\[
  U+\partial_s\log T=2w\partial_w V+
       \big(\La+2w\partial_w\log T\big)V.
\]
Insert \eqref{p3:V}. Split $-\La\calC[\nu]$ into $-\int\La[w,v]\dd\nu(v)$ and $-\calC[\La\,\nu]$. Subtract the right side of \eqref{p3:U} from $U$. The resulting expression extends through the positive cut, since $U,\La$ have poles only at the negative zeros of $\mathcal F_0$. It also extends through the negative zeros, since the expression from the logarithmic derivative uses there only $T$, its derivatives, polynomials and Cauchy transforms on the positive axis. Here $T_0$ has no negative zeros. The singularities at zero are removable in the first representation. On the same large circles the second representation tends to zero, by the decay of the Cauchy transforms and the polynomial subtraction. Liouville's theorem proves \eqref{p3:U}. These operations are justified inductively, since $\La_0(w)=\sum_i2w/(w+a_i^2)$ has polynomial bounds with derivatives near the positive axis and the formula gives such bounds at each new order. The update equations now follow by differentiation.
\end{proof}

\subsection*{The direction of the first change}
Let $\mu=h_0(0)$ and $t=\int v\dd\lambda(v)$. The constant term of $D$ at order zero is $-\mu/3$ by \eqref{p3:cot}, and \eqref{p3:R} reads
\[
                 R_0(v)=-\mu/3+\gamma_0+v/6 .
\]
Thus $\gamma_0=(2\mu-t)/6$ and $K_1=\beta(2\mu-t)/24$. The centred function $(v-t)/6$ determines all the inverse powers in the first velocity. In particular
\[
           [w^{-1}]V_0=-\frac16\int(v-t)^2\dd\lambda(v).
\]
At the following orders we use the same division on the positive axis. The initial contacts in \eqref{p3:initial} suffice throughout.

\section{The finite signs}\label{p3:sec4}
\begin{proof}[Proof of Theorem~\ref{p3:finite}]\markpf{p3:finite}
The calculation in \texttt{angular32.cpp} uses $.278<\beta<.286$ and the contact bounds of Sections~\ref{p1:sec5} and~\ref{p1:sub12.8}. To obtain the intervals in Figure~\ref{p3:fig:cut} we integrate the signed term of \eqref{p3:U} using only $\ell$.

\smallskip\noindent\emph{Division at a negative point.}
Use $g_{ab}(v,z)=v^a/(1+zv)^b$ with $z=a_i^{-2}$ or zero. Set
\[
 l_a(z)=\int g_{a1}(v,z)c(v)\dd\ell(v),\quad
 m_a(z)=\int g_{a1}(v,z)\dd\nu(v),\quad
 r_a(z)=\int g_{a1}(v,z)R(v)\dd\ell(v).
\]
Equation \eqref{p3:driving} gives
\begin{equation}\label{p3:divide}
 l_0(z)m_a(z)=r_{a+1}(z)-\sum_{q<a}m_q(0)l_{a-q}(z).
\end{equation}
Indeed take $w=-1/z$, subtract the first $a$ terms at infinity and divide by the remaining power of $-z$. Expand in $-z$ about the chosen point to get higher denominators. For $a<b-1$ use $g_{ab}=g_{a,b-1}-z g_{a+1,b}$. The constant coefficient of $l_0(z)$ is positive.

The rational basis suffices because $w\partial_w g_{ab}=(a-b)g_{ab}+b g_{a,b+1}$. For the divided difference in \eqref{p3:U} telescope products of $w$, $1/(1+zw)$ and $w/(1+zw)$. The last two divided differences have the common denominator $(1+zw)(1+zv)$ and numerators $-z$ and $1$. After the first 47 poles expand $zv/(1+zv)$ through degree seven in $zv$ and retain the term $-(zv)^8/(1+zv)$. Use the sum of the eighth powers of $z$ and the interval from zero to $a_{48}^{-2}$ for its parameter. This encloses the infinite sum since, with the common moments fixed, \eqref{p3:U} and the update for $\La$ act linearly on each such summand.

\smallskip\noindent\emph{Initial moments.}
Use the brackets for the first 384 contacts and the power sums for the remainder from the proof of Theorem~\ref{p1:firsteleven}. The program repeats the inclusions and the four-point Gaussian integrations there with $x=t^2$, $0\le t\le11$. For $0\le q\le31$, the omitted integral of $x^{2q}\rho(x)$ is at most $6\cdot10^{-49}\cdot121^{2q}$, by $\rho(x)\le20xe^{-x}$ and $(x/121)^{63}\le e^{63(x-121)/121}$.

\smallskip\noindent\emph{All subsequent moments.}
Write $\dd\ell=\sum f_n s^n\dd\lambda$ and $D_+(x)=\mathcal F_0(x^2)/\mathcal F_0(0)$. Apply the even trapezoidal rule of mesh $1/65$ through $Y=269$ to $f_n(x^2)g_{ab}(x^2,z)/D_+(x)$, with half weight at zero. Normalize by the integral for $n=a=b=0$. Cancellations in the last division require absolute bounds on both errors.

For $|\Ima x|\le1$ and $t=|\Rea x|$ one has
\[
 |1+zx^2|\ge1-z>1/4,\qquad |1/D_+(x)|\le 10(1+t)e^{-t}
\]
by Section~\ref{p1:sub12.8}. In \texttt{guard} the coefficients $p_{n,i}$ majorize $|f_n(x^2)|$ by $\sum p_{n,i}(1+t)^{2i}$. Start with $p_{0,0}=1$. Replace each term $u g_{ab}$ of $[s^k]U$ by $|u|4^b(1+t)^{2a}$ and take absolute values in
\begin{equation}\label{p3:major}
 (n+1) f_{n+1}=-\sum_{k=0}^n [s^k](\gamma+U)\, f_{n-k}.
\end{equation}
The integration ranges give $a\le40-n$, $b\le31-n$, and the code verifies
\[
                  4^{31-n}\sum_i p_{n,i}\{2(i+40-n)+1\}! < 10^{149}.
\]
Since $\int_0^\infty (1+t)^k e^{-t}\dd t\le e k!$ and the normalizing integral exceeds $1/10$, shifting the Fourier integral to each boundary line bounds the sum of the nonzero frequencies by $1200\cdot10^{149}/(e^{130\pi}-1)<10^{-21}$. The same allowance encloses the error in the normalizing integral itself.

For $x>Y$ use \eqref{p3:major} again with $|u|x^{2a}/(1+zY^2)^b$ for each term. For the final moment ignore its denominator and use $1/D_+(x)\le 3xe^{-x}$. For each resulting power $x^k$, the tail of the mesh sum with weight $e^{-x}$ is at most $2I_k$, where
\[
 I_0=e^{-Y},\qquad I_k=Y^k e^{-Y}+k I_{k-1}.
\]
Indeed integrate on the mesh interval preceding each node and use $k/(65Y)<1/2$. The initial normalizer uses the same bound for $k=1$, covered by the unused margin in $10^{-21}$. We thus add 60 times the corresponding sum of $I_k$ to each normalized error bound.

The computation uses real intervals with a 64-bit significand. Each arithmetic endpoint and square root is widened by $1.5\cdot10^{-19}$ times the absolute rounded result plus $10^{-2200}$. The first factor exceeds twice the unit roundoff. The second covers the subnormal range. The contact brackets use interval signs, independently of the floating point proposals. The following table records outward bounds for $C A_j$. The list is in \texttt{angular32-bounds.txt}, with rational comparisons in \texttt{bounds.py}.

\def\intervalrows{1&0.867884&0.867885&17&5.668588&5.668589\\
4&3.547807&3.547808&20&5.701571&5.701572\\
8&5.215457&5.215458&24&5.727642&5.727643\\
12&5.546730&5.546731&28&5.743283&5.743284\\
16&5.653188&5.653189&32&5.753400&5.753402\\}

\begin{center}\small
\begin{tabular}{@{}crr@{\qquad}crr@{}}\toprule
$j$&Lower&Upper&$j$&Lower&Upper\\\midrule
\intervalrows
\bottomrule
\end{tabular}
\end{center}
Each lower endpoint exceeds the preceding upper endpoint, and the final upper endpoint is below $C$ by the bracket on $\beta$.
\end{proof}

\section{Two criteria for the higher signs}\label{p3:sec5}
Let $H(z)=b(\sqrt z)$, with $b$ the height of the period equation \eqref{p1:period} and $\Ima\sqrt z>0$. Put $W(L)=2e^L\Ima H(L^{-2}+i0)/(\pi L)$.
By Lemmas~\ref{p1:deform} and \ref{p1:jumplemma}, $H$ is bounded and holomorphic in a small slit disc, has conjugate continuous bank values away from zero, and $W(L)\to C$.

\begin{proposition}\label{p3:circle}
Suppose these continuation properties hold out to $|z|=26^{-2}$ and
\[
 \max_{|z|=26^{-2}}|H(z)-\beta|\le1/10,\qquad
 W(L)\ge\begin{cases}-1000&26\le L<40,\\ 1&L\ge40.\end{cases}
\]
Then all the sign inequalities in \eqref{p3:vc} hold.
\end{proposition}
\begin{proof}\markpf{p3:circle}
For $k=2j\ge66$, the dispersion formula \eqref{p1:dispersion}--\eqref{p1:momentlarge} gives
\begin{equation}\label{p3:cut}
  C A_j=\frac{d_j}{k!}+
        \int_{26}^\infty W(L)\frac{e^{-L}L^k}{k!}\dd L ,
                  \qquad |d_j|\le 26^k/10 .
\end{equation}
The gamma mass below $40$ decreases with $k$ and is at most
\[
  1-e^{-40}\sum_{l=0}^{66}\frac{40^l}{l!}<\frac1{16000}.
\]
Since $26^k/k!\le26^{66}/66!<9/2$, we obtain $CA_j>1-1001/16000-9/20>0$. The earlier orders follow from Theorem~\ref{p3:finite}.
\end{proof}

Put $A_0=\beta/C$ and $F_*(z)=(1-z)\sum_{j\ge0}A_jz^j$. Then $F_*(1)=1$ and $F_*'\in H^2$ since $A_{j+1}-A_j=O(j^{-2})$ by Theorem~\ref{p1:increasing}.

\begin{corollary}\label{p3:energy}
If any sign in \eqref{p3:vc} fails, then
\[
 \frac1{2\pi}\int_0^{2\pi}|F_*'(e^{it})|^2\dd t
   \ \ge\ \sum_{k=1}^{32} k^2(A_k-A_{k-1})^2+\frac{(1+A_{32})^2}{\sum_{k>32}k^{-2}}>130 .
\]
\end{corollary}
\begin{proof}
If $A_j\le0$ for some $j>32$, the total variation of the sequence from index 32 onwards is at least $A_{32}+1$. Apply Cauchy--Schwarz with weights $k$ and $1/k$, then Parseval. The intervals give $A_{32}>0.9943$ and put the finite sum in $(1.63473,1.63474)$. By convexity $\sum_{k>32}k^{-2}<\int_{32.5}^\infty t^{-2}\dd t$.
\end{proof}

\Needspace{10\baselineskip}
\part{The first cut of the Borel transform}
\def\lastindex{39}
\def\lastinc{37}
\def\circlebound{10^{20}}
\def\lastlow{4.745074}
\def\lasthigh{6.783685}
\def\tailorder{4}
\def\tailorderplus{5}
\def\maxpower{443}

\section{Two variations of the extremal problem}\label{p4:sec1}
Write $E_m(f)$ for uniform distance on $[-1,1]$ to polynomials of degree at most $m$. Put
\[
 X=2\pi n,\qquad 2nE_{2n}(|x|)\sim\sum_{j\ge0}(-1)^j c_j X^{-2j},
 \qquad c_0=\beta,\quad C=\frac{16}{\pi^2\beta}.
\]
Varga and Carpenter \cite[(1.19)]{vc} conjectured this expansion with $K_j=c_j/(2\pi)^{2j}>0$ for every $j\ge1$. The expansion and the eventual signs follow from Theorems~\ref{p1:expan} and \ref{p1:factorial}. The angular recurrence in Theorem~\ref{p3:finite} gives a finite test. We use it through $j=\lastindex$ and reduce positivity at all higher orders to two compact bounds.

Rotate the Borel variable to put the first singularity at one. Set
\[
 \bb(z)=\sum_{j\ge0}\frac{c_j}{(2j)!}z^{2j},\qquad
 A_j=\frac{c_j}{C(2j)!}.
\]
By Theorem~\ref{p2:borel}, near one we have
\begin{equation}\label{p4:germ}
 \bb(z)=\frac C2\left(\frac1{1-z}+\cD(z-1)\log(1-z)\right)
                  +\text{a holomorphic function}.
\end{equation}
Here $\cD(t)=\sum d_k t^k$ is analytic near zero and $d_0=d>0$ is the constant in $A_j=1-d/(2j)+O(j^{-2})$.

\begin{maintheorem}\label{p4:sing}
The function $\bb$ continues to $|\Rea z|<2$ cut along the real rays from $\pm1$ outwards. The radius of $\cD$ is one, with
\begin{equation}\label{p4:dlimits}
      \lim_{j\to\infty}\frac{d_{2j-1}}{2j}=\frac{2C}{\beta},
      \qquad
      \lim_{j\to\infty}d_{2j}=-\frac{Cd}{\beta}.
\end{equation}
For $1<x<2$ the upper value minus the lower value of $\bb$ equals $-i\pi C\cD(x-1)$. As $x\uparrow2$ the difference is asymptotic to $-i\pi C^2/(\beta(2-x)^2)$.
\end{maintheorem}

The difference of the two continuations thus detects the singularity at two.

\begin{maintheorem}\label{p4:precision}
For $1<\lambda<2$, take $\lambda-1<a<1$. Put
\[
 P_*(x)=\int_0^\infty\frac{e^{-s}\dd s}{1+(s/x)^2},\qquad
 M_a(X)=C\left(P_*(X)-\int_0^a \cD(t)P_*((1+t)X)\frac{\dd t}{1+t}\right).
\]
For $2N=\lambda X+O(1)$,
\begin{align}
 2nE_{2n}(|x|)&= M_a(X)+\sum_{j<N}(-1)^j(c_j-m_j) X^{-2j}
                +O_{\lambda,a}(\sqrt X e^{-\lambda X}),\label{p4:second}\\
 m_j&=C(2j)!\left(1-\int_0^a\frac{\cD(t)\dd t}{(1+t)^{2j+1}}\right).\nonumber
\end{align}
For each $0<q<1$, as $j\to\infty$,
\begin{equation}\label{p4:late}
 A_j=1-\sum_{k<j}d_k\,\frac{k!(2j-1-k)!}{(2j)!}+O_q((1+q)^{-2j}).
\end{equation}
\end{maintheorem}

Formula \eqref{p4:second} uses the function $\cD$. Formula \eqref{p4:late} uses just its first $j$ coefficients. To find them we vary the original problem in two directions. One direction has a direct interpretation at finite degree.

\subsection*{A polynomial multiplying the corner}
For $p>1/2$ use $H_p(x)=-|x|^p/\sin(\pi p/2)$, with $H_{2k}(x)=2(-1)^{k+1}x^{2k}\log|x|/\pi$. Write $B_p=\lim (2n)^p E_{2n}(H_p)$ and
\[
 \av{F}=\frac1\pi\int_0^\pi F(\sin^2 t)\dd t,\quad
 J_p(P)=\av{v^{p-1} P(v)^2}.
\]
The variable of the polynomial $P$ is $v=x^2$.

\begin{maintheorem}\label{p4:pol}
For every real polynomial $P$ with $P(0)>0$,
\begin{align}
 (2n)^p E_{2n}(H_p(x)P(x^2))&\sim\sum_{j\ge0}(-1)^j c_j(P,p)X^{-2j},
 \qquad c_0(P,p)=B_p P(0),\label{p4:family}\\
 \frac{c_j(P,p)}{\Gamma(2j+2p-1)}&\longrightarrow
 \frac{16p\,J_p(P)}{\pi^{2p} B_p P(0)}=:C_p(P).\label{p4:norm}
\end{align}
The remainder after $N$ terms with $2N=X+O(1)$ is equivalent to
\[
 (-1)^N\,\frac{C_p(P)}{2}\sqrt{2\pi}\, X^{2p-3/2}e^{-X}.
\]
At $p=1$ we have more precisely
\begin{equation}\label{p4:secondterm}
 \frac{c_j(P,1)}{C(2j)!}
  =\frac{\av{P^2}}{P(0)}-\frac{d\,P(0)}{2j}+O_P(j^{-2}).
\end{equation}
The expansions and coefficient estimates can be differentiated in the coefficients of $P$ in any fixed degree. The differentiated limits in \eqref{p4:norm} may vanish.
\end{maintheorem}

For example, let $\omega_n$ be the symmetric alternating measure of variation one on the contacts for $|x|$, oriented to integrate $|x|$ positively. For fixed $Q$ the coefficients of $2n\int |x| Q(x^2)\dd\omega_n$ in the convention of \eqref{p4:family}, divided by $C(2j)!$, are
\begin{equation}\label{p4:dual}
            2\av{Q}-Q(0)-\frac{dQ(0)}{2j}+O_Q(j^{-2}).
\end{equation}
For $Q=1-v$ only the negative term remains to first order. For perturbations vanishing at zero, the normalized second derivative at $P=1$ tends to the positive definite form $2\av{Q^2}$. Thus the same integral controls the size of the error and its sensitivity to the multiplier.

\begin{figure}[H]\centering
\begin{tikzpicture}[x=1cm,y=1cm]
\fill[mist] (0,.35) rectangle (5.8,1.32);
\draw[ax](-.55,.35)--(9.15,.35)node[right]{$x$};
\draw[ink,thick] (0,.35) --(0,1.32)--(5.8,1.32)--(5.8,.35);
\draw[coord,dashed] (2.9,.35)--(2.9,2.22) (5.8,.35)--(5.8,2.42);
\foreach \x/\s in {0/0,2.9/{L/2},5.8/L,8.7/{3L/2}}{\draw[ink](\x,.28)--(\x,.42) node[below=5pt]{$\s$};}
\node[ink] at (1.45,.82){$4g^2$};
\draw[rust,line width=1.15pt,domain=2.9:5.8,samples=71]plot(\x,{1.32+4.1*(5.8-\x)*exp(-3*(5.8-\x))});
\draw[sea,line width=1.15pt,domain=5.8:8.7,samples=71]plot(\x,{.35-4.1*(\x-5.8)*exp(-3*(\x-5.8))});
\draw[<->,ink](5.08,2.12)--(6.52,2.12);
\node[ink,above] at (5.8,2.12){$L-y\longleftrightarrow L+y$};
\node[rust] at (4.39,1.66){$+r(y)$};
\node[sea] at (7.4,-.38){$-r(y)$};
\draw[ink,->,thick](9.6,.89)--(10.82,.89);
\begin{scope}[shift={(11.25,.35)},x=2.8cm,y=1.68cm]
\draw[ax](-.05,0)--(1.09,0);
\draw[sea,very thick,domain=0:1,samples=80]plot(\x,{sin(180*\x)^2});
\node[sea]at(.5,1.24){$8g^2$};
\node[below]at(0,0){$0$};\node[below]at(1,0){$L$};
\end{scope}
\end{tikzpicture}
\caption{The correction to the trial density in \eqref{p4:trial}. At left the strip denotes the support of $4g^2$. The two additions have opposite signs at equal distances from $L$. After even extension and summation over all translates by $L$ they cancel. The right diagram shows the surviving density for $P=1$, up to scale.}
\label{p4:period}\end{figure}

\section{A change of period}\label{p4:sec2}
For $\Ima w>0$ near zero set
\[
 \xi_w(x)=\frac{\sin(\pi w x)}{\pi w},\qquad
 K_w f(x)=\pv\int_{\RR}w\cot(\pi w(x-y)) f(y)\dd y .
\]
At zero use $x$ and the Hilbert transform $H$, with kernel $1/(\pi x)$. The height $b=b(w;P,\eta)$ and an even density $f$ solve, for $x>0$,
\begin{equation}\label{p4:eq}
 b\sinh(x+K_w f)\,A(f)=\xi_w(x)^p P(\sin^2(\pi w x)),\qquad
 A(r)=\frac{\sin r}{1+\eta\sin r\cos r}.
\end{equation}
Take the power from positive imaginary $w$. We use $\eta=0$ except when $p=1$. All parameter statements are local near a given real $P$ and $\eta=0$. We denote the value at $w=0$ by $b_*$. At $\eta=0$ it is $B_pP(0)$ and the density is the angle $\rho$ of Theorem~\ref{p1:map}.

\begin{lemma}\label{p4:banks}
The solution near $(B_pP(0),\rho)$ is holomorphic in $w$ in a small upper half-disc and in the auxiliary parameters. It has lateral values and $b=b_*+O(w^2)$. For real parameters $b(-\bar w)=\overline{b(w)}$. At $\eta=0$, for real $P$ and all large $n$, $b(i/X;P,0)$ is the left side of \eqref{p4:family}.
\end{lemma}
\begin{proof}
We specify the changes to Lemma~\ref{p1:deform}. Use its equation divided by $B_pP(0) F(ix)$ near zero, and the equation solved for $f$ by the local inverse of $A$ on the tail, with the same fixed blend and multiplier there. At $w=\eta=0$ the linearization after rescaling the height by $P(0)$ is the isomorphism in that lemma. The extra multiplier $P(\sin^2(\pi w x))/P(0)$ differs from one by $O(|w|^2x^2)$ for $|wx|\le1$, and grows at most as $C\exp(2\pi\deg(P)|w|x)$ elsewhere. These estimates hold in the local norms of the lemma. The zeros of the sine retain the same powers. Near zero $A$ still vanishes simply at $\pi$, and near the tail $A^{-1}(z)=z+O(z^2)$. Thus the bounds on the equation and its first derivative used for the contraction there change by $O(|w|^2+|\eta|)$ from their values at zero. This proves the assertions on the solution, including the lateral limits by the same local compactness argument. The argument works with a variable positive tail weight $e^{\delta x}$ in place of $e^{x/2}$ for every fixed $0<\delta\le1/2$. Indeed the inverse uses exponential decay at rate one up to powers for the imaginary part of the reciprocal factor. In the translated kernel estimates $e^{-\delta x}$ still absorbs any fixed power.

At $w=i/X$ the change of variable in the strip proof of that lemma is $Z=-2ni\sinh(z/(2n))$. On the bottom edge $Z^2/(2n)^2=\sin^2(\pi w x)$. Hence the reflected difference in that proof now uses $H_p(Z)P(Z^2/(2n)^2)$. It is entire, even and grows at most as $|Z|^{2n}$ for $2n>p+2\deg P$. The continuous phase on the imaginary edge still runs from zero to $(n+1)\pi$, giving alternation in $Z^2$. Scaling the logarithm adds a polynomial of admissible degree. This proves the identity.
\end{proof}

For a function $a$ of $w$ obtained from these solutions use $a^\pm=a(\pm L^{-1}+i0)$, $L>0$, and
\[
 [a]=\frac{a^+-a^-}{2i},\qquad \bar a=\frac{a^++a^-}{2}.
\]
These operations keep the parameters fixed, even for complex parameters. Put $E=e^{-L}$. For $a=b$ and the analytic combinations used below, Cauchy's formula in $w^2$ gives
\begin{equation}\label{p4:disp}
 a(w)=a_0(w^2)+\int_{L_0}^\infty\frac{\mu_a(L)}{1-w^2L^2}\dd L,
 \qquad \mu_a(L)=\frac{2[a]}{\pi L},
\end{equation}
where $a_0$ is holomorphic near zero and $L_0$ is sufficiently large. We use $[a]=\op(E)$, proved below. Here $\op$ permits a fixed polynomial factor in $L$. It follows that the coefficient of $w^{2j}$ is $[z^j]a_0+\int L^{2j}\mu_a(L)\dd L$.

\subsection*{The leading term for a power}
Write $H_L$ for the Hilbert transform on a period, with kernel $L^{-1}\cot(\pi x/L)$, summing the translates first for a density on the line. On even densities,
\[
 K^\pm=H_L\mp i\Delta_L,\qquad
 \Delta_L f(x)=\sum_{k\ge1}\{f(kL-x)-f(kL+x)\}.
\]
The change of $A$ enters through its derivative.

\begin{lemma}\label{p4:leading}
Locally uniformly in the parameters,
\begin{equation}\label{p4:leadingf}
 \frac{2[b]}{\pi E L^{2p-1}}\ \longrightarrow\
                    \frac{16p}{\pi^{2p}b_*}J_p(P).
\end{equation}
\end{lemma}
\begin{proof}
Put $R=\bar f$, $S=[f]$, $Y=x+H_L R$ and $g=\xi_{1/L}^p P(\sin^2(\pi x/L))/\bar b$ on $0<x<L$. We use the estimates for the reflected arguments in Lemma~\ref{p1:jumplemma}. All tail estimates allow a polynomial in $1+x$ outside the first two periods. They hold in the local norms of Lemma~\ref{p1:deform}, including the rescaled norms at zero.

First $f^\pm=\op(e^{-x})$ on the tail by the inverse equation, since the translated kernel is logarithmically bounded there. For the preliminary trial take the half-difference divided by $i$ of the two inverse equations at $\bar b,R$ beyond a fixed large point, with a smooth cutoff. Up to $L$, $\Delta_LR=\op(e^{x-L})$ and the numerator is the same on both banks. Past $L$ the density is already $\op(E)$. The trial is therefore $\op(E)$ and so are its periodic transform and translated difference on the first two periods. Restoring the trial inside the kernels costs $\op(E)e^{-x}$ up to powers on the tail. On the initial interval the uncorrected difference costs $\op(E)$ with the equation weight at zero by oddness of $\Delta_LR$. The uniformly bounded inverse on the segment from this trial to the solution gives
\begin{equation}\label{p4:rough}
                [b],\ S,\ H_L S,\ \Delta_L S=\op(E).
\end{equation}
More explicitly one subtracts the two equations with fixed means, varying only their half-differences. The averaged derivative is a small perturbation of the invertible derivative at zero. This also proves the bounds for complex parameters.

For $\eta=0$ the reflected calculation in Lemma~\ref{p1:jumplemma} now applies with $g$ as above. The two leading reflected values on the plus bank at $L-x,L+x$ are
\[
       2E g e^{Y+iR},\qquad 2E g e^{-Y+iR-i\pi p}
                    \qquad(0<x\le L/2).
\]
The minus bank reverses the two imaginary signs. The polynomial takes the same value at all three arguments. The trial for $S/E$ equal to $4g^2$ on the first half and given by the preliminary trial divided by $E$ beyond the midpoint therefore has periodization
\[
 8g^2+2g e^{-Y}\{\sin R+\sin(R-\pi p)\}
\]
up to $\op(e^{-L/2})$, with the second term reflected evenly. Here and below one can blend over a unit interval at the midpoint. In the linearized equation for the difference left over, the term that grows is the transform of $8g^2$ multiplying $\cosh Y\sin R$. The other local terms after subtraction are combinations of $g\sin R\cos R$ and $g e^{-Y}\cosh Y\sin R$ times bounded trigonometric functions. This follows by inserting the two reflected values in $-\Delta_LR\cosh Y\sin R/E+4g^2\sinh Y\cos R$. On the tail the equation in inverse form divides these terms by $\sinh Y\cos R$. They have bounded norm, as does the contribution of the exponentially decreasing term in the periodization.

For $p=1$ and variable $\eta$ the two reflected values have the same leading terms. The quadratic remainder of $A^{-1}$ at $L-x$ costs $O_*(E^2 e^{2x})$ before taking the difference. In the difference it costs $O_*(E^2 e^{2x}(e^{-x}+E))$ since the two phases there differ by $O_*(e^{-x}+E)$. The periodization acquires the further term $4\eta g^2\sin R\cos R$ since $\sinh Y\sin R=g(1+\eta\sin R\cos R)$ to leading order. In the local subtraction the two terms combine to
\[
 4g A(R)\cos R+4g\sinh^2Y\, A(R)(\cos R-A'(R)).
\]
They are bounded in the equation norm after division on the tail, since $\cos R-A'(R)=O(\sin R)$ there. All bounds on the local terms use $g=O((1+x)^p)$ on the first half and $R=O((1+x)^C e^{-x})$ on its tail. Thus just the transform of $8g^2$ contributes on the scale $L^{2p-1}$.

Indeed the derivative at zero of the $\pi$-periodic Hilbert transform of $|\sin t|^{2p} P(\sin^2t)^2$ is $-J_p(P)$, by differentiating the cotangent and using $2p>1$. To justify the limit, split at $2|t|$ on each side of zero. The local contribution to the difference quotient is $O(|t|^{2p-1})$ by rescaling and subtraction at the pole. The remainder is dominated by a constant times $|\sin s|^{2p-2}$. The same split after rescaling a local interval gives convergence in the weighted equation norm, since the quotient is bounded and the tail multiplier decays exponentially. Hence
\[
              L^{1-2p}H_L(8g^2)\longrightarrow -a x,\qquad
             a=\frac{8J_p(P)}{\pi^{2p-1}b_*^2}
\]
locally and after multiplication by the linearized equation factor. The limiting height response to $a x\cosh Y A(R)$ is $pab_*$. Indeed $H$ commutes with $x\partial_x$, so differentiation of the limiting equation gives this response with density change $-a x\partial_x R$. The latter is admissible by the endpoint estimates, or by differentiating the dilation of the limiting equation. This proves \eqref{p4:leadingf}.
\end{proof}

\begin{proof}[Proof of \eqref{p4:family} and \eqref{p4:norm}]\markpf{p4:pol}
Use \eqref{p4:disp} with $a=b$ and Lemmas~\ref{p4:banks} and \ref{p4:leading}. The density is equivalent to $C_p(P)e^{-L}L^{2p-2}$. Finite geometric division at $w=i/X$ gives the expansion and \eqref{p4:norm}. For the stated truncation, the fraction retained in the remainder is the mean of $(1+(L/X)^2)^{-1}$ against a density asymptotic in total variation to the gamma law of shape $2N+2p-1$ and rate one. This mean tends to $1/2$, giving the result by Stirling's formula. The holomorphic part has geometric coefficient growth and contributes negligibly. All limits of normalized coefficients are locally uniform, so Cauchy's formula gives their derivatives.
\end{proof}

\section{The full contribution of the first period}\label{p4:sec3}
For the rest of the paper $p=1$. Unless an argument is shown, $b$ now means $b(w;1,0)$. Define holomorphic functions by
\begin{equation}\label{p4:uv}
 U(w)=\frac{\beta}{b^2}\left.\partial_\tau b(w;1+\tau(1-v),0)\right|_0,
 \qquad V(w)=\frac{\pi\beta}{2}\left.\partial_\eta b(w;1,\eta)\right|_0 .
\end{equation}
Write $\widehat a(t)=\sum a_j t^{2j}/(2j)!$ for the Borel transform when $a(w)\sim\sum a_j w^{2j}$. Thus $\widehat b=\bb$.

\begin{maintheorem}\label{p4:identity}
For each $\epsilon>0$,
\begin{equation}\label{p4:bridge}
        \frac{\mu_b(L)}{C e^{-L}}=
             \bar U+\frac{\bar V}{L}+O_\epsilon(e^{-(1-\epsilon)L}).
\end{equation}
Consequently
\begin{equation}\label{p4:jumpformula}
                    \cD(t)=-\widehat U'(t)-\widehat V(t).
\end{equation}
\end{maintheorem}

The cancellation in Figure~\ref{p4:period} recovers a factor $e^{L/2}$ by retaining both sides of $L$.

\begin{lemma}\label{p4:fold}
At $\eta=0$ and for any $P$ as in Theorem~\ref{p4:pol}, let
\[
 h=8H_L(g^2),\qquad
 Y^+=x+K^+ f^+,\qquad g^+=\xi_{1/L}P(\sin^2(\pi x/L))/b^+ .
\]
Up to $O_\epsilon(e^{-(1-\epsilon)L})$, $[b]/E$ is the height component of the solution of
\begin{equation}\label{p4:response}
 \sinh Y^+\cos f^+\,k+\cosh Y^+\sin f^+\,K^+k+g^+\frac{\alpha}{b^+}
  =-h\cosh Y^+\sin f^++4g^+\sin f^+\cos f^+ .
\end{equation}
Here $\alpha$ is the height change. The same conclusion holds on the minus bank.
\end{lemma}
\begin{proof}
We keep the notation of Lemma~\ref{p4:leading}. Let $\chi(y)$ be one through $L/2-1$ and zero past $L/2$ with a fixed smooth transition. On $x>0$ subtract the following trial from $S/E$ and call the result $k$, where
\begin{equation}\label{p4:trial}
 q(x)=4g(x)^2{\bf1}_{x<L}+\sgn(L-x)r(|L-x|),
 \qquad r(y)=2\chi(y) g(y)e^{-Y(y)}\sin R(y).
\end{equation}
Extend evenly. Since $g^2$ is periodic and even, $H_L q=h$ exactly. Set $\alpha=[b]/E$ and $a=\alpha/\bar b$.

We measure errors in the original equation on the initial interval and after division by $\sinh Y\cos R$ on the tail, with the fixed factors of Lemma~\ref{p4:banks}. In the estimates below $\op(E)$ on the initial interval includes the factor $x$ at zero. In particular an odd kernel error of size $\op(E)$ with the local $1/2$-H\"older bound vanishes there to order $1/2$ and multiplies $\sin R=O(\sqrt x)$. At infinity all divisions are made past a fixed large $T$.

\smallskip\noindent\emph{Up to the midpoint.}
For $x\le L/2$ the two arguments of the hyperbolic sine are
\[
               Y+\Delta_L S\ \pm i(H_L S-\Delta_L R).
\]
Here $\Delta_L R=\op(Ee^x)$. Taking the mean and using \eqref{p4:rough} gives $\sinh Y\sin R=g+\op(E)$, since $E^2 e^{2x}\le E$. On the opposite side the inverse sine equations give
\begin{equation}\label{p4:reald}
 \frac{\Delta_LR(x)}E=4g\cosh Y\cos R+\op(E e^x).
\end{equation}
Indeed the leading values at $L\mp x$ are $2Eg e^{Y+iR}$ and $-2Eg e^{-Y+iR}$ on the plus bank. In the mean the discarded terms cost $\op(E^2e^x+E^3 e^{3x})$, from the changes in the exponent and the cubic remainders respectively. Higher translates cost $\op(E^2e^x)$. The paired error vanishes at zero with the odd weight.

Taking the half-difference divided by $iE$, the left side of \eqref{p4:response} with means and $H_L$ in place of plus values and $K^+$ has right side
\[
 -h\cosh Y\sin R+
      4g\cosh^2Y\sin R\cos R-4g^2\sinh Y\cos R .
\]
The last two terms reduce to $4g\sin R\cos R$ to the required accuracy. In tail units the error in \eqref{p4:reald} costs $\op(E)$, as does the cubic term
$O_*(e^{-x}(Ee^x)^3/E)$. The displacement $\Delta_L S$ costs $\op(E)$ after division in the difference, since $S/E=\op(1)$ and $e^{-x}\Delta_LR/E=\op(1)$. The cutoff term in $q$ is zero on this half. This proves the mean equation with error $\op(E)$ in these units. In particular
\[
                 k=\op(e^{-x}+E)\qquad (T\le x\le L/2)
\]
by $H_L k=H_LS/E-h=\op(1)$.

\smallskip\noindent\emph{Past the midpoint.}
For $x=L-y$, $0\le y\le L/2$, periodicity gives $x+H_LR(x)=L-Y(y)$ and $H_LS(x)=-H_LS(y)$. Also
\[
           \Delta_LR(x)=R(y)+\op(Ee^{-y}+E^2e^y).
\]
In the next display unmarked functions on the right are evaluated at $y$. The inverse sine equation gives
\begin{align}
 S(L-y)/E&=2g e^Y\{\sin R+\cos R(H_LS-aE)\}+\op(E),\label{p4:nearL}\\
 S(L+y)/E&=-2g e^{-Y}\sin R+\op(E).\nonumber
\end{align}
For \eqref{p4:nearL} it matters that the difference of the cubic terms after division by $E$ is $\op(E^2e^{3y}(e^{-y}+E))$. The factor in parentheses bounds the difference of their phases and relative amplitudes. The higher powers have the same bound by the convergent series. The real shift $\Delta_L S$ costs $\op(Ee^y(e^{-y}+E))$. Both errors are $\op(E)$. The small translated argument at $y=0$ retains its local H\"older bound because the numerator vanishes there.

Now $2ge^Y\sin R=4g^2+2g e^{-Y}\sin R+\op(E)$. Cutting off the second term costs $\op(E)$ since it decays as $e^{-2y}$ up to powers. Also
\[
 \tan R(L-y)=2E g(y)e^{Y(y)}\cos R(y)+\op(E^2 e^y).
\]
Consequently on $L/2\le x\le L$ we have
\[
 k(x)=-\tan R(x)\big(a+H_L S(x)/E\big)+\op(E).
\]
This is precisely the mean equation in tail units, since $\coth Y(x)=1+\op(e^{-2x})$, the remaining term there is $\op(e^{-2x})$, and $g(x)/(\sinh Y(x)\cos R(x))=\tan R(x)+\op(E)$ on this range. For the last estimate use the mean of the two reflected inverse sines. The factor $1-\cos R(y)$ costs $O_*(e^{-2y})$. On $[L,3L/2]$ we have $k=\op(E)$ by \eqref{p4:nearL}. On $[3L/2,2L]$ use
\[
  S/E=\op\big(e^{L-x}(e^{L-x}+e^{x-2L}+E)\big)=\op(E)
\]
from the two nearest translates. Beyond $2L$ use $\op(e^{L-x})$. Thus the mean equation holds on the whole tail to the same accuracy.

\smallskip\noindent\emph{Restoring one bank.}
The bounds on $k$ imply $\Delta_L k=\op(E e^x)$ for $0\le x\le L$, with the odd weight at zero. Its coefficient in tail units is $\op(e^{-x})$. Changing $Y$ to $Y^+$ costs $\op(E e^x)$ up to $L$, and in tail units the terms with this change are multiplied by $k$ or by an exponentially decreasing coefficient. More explicitly the coefficient of $k$ can be kept equal to one by division on each bank. The other coefficients involve $\tan f^+$, $g^+/\sinh Y^+$ or $\coth Y^+$ times these factors. Their differences cost $\op(E)$ by \eqref{p4:rough} and the exponential bound on $1/\sinh Y^+$. This argument uses bounded real parts of the changes from $H_L S$ and $\Delta_LR$ for real parameters, and uniform boundedness of these changes on the first two periods also for nearby complex parameters. Beyond $L$ the same tail bounds suffice directly. The estimates in local norms follow from the product bounds on unit intervals and rescaling at zero as in Lemma~\ref{p4:banks}. The total equation error has norm $O_*(E e^{2\delta L})$ with tail weight $e^{\delta x}$ and the fixed polynomial factor in the norm. Choose $2\delta<\epsilon$ and apply the bounded inverse. Interchanging the banks gives the other assertion.
\end{proof}

\subsection*{Removing the periodic forcing}
\begin{proof}[Proof of \eqref{p4:bridge}]\markpf{p4:identity}
When $P=1$,
\[
 h(x)=-\frac{4L^2}{\pi^2\bar b^2}\sin(2\pi x/L).
\]
Replacing $\bar b$ by $b^+$ costs $\op(E)$ in \eqref{p4:response}. For the velocity $v_1(x)=\sin(2\pi x/L)$ we have
\begin{equation}\label{p4:commute}
                 K^+(v_1 f')=v_1(K^+f)'
\end{equation}
on even densities. For $\Delta_L$ this follows by translation and reflection. For $H_L$, integrate by parts in the commutator. The kernel left over is $-2\pi\sin(2\pi y/L)/L^2$, whose integral against $f$ vanishes.

The change of variable can be differentiated without assuming smoothness at the translated origins. Let $\psi_t$ be the flow of $v_1$. The transform $K^+$ commutes with composition by $\psi_t$ on even densities. For the periodic part this follows first on smooth functions from \eqref{p4:commute} and then by approximation in a smaller H\"older exponent. The flow commutes with translation by $L$ and fixes every multiple of $L/2$. Thus $f^+\circ\psi_t$ solves the equation with $x$ in the hyperbolic sine replaced by $\psi_t(x)$ and the right side composed with $\psi_t$. The changed equation is differentiable in $t$ in the equation norm. The solutions are differentiable by the implicit function theorem, since composition stays in the uniqueness neighbourhood for small $t$ in the weaker norm. The inverse proof in Lemma~\ref{p1:deform} works with any local exponent strictly between zero and $1/2$ at $p=1$, keeping the same weights at zero.

Consequently the forcing $h((g^+)'-\cosh Y^+\sin f^+)$ has zero height response. Removing it leaves $-h(g^+)'$ in the first term of \eqref{p4:response}. With the plus denominator in $h$ this equals
\[
               \frac{8L}{\pi (b^+)^2} g^+\cos^2(\pi x/L).
\]
The two right sides are now the $\tau$ and $\eta$ derivatives in \eqref{p4:uv} multiplied respectively by $8L/(\pi(b^+)^2)$ and $4$. Averaging the two bank formulas proves \eqref{p4:bridge}.
\end{proof}

\begin{proof}[Proof of \eqref{p4:secondterm} and \eqref{p4:dual}]
For general $P$, the finite sine sum $h$ has, on fixed intervals, the leading linear term in Lemma~\ref{p4:leading} with error $O(L^{-1})$ in the weighted equation after multiplication by the response factor. Indeed each sine has an error bounded by a constant times $(x/L)^3$, and $\bar b=b_*+O(L^{-2})$. The derivative operator on the bank differs from its limit by $O(L^{-2})$ by Lemma~\ref{p4:banks} and its proof. The remaining forcing in \eqref{p4:response} has a limit with the same $O(L^{-2})$ accuracy in equation units. Its height response is $P(0)$ times the response for $P=1$, by scaling at $w=0$. For $P=1$ that constant in $2[b]/(\pi E)$ is $-Cd$ by Theorem~\ref{p1:increasing} and Lemma~\ref{p1:jumplemma}. Thus
\[
 \frac{\mu_b(L)}{C e^{-L}}=\frac{\av{P^2}}{P(0)}-\frac{dP(0)}L+O(L^{-2}).
\]
Integration gives \eqref{p4:secondterm}. At $P=1$ the norm derivative is integration against $\omega_n$, by uniqueness of the norming functional on even functions. Indeed in $x^2$ there are exactly $n+2$ contacts, so the normalized annihilator is unique. Differentiate to get \eqref{p4:dual}.

There is also a finite formula for the first derivative in \eqref{p4:uv}. Writing $N=2n$ and $p_N$ for the best approximant to $|x|$, we obtain
\begin{equation}\label{p4:endatom}
 \left.\partial_\tau b(i/X;1+\tau(1-v),0)\right|_0
    = \frac{b(i/X)}{1-1/N}\int(1-x^2)\dd|\omega_n|(x).
\end{equation}
Indeed $(1-x^2)\omega_n$ annihilates degree $N-1$ by symmetry and is supported where $xp_N'=|x|$. The polynomial $p_N-xp_N'/N$ has degree below $N$. Its integral against this measure therefore gives
\[
 (1-1/N)\int(1-x^2)|x|\dd\omega_n
    = E_N(|x|)\int(1-x^2)\dd|\omega_n|.
\]
Here the sign of $\omega_n$ is the sign of $|x|-p_N$ at each contact. The norm derivative thus gives \eqref{p4:endatom} for all sufficiently large $n$.

In particular we can find the second term of the logarithmic coefficient without continuing the height past its first singularity. Write $t_*=\int v\dd\lambda(v)$ for the first moment in \eqref{p1:der}, so $\dd\lambda(x^2)=2\dd x/(\pi\beta F(ix))$ on $x>0$. Subtract the height response to the constant multiplier from that to $1-v$. After division by $w^2$, the right side of the limiting variation in \eqref{p4:eq} is $-\pi^2 x^3$. The scalar solvability condition in Lemma~\ref{p1:deform} integrates this forcing against $\dd\lambda(x^2)/x$ and multiplies by $\beta$. Thus $b_\tau-b$ has coefficient $-\pi^2\beta t_*$ at order two. Passing to this variation on the imaginary axis is justified by the sine quotient estimate and the exponential tail in Lemma~\ref{p4:banks}. From \eqref{p4:uv} and \eqref{p4:jumpformula} we obtain
\[
                 d_1=\pi^2(t_*+4K_1/\beta)>0.
\]
\end{proof}

\section{The second singularity}\label{p4:sec4}
\begin{lemma}\label{p4:real}
Suppose \eqref{p4:disp} holds for $a$ with $\mu_a(L)=O((1+L)^k e^{-L})$ for some fixed $k$. For $0<r<1$ the transform $\widehat a$ is analytic on $|\Rea t|<1$ and
\begin{equation}\label{p4:realest}
    \bar a=L\int_0^r e^{-Lt}\widehat a(t)\dd t+R_r(L),
 \qquad
       \int_{M}^{M+1}|R_r(L)|\dd L=O_r(e^{-r M}).
\end{equation}
\end{lemma}
\begin{proof}
The integral part of $\widehat a$ is $\int \cosh(st)\mu_a(s)\dd s$ and the part from $a_0$ is entire of exponential type. The latter gives the required estimate by integration to infinity. Choose $r<r'<1$ and split the former at $s=r'M$. Below the split we may integrate to infinity as well. The omitted integral from $r$ onwards is bounded by a constant times $e^{-rM}\int e^{rs}|\mu_a(s)|\dd s$. Above the split, the integral on $[0,r]$ costs $O((1+M)^{k+2}e^{-r'M})$, using $e^{-Lt}\cosh(st)\le e^{(s-L)_+r}$.

For the bank mean above the split the kernel is the principal value of $\tfrac L2((L-s)^{-1}+(L+s)^{-1})$. This follows from the Cauchy boundary formula in $L^2$, or by averaging the two regularized kernels and passing to the $L^2$ limit. The Hilbert transform bound in $L^2$ and Cauchy--Schwarz on the unit interval give $O((1+M)^{k+1}e^{-r'M})$. The nonsingular term satisfies the same bound. This proves \eqref{p4:realest}.
\end{proof}

\begin{proof}[Proof of \eqref{p4:jumpformula} and Theorem~\ref{p4:sing}]\markpf{p4:sing}
The densities of $U,V$ satisfy Lemma~\ref{p4:real} by \eqref{p4:rough} and Cauchy differentiation. Since $U(0)=1$, integration by parts in \eqref{p4:bridge} gives for every $0<r<1$
\begin{equation}\label{p4:err}
 \frac{\mu_b(L)}{C e^{-L}}=
        1-\int_0^r e^{-Lt}D(t)\dd t+R_r(L),\qquad
                    D=-\widehat U'-\widehat V ,
\end{equation}
with the bound in \eqref{p4:realest}. With $\epsilon<1-r$, taking the hyperbolic cosine transform gives, up to a holomorphic function on $|\Rea z|<1+r$,
\begin{equation}\label{p4:rep}
 \bb(z)=\frac C2\sum_{\pm}\left(\frac1{1\pm z}
                   -\int_0^r\frac{D(t)\dd t}{1+t\pm z}\right).
\end{equation}
The bounded interval omitted at the lower limit in $L$ contributes an entire function. Subtract $D(z-1)$ in the singular integral near one. This proves \eqref{p4:jumpformula} by uniqueness in \eqref{p4:germ} and gives the continuation and discontinuity asserted in Theorem~\ref{p4:sing}.

Write $b_\tau,b_\eta$ for the derivatives in \eqref{p4:uv}. By \eqref{p4:leadingf}, the leading constants in $\mu_a/e^{-L}$ for $a=b,b_\tau,b_\eta$ are
\[
          C,\quad 0,\quad -C b_\eta(0)/\beta .
\]
Indeed $2\av{1-v}=1$ cancels the denominator derivative in \eqref{p4:norm}. The last constant comes from varying $b_*$ in \eqref{p4:leadingf}. Since $b_\tau(0)=\beta$ and $V(0)=-d$ by \eqref{p4:err} and \eqref{p4:secondterm}, the constants for $U,V$ are respectively $-2C/\beta$ and $Cd/\beta$. Taking the difference of the two quotients in $U$ gives the factor two. The moment formula after \eqref{p4:disp} shows that the Taylor coefficients of $t^{2j}$ in $\widehat U,\widehat V$ tend to those same constants. This proves \eqref{p4:dlimits}. Summing the odd terms against $t^{2j-1}$ gives $(1-t)^2\cD(t)\to C/\beta$ as $t\uparrow1$. The bounded even coefficients do not contribute to this limit.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{p4:precision}]\markpf{p4:precision}
The density in \eqref{p4:err} with $r=a$ and $R_a$ omitted gives $M_a$ on $0<L<\infty$ by substitution. The remaining density has integral of its absolute value on $[k,k+1]$ bounded by $O(e^{-(1+a)k})$. Its $2N$th absolute moment is $O((2N)!/(1+a)^{2N})$ by comparison with the gamma integral. Geometric division, with the remaining denominator at least one, proves \eqref{p4:second}. The bounded interval and the holomorphic part again cost only geometric growth in the coefficients.

For \eqref{p4:late}, take $q<a<1$. The coefficients $d_k$ are $O(k+1)$, so the Taylor tail from order $j$ on $[0,a]$ costs $O_a(jt^j)$. Its integral against $(1+t)^{-2j-1}$ is $O(j4^{-j})$ by $t/(1+t)^2\le1/4$. Extending the retained terms to infinity costs $O_a(j^2(1+a)^{-2j}+j^2 4^{-j})$. Indeed use $t^k\le1$ up to one and $t^k\le t^{j-1}$ beyond one, retaining $(1+t)^{-2}$ for integration. The complete integrals are beta integrals, giving \eqref{p4:late}.
\end{proof}

\section{A compact test for the signs}\label{p4:sec5}
The two points $1$ and $2$ allow a circle of radius $9/5$ after removing the part of the cut up to $1+9/10$. Let
\[
 \mathcal R(z)=\frac{\bb(z)}C-\frac1{1-z^2}
                 +\int_0^{9/10}\frac{(1+t)\cD(t)\dd t}{(1+t)^2-z^2}.
\]
Use the holomorphic extension given by \eqref{p4:rep}, including at the crossings with the real axis.

\begin{maintheorem}\label{p4:finite}
We have $K_j>0$ for $1\le j\le J=\lastindex$ and $0<A_1<\cdots<A_{\lastinc}<1$. The following two bounds together imply $K_j>0$ for every $j$ by Cauchy's inequality.
\begin{equation}\label{p4:test}
 \int_0^{9/10}\frac{|\cD(t)|\dd t}{(1+t)^{2J+3}}\le\frac12,\qquad
              \max_{|z|=9/5}|\mathcal R(z)|\le\circlebound .
\end{equation}
\end{maintheorem}

\begin{proof}\markpf{p4:finite}
For $j>J$, Cauchy's inequality gives $A_j\ge1-1/2-\circlebound(5/9)^{2J+2}>0$ under \eqref{p4:test}. For the finite part we use the angular recurrence of Sections~\ref{p3:sec2}--\ref{p3:sec4}. All comparisons use enlarged intervals for $C A_j$. The last one gives
\[
                    \lastlow < C A_J <\lasthigh.
\]
The run allocates $44$ orders and stops at the first inconclusive sign, $K_{40}$. It also gives $A_{38}<1$ and $22.740309<d_1<22.740310$, using $t_*=2h_0-24K_1/\beta$ from \eqref{p1:b1} with $h_0=(2/\pi)\int_0^\infty \rho(x)\dd x$.

The calculation in \texttt{forward.cpp} uses an angular mesh of $1/88$ through $269$. After the first 47 poles use the geometric expansion of $zv/(1+zv)$ to degree $\tailorder$ with its signed rational remainder. The remainder uses $0\le z\le a_{48}^{-2}$ and the sum of $z^{\tailorderplus}$ over those poles. In the phase integral the tail from $121$ now costs at most $20\cdot121\,e^{-121}121^{2j}/(1-87/121)$ for $0\le j\le43$. In the angular integration the largest power in the tail bound is $\maxpower$. On the strip the computed factorial majorants are less than $10^{211}$, so the sum of the Fourier errors is bounded by $1200\cdot10^{211}/(e^{176\pi}-1)<10^{-21}$. The recurrence, the interval bounds on every coefficient and the rational comparisons are in the accompanying certificate.
\end{proof}

\subsection*{Extrapolation and positivity for all powers}
The high coefficients and the errors of extrapolation come from the same part of the cut. Their dependence on $p$ enters through a single density. Use $H_p$ and $B_p$ also for $0<p\le1/2$ as in Part~I. Put
\[
 x_i=-i^{-2},\qquad F(x_i)=(2i)^p E_{2i}(H_p(x)P(x^2)),\qquad F(0)=B_p P(0).
\]
Write $U_0=F$, $k_j=U_j(0)$ and $U_{j+1}(x)=(U_j(x)-k_j)/x$, with values at zero from the asymptotic expansion. Thus $k_j=c_j(P,p)/(2\pi)^{2j}$. Let $I_m$ interpolate the first $m$ values by a polynomial of degree less than $m$.

\Needspace{7\baselineskip}
\begin{maintheorem}\label{p4:allpowers}
Take the following parameters, allowing all real polynomial multipliers with $P(0)>0$ in the first row.
\[
\begin{array}{c|ccc}
 & C_0&\ell&h\\ \hline
 p>1/2&C_p(P)&2p-1&0\\
 p=1/2,\ P=1&16/(\pi^2 B_p)&0&1\\
 0<p<1/2,\ P=1&H_p^*&0&0
\end{array}
\]
Let $w$ be the root of $\tan w=w$ in $(\pi,3\pi/2)$, $\gamma=\pi/w$ and $\sigma^2=\gamma(1-\gamma(1+w^{-2}))/2$. Then
\[
 F(0)-I_m(0)\sim
 \frac{C_0\sqrt\pi}{w\sqrt m}\left(\frac{2\pi m}{w}\right)^\ell
             (\log m)^h(1+w^2)^{-m}.
\]
For $j\to\infty$, $j<m$, with $\Phi$ the standard normal distribution function,
\[
              \frac{[x^j]I_m}{k_j}
          =\Phi\left(\frac{\gamma m-j}{\sigma\sqrt m}\right)+o(1).
\]
For any $r+1$ distinct grid points $S$, possibly including zero, the minor of $([S]U_{N+i+j})_{i,j\ge0}$ on increasing lists of $d$ rows and columns is positive whenever
\[
                       N+r+i_{\min}+j_{\min}\ge C_1\log(2d).
\]
Here $[S]$ is the divided difference. The same conclusion holds for the continuation to real nodes in $[-\eta,0]$, including repetitions, and for every mixed derivative of the minor in those nodes. The constants $C_1,\eta>0$ depend only on $p,P$.
\end{maintheorem}

\begin{proof}\markpf{p4:allpowers}
By \eqref{p2:disp}, Lemmas~\ref{p1:jumplemma} and~\ref{p4:leading}, and the dispersion argument for Theorem~\ref{p4:pol}, $F$ is an integral of $(1-xt)^{-1}$. For large $L$ the measure at $t=(L/(2\pi))^2$ is
\[
                  \dd\lambda=C_0(1+o(1))e^{-L}L^{\ell-1}(\log L)^h\dd L .
\]
Increase the lower endpoint so that this density is positive. The rest is a finite complex measure on a compact contour. Indeed represent the analytic part by Cauchy's formula with $t=1/\zeta$ on a small circle in $\zeta$ avoiding the grid. Use disjoint circles about the finitely many exterior data, continuing their differences from the tail integrals by constants. Their contributions at points inside the first circle vanish. This also gives the continuation used for repeated nodes.

\smallskip\noindent\emph{The interpolant.}
For one pole the interpolation error is
\[
                 \frac1{1-xt}\prod_{i=1}^m\frac{t(1+i^2x)}{t+i^2}
\]
by cancellation of the pole. At zero the contour costs $O(C^m/(m!)^2)$. On the ray put $L=2\pi my$. By the right endpoint rule the product at zero times $e^{-L}$ is bounded by $e^{-m\phi(y)}$, where
\[
 \phi(y)=2\pi y+\int_0^1\log(1+v^2/y^2)\dd v.
\]
The trapezoidal rule gives the additional factor $(1+y^{-2})^{-1/2}(1+O(m^{-1}))$ on compact subintervals of $(0,\infty)$. The minimum is $\log(1+w^2)$ at $1/w$, with $\phi''(y)=2/(y^2(1+y^2))$. Laplace's method gives the first formula.

The coefficient of degree $j$ in the error for one positive pole is $t^j\Pr(Y\le j)$, where $Y$ is a sum of independent indicators with probabilities $i^2/(i^2+t)$, by expansion of the product. The contour contributes $O(C^{j+1})$, since $\prod_i(i^2+|t|)/|i^2+t|$ is bounded there. On normalizing by $k_j$ this is negligible. The probability proportional to $t^j\dd\lambda$ on the ray is at distance $o(1)$ in total variation from the gamma law in $L$ of shape $2j$ and rate one. Indeed the extra factor $L^\ell(\log L)^h$ is asymptotically constant relative to its value at $2j$ on $|L-2j|\le j^{2/3}$, and the gamma tails absorb polynomial factors.

Conditional on $y$, the mean and variance of $Y$ are $m g(y)+O(1)$ and $m v(y)+O(1)$ by Riemann sums of bounded variation, where
\[
 g(y)=1-y\arctan(1/y),\qquad v(y)=-yg'(y)/2 .
\]
For $j=\gamma m+u\sqrt m$ with $u$ bounded, $y=1/w+(2u+\sqrt{2\gamma}\,Z_m)/(2\pi\sqrt m)$ with $Z_m$ asymptotically standard normal. The centred conditional sum divided by $\sqrt m$ tends to an independent normal of variance $v(1/w)$, since the central limit theorem for bounded summands is uniform for $y$ near $1/w$. Use $g(1/w)=\gamma$. The resulting variance in $u$ is
\[
 \frac{v(1/w)+\gamma g'(1/w)^2/(2\pi^2)}{(1-g'(1/w)/\pi)^2}=\sigma^2 .
\]
For $|u|\to\infty$ the mean differs from $j$ by more than any fixed multiple of $\sqrt m$ with probability tending to one, by monotonicity of $g$ and $L=2j+O_{\Pr}(\sqrt j)$. Chebyshev's inequality suffices there.

\smallskip\noindent\emph{The minors.}
Enclose the contour in $|t|\le R$, $R>1$. The positive tail dominates $e^{-c\sqrt t}\dd t$ for $t\ge B$ with $B$ arbitrarily large. For $\deg Q<d$,
\[
 \max_{|t|\le R}|Q(t)|^2
     \le (2d)^C\int_B^\infty |Q(t)|^2e^{-c\sqrt t}\dd t .
\]
Indeed put $X=2d+2B$ and substitute $t=B+(X^2-B)(2-z-z^{-1})/4$. Apply the logarithmic submean inequality to $z^{d-1}Q(t)$ at the preimage inside the disc. Its distance to the unit circle is comparable to $1/X$ and its argument is $O(1/X)$ by the quadratic formula. Thus the folded Poisson density on $[0,\pi]$ is at most $CX/(1+X^2\theta^2)$. Its image $\omega$ satisfies $\int\sqrt t\dd\omega=O(\log X)$ and $\int\log^+(\dd\omega/\dd t)\dd\omega=O(1)$ by division by $(X^2-B)\sin\theta/2$ at the two ends. Jensen's inequality applied to $|Q|^2e^{-c\sqrt t}\dd t/\dd\omega$ proves the bound.

Divided differences introduce the multiplier $t^r/\prod_{x\in S}(1-xt)$. The integral of a square of a real polynomial of degree below $d$ with weight
\[
                t^k\prod_{\ell=1}^l(1-x_\ell t)^{-1},\qquad l\le k+1,
\]
is strictly positive for nonzero polynomials if $k\ge C_1\log(2d)$. To see this take $\eta<1/(8R)$ and $B>8R$. Each power paired with a small-node denominator costs less than $2R$ on the contour and gives at least $4R$ on the tail. Unpaired powers satisfy the same bounds. There are only finitely many larger grid nodes, each occurring at most once. Their denominators and the possible extra denominator cost a bounded factor on the contour and at most polynomial growth in $t$ in the reciprocal tail bound, absorbed by increasing $c$.

Expand the minor as an integral with respect to the product measure and symmetrize. The two alternants give a squared Vandermonde times Schur polynomials with nonnegative monomial coefficients, after extracting $t^{i_{\min}+j_{\min}}$ in each variable. Differentiating in a node adds a positive factor times another $t/(1-xt)$ in one variable. Every term thus integrates the squared Vandermonde against a tensor product of the positive forms just proved. Its degree before squaring is $d-1$ in each variable. This proves strict positivity.
\end{proof}

\Needspace{10\baselineskip}
\part{Failure of complete monotonicity}
\section{An obstruction from the second singularity}\label{p5:sec1}
Let $E_m$ be the distance from $|x|$ to the polynomials of degree at most $m$ in the uniform norm on $[-1,1]$. Write
\[
 2l E_{2l}\sim\beta+\sum_{n\ge1}(-1)^n K_n l^{-2n},\qquad
 C=\frac{16}{\pi^2\beta},\qquad A_n=\frac{(2\pi)^{2n}K_n}{C(2n)!}.
\]
Varga and Carpenter \cite[(1.19)]{vc} asked for this expansion with $K_n>0$ for every $n$. Let $\nabla v_n=v_n-v_{n+1}$, $b_n=1-A_n$. For large $n$ we have $A_n\uparrow1$. In fact $\nabla^k b_n>0$ for $0\le k\le\delta n$ with an absolute $\delta>0$ by Theorems~\ref{p2:mom} and \ref{p2:signs}.

\begin{maintheorem}\label{p5:main}
Let $v_n$ be any of
\[
 1-A_n,\qquad A_{n+1}-A_n,\qquad
 A_n^{-\gamma},\qquad (A_{n+h}/A_n)^\gamma
         \qquad (\gamma>0,\ h=1,2,\ldots).
\]
For every sufficiently large $N$ there exist $n\ge N$ and $1\le k\le 3(n-N)+1$ such that $\nabla^k v_n<0$. In particular no tail is a Hausdorff moment sequence.
\end{maintheorem}

The positive linear range for the powers follows from Section~\ref{p2:sec6}. Theorem~\ref{p5:main} shows that the first failure has order at least linear eventually and at most linear along a subsequence. In particular this obstruction is compatible with $K_n>0$ for every $n$.

\begin{maintheorem}\label{p5:nonlinear}
The conclusion about failure of nonnegativity, allowing $k=0$, holds for
\[
           v_n=F(b_n,\ldots,b_{n+h}),\qquad
           \sum_{i=0}^h4^{-i}\partial_i F(0)\ne0 ,
\]
where $F$ is real analytic near zero. If $v_n\ge0$ eventually, the failure occurs at positive order.
\end{maintheorem}

\begin{figure}[H]\centering
\begin{tikzpicture}[x=1cm,y=1cm]
\begin{scope}[x=.9cm,y=.295cm]
\fill[mist](0,0)--(0,1)--(5,16)--(5,0)--cycle;
\draw[ax](0,-.5)--(0,17)node[above]{$k$};
\draw[ax](-.1,0)--(5.9,0)node[right]{$n-N$};
\draw[rust,thick](0,1)--(5,16)node[left=2pt]{$k=3(n-N)+1$};
\foreach \a in {0,...,5}{\pgfmathtruncatemacro{\high}{3*\a+1}
\foreach \b in {0,...,\high}\fill[ink](\a,\b)circle(1pt);}
\draw[sea,line width=1.4pt,->](0,0)--(1,0)--(1,2)--(2,2)--(2,6)--(3,6)--(3,10);
\fill[rust](3,10)circle(2.1pt);
\draw[ink,very thick,->](2,1)--(3,1)--(3,4);
\node[ink,anchor=west]at(3.18,2.75){$(1,3)$};
\node[below]at(0,-.12){$0$};
\end{scope}
\begin{scope}[shift={(8.25,.15)},x=6cm,y=3.4cm]
\draw[ax] (0,0)--(1.12,0)node[right]{$p$};
\draw[ax] (0,0)--(0,1.27)node[above right]{$p(1-p)^3$};
\draw[ink,line width=1.2pt,domain=0:1,samples=90]plot(\x,{9.48148*\x*(1-\x)^3});
\draw[coord,dashed](.25,0)--(.25,1);
\draw[rust,thick](.071946,.5452595)--(.52,.5452595);
\fill[sea](.071946,.5452595)circle(2pt);\fill[sea](.52,.5452595)circle(2pt);
\node[above left,sea] at(.08,.57){$q$};
\node[above right,sea] at(.52,.58){$p$};
\node[below]at(.25,0){$1/4$};\node[below]at(1,0){$1$};
\end{scope}
\end{tikzpicture}
\caption{At left a path stops on the boundary. The shorter path gives the shift that preserves the distance to the line. At right two geometric solutions have the same eigenvalue for this shift. The roots meet at $1/4$, the reciprocal square of the second Borel distance. The ordinate is divided by its maximum.}
\label{p5:fig}
\end{figure}

\section{Nonnegative differences below a line}\label{p5:sec2}
Put $s\ge1$ integral and $a=1/(s+1)$. For $a<p<1$ let $0<q<a$ be the other solution of
\[
                    p(1-p)^s=q(1-q)^s.
\]
Write $x=1/(1-p)$, $y=1/(1-q)$. Define
\begin{equation}\label{p5:h}
 H_l(p)=\frac{xp^l-yq^l}{x-y},\qquad
 H_l(a)=(sl+1)a^l,\qquad H_l(1)=1 .
\end{equation}

\begin{maintheorem}\label{p5:wedge}
For a sequence $u_l$, $l\ge0$, the inequalities $\nabla^k u_l\ge0$ for $0\le k\le sl+1$ hold if and only if
\begin{equation}\label{p5:class}
 u_l=\sum_{m\ge l} t_m(sl+1)
       \frac{\fall m l}{\fall{(s+1)m}l}+\int_{[a,1]} H_l(p)\dd\nu(p),
\end{equation}
where the factorials are falling, $\nu$ is a finite positive measure and $t_m\ge0$ are summable. At $l=0$ the quotient is one. If $G(z)=\sum u_l z^l$, the measure recovered from $G$ by Stieltjes inversion on $(a,1)$ is
\begin{equation}\label{p5:mass}
             \dd\sigma(p)=\frac{x}{x-y}\dd\nu(p),\qquad
                      \int_{(a,1)}(p-a)\dd\sigma(p)<\infty .
\end{equation}
\end{maintheorem}

\begin{proof}\markpf{p5:wedge}
Consider $h(l,k)=\nabla^k u_l$. It satisfies
\[
 h(l,k)=h(l+1,k)+h(l,k+1),\qquad 0\le k<sl+1 .
\]
Conversely these equations determine the whole table from its bottom row. We use the boundary problem for Pascal graphs (see \cite{gp}) with paths stopped at $k=sl+1$. Their height above absorption is $j=sl+1-k$, and each step adds $s$ or subtracts one.

From $(l,0)$ the number of paths first absorbed at $(m,sm+1)$ is
\[
        \frac{sl+1}{(s+1)m-l+1}\binom{(s+1)m-l+1}{m-l}.
\]
Indeed the generating function $T$ for first descent by one, marking upward steps, satisfies $T=1+zT^{s+1}$. Starting at height $sl+1$ gives $T^{sl+1}$, so coefficient extraction gives the count. Dividing by the count from the origin gives the summand in \eqref{p5:class} without $t_m$. Multiply the count from the origin by the boundary value to get $t_m$. Unrolling the recursion to any finite depth bounds the sum of these contributions by $u_0$. Subtract the corresponding path counts times the boundary values at every vertex. The remainder is nonnegative with zero boundary.

Normalize a nonzero remainder to one at the origin. All its entries are at most one by reachability. The set of these normalized tables is compact and convex in the topology of pointwise convergence. At an extreme point the translated table $h(l+1,k+s)$ must equal $r h(l,k)$ for some $0\le r\le1$. Indeed it is a nonnegative solution with zero boundary dominated by $h$, since one step right followed by $s$ steps up stays in the graph. Subtraction gives a decomposition. A table zero at the origin is zero everywhere.

For $r=0$ all rows $k\ge s$ vanish by translation. In each fixed row the recursion makes the next row summable from sufficiently large $l$. Descending through the rows, a row eventually constant must therefore be zero unless $k=0$. The recursion then gives the constant bottom row one. For $r>0$ write $h(l,k)=r^l f_j$ with
\[
               f_0=0,\quad f_1=1,\quad f_j=f_{j-1}+r f_{j+s}.
\]
A nonzero nonnegative sequence of this form must have a dominant positive characteristic root, by Pringsheim's theorem applied to its rational generating function. The polynomial $1+r z^{s+1}-z$ has positive roots only for $r\le a(1-a)^s$. For strict inequality its two positive roots are $y<x$ as above. Every other root has modulus greater than $x$. Indeed on each circle of radius between $y$ and $x$, the linear term dominates the sum of the others. At modulus $x$ equality requires the positive root. The double root case follows by continuity with the same equality test. Thus the recurrence gives
\[
                  f_j=(x^j-y^j)/(x-y)
\]
with derivative interpretation for the double root. These tables are nonnegative, and their bottom rows are exactly \eqref{p5:h}. By the Krein--Milman theorem and weak compactness of probability measures on $[a,1]$, this proves \eqref{p5:class}. Each boundary summand is itself a nonnegative path count after normalization, proving the converse.

The boundary sum is at most $(sl+1)a^l\sum t_m$. The integral has generating function with kernel
\[
           \frac{x/(1-pz)-y/(1-qz)}{x-y}.
\]
On compact subintervals of $(a,1)$ only the first fraction contributes to inversion of $G(1/w)/w$. At $p=a$ keep the fractions paired, which gives a removable divided difference away from $w=a$. This proves the formula for $\sigma$. The bound $(p-a)x/(x-y)\le 1$ follows from $q\le a$. 
\end{proof}

\section{The density at the second singularity}\label{p5:sec3}
\begin{proof}[Proof of Theorems~\ref{p5:nonlinear} and \ref{p5:main}]\markpf{p5:main}
Let $Y=\log4$. By Theorems~\ref{p4:sing} and \ref{p4:precision}, equation \eqref{p4:rep}, for each $0<T<Y$,
\begin{equation}\label{p5:lap}
 b_n=\int_0^T e^{-nt} w(t)\dd t+O_T(e^{-nT}),\qquad
 w(t)=\tfrac12\cD(e^{t/2}-1)
          \sim\frac{C}{2\beta(Y-t)^2}\quad(t\uparrow Y).
\end{equation}
Indeed set $1+u=e^{t/2}$ in the integral for $1-A_n$ and take the cut slightly longer than $T$. The last equivalence uses the discontinuity of the rotated Borel transform at two.

For $v_n=F(b_n,\ldots,b_{n+h})$ the same representation holds with the constant $F(0)$ added and with density
\[
 w_F(t)=w(t)\sum_{\ell=0}^h e^{-\ell t}\partial_\ell F(0)+O((Y-t)^{-1}) .
\]
Indeed replace products by ordinary convolutions of the densities $e^{-\ell t}w(t)$. In a convolution of order $l\ge2$ at most one variable exceeds $Y/2$. On the rest all factors are bounded by a fixed $D$. The part with a large variable is bounded by
\[
   lD^l \int_{Y/2}^t \frac{(t-z)^{l-2}}{(l-2)!(Y-z)^2}\dd z
   \le \frac{lD^l Y^{l-2}}{(l-2)!(Y-t)}
\]
when $t>Y/2$. With no large variable the bound is $D^lY^{l-1}/(l-1)!$. These bounds absorb the exponential growth of the Taylor coefficients. To justify the remainder in \eqref{p5:lap}, first truncate each density at $T$. The weighted $L^1$ norms with weight $e^{-n_0t}$ are arbitrarily small for large $n_0$, so the resulting series converges absolutely in this norm. Its part past $T$ costs $O_T(e^{-nT})$.

Suppose the table for $u_l=v_{N+l}$ is nonnegative through $3l+1$. Apply Theorem~\ref{p5:wedge} with $s=3$. On $1/4<p<1$, \eqref{p5:lap} determines the same measure as \eqref{p5:mass}, with density $p^{N-1}w_F(-\log p)$. Indeed the remainder has generating function analytic for $|z|<e^T$, and $T$ may approach $Y$. The constant contributes only at one. If the derivative sum in Theorem~\ref{p5:nonlinear} is nonzero, the density is asymptotic to a nonzero multiple of $(p-1/4)^{-2}$. This contradicts positivity or the integrability in \eqref{p5:mass}. For the four sequences in Theorem~\ref{p5:main} the sums are $1,3/4,\gamma,\gamma(1-4^{-h})$ respectively. All four are eventually positive.
\end{proof}

Theorem~\ref{p7:first} gives the limiting ratio of the first negative order to the starting index in terms of the sign of the continued density.

\begin{research}\label{question-2}
For nonintegral powers $p>0$, what is the complete singular set on the two principal continuations of the Borel transform? In the normalization placing the first singularities at $\pm1$, do all nonzero integers persist, and what replaces the integer pole orders?
\end{research}

\Needspace{10\baselineskip}
\part{The integer singularities}
\section{Continuation and the Catalan coefficients}\label{p6:sec1}
For degree $2n$ put $X=2\pi n$ and
\[
 B_n=2n\min_{\deg P\le2n}\max_{|x|\le1}\big||x|-P(x)\big|.
\]
We use the expansion proposed by Varga and Carpenter \cite[(1.19)]{vc} and established in Theorem~\ref{p1:expan},
\begin{equation}\label{p6:exp}
 B_n\sim\sum_{j\ge0}(-1)^j c_j X^{-2j},\qquad
 c_0=\beta,\qquad K_j=\frac{c_j}{(2\pi)^{2j}} .
\end{equation}
By Theorem~\ref{p1:factorial}, $c_j\sim C(2j)!$ with $C=16/(\pi^2\beta)$. The rotation in
\[
               \cB(z)=\sum_{j\ge0}\frac{c_j z^{2j}}{(2j)!}
\]
places the first two singularities at $\pm1$. We call the continuations from zero through the upper and lower half-planes the principal continuations.

\begin{maintheorem}\label{p6:principal}
Both principal continuations exist throughout their half-planes and extend locally through the real line except at the nonzero integers. For each positive integer $r$ set
\begin{equation}\label{p6:const}
 C_r=(-1)^{r+1}\frac{\cat_{r-1}}{4^{r-1}}\frac{C^r}{\beta^{r-1}},
 \qquad \cat_k=\frac1{k+1}\binom{2k}k .
\end{equation}
At $r$ either continuation, up to its real boundary, satisfies
\begin{equation}\label{p6:lead}
 \cB(z)=\frac{C_r(2r-2)!}{2(r-z)^{2r-1}}+
 \begin{cases}
  O(1+|\log|1-z||),& r=1,\\
  O(|r-z|^{2-2r}),& r>1 .
 \end{cases}
\end{equation}
The negative integers follow by evenness.
\end{maintheorem}

At two the common leading term is $-C^2/(4\beta(2-z)^3)$. It disappears when one subtracts the two continuations. The difference on $1<x<2$ has order $(2-x)^{-2}$ at two by Theorem~\ref{p4:sing}. Corollary~\ref{p6:both} gives its first term at every higher integer, on both sides.

Near one write
\[
 \cB(z)=\frac C2\left(\frac1{1-z}+\cD(z-1)\log(1-z)\right)+
     \text{a holomorphic function},\qquad
             \cD(t)=\sum_{k\ge0}d_k t^k.
\]
For truncation after $N$ terms set
\[
 S_N(X)=\sum_{j<N}(-1)^j c_j X^{-2j},\qquad
 Q_N(L)=1-\sum_{k<N}d_k k!\, L^{-k-1}.
\]
The first truncation alone gives an error of order $\sqrt X e^{-X}$ at $2N=X+O(1)$ by Theorem~\ref{p1:factorial}. For the second truncation we use twice as many terms of \eqref{p6:exp}.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=.55cm,y=.51cm]
\fill[ink!6] (-.42,-.42) rectangle (7.42,2.42);
\fill[ink!6] (-.42,2.42) rectangle (2.42,6.42);
\draw[ax] (-.5,-.64)--(8,-.64) node[right]{$i$};
\draw[ax] (-.64,-.5)--(-.64,7) node[above]{$j$};
\foreach \x in {0,...,7}\foreach \y in {0,...,6}{
\fill[ink!25] (\x,\y) circle (1.3pt);}
\draw[sea,thick] (3,6.35)--(3,3)--(7.37,3);
\foreach \x in {4,...,7}\fill[sea] (\x,3) circle (2.3pt);
\foreach \y in {4,...,6}\fill[sea] (3,\y) circle (2.3pt);
\fill[rust] (3,3) circle (3.3pt);
\draw[rust,<-] (3.23,3.24)--(5.1,5.2) node[right,rust]{$J_r$};
\node[below] at (3,-.65) {$r$};
\node[left] at (-.65,3) {$r$};
\draw[sea,->] (7.5,3)--(9,3) node[right]{$[a^k]\Phi_r\quad (i=r+k,\ k>0)$};
\node[anchor=west,ink] at (9.25,5.6) {$[a^i(b')^j]\,(F_+-F_--\sum_{s<r}q^sJ_s)$};
\node[anchor=west,ink] at (9.25,1) {The shaded rows and columns vanish.};
\end{tikzpicture}
\caption{The step from $r-1$ to $r$, drawn for $r=3$. Only the corner affects the phase independently of $U$. The rest of its row determines the new local inverse.}\label{p6:fig}
\end{figure}

\begin{maintheorem}\label{p6:sharp}
For $N=X+O(1)$ one has
\begin{align}
 B_n-S_N(X)&-(-1)^N C\int_0^\infty
   \frac{(L/X)^{2N} e^{-L}}{1+(L/X)^2} Q_N(L)\dd L \notag\\
   &\hspace{15mm}\sim (-1)^{N+1}\frac{C^2\sqrt\pi}{8\beta}
                                  X^{5/2} e^{-2X}.\label{p6:double}
\end{align}
For $A_j=c_j/(C(2j)!)$ the corresponding signed estimate is
\begin{equation}\label{p6:late}
  A_j=1-\sum_{k<j} d_k\,\frac{k!(2j-1-k)!}{(2j)!}
         -\frac{C}{8\beta}j^2\,4^{-j}+O(j\,4^{-j}).
\end{equation}
\end{maintheorem}

In particular the finite sum in \eqref{p6:late} subtracted from one overestimates $A_j$ for every sufficiently large $j$. The error bound in Theorem~\ref{p4:precision} was $O_q((1+q)^{-2j})$ for every $q<1$. The new term is fixed by the singularity common to the two continuations.

\section{Odd powers and the equation on a period}\label{p6:sec2}
The calculation uses a symmetry shared by all odd powers. Let $p$ be a positive odd integer and $Q$ a real polynomial with $Q(0)>0$. Write $B_n=(2n)^p E_{2n}(|x|^p Q(x^2))$, where $E_m$ denotes best uniform error on $[-1,1]$. Use \eqref{p6:exp} and the same Borel convention with these coefficients, writing $b_*=\beta_p Q(0)$ for the initial coefficient, where $\beta_p$ is the Bernstein constant for $|x|^p$. Put $\ell=2p-2$ and
\begin{equation}\label{p6:oddC}
 M_r=\frac1\pi\int_0^\pi \sin^{2pr-2}y\,Q(\sin^2y)^{2r}\dd y,\qquad
 C_r=\frac{(-1)^{r+1}p\,16^r M_r}{r\pi^{2pr} b_*^{2r-1}} .
\end{equation}

\begin{maintheorem}\label{p6:family}
The continuation in Theorem~\ref{p6:principal} holds with $2r$ replaced by $2pr$ in \eqref{p6:lead} and the logarithmic bound used only when $pr=1$. In particular all these singularities persist for sign-changing $Q$. With $A_j=c_j/(C_1(2j+\ell)!)$ and $Q_N(L)=\sum_{k=0}^N q_k L^{-k}$ defined in \eqref{p6:series}, one has
\begin{align}
 A_j&=\sum_{k=0}^j q_k\frac{(2j+\ell-k)!}{(2j+\ell)!}
       +\frac{C_2}{2^{\ell+1}C_1}j^{\ell+2}4^{-j}
       +O(j^{\ell+1}4^{-j}),\label{p6:familyA}\\
 B_n-S_N(X)&-(-1)^N C_1\int_0^\infty
  \frac{(L/X)^{2N}e^{-L}L^\ell}{1+(L/X)^2}Q_N(L)\dd L\notag\\
 &\hspace{12mm}\sim (-1)^N\frac{C_2\sqrt\pi}{2}X^{2\ell+5/2} e^{-2X}
 \qquad(N=X+O(1)).\label{p6:familyB}
\end{align}
\end{maintheorem}

For $Q=1$ the moment $M_r$ is $4^{1-pr}\binom{2pr-2}{pr-1}$. At $p=1$ this gives \eqref{p6:const}. For general $Q$ all the moments in \eqref{p6:oddC} come from the same measure. Namely $M_r/M_1$ is the moment of order $r-1$ of $v^pQ(v)^2$ under the probability measure proportional to $v^{p-1}Q(v)^2\dd v/\sqrt{v(1-v)}$ on $(0,1)$.

\subsection*{Periodization}
We recall the input from Lemma~\ref{p1:deform} and Section~\ref{p4:sec2}. For $w$ in a small upper half-disc put
\[
 K_w f(x)=\pv\int_{\RR} w\cot(\pi w(x-y))f(y)\dd y,\qquad
 \xi_w(x)=\frac{\sin(\pi w x)}{\pi w}.
\]
Put $G_w(x)=\xi_w(x)^p Q(\sin^2(\pi w x))$. The height $b(w)$ and the even density $f_w$ solve
\begin{equation}\label{p6:line}
 \cR_0(x+K_w f,f,G_w(x)/b)=0,\qquad
                  \cR_0(U,f,g)=\sinh U\sin f-g .
\end{equation}
At zero the kernel is the Hilbert kernel, $b(0)=b_*$ and $f_0=\rho$ with $\rho(0)=\pi$. At $w=i/X$ we have $b(w)=B_n$ for large integers $n$. Write $b^\pm=b(\pm1/L+i0)$, $L>0$ large, with this notation also used for other functions of $w$. Then
\begin{equation}\label{p6:disp}
 b(w)=b_0(w^2)+\int_{L_0}^\infty\frac{\mu(L)}{1-L^2w^2}\dd L,
 \qquad \mu(L)=\frac{b^+-b^-}{\pi i L},
\end{equation}
where $b_0$ is holomorphic at zero. The same formula holds for bounded holomorphic variations with an exponentially small jump, by Cauchy's formula.

Let $H_L$ denote the Hilbert transform on a period of length $L$, with kernel $L^{-1}\cot(\pi x/L)$. Write $F(x)=\sum_{n\in\mathbb Z} f(x+nL)$. The bank kernels are
\[
 K^\pm f(x)=H_L F(x)\mp i\left(\sum_{n<0} f(x+nL)-\sum_{n>0}f(x+nL)\right)
\]
by the partial fractions of the cotangent. Thus the values $f_n=f(x+nL)$ at one point of the period satisfy
\begin{equation}\label{p6:stack}
 \cR\left(U+nL\mp i\Delta_n,f_n,(-1)^n g\right)=0,\qquad
 \Delta_n=\sum_{k<n}f_k-\sum_{k>n}f_k .
\end{equation}
Here $U=x+H_L F$, $g=G_{1/L}(x)/b$. This uses $G_{1/L}(x+nL)=(-1)^n G_{1/L}(x)$, including for negative arguments. Initially $\cR=\cR_0$. We will change both $U$ and the local equation on the minus bank to obtain the height on the plus bank.

The following notation keeps track of the two ends of a period. Write $q=e^{-L}$ and
\[
                    a=e^{-U},\qquad b'=e^{U-L},\qquad ab'=q .
\]
We reserve $b$ for the height. In the middle of a period both $a$ and $b'$ are small. Near zero only $b'$ is small. The part of the middle expansion in which their powers are equal is independent of $U$.

\section{Interchanging the two orders of summation}\label{p6:sec3}
Allow formal equations
\[
           \cR=\cR_0+\sum_{r\ge1}q^r R_r(U,f,g)
\]
where $R_r$ is a Laurent polynomial in $e^U,e^{if}$ and a polynomial in $g$ divisible by $g$. Require the same odd symmetries as for $\cR_0$ under $(U,g)\mapsto(-U,-g)$ and $(U,g)\mapsto(U+i\pi,-g)$. At large positive $U$ we use the solution small at infinity, written
\begin{equation}\label{p6:phi}
 f=\Phi(a,g;q)=\arcsin\frac{2ag}{1-a^2}
                           +\sum_{r\ge1}q^r\Phi_r(a,g).
\end{equation}
At each step $\Phi_r$ is regular at $a=0$, vanishes there and has polynomial coefficients in $g$ of degree strictly less than $k+2r$ at $a^k$.

\subsection*{Eliminating the noncentral translates}
Hold $U,F,g$ fixed, set $f_0=F-\sum_{n\ne0} f_n$ and solve \eqref{p6:stack} off zero by \eqref{p6:phi}. For $n>0$ the argument replacing $a$ is $q^n a\exp(\pm i\Delta_n)$. For $n<0$ use reflection, giving $q^{|n|}a^{-1}\exp(\mp i\Delta_n)$ and the reversed sign of $(-1)^n g$. Each substitution gains at least one order of $q$. Only $|n|\le r$ enters order $r$. Denote the remaining left side at zero by $T_\pm(\cR)(U,F,g;q)$. Its coefficients are Laurent polynomials of the indicated form. Adding $q^r R_r$ changes its order $r$ coefficient by exactly $R_r(U,F,g)$.

\begin{lemma}\label{p6:formal}
There are polynomials $J_r(g)$, even and zero at zero, and an equation $\cR$ as above satisfying
\begin{equation}\label{p6:identity}
 T_-(\cR)(U,F-J,g;q)=T_+(\cR_0)(U,F,g;q),\qquad
          J=\sum_{r\ge1}q^rJ_r(g).
\end{equation}
They satisfy the bounds in \eqref{p6:phi} and
\begin{equation}\label{p6:diagonal}
 J_r(g)=i\,\frac{(-1)^{r+1}}r\,16^r g^{2r}
                         +\text{terms of lower degree}.
\end{equation}
\end{lemma}

\begin{proof}\markpf{p6:formal}
Suppose the construction has reached order $r-1$. Use the inverse truncated there, with higher coefficients set to zero. In the middle of the period solve \emph{all} the equations by this inverse. For $n\ge0$ its first argument is $a(ab')^n e^{\pm i\Delta_n}$ and for $n<0$ it is $b'(ab')^{-1-n}e^{\mp i\Delta_n}$. Iteration from zero gains a degree each time. Write $F_+$ and $F_-$ for the two sums, using the unmodified equation on the plus side.

Both sums are symmetric in $a,b'$. Indeed $n\mapsto-1-n$ reverses $\Delta$ and also interchanges the reflected and unreflected arguments. Simultaneously negating $a,b',g$ preserves each sum by the second symmetry. The coefficient at $a^i(b')^j$ is polynomial in $g$ of degree at most $i+j$, by substitution in \eqref{p6:phi}.

At fixed small nonzero $a$, put $b'=q/a$. The coefficient of $q^j$ in a middle series is $a^{-j}$ times its row of index $j$. The identity through order $r-1$ gives $F_+-F_-=J$ through that order, by solving the central equation on its small branch. Symmetry gives the same assertion for columns. Hence the difference after subtraction of the known terms is divisible by $(ab')^r$. The coefficient at the corner $(r,r)$ in Figure~\ref{p6:fig} gives $J_r$. It is even in $g$, and vanishes at $g=0$ since then the small solution is zero.

Choose $R_r$ by \eqref{p6:identity}. Both symmetries pass to the eliminated equation by uniqueness, and at $g=0$ the noncentral values vanish. Thus $R_r$ has the required form. At fixed $a$ the small inverse of the new equation exists formally by division by $\sinh U\cos\Phi(a,g;0)$. Its new coefficient could a priori have a pole at $a=0$. To identify it, keep using the old inverse off zero and use the new coefficient only at zero. Indeed in the elimination at fixed $U$ only coefficients through $r-1$ are used off zero at this step. The central correction enters the sum additively since feedback through any other index gains a power of $q$. Thus
\[
 [q^r](F_+-F_-)(a,q/a)=J_r(g)+\Phi_r(a,g).
\]
The row calculation proves regularity and vanishing at zero. It also proves that after the update all coefficients with $\min(i,j)\le r$ agree after subtraction of $J$.

Retain only monomials of degree $i+j$ in $g$. Every earlier correction in \eqref{p6:phi} drops out by induction. Only $n=0,-1$ can contribute, and the denominator $1-a^2$ in the inverse can be replaced by one. Writing $f,h$ for these two values gives
\[
           \sin f=2ag e^{\pm ih},\qquad
           \sin h=2b'g e^{\pm if}.
\]
Hence $\sin(f+h)=2g(a+b')\pm8iqg^2 e^{\pm i(f+h)}$. Solving at the origin gives
\[
 f+h=\arcsin\frac{2g(a+b')}{\sqrt{1+16qg^2}}
                 \ \pm\ \frac i2\log(1+16qg^2).
\]
The difference is entirely on the diagonal. This yields \eqref{p6:diagonal} and the strict degree bound for the rest of the row, completing the induction.
\end{proof}

At first order $J_1=16ig^2$. The two adjacent values on the plus side are $2qg e^{U+iF}$ and $-2qg e^{-U+iF}$ to first order. Consequently
\[
 [q]T_+(\cR_0)=-4g e^{iF}(\sinh^2 U\cos F+i\cosh^2 U\sin F).
\]
Change $i$ to $-i$ for the minus side and add $J_1\partial_F\cR_0$ to the difference. On the original equation this gives
\begin{equation}\label{p6:first}
                R_1(U,f,g)=-8ig\sin f\cos f\qquad(\cR_0=0).
\end{equation}

\section{The jump and its continuation}\label{p6:sec4}
The variable $q$ is exponentially small on the positive real axis. In continuing a coefficient we shall continue the factors depending algebraically on $L$ and the solution at $w=-1/L$. We do not continue the smallness estimate for $q$.

\begin{maintheorem}\label{p6:jump}
There are functions $D_r$, holomorphic for $\Ima L>0$ outside a disc depending on $r$, continuous up to the real boundary there, such that for every fixed $N$ and $\epsilon>0$, as $L\to+\infty$,
\begin{align}
 \mu(L)&=\sum_{r=1}^N e^{-rL}D_r(L)+O_{N,\epsilon}(e^{-(N+1-\epsilon)L}),\label{p6:many}\\
 D_r(L)&=C_r L^{2pr-2}+O(|L|^{2pr-3})\qquad(\Ima L\ge0).\label{p6:size}
\end{align}
\end{maintheorem}

\begin{proof}\markpf{p6:jump}
Fix $N$. Use a parameter $t$ in place of $q$ in $\cR,J,\Phi$, retaining through order $N$. On the minus bank add to $x+K^- f$ the periodic function
\[
        P(x)=H_L J(G_{1/L}/b;t)(x).
\]
This choice has a specific purpose. If the new sum of translates is $F^+-J$, the argument $U$ in \eqref{p6:stack} is unchanged. Let $b(t;L)$ be the resulting height, using the small inverse on the tail as specified below. Set
\begin{equation}\label{p6:dr}
               D_r(L)=\frac{[t^r] b(t;L)}{\pi i L}.
\end{equation}

\smallskip\noindent
\emph{Bounds for the inverse.}
Put $d(s)=s^{\min(1,p/2)}$. Take local $C^{1/2}$ norms for $p=1$ and $C^{1,1/2}$ norms for $p\ge3$ on $[s,2s]$ rescaled to $[1,2]$ near zero and on unit intervals at infinity. The weights by which the norms of the even density change and the equation on $x>0$ are divided are
\[
 \begin{array}{c|cc}
 &s\le1&s\ge1\\ \hline
 \text{density}&s^p/d(s)&e^{-\delta s}\\
 \text{equation}&s^p&e^{-\delta s}/(1+s)
 \end{array}
 \qquad (0<\delta\le1/2).
\]
Write $F_0(ix)$ for the entire contact factor in Lemma~\ref{p1:deform}, and $u=x+H\rho$ for the limiting real phase. With $Y=x+K^-f+P$, $g=G_{1/L}/b$, the two expressions used for the equation are
\begin{equation}\label{p6:norms}
 \frac{\cR(Y,f,g;t)}{F_0(ix)},\qquad
 \frac{\sinh u\cos\rho}{F_0(ix)}
                 \big(f-\Phi(e^{-Y},g;t)\big).
\end{equation}
Use the first up to a fixed large $T$, the second beyond $2T$, and a smooth interpolation between them. The linearizations agree at $t=w=0$.

The inverse in Lemma~\ref{p1:deform} works for every indicated $\delta$. For real changes $(A,h)$ of height and density the operator is
\[
 \Ima\{M(Hh-ih)\}+\frac{A Q(0)x^p}{b_*^2 F_0(ix)},\qquad
        M(x)=\frac{\sinh(u+i(\pi-\rho))}{F_0(ix)}.
\]
After subtracting the last term extend the remaining right side $G$ oddly. Fix $A$ by the condition $\int_0^\infty G(x)\dd x/x=0$. The function with boundary value $M(Hh-ih)$ is then $\pi^{-1}\int G(y)/(y-z)\dd y$. It is $O(d(|z|)^2)$ at zero by the moment condition and $O(|z|^{-2})$ at infinity by oddness. The modulus of the zero-free factor $M$ is comparable to $d(|z|)$ and $|z|^{-1}$ respectively. Near zero $\Ima M=O(s^p/d(s))$, which gives the stronger bound on the imaginary part of the quotient when $p\ge3$. Its imaginary part on the tail is exponentially small up to powers with rate one. Thus the negative imaginary part after division has the required weights, including $e^{-\delta s}$ from $G$. Local subtraction in the Cauchy integral gives the same estimates in the local norms. Complexify this inverse.

The paired translates in $K_w-H$ cost $O(|w|^2d(s))$ at zero and $O(|w|^2 s)$ for $1\le s\le1/(4|w|)$, and $O(1+\log(2+s))$ thereafter. These are the estimates of the same lemma. The split at half the distance to each translated pole uses only exponential decay with fixed positive rate. Consequently at $t=0$ the derivative differs from the limiting one by $O(|w|^2)$ on the solution. The exponential factor in the second expression of \eqref{p6:norms} absorbs all polynomial factors from the translated kernels.

\smallskip\noindent
\emph{Continuation of the coefficients.}
Write $T_h=H_\pi(\sin^{2ph}(\cdot)\,Q(\sin^2(\cdot))^{2h})$ for $h\ge1$. With $w=-1/L$ the contribution of $g^{2h}$ to $P$ is
\begin{equation}\label{p6:trig}
 \frac{L^{2ph-1}}{\pi^{2ph} b^{2h}}\,
                \frac{T_h(-\pi wx)}{-w}.
\end{equation}
Here $T_h$ is an odd trigonometric polynomial. Integration by parts in the periodic kernel gives
\[
 T_h'(0)=-\frac1\pi\int_0^\pi\sin^{2ph-2} y\, Q(\sin^2y)^{2h}\dd y
         =-M_h .
\]
Keep the displayed power of $L$ as a separate indeterminate. For the remaining factors use $K_w,G_w$ in \eqref{p6:norms} and differentiate only through order $N$ at $t=0$. Every coefficient so obtained before solving is holomorphic for small upper $w$, with its value at zero plus $O(|w|^2)$ in equation norm on substituting the base solution and bounded variations.

On the core, divisibility by $g$ gives the weight $s^p$ for every $R_r$, and the quotient in \eqref{p6:trig} is $O(s)$ at zero. On the tail the coefficients of $\Phi_r$ at $a^k$ have sums of absolute polynomial coefficients bounded by $C_N^{k+1}$. Indeed formal implicit division involves only finitely many products of Laurent polynomials, the small branch in \eqref{p6:phi} and its cosine reciprocal. Cauchy's inequality on fixed small circles in $a$ and $|g|=1$ gives the bound after cancellation of the principal parts. The degree estimate then gives $O_N(|a|(1+|g|)^{2r+1})$ when $|a|(1+|g|)$ is sufficiently small. The same argument applies to powers of $a\partial_a$ and $g\partial_g$. Differentiated tail terms therefore cost at most
\[
             C_N(1+x)^{C_N}\exp(-x+C_N|w|x)
\]
apart from the fixed linear density term. This also bounds the local norms. On $x\le1/(4|w|)$ the differences from the limiting coefficients gain $|w|^2$ at the cost of a polynomial by the kernel estimates and Taylor's formula. Farther out the exponential gives this gain. These estimates prove the assertion and allow recursive solution by the same bounded inverse. Boundary continuity follows by local compactness and uniqueness as in Lemma~\ref{p1:deform}. This argument needs only finite derivatives at zero for nonreal $w$.

A factor from order $s$ in $P$ has degree at most $2ps-1$ in the separate indeterminate. All other explicit changes at positive order have degree zero. Thus the highest degree $2pr-1$ in $[t^r]b$ can only come from the linear response to the highest term of $J_r$. At $w=0$ the response to adding $\sigma x$ to the phase is $-p b_*\sigma$ to first order, since the density becomes $\rho((1+\sigma)x)$ and the height $b_* /(1+\sigma)^p$. By \eqref{p6:diagonal} and \eqref{p6:trig}, division by $\pi i L$ gives the leading coefficient
\[
      (-1)^{r+1}\frac{p\,16^r M_r}{r\pi^{2pr}b_*^{2r-1}}=C_r.
\]
Putting the indeterminate equal to $L$ proves \eqref{p6:size}.

\smallskip\noindent
\emph{Comparison at $t=q$.}
For positive $L$, each trigonometric polynomial in $P$ is bounded by a power of $L$ in the local norms, with an extra $s$ at zero. Thus for $|t|\le L^{-K_N}$ with $K_N$ sufficiently large the preceding inverse argument gives a solution of \eqref{p6:norms} on a fixed ball, uniformly bounded there. Taylor's remainder at $q$ costs $\Op(q^{N+1})$, where $\Op$ allows a fixed power of $1+L$. It remains to compare this solution to the plus height. The comparison must be uniform through the middle of the period, where $a$ and $b'$ are both of size $q^{1/2}$.

Keep $b=b^+$, $U=x+H_L F^+$ and prescribe $F=F^+-J(g;q)$. The difference $U-x$ is bounded uniformly in local norms by the bank formula and exponential decay of the density. For $|x|\le L/2+1$ reconstruct the noncentral values on the minus side with this sum, using the truncated inverse. The sum of their sizes and the Lipschitz constant of the substitution in $\ell^1$ are $O((1+L)^{C_N}e^{-L+|x|})$. This follows by summing the factors $e^{-|n|L+|x|}$ in their first arguments. Set the central value by subtraction. On $|x|\le 2T$, \eqref{p6:identity} makes the central residual $\Op(q^{N+1})$ by convergent expansion of this substitution at fixed $U,F^+,g$. The coefficients and remainders vanish at $g=0$ since the tails and the change of equation vanish there. This gives the weight $s^p$ at zero. On the overlap, local implicit division shows that the other expression of \eqref{p6:norms} has the same accuracy, because the two inverses agree through order $N$.

For $T\le x\le L/2+1$ compare the \emph{unconstrained} small sums of the two middle systems. Their series converge and are bounded on
\[
            |a|,|b'|\le c_N/(1+|g|)
\]
for sufficiently small $c_N$. Indeed the bounds for $\Phi_r$ together with $q=ab'$ make the substitution a contraction in a small $\ell^1$ ball there. The two arguments lie inside half these radii for $T$ sufficiently large, since $|g|\le C x^p$. The plus sum is $F^+$ by uniqueness. By Lemma~\ref{p6:formal} and the row and column conclusion of its proof, the difference of sums less $J$ contains only terms with both exponents at least $N+1$. Cauchy's estimate gives the bound
\[
          O_N\big((1+|g|)^{2N+2}|ab'|^{N+1}\big).
\]
This is also the error in the central value from prescribing the sum, up to a bounded factor by the noncentral contraction. The error at index $n\ne0$ has the additional factor $O_{\rm pol}(e^{-|n|L+|x|})$. All estimates hold in the local norms by the same bounds on slightly larger parameter discs and the product inequality. Reflection treats negative $x$.

On the overlap about $L/2$ the two unconstrained small solutions coincide upon reindexing, since $U(x+L)=U(x)+L$ and $g(x+L)=-g(x)$. Interpolate the reconstructed lists there by a smooth partition of unity compatible with translation and reflection. This preserves their sum and yields an even density on the line. The errors in each entry are $\Op(q^{N+1})$ with the preceding additional decay away from the two central cells. The sums in $\Delta_n$ therefore change by $\Op(q^{N+1})$, and their coefficients in the inverse on the tail decay as $O_{\rm pol}(e^{-|x+nL|})$. The periodic phase is unchanged because $H_L F+P=H_L F^+$.

The reconstructed density belongs to the fixed inverse neighbourhood. Indeed on fixed intervals it converges to $\rho$, and on the tail all small values are bounded by $C(1+|y|)^{C_N}e^{-|y|}$ at $y=x+nL$ by the inverse estimates and the central error bound. In equation norm the residual is $\Op(q^{N+1}e^{2\delta L})$ since the cells beyond $2L$ have the additional exponential decay. Applying the fixed inverse contraction bounds the height difference by the same quantity. Taking $2\delta<\epsilon$ and using \eqref{p6:dr} proves \eqref{p6:many}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{p6:principal} and the continuation in Theorem~\ref{p6:family}]\markpf{p6:principal}
By \eqref{p6:disp}, up to an entire function,
\[
                \cB(z)=\int_{L_0}^\infty\cosh(zL)\mu(L)\dd L.
\]
On the right half-plane keep the decaying exponential on the real ray. Insert \eqref{p6:many} in the other half of the integral. Increase $L_0$ to suit $N$, which changes the entire term only. The remainder is holomorphic for $\Rea z<N+1-\epsilon$. For the term of index $r$, initially $\Rea z<r$ and $\Ima z>0$, rotate the ray to $i\infty$ with a circular connecting arc. This gives the upper continuation. At real $z>r$ tilt the ray farther to argument $3\pi/4$ for local extension. At real $z<r$ use the original ray.

Near $r$, one of the three angles $0,\pi/2,3\pi/4$ ensures $\Rea((r-z)L)\ge c|r-z|\,|L|$ on the chosen ray with absolute $c>0$. Integrating the leading monomial of \eqref{p6:size} gives \eqref{p6:lead} with $2pr$ in place of $2r$, up to a holomorphic term. Integrating the error gives the stated bound, logarithmic when $pr=1$. Let $N$ increase and use conjugation and evenness. The nonzero leading coefficients prove that every indicated point is singular.
\end{proof}

\begin{corollary}\label{p6:both}
At each integer $r\ge2$ the upper value minus the lower value satisfies, on either side of $r$,
\begin{equation}\label{p6:eachjump}
  \cB^+(x)-\cB^-(x)\sim
 \frac{i\pi (2pr-3)!}{b_*(r-x)^{2pr-2}}
 \left(\frac{p+1}{2p}-r\right)
                   \sum_{s=1}^{r-1} C_s C_{r-s}.
\end{equation}
At every nonzero integer $r$ each principal continuation has a convergent local representation
\[
      \cB(z)=P((r-z)^{-1})+A(z)\log(r-z)+B(z),
\]
where $P$ is polynomial and $A,B$ are holomorphic at $r$. The branch and coefficients are taken on the indicated side.
\end{corollary}

\begin{proof}
The coefficients of the separate powers of $L$ in the proof of Theorem~\ref{p6:jump} have expansions in even powers of $1/L$ on the positive ray. We establish this with exponential accuracy below. On the rotated rays the first two orders suffice. The $O(|w|^2)$ estimates following \eqref{p6:trig} apply to the solution coefficients by induction through the fixed inverse, since the linearization in each new unknown is the one at order zero.

For $r\ge2$ the term one degree below the leading term in $[t^r]b$ must use two highest phase terms. Indeed a single phase has only odd degrees before division by $L$, and a local change combined with a phase loses at least two degrees. Put
\[
     v_s=\frac{\pi i C_s}{b_*} L^{2ps-1}t^s,\qquad h=b/b_*-1 .
\]
At $w=0$ each leading phase is linear in $x$. Its coefficient is $-v_s(1+h)^{-2s}/p$ by \eqref{p6:trig}. Dilation thus gives, through second degree in the $v_s$,
\[
 1+h=\left(1-\frac1p\sum_s v_s(1+h)^{-2s}\right)^{-p}.
\]
The ordered quadratic sum in $h$ at index $r$ is $((p+1)/(2p)-r)\sum_{s=1}^{r-1}v_s v_{r-s}$. The coefficient after division by $\pi i L$ is purely imaginary. Integrating on the rotated ray and subtracting the conjugate gives \eqref{p6:eachjump}. The products in the sum have the same sign.

We prove convergence at each integer. Fix $r$. In the construction of $D_r$ keep the powers of $L$ in \eqref{p6:trig} separate until the last division in \eqref{p6:dr}. Thus $D_r$ is a sum of $L^j F(-1/L)$ with $-1\le j\le 2pr-2$. For some $\epsilon>0$ each coefficient has the representation
\begin{equation}\label{p6:local}
 F(-1/L)=c+\int_0^\epsilon e^{-Ls}f(s)\dd s+O(e^{-\epsilon L}),
 \qquad f\ \text{holomorphic near }[0,\epsilon].
\end{equation}

Indeed use the cutoff of Lemma~\ref{p2:dyadic} in \eqref{p6:norms}. In the transform cut off the input, and in the tail equation cut off only the small inverse $\Phi$. For $|w|\le b/M$ the coefficients through order $r$ are even holomorphic functions of $w$. The estimates \eqref{p2:dyadest} still hold for the unperturbed pair and inverse, since $Q(\sin^2(\pi wx))$ is bounded on the cutoff interval and differs from $Q(0)$ by $O(|wx|^2)$. For fixed $r$ the factors $T_h(-\pi wx)/w$ and their local derivatives cost at most a polynomial in $1+x$ there. On the initial interval each has the extra zero at $x=0$. On the tail these factors multiply the exponentially decreasing inverse or its derivatives, by the bounds following \eqref{p6:trig}.

Consequently every inhomogeneous term in the differentiated equation has the same exponential comparison between scales $M$ and $2M$, provided the lower variations do. On $x<M/2$ only a distant input of size $O(e^{-cM})$ has been cut off. Beyond $M/2$ the exponential in the inverse absorbs all polynomial losses. The same estimates compare the cutoff to the full negative bank at $w=-1/L$, by the translated kernel bounds in the proof of \eqref{p2:dyadest}. Applying the bounded inverse in that formula proves the comparison inductively, coefficient by coefficient in the separate powers of $L$. Lemma~\ref{p2:dyadic} gives \eqref{p6:local}, decreasing the endpoint if necessary.

Integrate by parts to absorb positive powers of $L$ into the polynomial part and the density. A factor $1/L$ integrates the density once and turns a constant into a constant density, up to exponentially small errors. Thus, modulo a function holomorphic at $z=r$, the contribution to $\cB$ is a polynomial in $(r-z)^{-1}$ plus
\[
             \int_0^\epsilon\frac{g(s)}{r-z+s}\dd s
\]
with $g$ analytic. This follows first for $\Rea z<r$ by the Laplace integral and then on each bank by continuation. All earlier indices are locally regular there by the rotated rays, and the later terms are regular by \eqref{p6:many}. Subtract $g(z-r)$ in the numerator. The constant term gives the logarithm and the difference gives a holomorphic function. Evenness covers the negative integers.
\end{proof}

\section{The signed error after two truncations}\label{p6:sec5}
Only the first variation on one bank is needed to compute the second truncation. Set
\[
 W_w(x)=\frac{16}{\pi^{2p+1}}\frac{T_1(-\pi wx)}{-w}.
\]
Let $b_\sigma,b_\eta$ be the height derivatives at zero for the separate changes
\[
 x+K_w f\ \mapsto\ x+K_w f+\sigma W_w,\qquad
 \cR_0\ \mapsto\ \cR_0-\eta g\sin f\cos f.
\]
For nonreal $w$ use the linearized equation as in the proof of Theorem~\ref{p6:jump}. Define
\begin{equation}\label{p6:series}
 U(w)=\frac{b_\sigma}{C_1 b^2},\qquad V(w)=\frac{8 b_\eta}{\pi C_1},
 \qquad U(w)+w^{\ell+1}V(w)\sim\sum_{k\ge0}q_k w^k .
\end{equation}
Here $U,V$ denote scalar functions, independent of the phase variable used earlier. Each has only even powers, and $q_0=1$ by the dilation calculation.

\begin{lemma}\label{p6:firstbank}
The functions in \eqref{p6:series} have representations \eqref{p6:disp} with densities $O(L^\ell e^{-L})$. Writing $\bar U,\bar V$ for the arithmetic means of their banks, one has
\begin{equation}\label{p6:two}
 \mu=C_1 e^{-L}\left(L^\ell\bar U+L^{-1}\bar V\right)
              +e^{-2L}\left(C_2 L^{2\ell+2}+O(L^{2\ell+1})\right).
\end{equation}
\end{lemma}

\begin{proof}
By \eqref{p6:first}, \eqref{p6:trig} and \eqref{p6:dr},
$D_1=C_1(L^\ell U^-+L^{-1}V^-)$. Indeed the phase change is $\pi i L^{2p-1}W_{-1/L}/b^2$ and the local change is $8i$ times the $\eta$ change. Taking real parts of \eqref{p6:many} through order two gives \eqref{p6:two}.

We justify the density bound since an exponential estimate with a loss in the rate would affect the result. At real $w=\pm1/L$, allow both parameters in a fixed small complex disc. The inverse is uniform there. In fact $W_w$ is periodic, is $O(x)$ on $x>0$ and has bounded first and second derivatives uniformly in $L$. Thus on the tail the inverse still decays at least as $e^{-3x/4}$ up to powers for small $\sigma$. The equation involving $\eta$ has small inverse beginning with $2ag$ and the same symmetries as before.

Apply the comparison in Theorem~\ref{p6:jump} at order one to this pair of perturbed banks. To see uniformity, use $U=x+\sigma W_w+H_LF^+$ in the middle calculation. The product $ab'=e^{-L}$ is unchanged. Both distances in the exponents are at least three quarters of the respective unperturbed distances up to a constant, since $W_w$ vanishes at either endpoint and has bounded derivative. The first diagonal coefficient is unchanged since it uses only $2ag$ from each end. The order-one correction to the local law still has coefficients bounded on the core and is divisible by $g$ by the same elimination. On the tail its inverse correction is regular by the same row calculation, using the analytic small inverse for the perturbed equation. In particular the Cauchy bound there is uniform for small $\eta$. The linear phase change costs $O(L^{2p-1})$ in equation norm by \eqref{p6:trig}, while the local change costs $O(1)$. With fixed small $\delta$ the comparison error is $O_{\rm pol}(e^{-2L+2\delta L})$. Hence the height jump is $O(e^{-L}L^{2p-1})$ uniformly on the two discs. Cauchy's inequality gives the same bound for both derivatives, proving the assertion by \eqref{p6:disp}.
\end{proof}

\begin{proof}[Proof of the error formulas in Theorems~\ref{p6:family} and~\ref{p6:sharp}]\markpf{p6:family}\markpf{p6:sharp}
Take the moment of order $2j$ in \eqref{p6:disp}. For the remainder after $j$ terms at $i/X$, geometric division gives the same integral with the factor $(-1)^j X^{-2j}/(1+(L/X)^2)$. We estimate both cases together, omitting the constant factor $(-1)^j X^{-2j}$ in the second.

Replace the first term of \eqref{p6:two} by $C_1 e^{-L}L^\ell Q_j(L)$. For either bank mean, let $m$ be the first omitted even power in its own expansion. Thus $m=j+O_p(1)$. By the boundary formula for \eqref{p6:disp}, its remainder on the positive ray is
\[
 \pv\int_{L_0}^\infty
           \frac{(y/L)^m\mu_a(y)}{1-y^2/L^2}\dd y
                       +O((R_0/L)^m),\qquad a=U,V,
\]
for fixed $R_0$ and $L$ sufficiently large. This identity holds in local $L^2$ by averaging the two boundary values. Write the denominator factor as
$\tfrac L2((L-y)^{-1}+(L+y)^{-1})$. Extend by zero to the line and reflect for the second kernel. By the Hilbert transform bound on $L^2$ the error in either moment is bounded, up to a constant, by
\begin{align*}
 \| L^{2j+\ell-m+1}e^{-L}\|_2\,
 \|y^{m+\ell}e^{-y}\|_2
      &= O\left((2j)!\,4^{-j}j^{2\ell+1}\right).
\end{align*}
Here the $V$ term has the smaller outside power. The estimate follows by integration and Stirling's formula. The holomorphic remainders and the bounded intervals omitted in extending the polynomial integral to zero cost at most $C_0^j(j+\ell+2)!$ for a fixed $C_0$, by \eqref{p6:disp} and Lemma~\ref{p6:firstbank}.

The remaining leading moment is therefore
\[
            C_2\,\frac{(2j+2\ell+2)!}{2^{2j+2\ell+3}}.
\]
Division gives \eqref{p6:familyA}. With the additional denominator and $j=N=X+O(1)$ this moment acquires a factor tending to $1/2$, since the gamma law with shape $2j+2\ell+3$ and rate two concentrates at $L/X=1$. Restoring the prefactor and applying Stirling's formula gives \eqref{p6:familyB}.

For $p=Q=1$, \eqref{p6:series} gives $q_{k+1}=-d_k k!$. Indeed in the integral for $\cB$ the term $L^{-k-1}e^{-(1-z)L}$ produces $-(z-1)^k\log(1-z)/k!$ modulo a holomorphic function, by differentiating $k+1$ times. The coefficient comparison to each fixed order follows also from the moment estimate above with fixed truncation, or from Theorem~\ref{p4:identity}. Substitution gives \eqref{p6:late} and \eqref{p6:double}.
\end{proof}

\Needspace{10\baselineskip}
\part{Polynomial recurrences and the first negative difference}
\def\lastunder{52}
\def\testradius{39}
\def\lastindex{52}
\def\lastinc{52}
\def\circlebound{10^{26}}
\def\lastlow{5.773612}
\def\lasthigh{5.774008}
\def\tailorder{4}
\def\tailorderplus{5}
\def\maxpower{523}

\section{Independence of the shifts}\label{p7:sec1}
Let $E_m(f)$ denote the best uniform error of polynomial approximation of degree at most $m$ on $[-1,1]$. In the expansion
\[
  2l E_{2l}(|x|)\sim\beta+\sum_{n\ge1}(-1)^n K_n l^{-2n},
  \qquad C=\frac{16}{\pi^2\beta},
  \qquad b_n=1-\frac{(2\pi)^{2n}K_n}{C(2n)!},
\]
Varga and Carpenter \cite[(1.19)]{vc} conjectured $K_n>0$ at every order. By Theorem~\ref{p1:increasing}, $b_n\to0$. An algebraic recurrence of fixed length would impose a polynomial relation among consecutive coefficients.

For each positive odd integer $p$ let $Q$ range over real polynomials with $Q(0)>0$. Denote by $(-1)^n K_{p,Q,n}$ the coefficient of $l^{-2n}$ in the expansion of $(2l)^p E_{2l}(|x|^p Q(x^2))$. Put
\[
                P_Q(v)=v^pQ(v)^2/Q(0)^2,\qquad R_p(Q)=\max_{0\le v\le1}P_Q(v).
\]
We identify sequences that agree eventually. Let $\mathcal K$ be the field generated by the factorials $(kn)!$, $k\ge1$, the powers $n^{cn}$, $c\in\RR$, and the sequences
\begin{equation}\label{p7:scales}
            g(1/n,e^{-\lambda_1 n},\ldots,e^{-\lambda_h n}),
           \qquad \lambda_i>0,
\end{equation}
for holomorphic germs $g$ at zero. The proof below also verifies that nonzero denominators are eventually nonzero.

\begin{maintheorem}\label{p7:ind}
For each $p$ choose any family with distinct $Q/Q(0)$. If a maximum $R_p(Q)$ is repeated, require for each multiplier with this maximum that $P_Q(1)$ be a nonzero regular value of $P_Q$ over $\CC$. On every infinite set of positive integers the sequences
\[
          K_{p,Q,an+i},\qquad a\ge1,\quad i\in\mathbb Z
          \qquad(a\text{ integral}),
\]
are algebraically independent over $\mathcal K$. In other words, every fixed nonzero polynomial in finitely many distinct members vanishes at only finitely many indices. For real coefficients its value eventually has constant strict sign.
\end{maintheorem}

In particular there is no polynomial relation between $K_n,K_{n+1}$ and $K_{2n}$ even on a subsequence. Taking $Q(v)=1+cv$, $c\ge0$, gives a continuum of independent families for each power. A prime $r$ separates the contributions of the different dilations at multiples of $2\log r$. The multipliers may even have the same maximum. For example take $Q(v)=1+cv(1-v)$ with $0<c<p/2$. Then $P_Q$ increases on $[0,1]$ and $P_Q(1)=1$. The exceptional $c$ for which $1$ is a critical value form a finite set. Indeed the two further possible critical points solve $p+(p+2)cv-(p+4)cv^2=0$. As $c\downarrow0$ both tend to infinity in modulus with $Q(v)\to4/(p+4)$, so their critical values are unbounded.

For the oscillation results use the differences $\nabla v_n=v_n-v_{n+1}$. For $b_n$ these are positive through $k\le c n$ for some $c>0$ and large $n$ by Theorem~\ref{p2:signs}. The second singularity gives negative entries with $k\le3n$ along a subsequence by Theorem~\ref{p5:main}. We locate negative entries in the range
\begin{equation}\label{p7:simple}
 k=3n+x\sqrt{12n},\qquad -1<x<1,
\end{equation}
uniformly on compact subintervals and for every sufficiently large $n$. The sign reverses for fixed $|x|>1$. More generally, let $\He_d$ denote the probabilists' Hermite polynomial, defined by
$\exp(xz-z^2/2)=\sum_{d\ge0}\He_d(x)z^d/d!$.

\subsection*{Normalization for odd powers}
For the next two theorems fix one multiplier $Q$ for each $p$ and suppress it in the notation. Put $\ell_p=2p-2$ and take $K_{p,0}$ to be the leading constant in Theorem~\ref{p7:ind}. Write $C_{p,r}$ for the constant in \eqref{p6:oddC} and put
\[
 c_{p,n}=(2\pi)^{2n}K_{p,n},\qquad
 b_{p,n}=1-\frac{c_{p,n}}{C_{p,1}(2n+\ell_p)!}.
\]
For $p=1$, $Q_1=1$ this gives $b_n$. For an integer $r\ge2$ set
\begin{equation}\label{p7:index}
 R=r^2,\quad Y_r=\log R,\quad
 \nu=\frac{nR}{R-1},\quad x=\frac{k-(R-1)n}{\sqrt{nR(R-1)}},
 \qquad H_{n,k}(t)=e^{-nt}(1-e^{-t})^k .
\end{equation}

\begin{figure}[t]\centering
\begin{tikzpicture}[x=1cm,y=1cm]
\begin{scope}[shift={(.12,0)},x=1.36cm]
\draw[ax](-.12,.16)--(4.63,.16)node[right]{$t$};
\foreach \x/\n in {0/1,1.386294/2,2.197225/3,2.772589/4,3.218876/5,3.583519/6,3.891820/7,4.158883/8}{
\draw[ink] (\x,.12)--(\x,.21);
\node[below] at (\x,.09) {$\scriptstyle\n$};}
\draw[very thick,sea,->] (0,.24) to[out=72,in=108,looseness=1.32] node[below=1pt,inner sep=1pt]{$2\log 2$}(1.386294,.24);
\draw[very thick,sea,->] (1.386294,.24) to[out=65,in=115] node[below=1pt,inner sep=1pt]{$2\log 3$}(3.583519,.24);
\draw[ink!80,thick,->] (0,.24).. controls (0,2.84) and (3.583519,2.84) .. node[above]{$2\log 6$}(3.583519,.42);
\fill[rust] (3.583519,.16) circle (2pt);
\node[align=center]at (2,-.78){Indices $r$ at the points $Y_r$};
\end{scope}
\begin{scope}[shift={(10.65,0)},x=1.16cm,y=.56cm]
\fill[mist](-1,0)parabola bend(0,-1)(1,0)--cycle;
\draw[ax](-2.42,0)--(2.58,0)node[right]{$x$};
\draw[coord] (0,-1.4)--(0,4.38);
\draw[ink,very thick,domain=-2.23:2.23,samples=72]plot(\x,{\x*\x-1});
\draw[rust,very thick,domain=-1:1,samples=47]plot(\x,{\x*\x-1});
\node[below left]at(-1,0){$-1$};\node[below right]at(1,0){$1$};
\node[ink,fill=white,inner sep=1pt]at (.04,3.23){$\He_2(x)$};
\node[align=center]at(0,-2.02){$k=3n+x\sqrt{12n}$};
\end{scope}
\end{tikzpicture}
\caption{At $Y_6$ a single term and the sum $Y_2+Y_3$ can contribute. If the linear term vanishes to all orders, the sum isolates the quadratic derivative. At right the first sign change of the limiting profile for $p=1$, $r=2$ occurs at $x=-1$.}\label{p7:primes}
\end{figure}

\begin{maintheorem}\label{p7:profile}
For fixed $p,r$ put $d=2p(r-1)$ and
\[
        a_{p,r}=-\frac{C_{p,r}}{2 C_{p,1} r^{\ell_p}}
                          \left(\frac2r\right)^{d+1}.
\]
Uniformly for bounded $x$,
\begin{equation}\label{p7:hermite}
 \frac{\nabla^k b_{p,n}}{H_{n,k}(Y_r)\nu^{d/2}}
                  =a_{p,r}\He_d(x)+O(n^{-1/2}).
\end{equation}
In particular $\nabla^{(r^2-1)n} b_{p,n}<0$ for all sufficiently large $n$.
\end{maintheorem}

Indeed $\sgn a_{p,r}=(-1)^r$ and $\sgn\He_d(0)=(-1)^{p(r-1)}$. When $p=1$, $Q_1=1$, $r=2$, the right side of \eqref{p7:hermite} tends to $C(x^2-1)/(8\beta)$. In particular the first negative order is at most $3n-\sqrt{12n}+O(1)$, by using the simple zero at $-1$.

\begin{maintheorem}\label{p7:analytic}
Let $F$ be a real analytic germ at zero in $z$ and finitely many variables $u_{p,i}$ with $i\ge0$, depending on at least one of the latter. Put
\[
           v_n=F(1/n,(b_{p,n+i})_{p,i}).
\]
For infinitely many integers $r\ge2$ there are an integer $D\ge1$ and a real $A\ne0$ such that, uniformly for bounded $x$ in \eqref{p7:index},
\begin{equation}\label{p7:general}
         \frac{\nabla^k v_n}{H_{n,k}(Y_r)\nu^{D/2}}
                  = A\He_D(x)+o(1).
\end{equation}
Thus every sufficiently late row has differences of both signs, and the number of changes of sign in the row tends to infinity.
\end{maintheorem}

A Hausdorff moment sequence has nonnegative differences at all orders. Theorem~\ref{p7:analytic} rules out every tail of $v_n$, including powers of the deficit and expressions whose linear part cancels at $1/4$. Nor can $v_n$ be smaller than every exponential throughout a tail.

\section{A distribution on the positive half-line}\label{p7:sec2}
The proof uses the leading terms at all the integers in Theorems~\ref{p6:principal}, \ref{p6:family} and Corollary~\ref{p6:both}. For a difference of consecutive terms write
\[
 \cB_p(z)=\sum_{n\ge0}\frac{c_{p,n}z^{2n}}{(2n)!},\qquad
 G_p(s)=\frac1{1-s}-\frac{(I^{\ell_p}\cB_p)(\sqrt s)}
                                      {C_{p,1}s^{\ell_p/2}},
\]
where $I$ integrates from zero. Thus $[s^n]G_p=b_{p,n}$. The leading pole at one cancels. At $s=r^2$, $r\ge2$, the leading term of $G_p$ on either side of the cut is
\[
                  \frac{a_{p,r}d!}{(1-s/r^2)^{d+1}} .
\]
Indeed integration lowers the order $2pr-1$ by $\ell_p$, and $r-\sqrt s\sim(r/2)(1-s/r^2)$.

\begin{lemma}\label{p7:lap}
There is a distribution $T_p$ supported in $[0,\infty)$ with the following properties.
\begin{enumerate}
\item For any $B>0$ and smooth compactly supported $\chi$ equal to one on a neighbourhood of $[0,B]$,
\[
                b_{p,n}=\lap{\chi T_p}+O_B(e^{-Bn}),
\]
with the constant allowed to depend on the cutoff.
\item Near zero $T_p$ is a smooth right-hand density extended by zero on the left. Away from zero it is smooth except at $Y_r=2\log r$, $r\ge2$. Near $Y_r$,
\begin{equation}\label{p7:delta}
                  T_p=a_{p,r}\delta_{Y_r}^{(d)}
                              +\partial_t^d g_{p,r},\qquad
      g_{p,r}=O(1+|\log|t-Y_r||).
\end{equation}
Here $g_{p,r}$ is locally integrable and smooth off $Y_r$.
\end{enumerate}
\end{lemma}

\begin{proof}
Use the upper minus lower boundary values of $G_p(e^t)$ divided by $2\pi i$. The change $s=e^t$ turns the coefficient integral into the integral against $e^{-nt}$. For the leading term use
\[
 \frac{(-y-i0)^{-d-1}-(-y+i0)^{-d-1}}{2\pi i}
                        =\delta_0^{(d)}(y)/d!,
\]
obtained by differentiating the formula at $d=0$. The other terms have at worst a pole of order $d$ on either side. After $d$ primitives they are at most logarithmic, by the expansion in Corollary~\ref{p6:both}. At zero only logarithms times nonnegative powers and regular terms remain, with the same real logarithmic coefficients on the two sides. Indeed the expansion of $D_1$ in \eqref{p6:many} has real coefficients since $\mu$ is real and the other exponentials are smaller. The convergent expansion in Corollary~\ref{p6:both} gives an analytic right density at zero. Deform the coefficient circle to the two sides of the cut and a circle of radius $e^{B'}$ with $B'>B$ before the cutoff changes and $B'\ne Y_j$. The circle integral costs $O(e^{-B'n})$. The boundary formula on the cut follows by taking enough primitives and integrating by parts against smooth cutoffs around the singularities. The discarded part beyond $B'$ costs at most a polynomial times $e^{-B'n}$. This proves both assertions.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{p7:profile}]\markpf{p7:profile}
Taking differences replaces $e^{-nt}$ by $H_{n,k}$. The omitted error costs $O(e^{-Bn}(1+e^{-B})^k)$, exponentially smaller than $H_{n,k}(Y_r)$ for $B$ sufficiently large. The kernel $H_{n,k}$ is concentrated near $Y_r$, since its logarithm has unique maximum at $\log(1+k/n)$. Outside a fixed neighbourhood the normalized kernel and any fixed number of derivatives are exponentially small. At zero use the factor $(1-e^{-t})^{k-j}$ after $j$ derivatives.

For $t=Y_r+z/\sqrt\nu$,
\begin{equation}\label{p7:gauss}
 \frac{H_{n,k}(t)}{H_{n,k}(Y_r)}
      =\exp\left(xz-z^2/2+O(n^{-1/2})\right)
\end{equation}
on bounded complex $z$ sets. The delta term in \eqref{p7:delta} gives \eqref{p7:hermite} by differentiation. To see the error without a logarithmic loss, subtract the leading singular term in the $t$ coordinate on a small interval. Follow the upper and lower sides of that interval, detouring around $Y_r$ on semicircles of radius $\nu^{-1/2}$ in their respective half-planes. On the semicircles the remainder is $O(\nu^{d/2})$ and \eqref{p7:gauss} applies. On the straight parts it is $O(|t-Y_r|^{-d})$ and the kernel ratio is bounded by $C e^{-c z^2}$ by strict concavity. Integration gives $O(\nu^{(d-1)/2})$ on both parts. This proves \eqref{p7:hermite}.
\end{proof}

\section{Analytic functions of shifts}\label{p7:sec3}
In the variable $t$, multiplication of sequences becomes convolution. Hence the possible singularities of a product lie at
\[
                  Y_{r_1}+\cdots+Y_{r_j}=Y_{r_1\cdots r_j}.
\]
We use distinct primes so that the number of positive singularities entering such a sum has a prescribed upper bound.

\begin{proof}[Proof of Theorem~\ref{p7:analytic}]\markpf{p7:analytic}
Use $e^{-jt}T_p$ for a shift by the nonnegative integer $j$, the constant density on $t\ge0$ for $1/n$, and $\delta_0$ for one. The Taylor series of $F$ gives a distribution $T_F$ by convolution.

On each fixed interval $[0,B]$ split every input into a smooth right-hand density near zero with a cutoff, and a finite sum of terms supported a positive distance from zero. Denote the list of near-zero pieces, including the density for $1/n$, by $Z$. At most a bounded number of the remaining factors occur in any convolution on this interval. Expand in these factors. The coefficient of order $j$ is the symmetric derivative $D_u^j F(Z)/j!$ evaluated by convolution. Each entry is a mass at zero plus a smooth right-hand density. Indeed a convolution of $l$ bounded densities on $[0,B]$ costs at most $C^l B^{l-1}/(l-1)!$. For a fixed number of derivatives distribute them among distinct factors, whose derivatives are sums of masses at zero and bounded densities. This leaves the same factorial bound with $l$ decreased by a fixed number. It absorbs the exponential Taylor bounds.

The resulting distribution has the approximation property of Lemma~\ref{p7:lap} for every $B$. To verify this first truncate the inputs beyond $B+2$. With weight $e^{-n_0 t}$ the near-zero pieces have arbitrarily small $L^1$ norm for large fixed $n_0$. Expand the scalar analytic function about their transforms to a fixed order large enough that the omitted products of the other factors are $O(e^{-(B+1)n})$, using their positive distance from zero and finite distribution order. Each retained derivative series converges in weighted measure norm. Convolution with the finitely many remaining distributions gives a finite sum of distributional derivatives of weighted integrable measures. Cutting off past $B$ with a positive margin therefore costs $O(e^{-Bn})$.

Let $m\ge1$ be least such that some entry of $D_u^m F(Z)$ has a nonzero mass or a nonzero right Taylor coefficient at zero. Such $m$ exists. If all positive derivatives vanished formally after substitution, formal Taylor translation back by the series of the $u$ inputs would make $F$ independent of $u$. In this argument a mass corresponds to the constant term and $t^{j-1}/(j-1)!$ on the right to $n^{-j}$, by convolution. Every input has zero constant term. Thus for $j<m$ the positive derivative entries extend smoothly across zero by zero.

Choose $m$ distinct large primes $r_1>\cdots>r_m$ and $r=\prod r_j$. Near $Y_r$ only terms with $m$ positive singularities can contribute to the singular part. In fact convolution with a compactly supported smooth function is smooth. Localizing the other factors near their finitely many singular points shows that a singularity requires their positions to sum to $Y_r$. Fewer than $m$ positive positions give a smooth term by minimality, and more are impossible by unique factorization. For exactly $m$ positions, they must be $Y_{r_j}$ in some order. The permutations cancel $m!$.

For a list of powers $\mathbf p=(p_1,\ldots,p_m)$, contract the entries of $D_u^mF(Z)$ having those powers with the monomials $\prod_j y_j^{i_j}$ in the shift indices, summing over all shift choices. This gives a polynomial in $y_1,\ldots,y_m$ with formal series coefficients in $n^{-1}$. For a nonzero polynomial of this kind let $s$ be the least exponent of $n^{-1}$ occurring and $P_{\mathbf p}$ its nonzero coefficient polynomial. For this assignment the highest possible derivative of a mass is of order
\[
                  D=\sum_j 2p_j(r_j-1)-s .
\]
When $D\ge1$ its coefficient is
\begin{equation}\label{p7:nonzero}
          P_{\mathbf p}(r_1^{-2},\ldots,r_m^{-2})\prod_j a_{p_j,r_j}.
\end{equation}
Indeed multiplication by a shift multiplies the top mass derivative by $r_j^{-2i_j}$. Convolution with $t_+^{s-1}/(s-1)!$ integrates $s$ times for $s>0$. Any use of the remainder in \eqref{p7:delta} leaves after $D$ primitives a locally integrable function. Lower mass derivatives also have locally integrable $D$th primitives. The Taylor terms of degree less than $s$ vanish entry by entry since distinct index tuples give distinct monomials. These observations also apply to a formally zero list, whose coefficient is smooth across zero.

Take the lexicographically largest list with nonzero polynomial series. Choose the primes from last to first, each sufficiently large compared with the sum of the later ones and all the finitely many exponents $s$. Avoid at each step the finitely many roots that would make $P_{\mathbf p}$ identically zero in the remaining variables. Then this list uniquely maximizes $D$, which can be made arbitrarily large, and \eqref{p7:nonzero} is nonzero. Locally $T_F$ is therefore this multiple of $\delta_{Y_r}^{(D)}$ plus the $D$th derivative of a locally integrable function.

Apply \eqref{p7:gauss}. On a small real interval about $Y_r$ the normalized $D$th derivative of the kernel, divided by $\nu^{D/2}$, is bounded by $C(1+|z|)^D e^{-c z^2}$ by differentiation. The integrable remainder gives $o(1)$ by dominated convergence. The mass gives \eqref{p7:general} with $A$ equal to $(-1)^D$ times \eqref{p7:nonzero}. Hermite polynomials have $D$ simple real zeros by Gaussian orthogonality. The asserted sign changes follow by taking integer orders on alternate sides of these zeros.
\end{proof}

\subsection{Sampling a Laplace transform}
For a general Laplace transform a lower bound on a subsequence already gives information on every set with divergent reciprocal sum.

\begin{lemma}\label{p7:sampling}
Suppose $v_n$ is bounded, $R=\limsup |v_n|^{1/n}>0$, and for each $B>0$ there is a compactly supported distribution $T$ on $[0,\infty)$ such that
\[
                   v_n=\lap{T}+O(e^{-Bn}).
\]
Then $\sum_{|v_n|\le c^n}1/n<\infty$ for $0<c<R$, with the sum over positive integers.
\end{lemma}

\begin{proof}
Choose $e^{-B}<c$. The Laplace transform of $T$ on the right half-plane has polynomial growth, by the finite order of $T$ (use a cutoff at distance $(1+|z|)^{-1}$ from its support). Divide by a constant times a power of $1+z$ to obtain a holomorphic function $G$ bounded by one. We still have $\limsup |G(n)|^{1/n}=R$.

Factor out the Blaschke product of the zeros $\zeta=\alpha+i\gamma$, counted with multiplicities. By Jensen's formula after mapping to the disc, $\sum \alpha/(1+|\zeta|^2)<\infty$. The quotient is bounded by one by the maximum principle applied to finite subproducts. Thus
\[
 -\log|G(n)|=h(n)+\frac12\sum_\zeta
            \log\left(1+\frac{4n\alpha}{|n-\zeta|^2}\right)
\]
with $h$ nonnegative harmonic. Harnack's inequality on the positive axis gives $h(y)/y\le h(x)/x$ for $y>x>0$. Write $a$ for its limit.

The terms with $|n-\zeta|\ge n/2$ contribute $o(n)$ by dominated convergence after division by $n$, with majorant $C\alpha/(1+|\zeta|^2)$. Discard the integers within $1/4$ of any zero. Their reciprocal sum is finite by the same Blaschke condition. For a fixed zero the other near terms have $n\asymp\alpha\asymp|\zeta|$. Grouping by the integer part of $|n-\alpha|$ gives
\[
 \sum_{1/4\le|n-\zeta|<n/2}
 \frac1{n^2}\log\left(1+\frac{4n\alpha}{|n-\zeta|^2}\right)
 \ll\frac{1}{\alpha^2}\sum_{1\le j\le 4\alpha+2}
       \log(1+C\alpha^2/j^2)
 \ll\frac{\alpha}{1+|\zeta|^2}
\]
when the sum is nonempty. The last bound follows by integration. Summing over the zeros shows that for each $\epsilon>0$ the near contribution exceeds $\epsilon n$ only on a set of finite reciprocal sum. Consequently $R=e^{-a}$ and the assertion follows by taking a rate strictly between $c$ and $R$ to absorb the polynomial factor and the truncation error.
\end{proof}

\subsection{Separating multipliers at a common maximum}

The singular coefficient in \eqref{p6:oddC} is a moment. Distinct maxima give distinct exponential rates. When the rates coincide the inverse branches of the polynomial distinguish the moments.

\begin{lemma}\label{p7:separate}
Fix $p$ and take a finite family as in Theorem~\ref{p7:ind}. If the Laurent polynomials $L_Q$ are not all zero, then
\[
                         \sum_Q L_Q(r)a_{p,Q,r}\ne0
\]
for all sufficiently large positive integers $r$.
\end{lemma}
\begin{proof}
Discard zero polynomials. By \eqref{p6:oddC} and the definition of $a_{p,Q,r}$ we can remove a common nonzero factor and absorb constants into $L_Q$. We obtain the moments
\[
 \int_0^1 P_Q(v)^r\,\frac{\dd v}{v^{3/2}\sqrt{1-v}}
       =r\int_\RR e^{-rt} J_Q(t)\dd t,\qquad
 J_Q(t)=\int_{P_Q(v)>e^{-t},\ 0<v<1}\frac{\dd v}{v^{3/2}\sqrt{1-v}} .
\]
Let $R$ be the largest maximum present. Just to the right of $-\log R$ only the terms of this maximum occur. There $J_Q$ is a nonzero signed sum of twice the branches
\begin{equation}\label{p7:branches}
                  \sqrt{(1-v)/v},\qquad P_Q(v)=z=e^{-t}.
\end{equation}
This follows by integration, with the endpoint $v=1$ contributing zero. The sums have convergent Puiseux expansions at $-\log R$ by local inversion. Multiply by a common inverse power of $r$ so that all powers in the Laplace integrals are nonpositive. Each $r^{-1}$ takes a primitive from the left. A nonzero Puiseux germ of the resulting sum gives a nonzero leading equivalent by integration, since the tails grow at most exponentially. This settles the case of a single leading multiplier. Otherwise vanishing of the germ would, after sufficiently many differentiations, give
\[
                   \sum_{R_p(Q)=R} D_Q(-z\,d/dz) J_Q=0
\]
with nonzero polynomials $D_Q$. We exclude this identity by analytic continuation.

Remove from the sphere zero, infinity, the critical values and all the values $P_Q(1)$ for the leading multipliers. For a single $Q$, continuation permutes the $n=\deg P_Q$ choices of $v$ transitively, with possible sign changes in \eqref{p7:branches}. A loop at the nonzero regular value $P_Q(1)$ changes just one sign. Conjugation gives every individual sign change. This signed permutation representation is irreducible over $\CC$, since subtracting a sign change isolates a coordinate. Hence the $n$ germs in \eqref{p7:branches} are linearly independent, as the kernel of their evaluation is invariant and proper. Applying any nonzero polynomial in $-z\,d/dz$ preserves this representation. Its kernel is invariant and cannot contain the branch at $v=1$, since solutions of the Euler equation are regular at $P_Q(1)$.

Two such representations can be equivalent only for the same normalized polynomial. Indeed the $n$ conjugate sign changes would give $n$ commuting conjugate reflections in the second signed permutation group. A reflection there changes one sign or interchanges two coordinates with equal signs on the two entries. In the latter case commuting pairs of supports are identical or disjoint, with at most two reflections per pair. Since $n=p+2\deg Q$ is odd this gives at most $n-1$ reflections. Thus an equivalence identifies the coordinate lines, and so identifies the two permutation actions on the inverse branches.

Matching one pair of sheets and continuing now gives an isomorphism of the two punctured $v$-spheres over the $z$-sphere. It extends across each puncture by the local power maps there. It fixes infinity, the sole pole, and zero, the unique root of odd multiplicity. It also sends $1$ to $1$, since the sign change around the regular value singles out that sheet. The isomorphism is therefore the identity. Equality of $P_Q$ gives equality of $Q/Q(0)$. The irreducible spaces for the leading multipliers are consequently pairwise inequivalent and their sum is direct. This excludes the identity.
\end{proof}

\subsection{The first point of support}
The sampling estimate applies to smooth densities. For the coefficients of this paper the convergent expansions in Corollary~\ref{p6:both} give a sharper conclusion. They prevent a density from vanishing to infinite order at the beginning of its support.

Write $X=(p,Q,a,i)$ and $u_X(n)=b_{p,Q,an+i}$, restoring $Q$ in the notation for the deficit. We use finite lists of distinct $X$ satisfying the hypotheses of Theorem~\ref{p7:ind}. For positive integers $h$ write
\[
 s_h(n)=\log\frac{(hn)!}{\sqrt{2\pi hn}\,(hn/e)^{hn}}.
\]
Let $\mathcal A$ consist of \eqref{p7:scales} with finitely many additional arguments $s_h(n)$ allowed in $g$. For a convergent power series in the $u_X$ with such coefficients we require joint holomorphy in all arguments. It is nonzero if some coefficient is a nonzero sequence in $\mathcal A$.

\begin{theorem}\label{p7:firstpoint}
Every nonzero series of this form, evaluated at $u_X(n)$, has an equivalent
\[
                  c e^{-\tau n}n^b(\log n)^j,\qquad
             c\ne0,\quad b\in\mathbb Z,\quad j\ge0\ \text{integral}.
\]
Here $\tau$ belongs to the additive semigroup generated by the rates $\lambda_i$ and the numbers $aY_k$ of the inputs, $k\ge2$.
\end{theorem}

\begin{proof}\markpf{p7:firstpoint}
We use Laplace transforms to every exponential accuracy as in Lemma~\ref{p7:lap}. All distributions have support in $[0,\infty)$, and primitives are taken from the left. The input $T_X$ for $X$ is the image of $e^{-it}T_{p,Q}$ under $t\mapsto at$, where $i$ is the integer shift. At $aY_k$ its leading term is
\begin{equation}\label{p7:scaledmass}
       a^d k^{-2i}a_{p,Q,k}\,\delta_{aY_k}^{(d)},
              \qquad d=2p(k-1).
\end{equation}
The remainder has a locally square integrable $d$th primitive by \eqref{p7:delta}. The exponential inputs are unit masses at $\lambda_i$. The input for $s_h$ is the image under $t\mapsto ht$ of the analytic density
\[
          \frac1t\left(\frac1{e^t-1}-\frac1t+\frac12\right).
\]
Indeed at $h=1$ the difference of its Laplace integrals at $n,n+1$ is $(n+1/2)\log(1+1/n)-1$ by integration by parts. Both sequences tend to zero by Stirling's formula. In particular the coefficient inputs apart from the masses are analytic densities on the entire positive ray, including the origin from the right.

\smallskip\noindent\emph{Convolution.}
On any bounded interval a sufficiently high primitive of each input is continuous, analytic between the indicated points, and on each side of such a point has a convergent expansion
\begin{equation}\label{p7:logclass}
                        \sum_{j=0}^J f_j(x)\log^j x,\qquad x>0,
\end{equation}
with $x$ the distance to the point and $f_j$ analytic at zero. This follows for the deficits by taking primitives of the two boundary values in Lemma~\ref{p7:lap}, using Corollary~\ref{p6:both}. At zero their right densities are analytic.

This property passes to convolution, with the exceptional points added. It suffices to convolve the continuous primitives. Split the integral at the two lists of endpoints, reflecting and translating the second list. Pieces away from coincident endpoints are analytic in the translation, by fixing the variable of integration at a singular endpoint and splitting the piece in the middle. When two endpoints meet, a shrinking interval gives \eqref{p7:logclass} by scaling it to $[0,1]$. For two intervals extending to the same side the local integral, up to analytic terms, has the form
\[
    \int_0^\epsilon f(y,x)\log^l y\,\log^m(y+x)\dd y
\]
with $f$ analytic near $(0,0)$. Scale at $2x$ on the first piece. On $[2x,\epsilon]$ expand $f$ in $y,x$ and write $\log(y+x)=\log y+\log(1+x/y)$. Integrate the resulting powers of $y$ times powers of $\log y$. At exponent $-1$ one extra logarithm occurs. The series at both endpoints converge for small $x$. Indeed the coefficients of each fixed power of $\log(1+z)$ are $O((3/2)^k)$ in degree $k$, and at $2x$ they acquire $2^{-k}$, at $\epsilon$ the factor $(x/\epsilon)^k$. Nonzero integer divisors from integration have modulus at least one. This proves \eqref{p7:logclass} on both sides.

Split each density at a common small $\eta>0$. On $[0,T]$ a convolution can contain at most $\lfloor T/\eta\rfloor$ far factors. For the near factors $g_i$ we claim the bound
\[
            |(g_1*\cdots*g_l)(z)|\le C(4C\eta)^{l-1}
\]
on the complex $\eta/4$-neighbourhood of each piece between successive multiples of $\eta$, using the continuation from that piece. Take $C$ to bound the analytic germs on $|z|\le2\eta$. In the induction step integrate from $z-\eta$ to $z$ through the intervening multiple of $\eta$, taking zero on the negative axis. Each straight segment stays in the corresponding neighbourhood. Their total length is at most $4\eta$.

Choose $\eta$ small enough to absorb the exponential Taylor bounds, including the number of words in the finitely many near factors. For fixed $T$ the choices of positions for far factors cost only a polynomial in the total degree. The same is true of any fixed number of input derivatives. This proves normal convergence on each near piece and justifies multiplication and differentiation of the substitution. The weighted norm argument of Theorem~\ref{p7:analytic} gives the Laplace approximation. Varying $\eta$ avoids the supplementary endpoints at any specified point outside the semigroup.

Consequently if the resulting distribution is nonzero, its first support point $\tau$ lies in the semigroup. At $\tau+x$ a sufficiently high primitive has first term $c_0 x^l\log^j x$ with $c_0\ne0$. Otherwise \eqref{p7:logclass} would vanish throughout a right neighbourhood. Integration with $x=v/n$ gives the asserted equivalent, since each primitive costs a factor $1/n$ in the Laplace transform. For coefficients alone the representation is exact on the whole ray for all large $n$. Indeed the input densities and masses have arbitrarily small total variation after weighting by $e^{-nt}$, so the full Taylor expansion converges in weighted measure norm. Hence a nonzero coefficient has nonzero distribution.

\smallskip\noindent\emph{A prime in the support.}
Suppose a series $F$ gives zero distribution. Let $a$ be the smallest dilation present. We claim that every partial derivative with respect to an input of dilation $a$ also gives zero distribution. Otherwise let $\tau$ be the earliest support point among the nonzero derivative distributions $H_X$ for this dilation.

Take a large prime $r$ and consider the point $\tau+aY_r$. Write $\tau=\sum b_i\lambda_i+\sum_j c_jY_{h_j}$ using a fixed expression for this support point. The group
\[
 G=\langle e^{\lambda_i/2}:1\le i\le h\rangle\cap\mathbb Q_{>0}
\]
is finitely generated since it is a subgroup of a finitely generated abelian group. Exclude the primes in its generators and in the $h_j$. In any other expression
\[
 \tau+aY_r=\sum m_i\lambda_i+\sum_\nu a_\nu Y_{k_\nu}
\]
the identity $Y_k=2\log k$ gives
\[
 \frac{r^a\prod_j h_j^{c_j}}{\prod_\nu k_\nu^{a_\nu}}
       =\exp\!\left(\tfrac12\sum_i(m_i-b_i)\lambda_i\right)\in G.
\]
Taking the valuation at $r$ gives $\sum_\nu a_\nu\operatorname{ord}_r(k_\nu)=a$. Every $a_\nu$ is at least $a$, so precisely one factor contains $r$ and its dilation is $a$.

Modulo a smooth function near the indicated point the distribution of $F$ therefore equals
\begin{equation}\label{p7:mark}
                \sum_{X:\,a_X=a} T_X^{[r]}*H_X ,
\end{equation}
where $T_X^{[r]}$ denotes the input localized near $aY_r$. To see this, mark the neighbourhoods of all $aY_{rk}$ up to the point in question with smooth cutoffs equal to one there. Two marked factors cannot occur by support for large $r$. Terms with none are smooth by the convolution argument, choosing the auxiliary endpoint $\eta$ to avoid accidental sums. Choosing the one marked factor gives the derivative, with its multiplicity. For $k>1$ the derivative has no support near $\tau-aY_k$. This proves \eqref{p7:mark}.

Take a common $L$th primitive of the $H_X$ continuous near $\tau$. Among those beginning at $\tau$ choose the greatest $p$, and for this $p$ the smallest leading power $l$ of $x$ in \eqref{p7:logclass}. Put $D=2p(r-1)$. Take $L+D$ primitives in \eqref{p7:mark}. Modulo $C^l$ functions the result vanishes on the left and at distance $x>0$ to the right equals
\[
           a^D x^l \sum_{Q,i} a_{p,Q,r}r^{-2i} P_{Q,i}(\log x),
\]
where $P_{Q,i}$ are the nonzero leading polynomials for the selected entries. Indeed lower powers $p$ give arbitrarily many extra integrations as $r$ increases. For the selected power the $l$th derivatives of the localized primitives of $H_X$ are square integrable. Convolution with the square integrable remainder primitive in \eqref{p7:scaledmass} thus gives a continuous $l$th derivative. Higher powers of $x$ give $C^l$ terms.

Take any power of $\log x$ with at least one nonzero coefficient. Its coefficient in the sum is a combination as in Lemma~\ref{p7:separate}, with distinct monomials $r^{-2i}$ for the shifts of each multiplier. It is therefore nonzero for every sufficiently large prime. A nonzero polynomial in $\log x$ times $x^l$, extended by zero to the left, is not $C^l$. This contradiction proves the claim.

Apply the claim repeatedly to all derivatives in the variables of dilation $a$. Taylor translation by the negatives of those inputs now sets them equal to zero in every derivative. This operation is legitimate by absolute convergence of the same series with the near densities doubled and the number of distant factors still bounded on each compact interval. Hence every coefficient in these variables gives zero distribution after substitution of the remaining inputs. Induction on the number of dilations reduces to the coefficient case already proved. This proves the theorem.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{p7:ind}]\markpf{p7:ind}
Theorem~\ref{p7:firstpoint} first makes $\mathcal A$ an integral domain under eventual equality. Over its fraction field every nonzero element has an equivalent $c e^{\lambda n}n^b$ with integral $b$, since the coefficient densities have no logarithms. Adjoin all $n^{cn}$ with $c\in\RR$. In a finite sum collect equal exponents. Distinct powers are separated by more than every exponential, so on taking quotients the equivalents gain a factor $n^{cn}$ with real $c$. Adjoining $\sqrt n$ gives a quadratic extension since no square in the previous field is equivalent to $n$. By the formula for $s_h$ this enlarged field contains $\mathcal K$.

The normalized inputs are algebraically independent on every infinite subsequence over the first fraction field by Theorem~\ref{p7:firstpoint}. Clearing denominators and taking the greatest exponent $c$ gives the same result after the first adjunction. Independence persists over the quadratic extension by multiplying a relation by its conjugate under $\sqrt n\mapsto-\sqrt n$. All coefficients remain defined on a tail. For the sign assertion the two parts of a numerator, with and without $\sqrt n$, cannot cancel their leading equivalents since the powers of $n$ then differ by a half-integer whenever the exponential factors agree. The same holds for denominators.

Finally the substitutions
\[
 K_{p,Q,an+i}=\frac{C_{p,Q,1}(2an+2i+\ell_p)!}{(2\pi)^{2an+2i}}
                          (1-u_X(n))
\]
are separately invertible over $\mathcal K$ by cancellation of finitely many factorial factors. This gives the assertion for the original coefficients.
\end{proof}
\begin{corollary}\label{p7:dfinite}
Under the hypotheses of Theorem~\ref{p7:ind}, fix $p,Q,a,i$. Let $w$ be nonzero with every forward shift in $\mathcal K$, including the shift by zero. The formal series
\[
              \sum_{n\ge n_0} w(n)K_{p,Q,an+i}z^n
\]
is not D-finite over $\mathbb C(z)$. This includes the factorial normalization of the Borel coefficients on every arithmetic progression.
\end{corollary}
\begin{proof}
Clearing denominators in a nonzero linear differential equation and comparing powers of $z$ gives, after translation of the index,
\[
        \sum_{j=0}^s P_j(n)w(n+j)K_{p,Q,an+i+aj}=0
\]
eventually, with polynomials $P_j$ not all zero. Indeed each diagonal of the differential operator acts on monomials by a linear combination of falling factorials of distinct degrees. This contradicts Theorem~\ref{p7:ind} since the offsets $i+aj$ are distinct. Factorials of integral affine arguments differ from those of integral multiples by rational factors, and shifting an exponential multiplies it by a constant.
\end{proof}

\begin{research}\label{question-3}
When several multipliers have the same maximum, can the regular-value hypothesis in Theorem~\ref{p7:ind} be removed? More precisely, which coincidences of the local branches of the maps $P_Q$ at $P_Q(1)$ permit an algebraic relation among the normalized families?
\end{research}

\section{The first negative difference}\label{p7:sec4}
For $p=Q_1=1$ let $k_n$ be the least order with $\nabla^{k_n}b_n<0$. Near $z=1$ write
\[
 \cB_1(z)=\frac C2\left((1-z)^{-1}
             +\cD(z-1)\log(1-z)\right)+\text{a holomorphic function}.
\]
By Theorem~\ref{p4:sing} the multiplier $\cD$ is real analytic on $[0,1)$ and is positive near both endpoints.

\begin{maintheorem}\label{p7:first}
Set $a=\inf(\{s\in[0,1):\cD(s)<0\}\cup\{1\})$. Then
\[
                \lim_{n\to\infty}\frac{k_n}{n}=(1+a)^2-1 .
\]
If $a=1$, then $k_n=3n-\sqrt{12n}+O(1)$.
\end{maintheorem}

\begin{proof}\markpf{p7:first}
On $0<t<Y_2$ the density of $T_1$ is $w(t)=\cD(e^{t/2}-1)/2$ by the jump formula. If $k/n\to\lambda<3$, the kernel concentrates at $\log(1+\lambda)$. When this point precedes $2\log(1+a)$ the integral is positive for large $n$. Indeed the density is nonnegative on a neighbourhood and positive on a smaller interval arbitrarily close to the maximum, so its contribution dominates the exponentially smaller complement. This also works at $\lambda=0$ by taking a small positive interval. At a point of negative density the same argument gives negative differences. This proves the limit for $a<1$. At $a=1$ use \eqref{p7:simple} for the upper bound.

Suppose $a=1$. It remains to exclude earlier negative entries for $k=3n-h$ with $h/\sqrt n\to\infty$, $h=o(n)$. Put $\Delta=Y_2-\log(1+k/n)\sim h/(4n)$. Use the boundary integral of $G_1(e^t)$ as in the proof of Theorem~\ref{p7:profile}, now detouring at radius $\Delta/8$ about $Y_2$. The leading pole contributes its full mass derivative, positive since
\[
 H_{n,k}''(Y_2)/H_{n,k}(Y_2)=h^2/9-4k/9 .
\]
On the real parts of the path the pole has zero jump. The remaining jump is positive just to the right of $Y_2$ by Corollary~\ref{p6:both}, and is nonnegative everywhere to its left. On an interval of radius $1/\sqrt n$ about the maximum its integral is at least a fixed multiple of $H_{\max}/(\sqrt n\,\Delta^2)$ since $w(t)\sim C/(2\beta(Y_2-t)^2)$. The remainder on the arcs is $O(H_{\max}\Delta^{-1} e^{-c n\Delta^2})$ by the quadratic expansion about the maximum and the pole bound of order two. More distant terms are exponentially small. Hence the difference is positive. For bounded $h/\sqrt n$ the $O(n^{-1/2})$ error in \eqref{p7:hermite} locates the first crossing to within $O(1)$ integer orders, proving the assertion.
\end{proof}

\section{The individual coefficients}\label{p7:sec5}

\begin{maintheorem}\label{p7:cert}
For $J=\lastindex$ and $A_j=1-b_j$ we have $0<A_1<\cdots<A_{\lastinc}<1$ and $\lastlow<C A_J<\lasthigh$. In particular $K_j>0$ through order $J$.
\end{maintheorem}

\begin{proof}\markpf{p7:cert}
In the recurrence of Sections~\ref{p3:sec2}--\ref{p3:sec4}, \texttt{angular.cpp} uses $768$ initial contacts, resolves the first $64$ poles separately and expands $zv/(1+zv)$ at the others through degree four with remainder $(zv)^5/(1+zv)$, $0\le z\le a_{65}^{-2}$, where $a_j$ are the positive contacts. For the initial phase moments put $y=t^2$ and integrate up to $t=13$. For $j\le51$ the omitted integral of $y^{2j}\rho(y)$ is bounded by $5\cdot10^{-70}169^{2j}$ since $\rho(y)\le20ye^{-y}$ there and $(y/169)^{103}\le e^{103(y-169)/169}$.

For the later integrals use $x=\sinh t$ with step $1/348$ through $2361/348$. In $|\Ima t|\le1/2$ put $y=\sinh|\Rea t|$. Then
\[
 \Rea x^2\ge .54y^2-.23,\qquad
 |1+zx^2|\ge(1-.23z)(1+.49zy^2),\qquad 0\le z\le.75 .
\]
For $D_+(x)=\prod(1+x^2/a_j^2)$ use $a_j\le j\pi$ and $\sum a_j^{-2}\le1/1.1^2+1/6<1$. Comparison with $\sinh(.7y)/(.7y)$ gives
$|1/D_+(x)|\le10(1+y)e^{-.7y}$. Also $|x|\le1+y$ and $|\cosh t|\le\cosh(\Rea t)$. The strip estimate in Section~\ref{p3:sec4} uses
\[
 4^{51-n}\sum_i p_{n,i}\{2(i+57-n)+1\}!<10^{310}
\]
with largest factorial argument $\maxpower$. Integration on both lines bounds the normalized trapezoidal error by $1200\cdot10^{310}(.7)^{-524}/(e^{348\pi}-1)<10^{-67}$.
For the omitted mesh terms use $D_+(x)^{-1}\le3xe^{-x}$ and bound the denominators at $442$. On each preceding step the polynomial and Jacobian increase by a factor less than $\exp(1.001\cdot524/348)<8$. The exponential decreases. Thus $240$ times the corresponding incomplete gamma integral from $442$ suffices, allowing a factor ten for normalization. The normalizing integral itself is enclosed with error $10^{-64}$ before division. The program \texttt{verify.py} checks the inequalities and enlarges all printed intervals for $C A_j$ by $10^{-14}$ times the larger of one and the endpoint magnitudes. The resulting intervals are disjoint and ordered.
\end{proof}

\begin{proposition}\label{p7:test}
Let $L_0=\testradius$. Suppose the height $b(w)$ of \eqref{p6:line} for $|x|$ continues holomorphically throughout the upper half-disc $0<|w|<1/L_0$, continuously to its boundary away from zero, with $|b|\le5$ on the semicircle. With $\mu(L)=(b(1/L+i0)-b(-1/L+i0))/(\pi i L)$, suppose
\begin{equation}\label{p7:tail}
           \int_y^\infty L^{2J}\mu(L)\dd L\ge0\qquad(y\ge L_0).
\end{equation}
Then $K_j>0$ at every order.
\end{proposition}
\begin{proof}
Cauchy's formula in $w^2$ writes $c_{1,j}=\int_{L_0}^\infty L^{2j}\mu(L)\dd L+e_j$ with $|e_j|\le5L_0^{2j}$, by the semicircle bound. For $j>J$ integration by parts against \eqref{p7:tail} gives $c_{1,j}\ge L_0^{2(j-J)}(c_{1,J}-10L_0^{2J})$. The last parenthesis is positive by the interval in Theorem~\ref{p7:cert} and rational comparison.
\end{proof}

\begin{research}\label{question-4}
Is $\cD$ nonnegative throughout $(0,1)$, so that Theorem~\ref{p7:first} locates the first negative difference to bounded error?
\end{research}

\par\Needspace{7\baselineskip}

\end{document}